\documentclass[11pt,a4paper]{article}
\usepackage[margin=22.5mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{25,51,68}
\definecolor{link}{RGB}{20,89,102}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={Positive Ricci curvature of String manifolds and the kernel of the Witten genus},
pdfauthor={Gerald H\"ohn},bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=2]{hyperref}
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{thmb}{Theorem B}
\newtheorem*{thmc}{Theorem C}
\newtheorem*{thmd}{Theorem D}
\newtheorem*{thme}{Theorem E}
\newtheorem*{corD}{Corollary}
\newcommand{\resultE}{\hyperref[integralbasis]{Theorem E}}
\newcommand{\resultD}{\hyperref[incgenerators]{Theorem D}}
\newcommand{\HH}{\mathbb H}
\newcommand{\HP}{\mathbb H\mathrm P}
\newcommand{\Sp}{\mathrm{Sp}}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\tr}{tr}
\newcommand{\resultB}{\hyperref[thmB]{Theorem B}}
\newcommand{\resultC}{\hyperref[thmC]{Theorem C}}
\DeclareMathOperator{\im}{im}
\newcommand{\calD}{\mathcal D}
\newcommand{\enlarged}{\widetilde{\calD}}
\newcommand{\mainresult}{\hyperref[main]{Theorem A}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\CP}{\mathbb{C}\mathrm{P}}\newcommand{\OP}{\mathbb{O}\mathrm{P}^2}
\newcommand{\Spn}{\mathrm{Spin}}\newcommand{\Str}{\mathrm{String}}
\newcommand{\Abase}{\widehat A_{\mathrm b}}
\newcommand{\A}{\widehat A}\newcommand{\W}{\varphi_W}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\calC}{\mathcal C}\newcommand{\calB}{\mathcal B}
\newcommand{\cO}{\mathcal O}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\Res}{Res}
\allowdisplaybreaks[1]
\makeatletter
\g@addto@macro\normalsize{%
  \setlength{\abovedisplayskip}{6.4pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{\abovedisplayskip}}
\makeatother
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Ric}{Ric}
\newcommand{\eps}{\varepsilon}\newcommand{\deriv}{\partial}
\newcommand{\m}{\mathfrak m}
\DeclareMathOperator{\Sig}{Sig}
\newcommand{\Pairs}{\mathcal T}
\newcommand{\sect}[1]{\ensuremath{\S}\,\ref{#1}}
\newcommand{\sects}{\ensuremath{\S\S}\,}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Positive Ricci curvature of String manifolds\\[5pt]
and the kernel of the Witten genus\par}
\vspace{7pt}
{\large Gerald H\"ohn\par}
\vspace{3pt}
{\small Department of Mathematics, Kansas State University\par}
{\small\href{mailto:gerald@monstrous-moonshine.de}{\texttt{gerald@monstrous-moonshine.de}}\par}
\vspace{4pt}
{\small Research draft, version 37 \enspace $\cdot$ \enspace 12/31/2026\par}
\end{center}
\begin{abstract}
We prove that in every positive dimension the kernel $J$ of the
Witten genus $\W$ in rational String bordism has a basis represented
by simply connected manifolds of positive Ricci curvature.
In dimensions $16$, $20$ and $24$ these representatives can be
chosen to form a $\Z$-basis of the lattice of integral classes in $J$.
We survey the evidence for the conjecture that $\W$ vanishes
on every closed String manifold of positive dimension admitting
such a metric.

For every standard Cayley plane bundle $E\to B$ over a closed
oriented base the characteristic number
$\A_2(E)=\A(E,\Lambda^2(TE\otimes\C))$ equals $\A(B)$.
The String total spaces over Ricci-positive bases of positive
dimension span the ideal $\calC=J\cap\ker\A_2$ degree by degree.
We describe $\calC/J^2$ over the ring of modular forms and
identify the span of differences over a common base with the
kernel on $J$ of the level-two elliptic genus.
Adjoining smooth well-formed weighted String complete intersections
enlarges $\calC$ in just six dimensions. The resulting space is
the intersection of $J$ with the span of thirteen families of
Ricci-positive String manifolds.

For every $4n\ge24$ we complete a basis of $\calC_{4n}$ to one of
$J_{4n}$ by a quaternionic incidence manifold $X$. Its fibre changes
from $\HP^1$ to $\HP^2$ over a locus $D$ with $\A_2(X)=\A(D)\ne0$.
We construct an integral String bordism to a Cayley plane bundle
over $D$. Every String structure on $X$ extends over this bordism.
Our metric construction works over any closed Ricci-positive base,
with no curvature assumption on $D$. In dimension $24$ the split
family over a quadric generates a sublattice of index $256$.
An incidence manifold over $\HP^2\times(S^4)^3$ and a Cayley plane
bundle over a linear section of $\mathrm{Gr}(2,6)$ give an integral basis.
\end{abstract}

\section{Introduction}\label{introduction}

By the Lichnerowicz formula \cite{hisLic}, the $\A$-genus of a
closed Spin manifold vanishes under positive scalar curvature and
hence under positive Ricci curvature. In each positive dimension
the only rational linear combinations of Pontryagin numbers that
vanish on all Spin manifolds of positive Ricci curvature are the
multiples of $\A$ \cite{HH}.

In 1990 Stephan Stolz announced his solution of the positive scalar
curvature problem for simply connected Spin manifolds of dimension
at least five \cite{hisSto,Sto92}. Prompted by this result, I suggested
in a footnote to my 1991 Diplom thesis on the complex elliptic genus
\cite{hisDipl}, p.~57, footnote~4, that Spin complete intersections
with $c_1>0$ might generate the kernel of $\A$ in rational Spin
bordism. By Yau's theorem \cite{Y} they admit K\"ahler metrics of
positive Ricci curvature.

Anand Dessai proved the assertion about Pontryagin numbers through
dimension $100$ using complete intersections \cite{D}, Proposition~3.5.
Philipp H\"ohn and I proved the general case using Spin Fano
complete intersections of quadrics and their products \cite{HH}.
For oriented bordism see Reiser \cite{hisR}, Corollary~D.

This paper concerns the analogous problem for String manifolds
and the Fourier coefficients of the Witten genus.
All manifolds representing bordism classes will be smooth and closed.

\paragraph{Definition of a String manifold.}\label{stringdef}
A \emph{String manifold} is a smooth manifold $M$ with a Spin
structure on its stable tangent bundle and a trivialization of its
integral Spin characteristic class
\[
                 \lambda(TM)=\tfrac12p_1(TM)\in H^4(M;\Z).
\]
More precisely, if $c:M\to B\Spn$ classifies the Spin bundle,
the trivialization is a nullhomotopy of
$M\xrightarrow{c} B\Spn\xrightarrow{\lambda} K(\Z,4)$.
Equivalently, it is a lift of $c$ to the homotopy fibre $B\Str$
of $\lambda$. These data constitute a \emph{String structure} on $M$.

For a given Spin structure the obstruction to such a lift is
$\lambda(TM)$. When it vanishes the choices up to homotopy form
a torsor for $H^3(M;\Z)$ \cite{hisRed}, Proposition~2.16.
Here $p_1/2$ denotes the canonical class on $B\Spn$. We use
$\lambda$ itself both for the bundles and for the integral
bordism in \sect{qgenus}.

\paragraph{The Witten genus.}
The $\A$-genus occurs as the constant term of Ochanine's level-two
elliptic genus at the Dirac cusp \cite{hisO,hisBT,HBJ}. For a String
manifold $X$ of dimension $4n$ it is also the constant term of the
normalized Witten genus $\W(X)$, a modular form of weight $2n$ for
the full modular group. The unnormalized genus
$\A(q,\mathcal L X)$ is formally the $\A$-genus of the free loop
space $\mathcal L X$ (\sect{conventions}).

In Zagier's expansion \cite{hisZag}, formula~(14), of the logarithm
of Witten's characteristic series \cite{hisWit}, the only
quasimodular Eisenstein series, $G_2$, is multiplied by $p_1$.
Thus modularity also holds for an oriented manifold on which all
Pontryagin numbers involving $p_1$ vanish.

Complete intersections again provide examples. For a smooth complete
intersection $X$ of positive complex dimension $2n$ and multidegree
$(d_1,\ldots,d_r)$ in $\CP^{2n+r}$, the condition $p_1=0$ gives
\[
 2n+r+1=\sum_i d_i^2,\qquad
 c_1(TX)=\left(\sum_i d_i(d_i-1)\right)h>0,
\]
where $h$ is the hyperplane class. Thus $X$ admits a metric of
positive Ricci curvature \cite{Y}. Landweber and Stong showed that
its Witten genus vanishes \cite{HBJ}, pp.~87--88.

A second example is the Cayley plane $\OP=F_4/\mathrm{Spin}(9)$.
It is String and has positive sectional curvature. Its Witten genus
is a cusp form of weight eight and hence zero.

The following conjecture \cite{S} dates from 1994
(see \cite{SCaine}, Conjecture~7.1).
Stephan Stolz presented it at the Bonn workshop on elliptic
cohomology in 1995 \cite{hisBonn}.

\begin{quote}
\textbf{Conjecture (vanishing).}\phantomsection\label{vanishingconj}
\emph{If a closed String manifold of positive dimension admits a
Riemannian metric of positive Ricci curvature, its Witten genus
vanishes.}
\end{quote}

In rational String bordism the conjecture says that the classes of
Ricci-positive String manifolds of positive dimension span a subspace
of the kernel of the Witten genus. The main result proves the
reverse inclusion. In every positive dimension the kernel has a basis
represented by simply connected String manifolds of positive Ricci curvature.
In dimensions $16$, $20$ and $24$ the representatives can be chosen
to form a basis of the lattice of integral classes in the kernel.

Dimension $24$ illustrates the difficulty. The rational kernel is
two-dimensional. Standard Cayley plane bundles with String total
space over Ricci-positive bases of positive dimension span the
line on which the twisted Dirac index
$\A_2(X)=\ind(D_X\otimes\Lambda^2 T_\C X)$ vanishes.
Adjoining smooth well-formed String complete intersections in a
single weighted projective space leaves this line unchanged.
A quaternionic incidence manifold $X_0$ with $\A_2(X_0)=24$
supplies a second generator.

\sect{statements} states the main results. \sect{evidence} surveys
the evidence for the vanishing conjecture.

\section{Statement of results}\label{statements}

\paragraph{Spin bordism.}
Put $P_d=\Omega_d^{\Spn}\otimes\Q$, $P=\bigoplus_d P_d$.
Let $P_d^+$ be the rational span of the classes of Ricci-positive
Spin manifolds for $d>0$ and set $P_0^+=0$. In this notation the Spin bordism result
\cite{HH}, Theorem~1.1, takes the form
\begin{equation}\label{spininput}
              P_d^+=\ker\bigl(\A:P_d\longrightarrow\Q\bigr).
\end{equation}

\paragraph{String bordism.}\label{bordintro}
Two closed String manifolds $M_0$, $M_1$ are bordant if
$M_0\sqcup(-M_1)$ bounds a compact String manifold inducing the
prescribed structures on the boundary.
With disjoint union and Cartesian product the rational ring is
\[
 R=\Omega_*^{\Str}\otimes\Q=\Q[x_2,\,x_3,\,x_4,\,\ldots],
 \qquad x_i\in R_{4i}.
\]
Subscripts on bordism groups denote real dimensions. Dimension $4n$
and modular weight $2n$ both have degree $n$. We take the indices
given by Pontryagin numbers to be zero in dimensions indivisible by four.
The forgetful map identifies $R$ with the subring of rational
oriented bordism on which all Pontryagin numbers involving $p_1$
vanish (\sect{conventions}). In particular, the rational class is
independent of the choice of trivialization.

\paragraph{The Witten kernel.}
Let $S=\Q[E_4,E_6]$ be the ring of modular forms for
$\mathrm{SL}_2(\Z)$ with rational Fourier coefficients. Both
Eisenstein series are normalized to have constant term one. The Witten genus is
a surjective graded homomorphism $\W:R\to S$. For a suitable choice
of polynomial generators,
\[
 \W(x_2)=E_4,\qquad \W(x_3)=E_6,\qquad
 J=\ker\W=(x_4,\,x_5,\,\ldots).
\]
The \emph{conormal module} $J/J^2$ retains the terms linear in
$x_4$, $x_5$, $\ldots$, since $J^2$ is generated by their pairwise products.
Multiplication therefore factors through $R/J=S$, giving
\begin{equation}\label{linearpart}
 J/J^2=\bigoplus_{i\ge4} S e_i,\qquad e_i=x_i\bmod J^2 .
\end{equation}
For instance $x_2x_4$ survives as $E_4e_4$ whereas $x_4^2$ vanishes.

\subsection{Theorem A. The Cayley plane bundle ideal}\label{mainresults}

Write $F=\OP=F_4/\Spn(9)$, oriented to have signature one.
A \emph{standard Cayley plane bundle} is a bundle $\pi:E\to B$
with fibre $F$ and structure group the compact group $F_4$ acting
in the usual way. For every closed oriented base $B$ the Witten
genus of $E$ vanishes.

In computing $\W(E)$ by the Borel--Hirzebruch formula \cite{hisBH},
I obtained a sum of three terms from the roots of $F_4$ and $B_4$,
one for each fixed point of a maximal torus on $F$. Clearing
denominators gave the addition identity for the Weierstrass
$\sigma$-function (\sect{addition}). Rainer Jung obtained the
same identity \cite{D}, Section~4, and \cite{M}, p.~2047.

The addition identity also characterizes the $\sigma$-function.
I learned this characterization from Mario Bonk \cite{Bonk}.
Among entire functions $f$ with $f'(0)=1$, the only solutions of
the cyclic identity in \sect{addition} are $\sigma$ and its
degenerations up to a factor $e^{az^2}$, immaterial on String
manifolds. As Gavrilov \cite{Gav} points out, the characterization
already occurs in Whittaker and Watson \cite{WW27}, Chapter~XX,
Miscellaneous Example~38.

The vanishing theorem for
bundles with nontrivial semisimple action on the fibre
(\sect{symmetrysurvey}) became clear to me
only after I learned of Liu's equivariant vanishing theorem
\cite{hisLiu}, Theorem~4.
For multiplicativity of other genera on Cayley plane bundles see
McTague \cite{hisMc} and Chernykh \cite{Cher}.

With no restriction on the base, the String total spaces of
standard Cayley plane bundles span the Witten kernel $J$
\cite{D,M}. If the base admits a metric of positive Ricci curvature,
so does the total space \cite{N,Poor}. Restricting the base to be
Ricci-positive and of positive dimension gives a subspace of $J$
that can be described by a single characteristic number.

Let $\calC_d\subset R_d$ be the rational span of the String total
spaces of standard Cayley plane bundles over closed connected
Ricci-positive bases of positive dimension, and put
$\calC=\bigoplus_d\calC_d$. Only the total space is required to
be String.

\paragraph{The characteristic number of the base.}
For $X$ closed and Spin, put $T_\C X=TX\otimes_\R\C$ and
\begin{equation}\label{indices}
 \A_j(X)=\A(X,\Lambda^j T_\C X)
        =\ind(D_X\otimes\Lambda^j T_\C X),\qquad j\ge0.
\end{equation}
In particular $\A_0=\A$. The constant and linear coefficients of $\W$
determine $\A$ and $\A_1$, so both vanish on $J$. The index
$\A_2$ is one of the integral coordinates of Han and Huang in
dimension $24$ \cite{HH22}, Theorem~1.

For any closed oriented $X$ we use the rational characteristic number
\[
            \A_j(X)=\int_X\A(TX)\ch(\Lambda^j T_\C X).
\]
For a standard Cayley plane bundle over any closed oriented base $B$,
\begin{equation}\label{bundleintro}
             \W(E)=0,\qquad \A_2(E)=\A(B).
\end{equation}
The calculation at the same three fixed points gives the second
identity by triality and a first-order deformation of $\A$.
If $E$ is String, then $B$ is Spin by \sect{pairs} and the second
identity also follows by comparing the leading terms of the level-two
elliptic genus $\Phi$ at the Dirac cusp (\sect{cusps}).
Lichnerowicz's theorem now gives $\calC\subseteq J\cap\ker\A_2$.
\mainresult{} gives the reverse inclusion.

\paragraph{The map on the conormal module.}

For homogeneous $x\in J$ and $y\in R$ the exterior square of a
direct sum gives
\begin{equation}\label{a2intro}
 \A_2(xy)=\A_2(x)\A(y)
          =\A_2(x)\,[q^0]\W(y).
\end{equation}
The other two summands vanish because $\A_1(x)=\A(x)=0$.
In particular $\A_2$ vanishes on $J^2$. To keep track of degrees, give $u$
degree one and define
$\rho:S\to\Q[u^2,u^3]$ by $\rho(E_4)=u^2$, $\rho(E_6)=u^3$.
For a form of weight $2n$ this gives its constant term times $u^n$.
Let $\m=(u^2,u^3)$ in $\Q[u^2,u^3]$. Then
$\m^2=u^4\Q[u]$, with $S$ acting through $\rho$.

\phantomsection\label{main}
\begin{mainthm}
The span $\calC$ is an ideal of rational String bordism. It satisfies
\begin{equation}\label{idealdescription}
        J^2\subseteq\calC,\qquad
        \calC_{4n}=\{x\in J_{4n}:\A_2(x)=0\}.
\end{equation}
In dimensions $4n\ge24$ it suffices to use bases that are smooth
Fano complete intersections in ordinary projective space.

There is a nonsplit exact sequence of graded $S$-modules
\begin{equation}\label{exact}
 0\longrightarrow\calC/J^2\longrightarrow J/J^2
 \xrightarrow{\ h\ }\m^2\longrightarrow0,\qquad
 h(\bar x)=u^n\A_2(x)\quad(x\in J_{4n}).
\end{equation}
The kernel is free over $S$ on one generator in each degree $n\ge6$
and one additional generator in each of degrees $7$ and $8$.
The quotient ring is the square-zero extension
$R/\calC\simeq S\ltimes\m^2$ for the action $\rho$.
\end{mainthm}

The ring section comes from lifting $E_4,E_6$ to $R$. The obstruction
to an $S$-linear section of \eqref{exact} is explained in \sect{quot}.

In particular $\calC_{4n}$ has codimension one in $J_{4n}$ for
$n\ge4$. By duality, the rational linear combinations of Pontryagin
numbers vanishing on these bundles are precisely the combinations
of $\A_2$ and the Fourier coefficients of $\W$ on String manifolds.
The proof is independent of the vanishing conjecture.

The positive dimension of the base matters. The Cayley plane itself
has $\A_2(F)=1$, so $\calC_{16}=0$ and $J_{16}=\Q\cdot[F]$.
The transfer in \sect{transfer} gives generators $x_i$ with
$\A_2(x_i)=1$ for $i\ge4$. In dimension $24$, $(J^2)_{24}=0$ and
\[
 J_{24}=\Q x_6\oplus\Q x_2x_4,\qquad
 h(a e_6+bE_4e_4)=(a+b)u^6,\qquad
 \calC_{24}=\Q(x_6-x_2x_4).
\]
Intrinsic coordinates (\sect{intrinsic}) identify
$(J/J^2)_{4n}$ with $\bigoplus_{j=4}^n S_{n-j}$, where $S_r$
consists of forms of weight $2r$. After rescaling, $\A_2$ adds
their constant terms.

\paragraph{From Spin bases to String total spaces.}
For a standard bundle classified by $f:B\to BF_4$ the vertical
tangent bundle is Spin. Since $F$ is $7$-connected, the existence
of a String structure on $E$ amounts to a Spin structure on $B$
satisfying
\[
 \lambda(TB)+2 f^*a=0\quad\text{in }H^4(B;\Z),
\]
with $a$ the generator fixed in \sect{pairs}. In particular
the base need not be String. For other fibres the vertical $w_2$
can cancel that of the base. \sect{compact} explains how
rigidity limits this possibility.

A single circle in $\Spn(9)\subset F_4$ gives a surjective formal
transfer $T:P_{4m}\to J_{4m+16}$ with $\A_2 T=\A$. Thus
$T(\ker\A)=J\cap\ker\A_2$ degree by degree. The geometric realization
uses a spanning set for $\ker\A$ consisting of Spin Fano complete
intersections with $p_1$ divisible by four. For each such base $B$,
the construction fixes $f^*a=-p_1(TB)/4$ and interpolates in the
higher classes of the principal bundle.

\paragraph{Comparison with quaternionic projective plane bundles.}
Kreck and Stolz \cite{KS93}, Proposition~3.4(1), describe the
kernel of Ochanine's $KO$-valued elliptic genus in Spin bordism
by $\mathbb H\mathrm P^2$-bundles with structure group
$\mathrm{PSp}(3)$ whose underlying Spin base bounds. The classifying
map of the bundle need not extend over the bordism.

For a Cayley plane bundle with String total space $E\to B$,
write $b$ for the bordism class of the base with its bundle data,
$Ub=[B]$ for the underlying Spin class and $\tau b=[E]$ for the
String class. Extending linearly to rational sums gives the
following comparison (see \sect{pairs}).
\[
\begin{array}{c|c}
 \text{additional condition on }b&
 \text{image under }\tau\\ \hline
 \text{none} & J\\
 \A(Ub)=0 & \calC=J\cap\ker\A_2\\
 Ub=0 & J\cap\ker\Phi .
\end{array}
\]
The middle row follows from \mainresult{} and Theorem~\ref{source}, as in \eqref{diagram}.
For the last row Proposition~\ref{fixedvariation} shows that
differences over the same Spin Fano complete intersection suffice.
The underlying base then cancels in bordism.

\subsection{Theorem B. Adjoining complete intersections}\label{introB}

By \mainresult{}, the quotient $J_{4n}/\calC_{4n}$ is one-dimensional
for $n\ge4$. A String complete intersection in the Witten kernel
generates this quotient precisely when $\A_2\ne0$.

Let $\calD^{\rm ord}$ be the graded rational subalgebra of $R$ generated
by $\calC$ and smooth String complete intersections of positive dimension
in ordinary complex projective space. Let $\calD$ be defined in the same
way allowing smooth well-formed String complete intersections in a
single weighted projective space. Neither algebra contains a unit.

\phantomsection\label{thmB}
\begin{thmb}
Put $\Sigma=\{16,20,28,32,40,52\}$. For each $d\in\Sigma$ let $X_d^{\rm ci}$
be the complete intersection of real dimension $d$ in
Table~\ref{exceptions}. Then
\begin{equation}\label{Dsplit}
 \calD^{\rm ord}=\calC\oplus
       \bigoplus_{d\in\Sigma\setminus\{52\}}\Q\cdot[X_d^{\rm ci}],
 \qquad
 \calD=\calD^{\rm ord}\oplus\Q\cdot[X_{52}^{\rm ci}].
\end{equation}
Thus for $d=4n\ge16$, $\calD_d=J_d$ if $d\in\Sigma$ and
$\calD_d=\calC_d$ otherwise. The corresponding pairs of dimensions
$(\dim(\calD_d/\calC_d),\dim(J_d/\calD_d))$ are $(1,0)$ and $(0,1)$,
respectively.
All products of two elements of $\calD$ lie in $\calC$. The ideal
of $R$ generated by $\calD$ is $J$.
\end{thmb}

The first five contributions come from the multidegrees
$(2,2,2)$, $(2,3)$, $(4)$, $(2,2,2,3)$ and $(2,2,4)$, respectively.
The sixth is a double cover of $\CP^{26}$ branched over a sextic.
In dimension $24$, $\calD_{24}=\calC_{24}$, whereas
$x_2[X_{16}^{\rm ci}]\in J_{24}$ has $\A_2=72$. Thus allowing
arbitrary bordism multipliers changes the answer.

\subsection{Theorem C. Comparison with other constructions}\label{introcomparison}

The preceding theorems give a short test for a rational String
class $x$ of dimension $d=4n\ge16$,
\begin{equation}\label{membership}
 x\in\calD_d\quad\Longleftrightarrow\quad
 \W(x)=0\quad\text{and}\quad
      \big(d\in\Sigma\ \text{or}\ \A_2(x)=0\big).
\end{equation}
Among the thirteen families of Table~\ref{summary}, (2) consists
of bundles with compact Lie structure group and (3) of complete
intersections in products of weighted projective spaces.
In (2) we assume that the fibre $F$ has $\W(F)=0$.

\phantomsection\label{thmC}
\begin{thmc}
In each real dimension $d=4n\ge16$, the Ricci-positive String
manifolds in Table~\ref{summary} span exactly $\calD_d$ in rational
String bordism. Families (2) and (3) alone suffice.

Let $\enlarged_d$ be the rational span of all thirteen families
after removing only the condition $\W(F)=0$ in (2). Then
\[
                   \enlarged_d\cap J_d=\calD_d .
\]
\end{thmc}

In particular, allowing bundles with nonzero Witten genera
and then taking linear combinations in which the genera cancel
adds no class to $\calD_d$.
The equality $\enlarged_d=\calD_d$ in every such dimension
is equivalent to the vanishing conjecture (\sect{familyspan}).

Table~\ref{summary} compares (2) and (3) with homogeneous spaces,
intersections in flag varieties, zero loci on Grassmannians,
biquotients, manifolds of cohomogeneity one and branched covers.

The covers of $E_6/P_1$ and $E_8/P_1$ constructed in \sect{cover}
have dimensions $32$ and $156$. Neither is a smooth bundle with
closed connected base and fibre of positive dimension. Both classes
lie in $\calC$ and each is independent of the weighted complete
intersections modulo $J^2$. In dimension $156$ the $34$ reduced
complete-intersection classes and the double cover remain independent
modulo $J^3$.
The eighteen bundles obtained from the twistor space of the Rosenfeld
plane EVI give a basis of $(\calC/J^2)_{64}$. A nineteenth has
$\A_2=2$ and completes the basis of $(J/J^2)_{64}$. Its base has
nonzero $\A$-genus, and positive Ricci curvature on the total space
remains undecided.

Above dimension $52$, $\enlarged_d\cap J_d=\calC_d$. For equal-rank biquotients the general
case with several simple numerator factors and a nonabelian acting
group remains open. A free quotient of a cohomogeneity-one
manifold may have higher cohomogeneity \cite{secST}. The Brieskorn
examples are treated in \sect{isolated}. A metric construction
such as \cite[Theorem~A]{isoSW}, need not determine the isotropy
representations or the characteristic numbers. For applications of Wiemeler \cite{W}, Corollary~1.3, the remaining
Fano ambient varieties of
complex dimension $N$ would have index at most $N-3$ and $p_1$
a positive integral multiple of the square of the ample generator.
\sect{towers} covers the families surveyed in \cite{ACH}, assuming
a well-formed presentation in the weighted case.

In dimension $24$, \sect{bottquad} gives a simply connected smooth
String manifold with $\W=0$ and $\A_2=194\,816$. Whether that
particular manifold admits positive Ricci curvature remains open.
For smooth holomorphic intersections in the same construction the
rational bordism class vanishes.

\subsection{Theorem D. A basis of the Witten kernel in every dimension}\label{introRational}
\phantomsection\label{incgenerators}
\begin{thmd}
In every positive dimension the kernel of the Witten genus in
rational String bordism has a basis represented by closed simply
connected String manifolds of positive Ricci curvature.

For $n\ge6$ the incidence manifold $X_n^{\rm inc}$ defined by
\eqref{incidenceX} and \eqref{incparams} is such a representative in
dimension $4n$ and satisfies
\begin{equation}\label{incsplit}
  \W(X_n^{\rm inc})=0,\qquad \A_2(X_n^{\rm inc})>0,\qquad
  J_{4n}=\calC_{4n}\oplus\Q[X_n^{\rm inc}] .
\end{equation}
For every such $n$, the quadric family \eqref{incidenceX} has
infinitely many distinct images in $J_{4n}/\calC_{4n}$.
\end{thmd}

\begin{corD}
In each positive dimension, every rational linear combination of
Pontryagin numbers that vanishes on all closed String manifolds of
positive Ricci curvature is, on String bordism, a rational linear
combination of the Fourier coefficients of the Witten genus.
\end{corD}

\begin{proof}
By \resultD{}, such a linear combination in dimension $d$ vanishes
on a basis of $J_d$ and hence factors through $R_d/J_d$. The Fourier
coefficients of the Witten genus separate points of this
finite-dimensional space and therefore span its dual.
\end{proof}

The converse of the corollary is precisely the vanishing conjecture.

\paragraph{The incidence construction.}
Let $E$, $V$ be quaternionic Hermitian bundles of ranks one and
three over a closed manifold $B$. For a smooth section $A$ of
$\operatorname{Hom}_\HH(E,V)$ transverse to zero, take the lines
in $V_b$ perpendicular to $\operatorname{im}A_b$. The fibre is
$\HP^1=S^4$ away from $D=A^{-1}(0)$ and $\HP^2$ over $D$.
The total space has dimension $\dim B+4$. It admits a metric of
positive Ricci curvature whenever $B$ does (Theorem~\ref{geometric}).

\begin{samepage}
For oriented $B$ there is a bordism to a standard Cayley plane
bundle over $D$ extending every String structure on the incidence
manifold (Theorem~\ref{incbord}). Thus in the String case $\W=0$ and
$\A_2=\A(D)$ by \eqref{bundleintro}. When this index is nonzero,
$D$ itself admits no metric of positive scalar curvature. The metric
on the incidence manifold requires no curvature assumption on $D$.\par
\end{samepage}

For \resultD{} we use sums of quaternionic lines induced by powers
of a line bundle on $Q^{2n-2}$. These examples enlarge
$\calD_{4n}$ in dimensions $24$, $36$, $44$, $48$ and every $4n>52$.
In the six dimensions of $\Sigma$ that span is already the full kernel.

\subsection{Theorem E. Integral bases in dimensions 16, 20 and 24}\label{introE}
Consider the lattice of integral classes in the rational Witten kernel
\[
             J_d^{\Z}=J_d\cap\im\bigl(\Omega_d^{\Str}\longrightarrow R_d\bigr).
\]
The first three nonzero groups occur in dimensions $16$, $20$ and
$24$, with ranks $1$, $1$ and $2$, respectively, by \eqref{dim}.

\phantomsection\label{integralbasis}
\begin{thme}
For $d=16,20,24$ the lattice $J_d^{\Z}$ has a $\Z$-basis represented
by closed simply connected String manifolds of positive Ricci curvature.
In dimension $16$ one can take the Cayley plane $\OP$ and in dimension
$20$ a smooth section $X_{20}^{\rm lin}$ of $E_6/P_1$ by six general
hyperplanes. The respective integral coordinates are $\A_2$ and
$\A_2/2$. We have
\[
             \A_2(\OP)=1,\qquad \tfrac12\A_2(X_{20}^{\rm lin})=1 .
\]
In dimension $24$ one can take a standard Cayley plane bundle $P$ over
a section of $\mathrm{Gr}(2,6)$ by four Pl\"ucker hyperplanes and an
incidence manifold $X_*$ over $\HP^2\times(S^4)^3$. The integral
coordinates $(\A_2,\sigma/8)$ take the values
\[
 (\A_2,\sigma/8)(P)=(0,1),\qquad
 (\A_2,\sigma/8)(X_*)=(1,32).
\]
The split quadric family \eqref{dioph}--\eqref{incidenceX} in dimension
$24$ generates a subgroup of index $256$ in $J^{\Z}_{24}$.
\end{thme}

Clearing denominators in \resultD{} and taking disjoint unions
with suitable orientations gives a Ricci-positive representative
of some positive multiple of each class in $J_d$ for $d\ge2$.
For $d=16,20,24$, \resultE{} gives such a representative of
each integral class itself. These representatives may be disconnected.

\begin{quote}
\textbf{Conjecture (realization).}
\emph{Let $M$ be a closed String manifold of dimension $d\ge2$
with $\W(M)=0$. Then there is a closed connected String manifold
$N$ of dimension $d$ admitting a metric of positive Ricci curvature
such that $[M]=[N]$ in $R_d$.}
\end{quote}

Equivalently, for some integer $k>0$, the disjoint union of $k$
copies of $M$ is String bordant to the disjoint union of $k$ copies
of $N$. If $4\nmid d$, the round sphere suffices since $R_d=0$.
For the corresponding question in Spin bordism see Reiser
\cite{hisR}, Question~5.10.

\paragraph{The first quadric example.}
Dimension $24$ is the first in which $\calD_d$ is a proper
subspace of $J_d$. On a smooth quadric $B=Q^{10}\subset\CP^{11}$
six more quadrics meeting transversely give a map
$\OO_B(-2)\to B\times\C^6$. Identify $\C^6$ with $\HH^3$ using
right multiplication by $i$ and extend by quaternionic linearity
to $A:\OO_B(-2)\otimes_\C\HH\to B\times\HH^3$. Put
\begin{equation}\label{firstinc}
 X_0=\{(b,\,\ell)\in B\times\HP^2:\ell\perp\operatorname{im} A_b\}.
\end{equation}
Here $D$ is the intersection of the seven quadrics.
We obtain $\A_2(X_0)=24$ and $\sigma(X_0)=2816$, so
\begin{equation}\label{D24split}
 J_{24}=\calC_{24}\oplus\Q[X_0]=\calD_{24}\oplus\Q[X_0].
\end{equation}
In particular $[X_0]\notin\enlarged_{24}$ by \resultC{}. The choice \eqref{incparams} for $n=6$ gives a different
example, with $\A_2=1694$. The two examples form a rational basis.
Every member of the split quadric family in dimension $24$ is
simply connected, String and Ricci-positive with
$\W=0$, $\A_2=\A(D)>0$ and $\sigma=\sigma(D)$.

\paragraph{Notation for the principal subspaces.}
In each dimension $d=4n\ge16$ we have
\[
 \underbrace{\calC_d}_{\text{standard Cayley plane bundles}}
 \ \subseteq\
 \underbrace{\calD_d}_{\text{span of Table~\ref{summary}}}
 \ =\ \underbrace{\enlarged_d}_{\text{no fibre genus condition in (2)}}
 \ \cap\ \underbrace{J_d}_{\text{Witten kernel}} .
\]
Here $\calC_d$ uses only Ricci-positive bases of positive dimension.
The integral lattice in $J_d$ is denoted by $J_d^\Z$.

\subsection*{Organization of the paper}
\addcontentsline{toc}{subsection}{Organization of the paper}
After the survey in \sect{evidence}, we derive \eqref{bundleintro}
in \sect{problems} by triality and the addition law for the Weierstrass
$\sigma$-function. The proof of \mainresult{} in
\sects\ref{proofA}--\ref{quot} uses Theorem~\ref{source} on bordism of pairs.
\sect{bases} gives bases of $\calC_d$ through dimension $100$.
We prove \resultC{} in \sect{familyspan} using \resultB{}
(\sect{proofB}), \sects\ref{compact}--\ref{evi} and Appendix~\ref{prod-sec}.
The two longer estimates for the group actions are the
\hyperref[biq:estimate]{rank estimate} in Proposition~\ref{biq:simple}
and the construction of a \hyperref[common:direction]{common torus direction}
in Proposition~\ref{cohomone:bound}.
\sect{signaturesec} treats differences of Cayley plane bundles over a common base.

For \resultD{} one can pass from \mainresult{} and the first two
examples of Table~\ref{exceptions} directly to \sect{incsec}.
We prove \resultE{} in dimensions $16$ and $20$ in \sect{flagapp}
and in dimension $24$ in \sect{numberssec}. The metric construction
in \sects\ref{qlink}--\ref{join} is independent of the bordism
calculation and completes both proofs. In particular, neither
proof depends on the comparison in \resultC{}.
Appendix~\ref{appfilling} prescribes the boundary curvatures of a
filling and uses it to shrink the regular fibres at a fixed cut.
Appendix~\ref{computer} describes the accompanying calculations.

\section{Evidence for the vanishing conjecture and attempts at a proof}\label{evidence}

The \hyperref[vanishingconj]{vanishing conjecture} remains open. In dimension $4n>0$ positive scalar
curvature already forces the constant term $\widehat A(M)$ to vanish.
The remaining cusp form has weight $2n$, so it vanishes below
dimension $24$ and in dimension $28$. In dimensions $24$, $32$, $36$, $40$, $44$
and $52$ the cusp space is one-dimensional and the first Fourier
coefficient determines the form. Since
\[
 [q]\W(M)=\A_1(M)-4n\widehat A(M),\qquad
 \A_1(M)=\ind(D_M\otimes T_{\C}M),\qquad T_{\C}M=TM\otimes_{\R}\C,
\]
the question in these dimensions reduces to the vanishing of $\A_1$.
Stolz \cite{S}, Section~6.1, observed that positive scalar curvature
alone does not suffice in dimension $24$ or in dimensions $4n\ge32$.
For a simply connected String $24$-manifold $X$ with positive scalar
curvature and $\W(X)=24\Delta$, equivalently $\A(q,\mathcal L X)=24$,
see Devalapurkar \cite{Deva}, proof of Corollary~6.3 and Remark~6.7.

\subsection{Group actions and bundles}\label{symmetrysurvey}
For homogeneous Spin manifolds $G/H$ of positive dimension with
$p_1=0$, Matthias Kreck, Wilhelm Singhof and Stephan Stolz proved
vanishing by an explicit calculation \cite{S}, p.~790. Their
calculation covered compact semisimple $G$ whose universal cover
has no factor of type $E_6$, $E_7$ or $E_8$. McTague \cite{M}, p.~2047,
also mentions their proof for Cayley plane bundles.

Liu's equivariant vanishing theorem \cite{hisLiu}, Theorem~4,
applies when the equivariant $p_1$ of a nontrivial circle action
on a connected String manifold comes from $BS^1$. At a fixed point
the sum of the squared rotation weights gives the required sign.
Without fixed points all Pontryagin numbers vanish. In Bonn Liu treated
the case of $2$-connected String manifolds
\cite{LiuBonn}, discussion following Theorem~1.
For the connection with the conjecture see \cite{LiuMT}, after Corollary~2.3, and
\cite{LiuICM}, after Corollary~2.2.

Applied to homogeneous String manifolds, Liu's theorem gives
vanishing also in the exceptional cases \cite{D}, Section~2,
and \cite{M}, p.~2047. Dessai \cite{D} also records my independent
argument in the homogeneous case just before his Theorem~2.5.
Dessai \cite{Des94,DesTh,hisDes99,hisDes00}
observed that Liu's condition holds for a suitable circle in a
nontrivially acting $S^3$. For the resulting equivariant vanishing
theorem for $S^3$-actions see Stolz \cite{S}, Theorem~3.3, and
F\"orster \cite{secFor}, pp.~8, 17.

More generally, let a compact connected semisimple Lie group $G$
act nontrivially on a closed connected String manifold $F$. Then
the $G$-equivariant Witten genus of $F$ vanishes. Consequently the
Witten genus vanishes on the total space of every smooth bundle with
fibre $F$ and structure group $G$ over a closed oriented base
\cite{D}, Theorems~2.5 and~2.6. Dessai also proves the conjecture
for cohomogeneity-one manifolds \cite{D}, Corollary~3.3.
Liu, Ma and Zhang
\cite{LMZ}, Corollary~3.2 and Conjecture~6.1, treat foliations with
leafwise $S^3$-symmetry and formulate a leafwise version of the
conjecture.

Wiemeler \cite{Wsym}, Corollaries~4.2 and~4.5, also obtains
vanishing from actions on a product. For instance, let $M$ be Spin
with $p_1(M)=0$ and let $G$, $H$ be compact connected semisimple
groups. If $G$ acts almost effectively on $M\times H/T$, with
$T$ a maximal torus of $H$ and $\mathrm{rank}\,G>\mathrm{rank}\,H$,
then $\W(M)=0$.

For an almost effective torus action on a Spin manifold with
$p_1=0$ rationally, rank greater than $b_2$ suffices
\cite{hisWt}, Theorem~1.1. Corro and Galaz-Garc\'ia
\cite{Corro}, Proposition~E, prove vanishing for simply connected
String manifolds with an effective torus action of cohomogeneity two.
Wiemeler \cite{secWtor} shows that toric String Fano manifolds are
products of projective lines and proves vanishing for String torus
manifolds with invariant metrics of nonnegative sectional curvature.

For biquotients with simple numerator, Dessai \cite{D}, Section~3,
reports vanishing for the cases in Eschenburg's list and points out
that the list is incomplete. Proposition~\ref{biq:simple} uses the two
homomorphisms defining the action and avoids classification.

\subsection{Complete intersections}
F\"orster's dissertation \cite{secFor} treats generalized complete
intersections in compact Hermitian symmetric spaces. For products
of projective spaces his residue argument requires orthogonality
to the other columns and a norm identity for just one column of the
degree matrix \cite{secFor}, Proposition~3.1 and Theorem~3.3.
Chen and Han \cite{hisCH}, Theorem~1.1, allow signed degrees in
$\prod_j\CP^{n_j}$ when $n_j\ge m_j+2$, where $m_j$ counts the
equations involving the $j$th factor. Further results concern
Grassmannians and flags \cite{hisZZ,hisZh}, toric varieties
\cite{hisX} and two-stage generalized Bott manifolds \cite{hisLHL}.
For variants involving $\mathrm{Spin}^c$ structures and mod-two
indices see Chen, Han and Zhang \cite{CHZnote,CHZ}. Gettig's
dissertation \cite{G}, Theorems~4.3.8 and~4.3.15, uses generalized
Spin structures to study zero loci and branched covers. His
branched-cover theorem applies to the examples in
\sects\ref{wci} and~\ref{cover}.

Wiemeler \cite{W}, Theorems~1.1, 1.2 and Corollary~1.3, uses
symmetries of the ambient $\mathrm{Spin}^c$ manifold $Y$. Under his
hypotheses on the action, the extended normal bundle $V$ need only
satisfy $w_2(V)=w_2(Y)$ and $p_1(V)=p_1(Y)$ in $H^4(Y;\Q)$.
In particular, in a Fano manifold $Y$ with $b_2(Y)=1$ and an
effective two-torus action, every String complete intersection of
complex dimension at least four is Fano and has vanishing Witten genus.
The same corollary allows an almost effective action of a simply
connected compact Lie group with a fixed point.
\sects\ref{bottsplit}, \ref{bottquad} and~\ref{towers}
compute the additional index for the indicated families.

\subsection{Curvature and indices}
Dessai \cite{Des05,Des07} proves $\A_1=0$ on positively sectionally
curved Spin manifolds of dimension different from eight with an
effective isometric two-torus action. In the $2$-connected case
a circle suffices. This proves the conjecture under these hypotheses
through dimension $44$ and in dimension $52$
\cite{D}, Proposition~3.4. In dimension $24$ an effective isometric
four-torus under positive sectional curvature forces the first
three Dirac-cusp coefficients of the level-two genus to vanish
\cite{Des07}, Theorem~17. In particular
$\A_2=\ind(D_M\otimes\Lambda^2 T_{\C}M)$ vanishes.
Weisskopf \cite{Wei17}, Theorem~1.3 (see also \cite{WeiTh}), obtains $\A_1=\A_2=0$ on closed Spin
manifolds of dimension $4n\ge24$ under positive sectional curvature and effective
isometric torus symmetry of rank at least five if $x^n=0$
for every $x\in H^4(M;\Q)$.

Bettiol and Goodman \cite{hisBG}, Theorems~A--C, give explicit
curvature operator inequalities $C_r(R)>0$. For String manifolds
of dimension $4n$, the inequality with $r=\dim M^{\rm cusp}_{2n}>0$ implies
$\W=0$, where $M^{\rm cusp}_{2n}$ denotes the cusp forms of weight $2n$.
Their estimate on the exterior square gives $\A_2=0$ under $C_2(R)>0$
on Spin manifolds of dimension $4n\ge8$. They also prove a converse
in dimensions $24\le d<48$ and $d=52$ \cite{hisBG}, Section~1.3. If a String manifold has
$\W=0$, some positive multiple of its Spin bordism class has a Spin
representative with $C_1(R)>0$. This inequality can hold on manifolds
with infinite fundamental group and thus does not imply positive
Ricci curvature.

Chen, Ge and Han
\cite{hisCGH}, Theorem~1.3, prove vanishing on String manifolds
with infinite fundamental group for sequences of metrics with
$\Ric\ge-1$, diameter tending to zero and a uniform volume-normalized
$L^p$ bound on curvature for some $p>\dim M/2$.

\subsection{Loop spaces and chiral algebras}
Stolz's heuristic argument \cite{hisBonn,S} starts from Witten's
formal interpretation of $\A(q,\mathcal L X)$ as the Dirac index
on the free loop space, equivariant for rotation of loops
\cite{hisWit}, p.~165, (17)--(18). In his 2009 lectures
\cite{SCaine}, pp.~21--22, Stolz used $\mathbb H\mathrm P^2$ to
explain why an argument applying a Weitzenb\"ock formula separately
to the twisted Dirac operators would have to use the String condition.
The proposed curvature term
$\int_0^1\Ric_M(\dot\gamma,\dot\gamma)\,dt$
is positive on nonconstant loops for $\Ric_M>0$
\cite{DesFlat}, Section~4. For early work by Paycha and Rosenberg
see \cite{Loop99}, pp.~6--7. Takata constructs a localized
circle-equivariant index in $KK$-theory and discusses the problem
of recovering the Witten genus \cite{Tak}, Problem~4.26.
See also Berwick-Evans \cite{BE}.

Following Witten \cite{Wit02}, Tan and Yagi \cite{hisTY} studied
the effect of instantons on the chiral algebra of the $(0,2)$ model
for complete flags. Yagi's dissertation \cite{YagiTh}, Chapters~4--5,
develops this approach. For a compact K\"ahler String target with
$c_1>0$ containing a projective line with holomorphically trivial
normal bundle, Yagi \cite{Yagi12,hisYagi} gives a physical argument
for vanishing of the chiral algebra and hence of the index.
For gauged models see Tan \cite{Tan15}. Dai \cite{Dai} announced
an approach using chiral differential operators.

\subsection{Refinements and converses}
For canonical connections and three-forms associated to String
structures see Redden \cite{RedTh,hisRed}. Qin Li \cite{QinLi} studied
the Pontryagin form condition for invariant metrics on $G/T^j$.
Shim discusses the conjecture in the setting of indefinite String
structures \cite{ShimTh}, Conjecture~6.1.2. Reiser
\cite{ReiserTh}, Section~3.2, discusses its implications for the
passage from positive scalar to positive Ricci curvature.
Crowley and Wraith \cite{CW}, Conjecture~1.2, conjecture that a highly
connected manifold admitting positive scalar curvature and having
vanishing Witten genus admits positive Ricci curvature after connected
sum with a suitable homotopy sphere. Botvinnik and Labbi \cite{BL}, Corollary~B,
show that for a $(3+r)$-connected String manifold of dimension
at least $9+2r$ with vanishing Witten genus, some connected sum
of copies admits positive $(r+2)$-curvature, $0\le r\le3$.

Dessai \cite{Des94}, Corollary~5, showed that a String manifold has
vanishing Witten genus precisely when some positive multiple of its
bordism class has a representative with a smooth $S^3$-action
nontrivial on each component. One can take a Cayley plane bundle
with circle structure group \cite{D}, Theorem~2.8. Jung and Dessai
described the rational kernel in terms of Cayley plane bundles, and
McTague \cite{M}, Theorem~1 and p.~2047, proved that standard
$F_4$-bundles generate the kernel over $\Z[1/6]$. The curvature
of the base plays no role in these results.\footnote{In
Dessai's $24$-dimensional example \cite{D}, (5.4), the base $B$ is an
intersection of four hypersurfaces in $\CP^8$ with $\sum d_i^2=9+8a^2$,
$a\ne0$. Modulo eight, exactly one $d_i$ is odd and at least one is
divisible by four. Thus $\sum d_i\ge9$ and, as in \eqref{inctwist},
$\A(B)=2h^0(B,\OO_B((\sum d_i-9)/2))>0$. Burdick
\cite{BurTh}, Section~1.1.2.2, p.~11, describes these generators as
Ricci-positive. Dessai's fibrewise $S^3$-action
\cite{D}, Theorem~2.8 and Proposition~2.9, leaves the metric question
open for this total space.}

McTague's formulation uses connected structure groups.
Connectedness alone does not suffice for smooth bundles.
Yuanchu Li \cite{YuLi} constructs a smooth
Cayley plane bundle over $S^8$ with fibrewise positive scalar
curvature whose String total space has Witten genus a nonzero
multiple of $\Delta$. Since $S^8$ is simply connected, the group
reduces to $\operatorname{Diff}_0(\OP)$. There is no compact Lie
reduction by Proposition~\ref{introC}. Li also proves that the total spaces of smooth Cayley plane bundles with
fibrewise positive scalar curvature span the rational kernel of
$\widehat A$ in String bordism. For smooth bundles with nonzero
$\A$-genus see Mandal and Sarkar \cite{MS26}, Theorem~1.6,
and the discussion in \sect{smoothcayley}.

\section{The infinitesimal genus and the Cayley plane}\label{problems}
Localization at three fixed points proves both formulas in
\eqref{bundleintro}. The $\A$-series deformed over
$\Q[\eps]/(\eps^2)$ has fibre integral $\eps$. The addition law for $\sigma$ makes
the fibre integral of the Witten series zero.

\subsection{Rational String bordism and the Witten genus}\label{conventions}
We write $\sigma$ for the signature and $L(V)$ for
Hirzebruch's signature class of a real vector bundle $V$. For a
complex bundle $U$ let $S_t(U)=\sum_{i\ge0}S^i(U)t^i$ denote its
total symmetric power, extended to virtual bundles by multiplicativity.
On a closed Spin manifold $M$ of real dimension $d=4n$ we normalize
the Witten genus by
\begin{equation}\label{witten}
 \W(M)=\ind\left(D_M\otimes
 \bigotimes_{r\ge1}S_{q^r}(T_\C M-\C^d)\right).
\end{equation}
For a String manifold of dimension $4n$ this is a modular form of
weight $2n$ on $\mathrm{SL}_2(\Z)$ with constant term $\A(M)$
\cite{HBJ,hisZag}. Denote the associated normalized multiplicative
characteristic class by $\mathcal W_q$. In terms of the Pontryagin
roots given by $p(TM)=\prod_\nu(1+z_\nu^2)$ it is
\[
 \mathcal W_q(TM)=\prod_\nu\left(\frac{z_\nu/2}{\sinh(z_\nu/2)}
 \prod_{r\ge1}\frac{(1-q^r)^2}{(1-q^re^{z_\nu})(1-q^re^{-z_\nu})}\right).
\]
The formula $\W(M)=\int_M\mathcal W_q(TM)$ extends the definition
to closed oriented manifolds of dimension $4n$.

\paragraph{The formal $\A$-genus of the loop space.}
Put $\mathcal L X=C^\infty(S^1,X)$, $q=e^{2\pi i\zeta}$ with
$\operatorname{Im}\zeta>0$, and
$\eta(\zeta)=q^{1/24}\prod_{r\ge1}(1-q^r)$. For a closed Spin
manifold $X$ of dimension $d=4n$ we write
\[
 \A(q,\mathcal L X)
   =q^{-d/24}\ind\!\left(D_X\otimes
          \bigotimes_{r\ge1}S_{q^r}(T_\C X)\right)
   =\frac{\W(X)}{\eta(\zeta)^d}
\]
for the \emph{unnormalized Witten genus}
\cite{hisWit}, p.~165, (17)--(18), using $S_t(\C^d)=(1-t)^{-d}$.
For String $X$ this has weight zero and finite character since
$\eta^{24}=\Delta$. The multiplier under $\zeta\mapsto\zeta+1$
is $e^{-2\pi i d/24}$. Thus it is modular on the kernel of the
character, and on the full group when $24\mid d$. In each dimension
the two genera have the same kernel.

\paragraph{Rational String bordism.}
In the fibration $K(\Z,3)\to B\Str\to B\Spn$ the generator of the
exterior algebra $H^*(K(\Z,3);\Q)$ transgresses to $\lambda=p_1/2$.
This class is a non-zero-divisor in $H^*(B\Spn;\Q)=\Q[p_1,p_2,\ldots]$.
Hence the rational Serre spectral sequence gives
\[
 H^*(B\Str;\Q)=\Q[p_2,\,p_3,\,\ldots].
\]
By the Thom isomorphism and rational stable Hurewicz theorem
\cite{Thom,Stong}, evaluation identifies $R_d^\vee$ with
$H^d(B\Str;\Q)$. Thus $R_d=0$ unless $4\mid d$. The dual of the
forgetful map to rational oriented bordism sets $p_1=0$. It follows
that the forgetful map is injective and its image is cut out by the
Pontryagin numbers involving $p_1$.

Put $s_i=\sum_\nu z_\nu^{2i}$ and $\wt s_i=i$. The change from $p_i$
to $s_i$ is triangular with diagonal $(-1)^{i-1}i$, so the monomials
of weight $n$ in the $s_i$ for $i\ge2$ form a basis of $R_{4n}^\vee$.
In dimensions $8$ and $12$ the top $\A$-classes reduce to
$-p_2/1440$ and $-p_3/(60\,480)$, respectively. Both are nonzero
functionals. Since the spaces of modular forms of weights $4$ and
$6$ are one-dimensional, the image of $\W$ contains $E_4$ and $E_6$.
This proves surjectivity and gives
\begin{equation}\label{dim}
 \dim J_{4n}=p_{\ge2}(n)-\#\{(a,\,b)\in\Z_{\ge0}^2:2a+3b=n\},
\end{equation}
where $p_{\ge2}$ counts partitions with no part equal to one.
In particular $J_d=0$ for $d<16$.

Normalize $x_2$, $x_3$ by $\W(x_2)=E_4$, $\W(x_3)=E_6$. For $i\ge4$
start with a class in $R_{4i}$ on which $s_i$ is nonzero. Subtracting
a polynomial in $x_2$, $x_3$ with the same Witten genus gives a class
$x_i\in J_{4i}$ with $s_i[x_i]\ne0$, since $s_i$ vanishes on products
of positive-dimensional classes.
For partitions $\mu$, $\nu$ with parts at least two the pairing
$s_\mu[x_\nu]$ of the corresponding products is triangular.
By additivity of the Newton classes it vanishes unless the parts
of $\mu$ group into those of $\nu$, and the diagonal entry for
$m_i$ parts of size $i$ is $\prod_i m_i!\,s_i[x_i]^{m_i}\ne0$. Thus
\begin{equation}\label{poly}
 R=\Q[x_2,\,x_3,\,x_4,\,\ldots],\qquad J=(x_i:i\ge4).
\end{equation}
The uniquely normalized $x_2$, $x_3$ give a section of $R\to S$.

\subsection{The deformation and the exterior square}\label{dformula}
The index $\A_2$ is the quadratic coefficient of the multiplicative
series $\sum_{j\ge0}\A_j(M)t^j$. On $J$ we can recover it as a
first derivative instead. Let $\pi:B\Spn(9)\to BF_4$ be the universal
Cayley plane bundle and $T_\pi$ its vertical tangent bundle. Over
$\Q[\eps]/(\eps^2)$ set
\begin{equation}\label{deformed}
 Q_\eps(z)=\frac{z/2}{\sinh(z/2)}
          \left(1-\eps\big(2\sinh(z/2)\big)^4\right),\qquad
 \int_M Q_\eps(TM)=\A(M)+\eps\deriv(M).
\end{equation}
We use the same letter for a characteristic series and its
multiplicative class.

\begin{thm}[Deformation theorem]\label{defthm}
The vertical integral satisfies $\pi_!Q_\eps(T_\pi)=\eps$.
The derivative $\deriv$ agrees with $\A_2$ on $J$ and vanishes on $J^2$.
Every even first-order deformation of the $\A$-series with constant
term one in $z$ and with this same vertical integral induces the same
map on $J/J^2$.
\end{thm}

\paragraph{The derivative.}
We prove the index assertion first. The vertical integral and
uniqueness are proved in \sect{triality}.
Put $y(z)=e^z+e^{-z}-2=(2\sinh(z/2))^2$,
$V=T_\C M-\C^d$ and $W_i=[q^i]\W$. The infinitesimal term in
\eqref{deformed} inserts $-\sum_\nu y(z_\nu)^2$ into the $\A$-class.
Since $\ch(V)=\sum_\nu y(z_\nu)$ and $y(z)^2=y(2z)-4y(z)$, this
insertion is $\ch(4V-\psi^2V)$, where $\psi^2$ is the second Adams
operation. Using $\psi^2 V=S^2V-\Lambda^2V$ gives
\[
 \deriv(M)=-\ind(D_M\otimes\psi^2 V)+4W_1(M)
 =\ind(D_M\otimes\Lambda^2V)+5W_1(M)-W_2(M).
\]
Here the twists for $W_1$ and $W_2$ are $V$ and $S^2V+V$ by
\eqref{witten}.
Expanding $\Lambda^2V=\Lambda^2 T_\C M-dT_\C M+\binom{d+1}2$ gives
\begin{equation}\label{change}
 \deriv=\A_2+(5-d)\A_1+\tfrac12d(d-9)\A-W_2.
\end{equation}
Since $\A=W_0$ and $\A_1=W_1+dW_0$, the vanishing of
$W_0,W_1,W_2$ suffices for $\deriv=\A_2$. In particular this
holds on $J$. Multiplicativity gives
\begin{equation}\label{leibniz}
 \deriv(ab)=\A(a)\deriv(b)+\deriv(a)\A(b),\qquad \deriv(J^2)=0.
\end{equation}
The direct sum formula gives
$\A_2(ab)=\A(a)\A_2(b)+\A_1(a)\A_1(b)+\A_2(a)\A(b)$.
These identities extend to oriented manifolds by characteristic numbers.

\subsection{The three fixed points and their signs}\label{fixedsign}
In the fixed point calculation $A=(x_1,x_2,x_3,x_4)$ denotes the
list of torus coordinates of $\Spn(9)$.
Define $B'$, $C$ to be the lists of the four weights
$(x_1\pm x_2\pm x_3\pm x_4)/2$ with an even and an odd number of
minus signs, respectively. The maximal torus has three fixed points
on $F$, indexed by the Weyl group cosets of $\Spn(9)$ in $F_4$.
The short roots of $F_4$ split into the vector and two half-spin
systems for $\Spn(8)$. At each point the stabilizer contains one
of the three systems, so the tangent weights up to signs are
the concatenated lists $AB'$, $AC$, $B'C$. For $e(V)=\prod_{x\in V}x$
one has $e(A)-e(B')+e(C)=0$ by expansion. Localization
\cite{AB} applied to $\pi_!1=0$ gives a signed sum of the three
reciprocal Euler products. Clearing denominators leaves a signed
sum of $e(C)$, $e(B')$, $e(A)$, so the relative signs in the
indicated order are $+$, $-$, $+$.
To fix the common sign, take $v\in H^8(F;\Z)$ with $\int_Fv^2=1$.
The signature theorem \cite{Hir} and $\A(F)=0$ give
$381p_4-19p_2^2=14\,175v^2$ and $13p_2^2=12p_4$.
Thus $p_2=6v$ after a choice of sign, $p_4=39v^2$, and
$s_4[F]=(2p_2^2-4p_4)[F]=-84$.

\paragraph{One circle.}
At $v_0=(1,1,1,5)$ we have $B'=(4,-2,-2,2)$,
$C=(-1,3,3,-3)$ up to ordering, and the Euler products are
$5$, $32$, $27$. With these signs the localization sum for $s_k$, evaluated
at $v_0$, is $L(k)/(5\cdot32\cdot27)$, where
\[
 L(k)=32(16^k+3\cdot4^k)-5(25^k+3)-27(3\cdot9^k+1).
\]
Partial fractions give
\begin{equation}\label{Lseries}
 \sum_{k\ge0}L(k)t^k=\frac{-9!\,t^4}{\prod_{r=1}^5(1-r^2t)} .
\end{equation}
The coefficients of $(1-r^2t)^{-1}$ are
$-42$, $96$, $-81$, $32$, $-5$ in order. Thus $L(4)/(5\cdot32\cdot27)=-84$,
fixing the common sign. Equivalently, $L(k)$ is $-9!$ times the
fourth divided difference of $w^k$ at $1$, $4$, $9$, $16$, $25$. In particular
$L(k)<0$ for every $k\ge4$.

\subsection{Triality and uniqueness}\label{triality}
Write $Q_0(z)=(z/2)/\sinh(z/2)$ and consider
$Q_0(z)(1-\eps g(z))$ with $g\in z^2\Q[[z^2]]$. For $U=A$, $B'$, $C$ put
\[
 \chi_U=\sum_{z\in U}(e^z+e^{-z}),\quad
 \delta_U=\prod_{z\in U}2\sinh(z/2),\quad
 g_U=\sum_{z\in U}g(z),\qquad (X,\,Y,\,Z)=(\chi_A,\,\chi_{B'},\,\chi_C).
\]
The half-spin character identity and triality give
\[
 \delta_A=Y-Z,\qquad \delta_{B'}=X-Z,\qquad \delta_C=X-Y.
\]
The first follows by expansion, the second by the orthogonal
change $A\mapsto B'$ with rows $(++++)$, $(++--)$, $(+-+-)$, $(+--+)$
divided by two, and the third by reversing the sign of $x_4$ in the second.

Each factor $Q_0(z)$ divided by the Euler factor $z$ becomes
$1/(2\sinh(z/2))$. Thus the fixed point with tangent list $B'C$ contributes
$(1-\eps(g_{B'}+g_C))/((X-Y)(X-Z))$ to the vertical integral.
Write $-g_{B'}-g_C=g_A-(g_A+g_{B'}+g_C)$ and sum
cyclically. The terms with common numerator cancel, leaving
$\eps$ times
\begin{equation}\label{trialdiff}
 \frac{g_A}{(X-Y)(X-Z)}+
 \frac{g_{B'}}{(Y-X)(Y-Z)}+
 \frac{g_C}{(Z-X)(Z-Y)} .
\end{equation}
The calculation takes place after inverting the weights. The
sum is the restriction of a class on $BF_4$, and restriction to
the maximal torus is rationally injective.
For $g=y^2$ we have
\[
 g_A=\psi^2 X-4X+24=X^2-4X+24-2\chi_{\rm ad}
\]
and likewise for $B'$, $C$, since all three exterior squares are the
adjoint representation of $\Spn(8)$. Thus \eqref{trialdiff} is the
second divided difference of a monic quadratic, hence equals one.

\begin{prop}\label{classify}
For $g\in z^2\Q[[z^2]]$, the expression \eqref{trialdiff} equals a
constant $c$ precisely when
\begin{equation}\label{ambiguity}
 g(z)=c\,y(z)^2+a z^2+b\,y(z)+\ell\bigl(1-(z/2)\coth(z/2)\bigr)
\end{equation}
for some rational $a$, $b$, $\ell$.
\end{prop}
\begin{proof}
The last three terms lie in the kernel. The quadratic sums of the
three lists are equal, $\sum_{z\in A}y(z)=X-8$ is affine in $X$, and the last
term is $zQ_0'(z)/Q_0(z)$. Rescaling $z$ in $Q_0$ preserves the
vanishing of its vertical integral degree by degree. The three
coefficient vectors in degrees $2$, $4$, $6$ have determinant
$-1/(151\,200)$. Hence after subtracting $cy^2$ we can subtract
a unique linear combination of these three solutions to leave
a series starting in degree at least eight.

If the remaining series is nonzero, rescale it to have leading
term $z^{2k}$. Clearing denominators in \eqref{trialdiff} gives
$\delta_Ag_A-\delta_{B'}g_{B'}+\delta_Cg_C=0$.
At $A=tv_0$ the coefficient of $t^{2k+4}$ is
$5(25^k+3)-32(16^k+3\cdot4^k)+27(3\cdot9^k+1)=-L(k)$.
This contradicts \eqref{Lseries} since $k\ge4$.
\end{proof}
In dimension $4n$ the three extra terms change the derivative by
$-a\int_M p_1\A-bW_1(M)-2n\ell\A(M)$, the last term by homogeneity.
These contributions vanish on $J$, completing the proof of
Theorem~\ref{defthm}.\qed

The projection formula for any standard Cayley plane bundle gives
\begin{equation}\label{projection}
   \int_{E_f}Q_\eps(TE_f)=\eps\int_B Q_\eps(TB)=\eps\A(B).
\end{equation}

\paragraph{Why first order is essential.}
In rational oriented bordism, multiplicativity on all standard
Cayley plane bundles imposes McTague's relation \cite{hisMc},
Theorem~2,
\[
 [\OP]\bigl([\OP]-[\HP^2]^2\bigr)=0 .
\]
Both projective planes have $\A=0$, and the value on $\OP$ is
$\eps$ to first order. An extension of \eqref{deformed}
modulo $\eps^3$ would send the left side to $\eps^2\ne0$.
The characteristic series extends, but multiplicativity on these
bundles cannot persist to second order.

\subsection{Cancellation at the three fixed points}\label{addition}
For $\operatorname{Im}\zeta>0$ let $\sigma$ be the Weierstrass sigma
function of $2\pi i(\Z+\zeta\Z)$, normalized by $\sigma'(0)=1$. On a
String manifold the characteristic series of \eqref{witten} can be
taken to be $z/\sigma(z)$. The exponential of a multiple of
$z^2$ relating the theta and sigma normalizations contributes only
an exponential in $p_1$. In the universal bundle, $p_1(T_\pi)$
is pulled back from $BF_4$ because the fibre is $7$-connected.
The projection formula therefore makes vanishing of the vertical
integral independent of these two normalizations, even when the
base is not String.

Write $S_\sigma(U)=\prod_{x\in U}\sigma(x)$ for the lists in
\sect{fixedsign}. For the roots $z_i$ of $T_\pi$ localization gives
\begin{equation}\label{triple}
 \pi_!\left(\prod_i\frac{z_i}{\sigma(z_i)}\right)
 =\frac{S_\sigma(A)-S_\sigma(B')+S_\sigma(C)}
        {S_\sigma(A)S_\sigma(B')S_\sigma(C)}=0
\end{equation}
on the maximal torus by the three-term addition identity
\cite{Bonk}, equation~(0.1). See also \cite{D}, Section~4,
\cite{Koorn}, equations~(3.1) and~(3.3), and \cite{Cher}, Theorem~2.
To see this, put $A=(a+b,a-b,c+d,c-d)$ and
\[
 P(u,v)=\sigma(u+v)\sigma(u-v)
       =\sigma(u)^2\sigma(v)^2\big(\wp(v)-\wp(u)\big).
\]
The lists $B'$ and $C$ pair $a$ with $c$ and $d$, respectively.
Since $P(b,d)=-P(d,b)$, the numerator becomes
\[
 P(a,b)P(c,d)+P(a,c)P(d,b)+P(a,d)P(b,c),
\]
with $(u,v_1,v_2,v_3)=(a,b,c,d)$ in Bonk's notation.
For the characterization in \sect{mainresults}, replacing $\sigma$
by $f$ in this cyclic identity first gives $f(0)=0$ at the origin.
Setting $b=d=0$ then gives $f(a)^2 f(c)(f(c)+f(-c))=0$.
Thus $f$ is odd, as assumed in \cite{Gav}.

For $\sigma$ the three products of differences cancel after
division by the common sigma factors. Rational injectivity of
restriction and the projection formula give $\W(E_f)=0$ over
every closed oriented base. In particular $W_0=W_1=W_2=0$ on $E_f$.
By \eqref{change} and \eqref{projection},
$\A_2(E_f)=\deriv(E_f)=\A(B)$ as characteristic numbers.
This proves \eqref{bundleintro} without any lifting hypothesis.

\section{The Cayley plane transfer and the conormal module}\label{transfersec}
We separate the algebra of the transfer from the realization of
its image. A single circle gives a formal transfer from rational
Spin bordism onto $J$. The geometric transfer has a larger domain,
the bordism of bases equipped with a principal $F_4$-bundle and
a trivialization of the String obstruction. The comparison of the
two maps in \sect{spinspan} will allow us to impose positive Ricci
curvature on the base.

\subsection{The String condition and the two indices}\label{pairs}
Put $G=F_4$, $K_0=\Spn(9)$ and $F=G/K_0$. Let $\pi:E_f\to B$
be the pullback of $F\to BK_0\to BG$ by $f:B\to BG$.
As $F$ is $7$-connected, $\pi^*$ is an isomorphism through
degree seven with integral or mod-two coefficients. In particular,
in the universal bundle there is a unique generator
$a\in H^4(BG;\Z)$ restricting to $\lambda$ of the universal
nine-plane bundle on $BK_0$.

The isotropy representation is the real spin representation of
dimension $16$. It lifts to $\Spn(16)$, so $T_\pi$ has a canonical
Spin structure. For roots $x_i$ of the nine-plane bundle its weights
are $(\pm x_1\pm x_2\pm x_3\pm x_4)/2$. Summing squares over one
weight from each opposite pair gives $2\sum x_i^2$. Consequently
\[
 \lambda(T_\pi)=2\pi^* f^*a,\qquad
 \lambda(TE_f)=\pi^*\big(\lambda(TB)+2f^*a\big)
\]
for Spin $B$. The first holds integrally since $H^4(BK_0;\Z)=\Z$,
the second by $TE_f=T_\pi\oplus\pi^*TB$. Conversely, if $E_f$
is Spin, $w_1(TB)$ and $w_2(TB)$ vanish by injectivity, and
every Spin structure comes from $B$ and the canonical one on
$T_\pi$ by the isomorphism on $H^1(-;\Z/2)$. Hence
\begin{equation}\label{cancel}
 E_f\text{ admits a String structure}\quad\Longleftrightarrow\quad
 B\text{ is Spin and }\lambda(TB)+2f^*a=0\ \text{in }H^4(B;\Z).
\end{equation}
Fix a homotopy realizing the universal vertical identity.
A trivialization of the class on the right induces one on the
total space. All choices arise this way, since pullback identifies
the two torsors of trivializations by the isomorphism on $H^3(-;\Z)$.

\paragraph{Bordism of pairs.}
We call a Spin base $B$ together with $f$ and a trivialization $\eta$
as in \eqref{cancel} an \emph{admissible pair}. Its class is written
$[B,f,\eta]$, often suppressing $\eta$. The classifying space and
rational bordism groups for these data are
\begin{equation}\label{theta}
 \mathcal X=\operatorname{hofib}\!\left(
 B\Spn\times BF_4\xrightarrow{\ \lambda+2a\ }K(\Z,4)\right),
 \qquad \Pairs_j=\Omega_j^\theta\otimes\Q ,
\end{equation}
where $\theta:\mathcal X\to B\mathrm{SO}$ classifies the stable
tangent bundle via the first factor. Ordinary $\Omega_j^{\Str}(BF_4)$
would require a trivialization of $\lambda(TB)$ independently of $f$.

Forgetting the bundle data and taking total spaces both commute
with restriction to boundaries. They define the two maps
\[
   P_j \xleftarrow{\ U\ } \Pairs_j \xrightarrow{\ \tau\ } R_{j+16},
   \qquad U[B,\,f,\,\eta]=[B],\quad \tau[B,\,f,\,\eta]=[E_f].
\]
Let $\Pairs_j^+$ be the span of the pairs with positive-dimensional
Ricci-positive base. Thus $\tau(\Pairs_j^+)=\calC_{j+16}$ and
$U(\Pairs_j^+)\subseteq P_j^+$. We write $\Abase=\A\circ U$.

\paragraph{The two indices.}
For an admissible pair the identities proved in \sect{addition} read
\begin{equation}\label{indexidentity}
       \W(E_f)=0,\qquad \A_2(E_f)=\deriv(E_f)=\A(B).
\end{equation}
Thus $\tau$ takes values in $J$ and $\A_2\circ\tau=\Abase$.
When the base admits positive Ricci curvature, the invariant
metric on $F$ and the bundle theorem of Nash
\cite{N}, Theorem~3.9, and Poor \cite{Poor} give positive Ricci
curvature on $E_f$. In positive base dimension the Lichnerowicz
formula gives $\A(B)=0$. This proves
$\calC\subseteq J\cap\ker\A_2$.

\subsection{The formal transfer}\label{formaltransfer}
The geometric transfer $\tau$ requires an admissible pair. To define
a map on $P=\Omega_*^{\Spn}\otimes\Q$ alone we impose
\eqref{cancel} formally. For a nonzero cocharacter $v\in\Z^4$ of
$\Spn(9)$ (even coordinate sum) put $N_v=\sum v_i^2$.
Restrict the universal bundle to this circle, with parameter
$z\in H^2(BS^1;\Q)$. For $[M]\in P_{4m}$ define $T_v(M)\in R_{4m+16}$ by
\begin{equation}\label{Tv}
 p[T_v(M)]=\int_M\left.\pi_!p(TM\oplus T_\pi)\right|_{z^2=-p_1(TM)/(2N_v)}
\end{equation}
for every Pontryagin polynomial $p$ of weight $m+4$. In the
pushforward we treat the base classes as coefficients. Only even
powers of $z$ occur by degree, so the substitution gives a
Pontryagin number of $M$. Since $p_1(T_\pi)=2N_v z^2$, the
substitution kills every number involving the total $p_1$.
By \sect{conventions} these prescriptions define a unique rational
String class, without requiring a line bundle of the prescribed
square. For String $X$ we have $p_1(T(X\times M))=\operatorname{pr}_M^*p_1(TM)$.
The substitution is unchanged and the Whitney sum formula
gives $T_v(XM)=X T_v(M)$.
Applying the substitution to the universal integrals in
\sect{problems} gives
\begin{equation}\label{two}
             \im T_v\subset J,\qquad \A_2 T_v=\A.
\end{equation}

\subsection{Polynomial generators from one circle}\label{transfer}
In rational oriented bordism put $\xi=-8[\CP^2]$, so that
$p_1[\xi]=-24$ and $\A(\xi)=1$. Under the identification with
rational Spin bordism we have $P=R[\xi]$ by the same Newton number
criterion as in \eqref{poly}, now allowing parts of size one.

For the circle $v_0=(1,1,1,5)$ of \sect{fixedsign} set
$T=T_{v_0}$ and $Z_{m+4}=T(\xi^m)$. By \eqref{two},
$Z_{m+4}\in J$ and $\A_2(Z_{m+4})=1$. For $n=m+4$ we have
\begin{equation}\label{top}
 s_n[Z_n]=\frac{m!\,(3/7)^m}{5\cdot32\cdot27}\,L(n)
 =-84\,m!\,(3/7)^m h_m(1,\,4,\,9,\,16,\,25)<0.
\end{equation}
Here $h_m$ is the complete homogeneous symmetric polynomial.
The horizontal $s_n$ vanishes by dimension. The vertical
sum of \sect{fixedsign} acquires a factor $z^{2m}$. As $N_{v_0}=28$,
this factor contributes
$(-1/56)^m p_1^m[\xi^m]=m!(24/56)^m$ by \eqref{Tv}. Now apply
\eqref{Lseries}.

We may therefore take $x_i=Z_i$ for all $i\ge4$ in \eqref{poly}.
The $R$-linear map $T$ sends $\xi^m$ to the corresponding generator
of $J$. Hence \eqref{two} gives, degree by degree,
\begin{equation}\label{short}
                    \boxed{T(P)=J,\qquad T(\ker\A)=J\cap\ker\A_2.}
\end{equation}
Since $T$ is $R$-linear and onto $J$, it takes $JP$ onto $J^2$.
The induced map sends the $S$-basis $(\xi^m)_{m\ge0}$ of $P/JP$
to the $S$-basis $(e_{m+4})_{m\ge0}$ of
\eqref{linearpart}, where $e_i=\bar Z_i$. Thus
\begin{equation}\label{conormal}
 \boxed{\quad P/JP=S[\xi]\xrightarrow[\ \bar T\ ]{\ \sim\ }J/J^2,
 \qquad h\bar T(p)=u^4 p(u^2,\,u^3,\,u).\quad}
\end{equation}
Here $p=p(E_4,E_6,\xi)$ and $\bar T$ is $S$-linear of degree four.
The formula for $h\bar T$ follows from $h(e_i)=u^i$ and the
$S$-action through $\rho$. In particular $T^{-1}(J^2)=JP$ and
$\bar T^{-1}(\ker h)=(E_4-\xi^2,E_6-\xi^3)$ by elimination.

\subsection{Proof of Theorem A}\label{proofA}
For $m\ge1$ put $K_{4m}=\ker(\A:P_{4m}\to\Q)$.
By \eqref{factors} and Theorem~\ref{source}, proved independently
in \sect{spinspan}, $U$ has a section $s_{v_0}$ with
$\tau s_{v_0}=T$ and $\Pairs_{4m}^+=U^{-1}(K_{4m})$. Thus by \eqref{short}
\[
 J_{4m+16}\cap\ker\A_2
 =T(K_{4m})
 =\tau s_{v_0}(K_{4m})\subseteq\tau(\Pairs^+_{4m})=\calC_{4m+16}.
\]
The reverse inclusion holds by \sect{pairs}. For $m\ge2$
Theorem~\ref{source} gives the stated Fano bases. Both spaces vanish for $m=1$
since $P_4=\Q\xi$, $\A(\xi)=1$, and for $m=0$ since $J_{16}=\Q Z_4$,
$\A_2(Z_4)=1$ and the base must have positive dimension.

The need to vary the principal bundle is already visible on a
base with $p_1(TM)=-4t_Mh^2$ and $h^2\ne0$ rationally. A circle
with line class $kh$ would require $N_vk^2=2t_M$ by \eqref{cancel},
allowing only finitely many vectors $kv$ and none nonzero for
$t_M\le0$. Lemma~\ref{lift} allows the higher classes to vary on a
full-rank lattice.

\paragraph{The module statement.}
By \eqref{a2intro}, $\calC$ is an ideal containing $J^2$.
By \eqref{conormal}, $h$ maps onto $u^4\Q[u]$, proving \eqref{exact}.

\subsection{The quotient as a module and as a ring}\label{quot}
By \eqref{poly}, $J/J^2$ is free over $S$ on the classes of
$x_i$, $i\ge4$. The discriminant
$\Delta=(E_4^3-E_6^2)/1728$ annihilates $\m^2$ and acts injectively
on this free module. Thus \eqref{exact} admits no $S$-linear section.
Its degreewise splittings over $\Q$ will be given in
\sect{cy}. The Hilbert series is
\[
 \sum_{n\ge0}\dim(J/J^2)_{4n}z^n
   =\frac{z^4}{(1-z)(1-z^2)(1-z^3)} .
\]
The coefficient counts $a\ge0$, $b\ge0$ with $2a+3b\le n-4$. Summing
$\lfloor(n-4-3b)/2\rfloor+1$ over $0\le b\le (n-4)/3$ and
separating the six residue classes modulo six gives, for $n\ge4$,
\[
 \dim(J/J^2)_{4n}=\left\lfloor\frac{(n-1)^2+3}{12}\right\rfloor,
 \qquad
 \dim(\calC/J^2)_{4n}=\dim(J/J^2)_{4n}-1 .
\]
For comparison, the dimensions in several degrees are
\begin{equation}\label{dimtable}
\begin{array}{c|rrrrrrrrrr}
 4n &16&20&24&28&32&40&64&100&128&156\\ \hline
 R &2&2&4&4&7&12&55&383&1507&5170\\
 J &1&1&2&3&5&10&52&379&1501&5163\\
 J^2 &0&0&0&0&1&3&33&331&1421&5043\\
 J/J^2 &1&1&2&3&4&7&19&48&80&120\\
 \calC/J^2 &0&0&1&2&3&6&18&47&79&119
\end{array}
\end{equation}

\paragraph{A basis for $\calC/J^2$.}
We have $Z_4=[\OP]$ and $Z_5=[X(2,3)]/182$, where $X(2,3)\subset\CP^{12}$ is the quadric--cubic intersection. Indeed $J_{16}$ and
$J_{20}$ are lines and both normalizations give $\A_2=1$
by \eqref{projection} and Table~\ref{exceptions}. The integral
generators are $Z_4$ and $2Z_5$, respectively (\sect{flagapp}).
As $h(e_i)=u^i$, a free $S$-basis of $\calC/J^2$ is
\begin{equation}\label{kernelbasis}
 e_{i+2}-E_4e_i\quad(i\ge4),\qquad
 E_6 e_4-E_4 e_5,\qquad E_4^2 e_4-E_6 e_5 .
\end{equation}
The first family eliminates all $e_j$ with $j\ge6$, each
with leading coefficient one. The remaining two relations have
determinant $E_4^3-E_6^2\ne0$, proving independence. Modulo these
relations we can eliminate $E_6e_4$ and $E_6e_5$, reducing the
exponent of $E_6$ at every step. The monomials left are
$E_4^a e_4$, $E_4^a e_5$, with distinct images $u^{2a+4}$, $u^{2a+5}$.
Lifting \eqref{kernelbasis} to $J$ gives
\[
 \calC=\big(Z_{i+2}-x_2Z_i\ (i\ge4),\
 x_3 Z_4-x_2 Z_5,\ x_2^2 Z_4-x_3 Z_5,\ Z_4^2,\ Z_4 Z_5,\ Z_5^2\big).
\]
Modulo the first family $J$ is generated by $Z_4$ and
$Z_5$, so the last three generators account for $J^2$.

The transfer generators all have $\A_2=1$. In each degree $i\ge6$
we can instead choose a polynomial generator in $\calC$ represented
by a single standard bundle over a Fano complete intersection. Indeed
$Z_i-x_2Z_{i-2}$ has nonzero $s_i$, so some bundle in a spanning
expression for it does too. For any such choices $x_i$ the first
family of generators of $\calC$ above is replaced by $x_i$ for
$i\ge6$, since these classes already lie in the kernel and
the relations on $e_4$, $e_5$ are unchanged.

For example, $e_8$, $E_4e_6$, $E_6e_5$, $E_4^2e_4$ all map to $u^8$.
Three independent differences lift to a basis of $\calC_{32}$
together with $Z_4^2$, the first nonzero class in $J^2$.

\paragraph{The quotient ring.}
Although \eqref{exact} does not split over $S$, the projection
$R/\calC\to S$ has a ring section. Recall $\rho:S\to\Q[u^2,u^3]$ from \sect{mainresults}.
The section $S\to R$ of \eqref{poly} and \eqref{exact} give
\begin{equation}\label{split}
 R/\calC\simeq S\ltimes\m^2,\qquad
 (f,\,a)(g,\,b)=(fg,\,\rho(f)b+\rho(g)a).
\end{equation}
The kernel $J/\calC$ of the projection onto $S$ has square
zero, and \eqref{exact} identifies it with $\m^2$ and determines
the action of $S$. Equivalently, the genus
\[
 x\longmapsto u^n\left(\W(x)+\eps\deriv(x)\right)
 \quad(x\in R_{4n}),\qquad \eps^2=q\eps=0,
\]
with values in $\Q[[q]][u,\eps]/(\eps^2,q\eps)$, has kernel
$\calC$. The relation $q\eps=0$ gives precisely the rule
\eqref{leibniz}. Thus \eqref{split} describes the universal rational
String genus vanishing on the total spaces defining $\calC$.
Any such genus with values in a reduced algebra factors through
$\W$, since $J^2\subseteq\calC$.

Both $W_1$ and $d\A$ obey \eqref{leibniz}, where $d$ is the
real dimension. The derivation $\deriv_0=\deriv+40W_1-840d\A$
agrees with $\deriv$ on $J$ and vanishes on $x_2$, $x_3$, as the
next calculation shows. Thus in \eqref{split} the coordinates of
$x\in R_{4n}$ are $(\W(x),u^n\deriv_0(x))$.

\subsection{Intrinsic coordinates and low dimensions}\label{numcoord}\label{intrinsic}
The coordinates in \eqref{linearpart} depend on the generators $x_i$.
There is also a description by characteristic numbers alone. Put
$S_r=M_{2r}(\mathrm{SL}_2(\Z);\Q)$, with $S_r=0$ for $r<0$, and set
\begin{equation}\label{djdef}
 D_j(M)=\int_M s_j(TM)\mathcal W_q(TM),\qquad
 d_j(M)=[q^0]D_j(M)=\int_M s_j(TM)\A(TM).
\end{equation}
For a String class of dimension $4n$ and $j\ge2$ we have
$D_j(M)\in S_{n-j}$. The coefficient of $s_i$ in
$\log\mathcal W_q$ is a multiple of $E_{2i}$ for $i\ge2$
(\sect{fromp}), and $s_1=0$.
Inserting a single additive class gives
\[
 D_j(xy)=D_j(x)\W(y)+\W(x)D_j(y).
\]
Each $D_j$ therefore induces an $S$-linear map of degree $-j$ on $J/J^2$.

\begin{prop}\label{intrinsicprop}
For $n\ge4$ the maps $D_j$ give an isomorphism
\begin{equation}\label{djiso}
 (J/J^2)_{4n}\xrightarrow{\ \sim\ }\bigoplus_{j=4}^n S_{n-j},
 \qquad \bar x\longmapsto (D_j(x))_{j=4}^n .
\end{equation}
In these coordinates the exterior-square index on $J$ is
\begin{equation}\label{djformula}
 \boxed{\displaystyle
 \A_2(x)=\sum_{j=4}^n\gamma_j d_j(x),\qquad
 \gamma_j=\frac{88-2\cdot4^j+1680B_{2j}}{(2j)!}\quad(x\in J_{4n}).}
\end{equation}
All $\gamma_j$ for $j\ge4$ are nonzero.
\end{prop}
\begin{proof}
Relative to \eqref{linearpart} the matrix has entries $D_j(x_i)$.
They vanish for $j>i$, and $D_i(x_i)=s_i[x_i]\ne0$. Thus the
matrix in each degree is triangular with invertible diagonal.

We compute $\deriv_0=\deriv+40W_1-3360n\A$ on $R_{4n}$. Write
$a_j=-B_{2j}/(2j(2j)!)$, so that $\log\A=\sum_{j\ge2}a_js_j$
on String bundles. Applying the Euler operator for $\wt s_j=j$
to the exponential gives the last of the three identities
\[
 \deriv=-\sum_{j=2}^n\frac{2(4^j-4)}{(2j)!}d_j,\qquad
 W_1=\sum_{j=2}^n\frac{2}{(2j)!}d_j,\qquad
 n\A=\sum_{j=2}^n j a_j d_j .
\]
The first two follow by expanding $-y(z)^2$ and $y(z)$ in
\sect{dformula}. Substitution gives the coefficients in \eqref{djformula}.
The terms for $j=2$, $3$ cancel since $B_4=-1/30$ and $B_6=1/42$.
On $J$ we have $\deriv_0=\deriv=\A_2$.

For even $j\ge4$, $B_{2j}<0$ and $\gamma_j<0$. For $j=5$, $7$, $9$
the values $B_{10}=5/66$, $B_{14}=7/6$, $B_{18}=43\,867/798$
also give $\gamma_j<0$. For odd $j\ge11$, Euler's formula gives
\[
 1680 B_{2j}=\frac{3360(2j)!}{(2\pi)^{2j}}\zeta(2j)>2\cdot4^j .
\]
The inequality without the zeta factor holds at $j=11$
using $\pi<22/7$, and the ratio of the two sides without that factor
increases by $(2j+1)(2j+2)/(16\pi^2)>1$ at each step.
\end{proof}

Thus $\deriv_0=\sum_{j=4}^n\gamma_j d_j$
on $R_{4n}$, in particular zero on $x_2$, $x_3$.
Equivalently, in dimensions $d=8$, $12$ only the top Newton class
contributes to $W_1$ on String classes, so $\deriv=(4-2^{d/2})W_1$,
with $W_1(x_2)=240$ and $W_1(x_3)=-504$. For $x\in J_{4n}$
write $\bar x=\sum f_i e_i$. By \eqref{conormal} and \eqref{djformula},
\[
 h(\bar x)=u^n\sum_{i=4}^n[q^0]f_i
          =\sum_{j=4}^n u^j\rho(\gamma_jD_j(x)).
\]
Thus in either system of coordinates the kernel is defined by a
single relation on constant terms. It contains every tuple of
cusp forms.

For example,
$\gamma_4=-1/84$, $\gamma_5=-1/1980$ and $\gamma_6=-1/56\,160$.
In dimension $24$ we have $S_1=0$, so the two coordinates are
$D_4=aE_4$ and $D_6=b=s_6[x]$. Then
\[
 \A_2(x)=-\frac{a}{84}-\frac{b}{56\,160},\qquad
 x\in\calC_{24}\ \Longleftrightarrow\ 4680a+7b=0
 \quad(x\in J_{24}).
\]
Since $a=(s_2s_4)[x]/2880$, the equation is equivalently
\begin{equation}\label{line24}
                 13(s_2s_4)[x]+56s_6[x]=0 .
\end{equation}
For the Cayley plane itself $D_4=s_4[F]=-84$, giving $\A_2(F)=1$.

\paragraph{Finite coordinates.}
In the computations we use $D_{j,k}=[q^k]D_j$ for $j\ge4$ and
$0\le k<\dim S_{n-j}$. These coefficients determine $D_j$.
To see this, take the basis of $S_r$ consisting of forms
$\Delta^k E_4^a E_6^b$ with $b=0$ or $1$ and $6k+2a+3b=r$,
one for each $k$ from zero to $\dim S_r-1$. This follows by reducing
$E_6^2=E_4^3-1728\Delta$. Their distinct leading terms $q^k$
prove independence and the assertion. Thus the $D_{j,k}$ give scalar
coordinates on \eqref{djiso}.

\subsection{A complementary class in every degree}\label{cy}
For $m=2r+3s$ with $r$, $s$ nonnegative, the trivial bundle
class $[\OP]x_2^rx_3^s$ complements $\calC_{4m+16}$ in $J_{4m+16}$
by \eqref{indexidentity}, since $\A(x_2)=\A(x_3)=1$. This includes
$m=0$ and misses only $m=1$, where $R_4=0$.

\paragraph{An integral calculation.}
Let $B$ be a smooth complete intersection of degrees $d_j$ in
$\CP^N$, with hyperplane class $h$. Take $H=\OO(1)$ on $\CP^\infty$.
The Euler and normal sequences express the stable complex tangent
bundle as the restriction of $(N+1)H-1-\sum_j H^{d_j}$. If $N+1-\sum_jd_j$ is even,
this virtual bundle is Spin after realification. Since
$H^4(\CP^\infty;\Z)=\Z\,c_1(H)^2$, the formula
\[
              \lambda(TB)=\tfrac12(N+1-\textstyle\sum_jd_j^2)h^2
\]
holds integrally by pullback. For a cocharacter $v$ as in
\sect{formaltransfer}, restriction to $BS^1$ likewise gives
$f^*a=\tfrac12N_v h^2$ for the bundle induced from $H|_B$.

\paragraph{A geometric complement.}
The following construction also covers $m=1$.
In a list of degrees an exponent denotes a repetition. For $m\ge1$
take a smooth complete intersection $B_m^0$ of complex dimension $2m$
in ordinary projective space with degrees
\begin{equation}\label{boundary}
 (2,\,3^m)\quad(m\ {\rm odd}),\qquad
 (2^3,\,3^{m-1})\quad(m\ {\rm even}).
\end{equation}
With $h$ the hyperplane class and $t=\lceil3m/2\rceil$, adjunction gives
\[
 \sum_j(d_j-1)=2m+1,\qquad K_{B_m^0}=\cO,\qquad
 p_1(B_m^0)=-4t h^2 .
\]
The intermediate $H^{0,i}$ vanish by weak Lefschetz and Hodge
decomposition. The two endpoint terms in $\chi(\cO)$ are both $+1$,
so $\A(B_m^0)=\chi(\cO_{B_m^0})=2$ since $c_1=0$. By the
four-square theorem choose $v\in\Z^4$ with $\|v\|^2=2t$. Its
coordinate sum is even.
The cocharacter $v$ and the hyperplane line bundle
give $f^*a=t h^2$, while $\lambda(TB_m^0)=-2t h^2$.
The associated total space
$E_m^0$ therefore satisfies
\begin{equation}\label{cyindex}
 \W(E_m^0)=0,\qquad \A_2(E_m^0)=2 .
\end{equation}
Write $b_m^0=[B_m^0,f,\eta]$. For $m\ge1$ the projections onto
$\ker\Abase$ and $\calC_{4m+16}$ commute with $\tau$ and are given by
\[
 b\longmapsto b-\tfrac12\Abase(b)b_m^0,\qquad
 x\longmapsto x-\tfrac12 \A_2(x)[E_m^0] .
\]

\section{Spin bases and the realization of admissible pairs}\label{spinspan}
To realize the kernel of $\Abase$ we first span $\ker\A$ by Spin
Fano bases for which \eqref{cancel} is soluble. We then hold the
base fixed and vary the principal bundle to span $\ker U$. The
same interpolation in the defining degrees enters both arguments.

\subsection{A restricted spanning theorem in Spin bordism}
The proof of \eqref{spininput} in \cite{HH} uses smooth intersections
of $\ell=1$, $3$, $\ldots$, $2m-1$ quadrics in $\CP^{2m+\ell}$
and their products. With $h$ the hyperplane class, $c_1=(2m+1-\ell)h$
and $p_1=(2m+1-3\ell)h^2$. For $m\ge3$, $h^2$ generates integral
$H^4$ by Lefschetz. Hence \eqref{cancel} requires
$\ell\equiv2m-1\pmod4$. Only $\lceil m/2\rceil$ choices remain.
For $K=\ker\A$ taken degreewise in $P$, products lie in $K^2$,
whereas $\dim(K/K^2)_{4m}=m-1$ for $m\ge2$ by \cite{HH},
Proposition~3.1. The quadrics therefore fall short for $m\ge4$,
starting with $\ell=3$, $7$ for a three-dimensional quotient.

For $m\ge2$, let $\calB_m$ consist of smooth intersections
$B=X(d_1,\ldots,d_r)\subset\CP^{2m+r}$ with
\[
 \sum_j(d_j-1)\le 2m-1,\qquad
 \#\{j:2\mid d_j\}=e,\quad
 e=\begin{cases}1&m\text{ odd},\\3&m\text{ even}.\end{cases}
\]
Degrees one are allowed as padding. With $h$ the hyperplane class,
the tangent and normal sequences give
\[
 c_1(B)=\left(2m+1-\sum_j(d_j-1)\right)h,\qquad
 p_1(B)=\left(2m+1-\sum_j(d_j^2-1)\right)h^2.
\]
The manifold $B$ is therefore Spin and Fano. It is Ricci-positive by Yau's theorem
\cite{Y} and has $\A(B)=0$ by the Lichnerowicz formula \cite{hisLic}. Since $2m+1-3e\equiv0\pmod4$, we have
\begin{equation}\label{t}
 p_1(B)=-4t_B h^2,\qquad t_B\in\Z .
\end{equation}
No sign assumption on $t_B$ is needed.
\begin{prop}\label{base}
For every $m\ge2$ the classes of the members of $\calB_m$ span
$P_{4m}^+=K_{4m}$.
\end{prop}

We adapt the deformation in \cite{HH}. For odd $m$ we interchange
two parities. For even $m$ we first span the products in $K^2$.

\subsection{Coordinates and divided differences}
Use the universal even characteristic series $Q(x)=H(z)^{-1}$ with
\[
 z=x^2/24,\qquad H(z)=\sum_{i\ge0}\frac{6^i X_i}{(2i+1)!}z^i,
 \qquad X_0=1,\quad\wt X_i=i.
\]
Putting all $X_i=1$ recovers the $\A$-series since then
$H(z)=\sinh(x/2)/(x/2)$.
The deformation \eqref{deformed} corresponds to
$X_i=1+\eps(5^{2i+1}-5\cdot3^{2i+1}+10)$, by
$16\sinh^5 t=\sinh(5t)-5\sinh(3t)+10\sinh t$.
The coefficients of $\eps$ vanish for $i=0$, $1$ and their successive
differences are $120(25^i-9^i)$. Here we allow all first-order variations.
The genus identifies the rational Spin bordism ring with
$\Q[X_1,X_2,\ldots]$, assigning weight $i$ to dimension $4i$.
Rational Spin and oriented bordism coincide \cite{ABP,Thom}, and the
genus of $\CP^{2i}$ is a nonzero multiple of $X_i$ plus a polynomial
in lower variables. In these coordinates the ideal $K$ is
\[
 K=(X_{i+1}-X_1 X_i:i\ge1),
\]
since the quotient is $\Q[X_1]$ with $X_i=X_1^i$ and in each
weight the $\A$-genus is evaluation at $X_i=1$.
For $B\in\calB_m$ set $z=h^2/24$. The tangent and normal sequences
give the class $H(z)^{-(2m+1+r)}\prod_j H(d_j^2z)$ on $B$.
As $\int_B h^{2m}=\prod_jd_j$, the polynomial representing $[B]$
after division by $(\prod_jd_j)/24^m$ is
\begin{equation}\label{row}
 [z^m]\,H(z)^{-(2m+1+r)}\prod_{j=1}^r H(d_j^2z).
\end{equation}

\paragraph{Interpolation with fixed parities.}
Call the position of one defining degree a slot. Use superscripts
$o$, $e$ for odd and even slots. For $p=o$, $e$ use nodes $q_{o,k}=(2k+1)^2$ and
$q_{e,k}=(2k+2)^2$, $k\ge0$. Define
\[
 U_i^p(z)=\frac{(2i+1)!}{6^iz^i}
 [q_{p,0},\,\ldots,\,q_{p,i}]_w H(wz),
\]
where brackets denote the ordinary divided difference in $w$.
This operator kills $w^j$ for $j<i$ and sends $w^i$ to $1$,
so $U_i^p(0)=X_i$. In a list of $r$ slots choose orders $i_j$
and parities $p_j$ with exactly $e$ even slots. Put $k=\sum i_j$.
For $2k+e\le2m-1$, the polynomial
\begin{equation}\label{dd}
 [z^{m-k}]\, H(z)^{-(2m+1+r)}\prod_j U_{i_j}^{p_j}(z)
\end{equation}
belongs to the span of $\calB_m$. Each choice of nodes
contributes at most $2i_j$ for an odd slot and $2i_j+1$ for an
even slot to $\sum_j(d_j-1)$. Each resulting list therefore occurs
in $\calB_m$. Applying the divided differences to \eqref{row}
extracts the common factor $z^k$, leaving \eqref{dd} up to a
nonzero rational scalar. An odd slot of order zero cancels against the denominator.

The three coefficients we need are
\[
 U_i^p=X_i+a_i^p X_{i+1}z+c_i^p X_{i+2}z^2+O(z^3),
 \qquad
 \begin{array}{c|cc}
 p&a_i^p&10c_i^p\\ \hline
 o&2i+1&20i^2+16i+3\\
 e&2i+4&20i^2+76i+48 .
 \end{array}
\]
For verification, the divided differences of $w^{i+1}$ and $w^{i+2}$
are $\sum q_j$ and $\big((\sum q_j)^2+\sum q_j^2\big)/2$ on the
chosen nodes. Multiplying by the corresponding ratios of factorials
gives the table.

\paragraph{The two parity cases.}
Interchange the parities of a slot of order $i\ge1$ and a slot
of order zero, taking the difference as follows.
\begin{equation}\label{swap}
 U_i^e U_0^o-U_i^o U_0^e
 =3z(X_{i+1}-X_1X_i)+O(z^2).
\end{equation}
If $e=1$, take $k=m-1$, with all other slots odd. Their orders
can be any partition of $m-1-i$. Since \eqref{dd} now extracts
$[z]$, only the constant terms of the remaining factors enter.
The differences therefore give every generator of $K$ times every
monomial of complementary weight, up to the factor $3$.
This proves the proposition for odd $m$.

If $e=3$, the largest allowed $k$ is $m-2$ and we extract $[z^2]$.
Use two disjoint swaps and a third even slot of order zero.
The alternating sum of the four rows gives the product of the
two linear coefficients in \eqref{swap}, multiplied by an arbitrary
monomial of complementary weight from the remaining odd slots.
This spans $(K^2)_{4m}$, which is zero for $m=2$. It remains to
span $(K/K^2)_{4m}$.

\subsection{The square-zero deformation in the even case}
Write $Y_i=X_{i+1}-X_1X_i$. The triangular change of variables
gives $P=\Q[X_1,Y_1,Y_2,\ldots]$ and $K=(Y_i:i\ge1)$. Hence
$X_1^{m-i-1}Y_i$, $1\le i\le m-1$, form a basis of $(K/K^2)_{4m}$.
Let $b_i$ be the value on the $i$th basis element of a linear
functional annihilating the rows modulo $K^2$, and put $b_0=0$.
To evaluate it, set $X_i=1+\eta u_i$ with $\eta^2=0$,
$u_0=u_1=0$ and $u_{i+1}-u_i=b_i$. Indeed $X_1=1$ and $Y_i=\eta b_i$,
so $[\eta]$ realizes the functional and kills $K^2$.

Take any row of \eqref{dd} with $e=3$, $k=m-2$. At $\eta=0$ the
series inside $[z^2]$ is $1+4z+O(z^3)$. Its linear coefficient is
$2k+r+9-(2m+1+r)=4$ and its quadratic coefficient vanishes since
the row lies in $K$. For a single slot the coefficients of $z$
and $z^2$ in $[\eta]\log U_i^p$ are $a_i^p b_i$ and
$c_i^p(b_i+b_{i+1})-(a_i^p)^2b_i$, respectively. Multiplying by
$1+4z+O(z^3)$ gives the contribution to $[\eta z^2]$
\[
 D_i^p=c_i^p(b_i+b_{i+1})+a_i^p(4-a_i^p)b_i .
\]
Since $H=U_0^o$, the denominator contributes $-(2m+1+r)D_0^o$.
The sum of all contributions vanishes on each row. Subtracting two
rows related by a single swap cancels every unchanged slot and
gives, for $1\le i\le m-2$,
\begin{equation}\label{rec}
 0=2(D_i^e-D_i^o+D_0^o-D_0^e)
   =(3-12i)b_i+(9+12i)b_{i+1}-9b_1 .
\end{equation}
The row of $m-2$ odd slots of order one and three even slots of order
zero gives
\[
 0=(m-2)D_1^o+3D_0^e-(3m+2)D_0^o
   =(12+6(m-2))b_1+\tfrac{39}{10}(m-2)b_2 .
\]
For $m=2$ the last term is absent. Otherwise \eqref{rec} at $i=1$
gives $b_2=6b_1/7$. In either case $b_1=0$, so \eqref{rec} forces
all $b_i=0$. This proves Proposition~\ref{base}.\qed

\subsection{Characteristic numbers of admissible pairs}\label{variation}
Choose integral classes $y_j\in H^{4j}(BG;\Z)$, $j=3$, $4$, $6$, such that
$H^*(BG;\Q)=\Q[a,y_3,y_4,y_6]$. This uses the degrees $2$, $6$, $8$, $12$
of the basic Weyl invariants of $F_4$ \cite{Borel,Bourbaki} and clearing denominators.
As in \sect{conventions}, the transgression for \eqref{theta}
kills the non-zero-divisor $\lambda+2a$. Eliminating $a$ gives
\begin{equation}\label{paircoh}
 H^*(\mathcal X;\Q)=
 \Q[p_1,\,p_2,\,p_3,\,\ldots,\,y_3,\,y_4,\,y_6],\qquad f^*a=-p_1(TB)/4 .
\end{equation}
The Thom isomorphism for the inverse stable tangent bundle and
rational stable Hurewicz identify $\Pairs_j$ with $H_j(\mathcal X;\Q)$.
In particular
\begin{equation}\label{pairseries}
 \sum_{m\ge0}\dim_\Q \Pairs_{4m}\,z^m
 =\frac{1}{(1-z^3)(1-z^4)(1-z^6)}
   \prod_{i\ge1}\frac{1}{1-z^i}.
\end{equation}
Every linear functional on $\Pairs_{4m}$ therefore has a unique expression
\begin{equation}\label{expand}
 \ell([B,\,f,\,\eta])=
 \sum_\nu\left\langle P_\nu(p(TB))
 \prod_{j\in\{3,\,4,\,6\}}(f^*y_j)^{\nu_j},[B]\right\rangle .
\end{equation}
Here $\nu=(\nu_3,\nu_4,\nu_6)$ has nonnegative entries,
$k=k(\nu)=3\nu_3+4\nu_4+6\nu_6\le m$ and $P_\nu$ has weight
$m-k$ for $\wt p_i=i$. Thus $\eta$ does not affect the rational
class. The forgetful map $U:\Pairs_{4m}\to P_{4m}$ is onto, since its
dual includes the pure Pontryagin polynomials in \eqref{paircoh}.

We can now interpret the formal transfer of \sect{formaltransfer}
as a map on pairs. In \eqref{expand} replace each $y_j$ by its
restriction to the circle $v$ and put $z^2=-p_1/(2N_v)$.
Evaluation on $b\in P_{4m}$ gives a linear functional on
$H^{4m}(\mathcal X;\Q)$, hence a rational pair class $s_v(b)$.
It satisfies
\begin{equation}\label{factors}
       U s_v=\mathrm{id}_P,\qquad \tau s_v=T_v .
\end{equation}
The first equality follows by testing pure Pontryagin numbers.
For the second, test a Pontryagin number of the total space by
integrating over the fibre. By naturality the substitution on the
resulting base classes is exactly the one in \eqref{Tv}.

\subsection{Integral variation at fixed degree-four class}\label{variationLift}
\begin{lem}\label{lift}
Let $m\ge1$, $L=\CP^{2m}$ and $x=c_1(\mathcal O_L(1))$. For every integer $t$
there are maps $g:L\to BG$ with $g^*a=t x^2$. With this constraint the
tuples of coefficients $g^*y_j=\lambda_j x^{2j}$, $j\in\{3,4,6\}$,
$j\le m$, contain a translate of a full-rank sublattice.
\end{lem}
\begin{proof}
Put $y_1=a$ and let
\[
 q:BG\longrightarrow \mathcal K=\prod_{j\in\{1,\,3,\,4,\,6\}}K(\Z,4j)
\]
represent the four classes. Replace $q$ by a fibration. It is a
rational homotopy equivalence by the rational cohomology calculation
and the rational Whitehead theorem. Its fibre is simply connected
and has finite homotopy groups in each degree by finite generation.

We first show that shifts by sufficiently divisible multiples of
the four generators can be lifted simultaneously. The divisibility
will depend only on $m$. Start with any $g_0:L\to BG$.
On $L\times L$ use the map to $\mathcal K$ with components
\[
 \operatorname{pr}_1^*g_0^*y_j + d_j\operatorname{pr}_2^* x^{2j}
 \qquad(d_j\in\Z).
\]
Take $*=[1:0:\cdots:0]$. On $L\times\{*\}$ the map agrees up to
homotopy with $qg_0$ and can be made to agree exactly by homotopy
extension. In the relative Moore--Postnikov lifting problem
\cite{Hatcher}, Section~4.3, the successive obstructions lie in
\[
 H^{r+1}(L\times L,L\times\{*\};A_r)
\]
where $A_r$ is the finite $r$th homotopy group of the fibre.
The coefficients are constant since $L\times L$ is simply connected.
At each stage precompose in the second factor by a self-map
multiplying $x$ by a positive multiple of the exponent of $A_r$
(coordinatewise powers suffice). This annihilates the class by
naturality. Every relative monomial contains a positive power of
the second hyperplane class, and integral homology is free. The
existing partial lift pulls back and the chosen lift $g_0$ on
$L\times\{*\}$ is unchanged. Only finitely many stages enter since
$\dim_\mathbb R(L\times L)=8m$. The product $N$ of the multipliers
can be fixed in advance, independently of $g_0$ and the $d_j$.
Restriction of the final lift to the diagonal gives simultaneous
shifts
\[
 g^*y_j=g_0^*y_j+N^{2j}d_j x^{2j}.
\]
Choose $t_0\ge0$ congruent to $t$ modulo $N^2$. Write
$2t_0=\sum_{\nu=1}^4 v_\nu^2$ by the four-square theorem.
The coordinate sum is even, so $v$ is a cocharacter of $\Spn(9)$.
The circle construction of \sect{cy} for $x$ gives $g_0^*a=t_0 x^2$
(using the trivial bundle if $t_0=0$). Use
$d_1=(t-t_0)/N^2$ and vary the other $d_j$ independently.
\end{proof}

The degree-four class is prescribed exactly. Only the higher
coordinates vary on a translated lattice, which suffices for
rational interpolation. For $B\in\calB_m$, a map $B\to\CP^\infty$
classifying $h$ factors
up to homotopy through $L=\CP^{2m}$ by cellular approximation. Pull back
Lemma~\ref{lift} with $t=t_B$. By \sect{cy} and \eqref{t},
$\lambda(TB)=-2t_Bh^2$ integrally, while the lemma gives
$f^*a=t_Bh^2$ for either sign of $t_B$. This proves \eqref{cancel}.
The bundles can be taken smooth by approximation.

\subsection{Variation over a fixed base and the forgetful map}\label{pairsrefine}
For $m\ge2$ we claim that
\begin{equation}\label{kerforget}
 \ker U=\operatorname{span}_{\Q}
 \big\{[M,\,f,\,\eta_f]-[M,\,g,\,\eta_g]:
            M\in\calB_m,\ (M,\,f),\,(M,\,g)\text{ admissible}\big\}.
\end{equation}
It suffices to use the bundles pulled back from $\CP^{2m}$
as above. One inclusion follows by forgetting the two bundles.
For the converse take a functional $\ell$ as in \eqref{expand}
that annihilates these differences. On a fixed $M$ put
$f^*y_j=\lambda_j h^{2j}$ for the pullbacks just constructed.
The resulting polynomial in the $\lambda_j$ is constant on the
translate of a full-rank lattice by Lemma~\ref{lift}. It is therefore
constant identically, by interpolation in one variable at a time.
Thus for every
$\nu\ne0$ with $k=3\nu_3+4\nu_4+6\nu_6$ we have
\[
            \int_M h^{2k}P_\nu(p(TM))=0 .
\]

We must deduce $P_\nu=0$ from these evaluations on $\calB_m$.
Set $d=m-k\le m-3$. By universality $P_\nu$ corresponds to a
linear functional on weight-$d$ polynomials in the $X_i$.
The displayed vanishing means that this functional kills the genus
of $TM$ paired with $h^{2k}$. Dividing by $(\prod_j d_j)/24^d$
gives \eqref{row} with $[z^d]$ in place of $[z^m]$, with the
exponent $-(2m+1+r)$ unchanged. For any partition
$\lambda$ of $d$, take the divided differences of \eqref{dd} with
orders $\lambda_i$ in odd slots and order zero in the prescribed
$e$ even slots. The cost is $2d+e\le2m-1$. The remaining constant
term is $\prod_i X_{\lambda_i}$, including $1$ for the empty
partition. The functional thus vanishes on a monomial basis,
proving the assertion.

Only $P_0$ in \eqref{expand} remains. Thus $\ell$ factors through
$U$, proving \eqref{kerforget} by duality. This part of the
argument uses the choice of degrees in $\calB_m$ but does not
use Proposition~\ref{base}.

\begin{thm}[Bordism of pairs]\label{source}
For every $m\ge1$ the sequence
\[
 0\longrightarrow \Pairs_{4m}^+\longrightarrow \Pairs_{4m}
 \xrightarrow{\ \Abase\ }\Q\longrightarrow0
\]
is exact. For $m\ge2$ the subspace $\Pairs_{4m}^+$ is already spanned by
pairs over smooth Fano complete intersections of complex dimension
$2m$ in ordinary projective space, with exactly one even defining
degree for odd $m$ and exactly three for even $m$. The principal
bundles can be pulled back from $\CP^{2m}$.
\end{thm}

\begin{proof}
Let $L_m\subseteq \Pairs_{4m}^+$ denote the span of the restricted
pairs in the statement. For $m\ge2$ every $M\in\calB_m$ supports
such a pair by Lemma~\ref{lift}. Thus $U(L_m)=K_{4m}$ by
Proposition~\ref{base}. Since $\ker U\subseteq L_m$ by
\eqref{kerforget}, we obtain
\begin{equation}\label{ann}
 L_m=U^{-1}(K_{4m})=\ker\Abase .
\end{equation}
The inclusions $L_m\subseteq \Pairs_{4m}^+\subseteq\ker\Abase$
give equality throughout. For $m=1$, \eqref{paircoh} gives
$\dim \Pairs_4=1$ and $U$ is an isomorphism, so $\Pairs_4^+=0$.
Finally $\Abase$ is onto for every $m$, since
$\Abase(s_{v_0}(\xi^m))=\A(\xi^m)=1$.
\end{proof}

\paragraph{Passage to the total space.}
From \eqref{factors} and \eqref{short} we recover the unrestricted
transfer theorem \cite{D}, Theorem~2.8,
\begin{equation}\label{unrestricted}
 \tau(\Pairs_j)=J_{j+16}.
\end{equation}

For $m\ge1$, $d=4m+16$, we obtain the commutative diagram
\begin{equation}\label{diagram}
\begin{array}{ccccccccc}
 0&\longrightarrow&\Pairs_{4m}^+&\longrightarrow&\Pairs_{4m}
     &\xrightarrow{\ \Abase\ }&\Q&\longrightarrow&0\\
 &&\Big\downarrow\rlap{$\scriptstyle\,\tau$}&&
 \Big\downarrow\rlap{$\scriptstyle\,\tau$}&&
 \Big\Vert&&\\
 0&\longrightarrow&\calC_d&\longrightarrow&J_d
     &\xrightarrow{\ \A_2\ }&\Q&\longrightarrow&0 .
\end{array}
\end{equation}
Both rows are exact and the vertical arrows are surjective.
In particular $\tau^{-1}(\calC_d)=\Pairs_{4m}^+$.
The splittings from \sect{cy} commute with $\tau$.

For $m=1$, $2$, $3$, $4$, \eqref{pairseries} and \eqref{dim} give
source dimensions $1$, $2$, $4$, $7$ and target dimensions
$1$, $2$, $3$, $5$. Thus the kernels have dimensions $0$, $0$,
$1$, $2$. We determine $\tau(\ker U)$ in \sect{variationphi}.

\section{Explicit bases and the proof of Theorem C}\label{evaluation}
After testing $\W(x)=0$ for $x\in R_{4n}$, a single number
$\A_2(x)=\deriv(x)=[u^n]h(\bar x)$ determines its class modulo
$\calC$. Off $J$ one needs the correction in \eqref{change}.

\subsection{From Pontryagin numbers}\label{fromp}
Put $d=4n$. For a partition $\lambda$ of $n$ with parts at least
two, let $m_i$ count its parts of size $i$. Write
$s_\lambda=\prod_i s_i^{m_i}$ and put
\[
 a_i=\frac{-B_{2i}}{2i(2i)!},\qquad
 b_i=\frac{2}{(2i)!\,a_i},\qquad
 A_\lambda=\prod_i\frac{a_i^{m_i}}{m_i!}.
\]
For $p_1=0$ the coefficient of $s_\lambda$ in the Witten
characteristic class is
\[
 A_\lambda\prod_i\left(1+b_i\sum_{r\ge1}
                 \sigma_{2i-1}(r)q^r\right)^{m_i},
\]
by expanding the logarithm of the characteristic series
\cite{hisZag}. Here $\sigma_k(r)=\sum_{t\mid r}t^k$.
With $t_\lambda=d+\sum_i m_i b_i$, the coefficients for $\A_1$
and $\A_2$ are respectively
\[
 A_\lambda t_\lambda,\qquad
 \frac{A_\lambda}{2}
 \left(t_\lambda^2-\sum_i m_i b_i^2-d-\sum_i m_i4^i b_i\right).
\]
To obtain these expressions, insert $\ch(T_\C)=d+\sum_i2s_i/(2i)!$ and use
$2\ch(\Lambda^2 T_\C)=\ch(T_\C)^2-\ch(\psi^2 T_\C)$.
Subtracting $\sum_i m_i b_i^2$ prevents the two linear terms in
the square from using the same occurrence of a part twice.

For $\deriv$, inserting the expansion of $-y(z)^2$ from
\sect{numcoord} gives the simpler coefficient
\begin{equation}\label{newtonD}
 -A_\lambda\sum_i m_i(4^i-4)b_i .
\end{equation}
By the valence bound, terms through $q^{\lfloor n/6\rfloor}$ decide
vanishing. The program \texttt{genus.py} uses either Pontryagin or
Newton numbers to compute $\W$ through at least
$q^{\max(2,\lfloor n/6\rfloor)}$, the three indices, $\deriv$
and the signature, checking \eqref{change}. Both inputs give
$\W=\A=\A_1=0$, $\A_2=\deriv=1$ on $\OP$.

\subsection{From twisted indices}\label{diraccusp}
For a Spin manifold the unreduced Dirac expansion of the level-two
elliptic genus is
\[
 \Phi_q(M)=\ind\left(D_M\otimes
 \bigotimes_{r\ge1}\Lambda_{-q^{2r-1}}T_{\mathbb C}M
 \otimes\bigotimes_{r\ge1}S_{q^{2r}}T_{\mathbb C}M\right).
\]
Its first three coefficients are
\begin{equation}\label{unred}
 \Phi_q(M)=\A(M)-q \A_1(M)+q^2\big(\A_2(M)+\A_1(M)\big)+O(q^3).
\end{equation}
Replacing $T_\C M$ by $V=T_\C M-\C^d$ in every factor gives the
reduced series $\Phi^{\rm red}_q$.
The two series differ only by the contribution of $\C^d$,
\[
 \Phi_q(M)=\Phi^{\rm red}_q(M)
 \left(\prod_{r\ge1}\frac{1-q^{2r-1}}{1-q^{2r}}\right)^d .
\]
Dividing out this unit gives
\[
 \Phi_q^{\rm red}(M)=\A(M)-W_1(M)q+
 \left(\A_2(M)+(1-d)\A_1(M)+\tbinom d2 \A(M)\right)q^2+O(q^3).
\]
On $J$ both expansions are $\A_2q^2+O(q^3)$.
For a complex Spin manifold one may evaluate the indices directly
from the virtual tangent expression and the half-canonical twist,
as in \sects\ref{wci}, \ref{flagapp} and~\ref{cover}.
The equivalent twisted signature formulas appear in
\sect{signaturesec}.

\subsection{Explicit bases through dimension 100}\label{bases}
Lemma~\ref{lift} gives no small bound on the characteristic classes
of the principal bundles. Yet for $24\le d\le100$ divisible by four,
$\calC_d$ has a basis of Cayley plane bundles induced by circles,
with cocharacter entries in $\{0,\ldots,8\}$ and defining equations
for the bases of degrees $2$, $3$, $4$.

Let $d=4n=4m+16$. Take a smooth complete intersection
$B\subset\CP^{2m+r}$ of multidegree $\mathbf d=(d_1,\ldots,d_r)$
and let $P_h$ be the principal circle bundle of hyperplane class $h$.
For a cocharacter $v\in\Z^4$ of $\Spn(9)$ set
\[
 E(\mathbf d,v)=P_h\times_{S^1}F .
\]
The following three tests ensure that $[E(\mathbf d,v)]\in\calC_d$.
\begin{equation}\label{rowtests}
 \sum_i v_i\equiv0\pmod2,\qquad
 2m+1>\sum_j(d_j-1),\qquad
 \sum_j(d_j^2-1)=2m+1+2\|v\|^2.
\end{equation}
The parity condition is the cocharacter condition, and the circle
homomorphism may have a finite kernel. The inequality makes $B$
Fano. The equality gives $p_1(B)=-2\|v\|^2h^2$ and, modulo two,
makes the coefficient of $h$ in $c_1(B)$ even. By \sect{cy},
$\lambda(TB)=-\|v\|^2h^2=-2f^*a$ integrally.
The selected rows of \texttt{bases.csv} in the first two dimensions are
\[
\begin{array}{c|c|c}
 d&\mathbf d&v\\ \hline
 24 &(2^3)&(0,\,0,\,1,\,1)\\
 28 &(2^5)&(0,\,0,\,0,\,2)\\
 28 &(2,\,3)&(0,\,0,\,1,\,1).
\end{array}
\]
In dimension $28$ the quartic in Table~\ref{exceptions} is the third
basis vector of $J_{28}$.

\paragraph{Fibre integration.}
Use the weight lists $U=AB',\,AC,\,B'C$ of \sect{fixedsign}
at $v$, with respective signs $\sigma_U=+1$, $-1$, $+1$. Write
$s_i(TB)=\kappa_i h^{2i}$, where $\kappa_i=2m+1+r-\sum_jd_j^{2i}$
for $i\le m$ and $\kappa_i=0$ otherwise. For a partition $\lambda$
of $n$ without ones, labelling repeated parts separately, we have
\begin{equation}\label{local}
 \begin{aligned}
 V_\eta(v)&=\sum_U\frac{\sigma_U}{\prod_{u\in U}u}
                 \prod_{i\in\eta}\sum_{u\in U}u^{2i},\\
 s_\lambda[E(\mathbf d,v)]&=\left(\prod_jd_j\right)
 \sum_{\lambda=\mu\sqcup\eta}
      \left(\prod_{i\in\mu}\kappa_i\right)V_\eta(v).
 \end{aligned}
\end{equation}
For the universal circle class $t$, localization gives
$\pi_!s_\eta(T_\pi)=V_\eta(v)t^{2|\eta|-8}$, since the Euler
denominator contributes $t^8$. The pushforward on the maximal
torus is polynomial, so $V_\eta$ vanishes for $|\eta|<4$ and is
otherwise homogeneous of degree $2|\eta|-8$. At singular $v$
one can interpolate along a regular direction using one more
regular value than the degree. Now pull back $t$ to $h$ and use
additivity of the Newton classes and $\int_B h^{2m}=\prod_jd_j$.

The basic $F_4$ invariants have degrees $2$, $6$, $8$, $12$.
Thus $V_{(6)}$ is a multiple of $\|v\|^4$. At $(2,4,8,16)$
we find $V_{(4)}=-84$ and $V_{(6)}=-24\,796\,200$.
Dividing the latter by $340^2$ gives $-429/2$, hence
\begin{equation}\label{newton24}
 s_6[E((2^3),(0,\,0,\,1,\,1))]=8(-429/2)\cdot 2^2=-6864 .
\end{equation}

For $E=E((2^3),(0,0,1,1))$ we get $(s_2s_4)[E]=29\,568$ by \eqref{local}.
Thus $(a,b)=(154/15,-6864)$ in \sect{numcoord}, verifying
\eqref{line24}. Since $\dim J_{24}=2$, \mainresult{} and \eqref{cyindex} give
\[
 \calC_{24}=\Q[E],\qquad J_{24}=\calC_{24}\oplus
 \Q[E((2^3,\,3),(0,\,1,\,1,\,2))].
\]
Both have $\A_1=0$. The second is $E_2^0$ of \sect{cy} with
$\A_2=2$. Its base has $\A=2$, so only the first construction
supplies a Ricci-positive metric.

For comparison, the manifolds $M_3=M_0^8\times\OP$, $M_4$ of Han
and Huang \cite{HH22}, (2.3), (2.4) and Sections~4--5, have
$(\A_2,\sigma)=(-1,224)$, $(0,8)$, respectively. Adjunction on the
base of $E$ gives $(p_1^2[B],p_2[B])=(128,224)$, hence
$\sigma(E)=\sigma(B)=32$. Since $[M_3],[M_4]\in J_{24}$ have
independent index pairs, they span this rational plane. Comparing
indices gives $[E]=4[M_4]$ and
\[
 J_{24}=\Q[M_4]\oplus\Q[M_3]=\Q[E]\oplus\Q[X_0],
\]
where both representatives in the last basis are Ricci-positive.
In \sect{numberssec} we construct a Ricci-positive representative of
$[M_4]$ itself.

\subsection{Rank and genus checks}\label{exactcheck}
\begin{table}[ht]
\centering
\caption{Dimensions and ranks. Here $j=\dim J_d$, $c$ counts
independent circle-induced Cayley plane bundles, $r=\dim\calD_d$ is the rank after adjoining
the weighted examples of Table~\ref{exceptions}, and $\mu$ is the indicated minor modulo
$1009$. A dash denotes an empty list.}\label{ranks}
\smallskip
\begin{tabular}{rrrrr@{\qquad\quad}rrrrr}
\toprule
$d$&$j$&$c$&$r$&$\mu$&$d$&$j$&$c$&$r$&$\mu$\\
\midrule
16&1&0&1&-- & 60&38&37&37&885\\
20&1&0&1&-- & 64&52&51&51&831\\
24&2&1&1&700 & 68&63&62&62&507\\
28&3&2&3&378 & 72&84&83&83&147\\
32&5&4&5&640 & 76&102&101&101&553\\
36&6&5&5&948 & 80&133&132&132&653\\
40&10&9&10&939 & 84&161&160&160&768\\
44&12&11&11&387 & 88&206&205&205&843\\
48&18&17&17&406 & 92&249&248&248&267\\
52&22&21&22&317 & 96&315&314&314&922\\
56&31&30&30&533 & 100&379&378&378&368\\
\bottomrule
\end{tabular}
\end{table}
The search for the bases is finite. Write $a,b,c$ for the numbers
of quadrics, cubics and quartics. In \eqref{rowtests} take
$0\le v_1\le\cdots\le v_4\le8$ with even sum, and list the
nonnegative triples satisfying
\[
 a+2b+3c\le2m,\qquad 3a+8b+15c=2m+1+2\|v\|^2 .
\]
Permuting coordinates or changing their signs leaves the row
unchanged by Weyl invariance. For each candidate form the row
of \eqref{local}, ordering the nondecreasing partitions
lexicographically. Keep a row whenever it increases the rank.
The $1\,871$ retained rows in \texttt{bases.csv} specify $d$, $v$
and $(a,b,c)$. The following test of independence uses only those
rows and can be performed with \texttt{verify.py}. At singular
weights extract the constant term along $v+T(2,4,8,16)$ before
reduction. For a denominator $T^kD(T)$ with $D(0)\ne0$, expand
the numerator divided by $D$ through order $k$. Eliminate in file order using the first available pivot
in each row. The pivot product $\mu$ is the minor in pivot order.
It is nonzero modulo both $1009$ and $1013$, proving independence over $\Q$.
For $24\le d\le100$ divisible by four the row count is
$\dim J_d-1=\dim\calC_d$ by \eqref{dim} and \mainresult{}.

In Table~\ref{ranks}, $r=\dim\calD_d$. Where $r<j$,
\eqref{cyindex} completes the basis of $J_d$, as checked also by
elimination. For instance $X(2,3^{21})\subset\CP^{64}$ with
$v=(0,0,0,8)$ gives a bundle with $\A_2=2$ supplementing the
$378$ rows at $d=100$. For a Ricci-positive complement use
$X_n^{\rm inc}$ of \eqref{incsplit}.

Independently, \texttt{direct.py} uses \sect{fromp} to verify
$\W=\A_1=\A_2=\deriv=0$ on all rows, $\W=0$ and the indices of
Table~\ref{exceptions}, and $\W=0$, $\A_2=\deriv=2$ on the sixteen
complementary bundles of \sect{cy}.

\subsection{Comparison with other families}\label{families}
Table~\ref{summary} specifies the thirteen families in the first
assertion of \resultC{}. We take
closed connected Ricci-positive String manifolds of real dimension
$d=4n\ge16$. For bundles and group actions these assumptions concern
the total space. The index calculations often apply more generally.
Bundle orientations are compatible. Intersections and zero schemes
are transverse, taken in their entirety with the expected dimension
and, in the holomorphic case, the complex orientation.

\begin{table}[!htp]
\centering\small
\caption{The thirteen families with the fibre condition in (2).
In every row $\W=0$, hence
$\A=\A_1=0$ and $\A_2=\deriv$. Put $s=\sigma$ for $d=16$ and
$s=0$ otherwise. The proof reference in the middle column applies to
both indices unless a separate reference is given for $\A_2$.}\label{summary}
\smallskip
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}r>{\raggedright\arraybackslash}p{.54\linewidth}>{\raggedright\arraybackslash}p{.18\linewidth}>{\raggedright\arraybackslash}p{.20\linewidth}@{}}
\toprule
 & Construction and hypotheses & $\W=0$ & $\A_2$\\
\midrule
1 & Homogeneous spaces of compact Lie groups
  & \cite{D} & $s$ by Cor.~\ref{allhom} using \cite{secHS}\\
\addlinespace
2 & Bundles over closed connected oriented Ricci-positive bases with closed connected oriented fibre $F$, both of positive dimension. The compact Lie structure group preserves a Ricci-positive fibre metric and $\W(F)=0$
  & Prop.~\ref{introC} & $0$ by Prop.~\ref{compactindices}\\
\addlinespace
3 & Complete intersections of nonnegative multidegrees in products of well-formed weighted projective spaces, disjoint from the singular locus \cite{PS}
  & Props.~\ref{vanish}, \ref{wall} & Table~\ref{exceptions} and \eqref{scaled-index}\\
\addlinespace
4 & Complete intersections of ample divisors in complex rational homogeneous varieties \cite{W,Bot57}
  & Prop.~\ref{ample} & $0$ outside $\Sigma\setminus\{52\}$\\
\addlinespace
5 & Zero loci on Grassmannians $Y$ of holomorphic sections of sums $V$ of globally generated irreducible homogeneous bundles for the standard special linear action, with $p_1(V)=p_1(TY)$ rationally
  & Prop.~\ref{higherGr} \cite{hisWt} & $0$, or $2$, $8$ at $d=16$, apart from reductions to (3)\\
\midrule
6 & Bundles of Proposition~\ref{sphere} with rational homology sphere fibre or base \cite{CHS}, and those of Proposition~\ref{broader}(1)
  & Props.~\ref{sphere}, \ref{broader}(1) & $0$\\
\addlinespace
7 & Biquotients $G/\!/H$ \cite{secST} with $\operatorname{rank}H<\operatorname{rank}G$ or $H$ a torus, allowing finite covers as in \sect{extra}
  & Props.~\ref{biq:rank}, \ref{biq:torus} & $0$\\
  & Biquotients with simple $\mathfrak g$ \cite{biqPan,biqBNZ}
  & Prop.~\ref{biq:simple} & $s$\\
  & Biquotient bundles of Corollary~\ref{biq:product} \cite{secST}
  & Cor.~\ref{biq:product} & $0$\\
\addlinespace
8 & Compact Lie group actions of cohomogeneity one \cite{GZ,dkc1}, or higher odd cohomogeneity with connected group and finitely many nonprincipal orbits \cite{isolTop,isolCurv}
  & \cite{D}, Cor.~3.3 and below, Cor.~\ref{isolbound} & $s$ by Prop.~\ref{cohomone:bound}, Cor.~\ref{isolbound}\\
\addlinespace
9 & Effective torus actions of rank $r>d/2$ or $r=d/2>b_2$, and torus manifolds of Proposition~\ref{torusnull} \cite{hisWt,secWtor}
  & \sect{torusindices} & $0$\\
\addlinespace
10 & $C_{\max(2,\dim M^{\rm cusp}_{2n})}(R)>0$ \cite{hisBG}, Reiser's plumbings \cite{secReiser} and the doubles of Searle and Wilhelm \cite{isoSW} specified in the indicated sections
  & \sects\ref{torusindices}, \ref{isolated} & $0$\\
\addlinespace
11 & Nef intersections of Proposition~\ref{bottnef} and smooth holomorphic quadric intersections of \sect{bottquad}
  & \sects\ref{bottsplit}, \ref{bottquad} & As in (3), scaled, or $0$, respectively\\
\addlinespace
12 & Towers of cyclic covers and ample intersections of \sect{towers}. Complete intersections of positive codimension in Fano $N$-folds of Picard number one and index $\ge N-2$, or in the $2$-Fano families of \cite{ACH}, Section~4, with well-formed weighted presentations as in \sect{towers}
  & \sect{towers} \cite{AC,ACH} & $0$ outside $\Sigma$\\
\addlinespace
13 & The covers in dimensions $32$, $156$ \cite{Y}
  & \cite{G} & $0$ by \sect{cover}\\
 & The first eighteen bundles of Table~\ref{evitable} \cite{Y,N}
  & \eqref{indexidentity} & $0$ by \eqref{eviindices}\\
\bottomrule
\end{tabular*}
\end{table}

In (2) shrinking the fibres gives a Ricci-positive connection
metric (\sect{allfibres}). By Proposition~\ref{introC} the condition
$\W(F)=0$ is automatic unless a finite cover of the base
trivializes the bundle. Corollary~\ref{compactC} treats the span
without that condition.

Family (3) includes all smooth well-formed
complete intersections in a single weighted projective space
by \cite{PS}, Proposition~2.11. These are Fano by Proposition~\ref{vanish},
so Yau's theorem \cite{Y} supplies the metric, as in (5).
Without the curvature restriction on the base, a standard Cayley
plane bundle still has $\W=0$, but $\A_2=\A(B)$ by
\eqref{indexidentity}, for instance $2$ over $B_m^0$.
For bundles with possibly nonzero Witten genus see
\sects\ref{othercompact} and~\ref{smoothcayley}.

\subsection{Proof of Theorem C}\label{familyspan}
Family (2) contains the generators of $\calC_d$ by \sect{pairs},
and (3) contains Table~\ref{exceptions}. Together they span at
least $\calD_d$ by \resultB{}. Conversely, by \eqref{membership}
it suffices to prove $\W=0$ and, outside $\Sigma$, $\A_2=0$.
Table~\ref{summary} gives both tests for all thirteen families,
with proofs in \sects\ref{compact}--\ref{evi} and Appendix~\ref{prod-sec}.
This proves the first assertion, including the sufficiency of
(2) and (3).

Let $\mathcal K_d$ be the span of family (2) without the fibre
condition $\W(F)=0$. Since $\calD_d\subseteq J_d$,
\[
 \enlarged_d\cap J_d
   =(\calD_d+\mathcal K_d)\cap J_d
   =\calD_d+(\mathcal K_d\cap J_d).
\]
For $d>16$ the last summand is $\calC_d$ by
Corollary~\ref{compactC}. The key point is the identity
$\A_2(y)=[q^2]\W(y)$ on the whole span $\mathcal K_d$
(Proposition~\ref{compactindices}). If $\W(y)=0$, then
$\A_2(y)=0$ even when the individual genera are nonzero, so
$y\in\calC_d\subseteq\calD_d$ by \mainresult{}.
For $d=16$ the assertion follows at once from $\calD_{16}=J_{16}$.

Every bundle added in (2) still admits a Ricci-positive metric
by shrinking the fibres. The vanishing conjecture therefore implies
$\enlarged_d=\calD_d$ for every $d=4n\ge16$. Conversely, any counterexample has a connected
component $M$ with $\W(M)\ne0$. Its dimension is divisible by four
and at least $24$ by the cusp form bound in \sect{evidence}.
The trivial bundle $M\times M\to M$ belongs to the enlarged
family (2). Since $\Q[[q]]$ is a domain,
$\W(M\times M)=\W(M)^2\ne0$. Its class lies
outside $\calD$, proving the equivalence claimed in \sect{introcomparison}.

Products of two or more examples from Table~\ref{summary} lie
in $\calC$ by \resultB{}.
Connected sums in fixed dimension give sums in $\calD$, regardless
of the metric on the sum, since oriented bordism suffices to
compare rational String classes (\sect{conventions}).
In particular, an oriented filling or an orientation-reversing
diffeomorphism forces the rational class, hence both indices, to vanish.

For $0<d<24$ or $d=28$ every closed Ricci-positive String
manifold represents a class in $\calD_d$, by the absence of cusp
forms in the relevant weights and \resultB{}. If $4\nmid d$ the
rational class vanishes. Dimension $24$ is the first requiring both tests.

\section{Characteristic numbers of smooth bundles}\label{compact}
\subsection{Compact structure groups and the Witten genus}
We use the normalized Witten class of \sect{conventions} and
interpret all indices on oriented manifolds by characteristic
numbers, zero in dimensions indivisible by four. Only the last two
subsections allow arbitrary structure groups.

\begin{lem}\label{equivform}
Suppose a compact connected semisimple group $G$ acts on a connected
manifold $M$ with $p_1(TM)=0$ rationally. The class $p_1^G(TM)$ is
pulled back from $H^4(BG;\Q)$. At every fixed point of a maximal
torus, the sum of squared tangent weights, one per opposite pair,
is the same Weyl-invariant quadratic form.
\end{lem}
\begin{proof}
In the rational Serre sequence of $M\to M_G\to BG$, the class
restricts to zero on the fibre. Since $H^i(BG;\Q)=0$ for
$1\le i\le3$, it lies in filtration four, the image of the edge
map. Restriction to a torus fixed point gives the stated sum.
\end{proof}

\begin{prop}[Multiplicativity]\label{introC}
Let $F\to E\xrightarrow{\pi} B$ be a smooth bundle of closed
connected oriented manifolds with compatible orientations and
compact Lie structure group. Suppose $F$ is Spin and
$p_1(T_\pi E)\in\pi^*H^4(B;\Q)$. Then
\[
 \W(E)=\W(F)\W(B).
\]
Unless a finite cover of the base trivializes the bundle,
$\W(F)=\W(E)=0$. The hypotheses on the tangent bundles hold
whenever $E$ is Spin and $p_1(E)=0$ rationally.
\end{prop}

\begin{proof}
It suffices to show
\begin{equation}\label{verticalW}
 \pi_!\mathcal W_q(T_\pi E)=\W(F)\,1
\end{equation}
and $\W(F)=0$ unless a finite base cover trivializes the bundle.
For semisimple groups see Lemma~\ref{equivform} and \cite{D},
Theorems~2.5 and~2.6. A torus factor may introduce a mixed
component in $H^2(BK;\Q)\otimes H^2(F;\Q)$ for the structure
group $K$. We use the classifying map to eliminate it
(cf.\ \cite{hisWt}, Lemma~3.1).

The last assertion of the proposition follows from
$TE=T_\pi E\oplus\pi^*TB$ by
restriction and additivity of $p_1$. In general $p_1(F)=0$ rationally.
Since $\pi_!$ commutes with pullback and transfer gives rational
injectivity, pass to a finite base cover reducing the group to
its identity component. Divide by the ineffective kernel and
write $E=P\times_K F$ with $K$ connected and acting effectively.

\smallskip\noindent\emph{Reduction of the torus quotient.}
For $D=[K,K]$ and $A=K/D$, the fibration $BD\to BK\to BA$ gives
$H^2(BK;\Q)=X^*(A)\otimes\Q$ by first Chern classes, since $D$
is connected semisimple. Put
\[
 \Lambda=\{\chi\in X^*(A): c_1(P\times_\chi\C)=0
            \text{ in }H^2(B;\Q)\},\qquad
 A_0=\bigcap_{\chi\in\Lambda}\ker\chi .
\]
Saturation of $\Lambda$ makes $A_0$ connected with character lattice
$X^*(A)/\Lambda$. A common finite connected cover $B'\to B$ kills
the integral Chern classes for a basis of $\Lambda$. A class
of order $m$ is the Bockstein of a class in $H^1(B;\Z/m)$, killed
on the cover defined by its kernel. Thus the $A/A_0$-bundle becomes
trivial and a section reduces the group to the inverse image $K_0$
of $A_0$. This group is connected with derived group $D=[D,D]$.
The classifying map on $H^2$ still has kernel
$\Lambda\otimes\Q$ after pullback to $B'$ by transfer.
Since $H^2(BK_0;\Q)=(X^*(A)/\Lambda)\otimes\Q$, the reduced
classifying map satisfies
\begin{equation}\label{h2inject}
 f^*:H^2(BK_0;\Q)\longrightarrow H^2(B';\Q)
 \quad\text{is injective}.
\end{equation}
For $K_0=1$ the bundle is now a product, giving \eqref{verticalW}.

\smallskip\noindent\emph{The mixed component.}
Suppose $K_0\ne1$. Compare the rational Serre sequences of
$F\to F_{K_0}\xrightarrow p BK_0$ and its pullback to $B'$.
The local coefficients are constant since $K_0$ is connected.
The class $\alpha=p_1^{K_0}(TF)$ vanishes on $F$ and hence lies
in filtration at least two since $H^1(BK_0;\Q)=0$.

By \eqref{h2inject} the comparison is injective in bidegree
$(2,2)$ on $E_2$. The sole incoming differential is $d_2$ from
$(0,3)$, where the comparison is the identity on $H^3(F;\Q)$,
so injectivity passes to $E_3$ and then to $E_\infty$ by taking
kernels. The image of $\alpha$ comes from $B'$ by hypothesis.
It follows that its $(2,2)$ component vanishes, and $H^3(BK_0;\Q)=0$ gives
$\alpha=p^*\beta$ for some $\beta\in H^4(BK_0;\Q)$.

\smallskip\noindent\emph{Equivariant vanishing.}
For odd-dimensional $F$, $p_!\mathcal W_q^{K_0}(TF)=0$ since
$H^{\rm odd}(BK_0;\Q)=0$. Otherwise restrict to any circle in a
maximal torus of $K_0$. Its nontrivial action lifts to the Spin
structure after at most a double cover, rationally injective on
classifying cohomology. At a fixed point the coefficient of $u^2$
in $\alpha$ is the sum of squared rotation weights, for $u$
generating $H^2(BS^1;\Z)$. It is positive by faithfulness of
the isotropy representation for an averaged metric. Thus the
equivariant $p_1$ of $-TF$ is a negative multiple of $u^2$.
Apply Liu's theorem \cite{hisLiu}, Theorem~4, in the rational cohomology
form of \cite{hisDes00}, Theorem~3.2, p.~243, as stated in
\cite{hisWt}, Theorem~2.2, with trivial determinant and
$V=W=0$. Without fixed points use the fixed point formula on
topological generators of the circle.

By the equivariant index theorem \cite{AS} the pushforward
therefore vanishes on every integral line. Each homogeneous term on
the maximal torus is a polynomial, so vanishing on these lines
implies vanishing on the torus, hence on $BK_0$ \cite{Borel}.
Restriction to a point gives $\W(F)=0$. Naturality and transfer give
\eqref{verticalW}, and the projection formula gives multiplicativity.
\end{proof}

\subsection{The Spin structure on the base}

\begin{lem}\label{spindescent}
Let $F\to E\to B$ be a smooth bundle of closed connected manifolds
with compact Lie structure group and $E$ Spin. If $\Phi_q(F)\ne0$,
then a finite cover of $B$ is Spin, and $B$ itself is Spin if the
structure group is connected. Independently of the value of
$\Phi_q(F)$, with compatible orientations one has
\[
 \Phi_q(E)=\Phi_q(F)\Phi_q(B),\qquad
 \sigma(E)=\sigma(F)\sigma(B).
\]
\end{lem}
\begin{proof}
Pass to a finite cover of $B$ reducing the structure group to a
connected group $K$. This orients the vertical bundle and hence
the covered base. When the original orientations are compatible,
the numerical identities descend since the two covering degrees
agree. The signature formula follows from the trivial action on
fibre cohomology \cite{CHS}.

Choose on $F$ the Spin structure obtained by restricting that of $E$
and framing its normal bundle using a frame at the base point.
Connectedness of $K$ preserves this structure. With an invariant
metric on $F$, the group of lifts to the Spin bundle is a central
double cover $\widehat K\to K$. Its identity component surjects onto
$K$. On this component each equivariant index in $\Phi_q(F)$ is
constant by rigidity \cite{hisBT,D}. By the equivariant index
theorem \cite{AS}, the corresponding vertical pushforward is constant
on its classifying space, hence on $BK$ by rational injectivity
for finite coverings of groups. For odd-dimensional fibres both
the index polynomial on the fibre and its universal pushforward
vanish by parity. The projection formula proves multiplicativity.

If any coefficient is nonzero, $\widehat K$ cannot be connected.
Its deck element acts by $-1$ on the spinors and trivially on the
tangent twists. Its character on that index would therefore be the
negative of the nonzero value at the identity, contrary to rigidity.
The identity component maps isomorphically to $K$. This gives a
vertical Spin structure agreeing on each fibre with the one induced
by $E$, since agreement is locally constant and holds on one fibre.

Subtract the vertical Spin structure from the one on $TE$.
The resulting Spin structure on $\pi^*TB$ is trivial on every
fibre relative to a constant frame. Over a contractible base chart,
a frame thus lifts on its inverse image, which retracts to a fibre.
On overlaps the lifted transition maps are constant along connected
fibres since they lift maps from the base through a double cover.
They descend and still satisfy the cocycle condition.
\end{proof}

\paragraph{A non-Spin base.}
The flag manifold $E=\mathrm{SU}(3)/T^2=\PP(Q)$ parametrizes
lines in the quotient bundle on $\CP^2$. The group $\mathrm{PU}(2)$
preserves the round metric on the fibre $\CP^1$, whose $\Phi_q$ vanishes.
For the base and relative hyperplane classes $h$, $y$ we have
$y^2+hy+h^2=0$ and $c_1(T_\pi)=2y+h$. Thus $c_1(TE)=2y+4h$
and $p_1(TE)=3h^2+(2y+h)^2=0$, so $E$ is String since
$H^4(E;\Z)$ is free abelian. All three spaces are Ricci-positive, yet the simply
connected base is non-Spin with $\A(\CP^2)=-1/8$. Taking fourth powers gives
a String total space of dimension $24$ over a base with $\A=1/4096$.
All Pontryagin numbers of $E^4$ vanish since $\dim E=6$.

\paragraph{The bundle formulas.}
Under the hypotheses of Lemma~\ref{spindescent} with compatible
orientations, compare the coefficients of $q$ and $q^2$ in
\eqref{unred}. Subtracting the formula for $\A_1(E)$ from that
for $\A_1(E)+\A_2(E)$ gives
\[
 \boxed{\A_2(E)=\A_2(F)\A(B)+\A_1(F)\A_1(B)+\A(F)\A_2(B).}
\]
If also $p_1(E)=0$ rationally, Proposition~\ref{introC} gives
multiplicativity of $\W$. In $\deriv=[q^2](\Phi^{\rm red}_q-\W)+4W_1$
the cross terms cancel since the two series have opposite linear
coefficients. Hence $\deriv(E)=\deriv(F)\A(B)+\A(F)\deriv(B)$.
In particular, even for non-Spin $B$, if $\W(F)=0$ then
\begin{equation}\label{bundleD}
 \W(E)=0,\qquad \A_2(E)=\deriv(E)=\A_2(F)\A(B).
\end{equation}

\subsection{The two indices of a bundle}\label{allfibres}
Through \sect{othercompact} consider smooth bundles $F\to E\to B$
of closed connected manifolds with compatible orientations and
compact Lie structure group. Assume $E$ is Spin with $p_1(E)=0$
rationally.

\begin{prop}\label{compactindices}
If $B$ has no finite Spin cover, $\Phi_q$ and $\W$ vanish
on $F$ and $E$. If $B$ admits positive scalar curvature and
$\A(F)=0$, then
\[
 \A(E)=\A_1(E)=\deriv(E)=0,\qquad \A_2(E)=[q^2]\W(E).
\]
\end{prop}
\begin{proof}
In the first case Lemma~\ref{spindescent} gives $\Phi_q(F)=0$.
If $\W(F)\ne0$, Proposition~\ref{introC} gives a finite product
cover whose base is Spin by restriction, a contradiction.
Multiplicativity gives both vanishings on $E$.

By \eqref{unred} and \eqref{change}, this also proves the
second claim unless $B$ has a finite Spin cover. In that case
Lichnerowicz's theorem \cite{hisLic} and transfer give $\A(B)=0$.
Since also $\A(F)=0$, the bundle formulas give
$\A(E)=\A_1(E)=\deriv(E)=0$ and
$\A_2(E)=\A_1(F)\A_1(B)=[q^2]\W(E)$.
\end{proof}

Recall from \sect{familyspan} that $\mathcal K_d$ is the rational
span of the String total spaces in (2) without the restriction on $\W(F)$.
\begin{cor}\label{compactC}
For $4\mid d$ and $d>16$ we have $\mathcal K_d\cap J_d=\calC_d$,
and even $\mathcal K_d=\calC_d$ if $d<48$ or $d=52$.
\end{cor}
\begin{proof}
The Spin fibre has $\A(F)=0$ by Lichnerowicz. Thus
$\A_2=[q^2]\W$ on $\mathcal K_d$ by linearity, and \mainresult{}
gives $\mathcal K_d\cap J_d\subseteq\calC_d$. The standard Cayley
plane bundles give the reverse inclusion. If $\W(E)\ne0$,
Proposition~\ref{introC} gives a finite product cover. Both factors
are String by restriction and Ricci-positive, so both Witten genera
are nonzero cusp forms. Each dimension is at least $24$ and neither
is $28$, excluding $d<48$ and $d=52$.
\end{proof}

In family~(2) a connection gives a submersion metric with totally
geodesic fibres. Uniform shrinking of the fibres gives positive
Ricci curvature \cite{geoBe}, 9.70, and \cite{RT}, Proposition~A.5,
with constant weight.

\subsection{Symmetric and homogeneous fibres}\label{homfibres}

\begin{cor}\label{allhom}
In the setting of \sect{allfibres}, suppose $F$ is homogeneous
under a compact Lie group, possibly different from the structure
group. For $f=\dim F>0$ we have
\[
 \W(F)=\W(E)=0,\qquad
 \A_2(E)=
 \begin{cases}
 \sigma(F)\A(B)& f=16,\\
 0 & f\ne16 .
 \end{cases}
\]
Thus $\A_2(F)=0$ for $f>16$, and $\A_2(E)=0$ in every case if
$B$ admits positive scalar curvature.
\end{cor}
\begin{proof}
The fibre is Spin with rational $p_1=0$. The identity component
acts transitively. If its derived group acts nontrivially,
apply Lemma~\ref{equivform} and the circle argument of
Proposition~\ref{introC} as in \cite{D}, Theorems~2.5 and~2.6.
Otherwise $F$ is a torus. Thus $\W(F)=0$ and $\A(F)=\A_1(F)=0$.
For $4\mid f$ Hirzebruch and Slodowy \cite{secHS}, Theorem~2.3
and (9), give $q^{-f/8}\Phi_q(F)=\sigma(F)$. Thus by \eqref{unred}
only $f=16$ can contribute to $\A_2(F)$, with value $\sigma(F)$.
Apply \eqref{bundleD} and Proposition~\ref{compactindices}.
\end{proof}

\paragraph{The Rosenfeld planes.}
The octonionic planes FII ($\OP$), EIII, EVI and EVIII have
dimensions $16$, $32$, $64$, $128$ and isotropy algebras
$B_4$, $D_5\oplus\mathfrak u(1)$, $D_6\oplus A_1$, $D_8$,
respectively \cite{JRT}, Introduction. Only FII and EVIII are
String. Indeed $p_1=6h^2\ne0$ for EIII (\sect{cover32}) and
$r^*p_1=4\ell^2\ne0$ under the twistor projection for EVI
(\sect{evinumbers}).

\paragraph{The symmetric space of type EVIII.}\label{eviii}
Orient $X=E_8/\mathrm{HSpin}(16)$ by positive signature
\cite{NT}, 2.17. Its compact symmetric metric is Einstein
with positive Ricci curvature. Here $\mathrm{HSpin}(16)$
is the quotient of $\Spn(16)$ by the order-two kernel of the
chosen real half-spin representation \cite{Baez}.

In the standard model the $D_8$ roots are $\pm e_i\pm e_j$ and the
complementary roots are the half-sums $(\pm e_1\pm\cdots\pm e_8)/2$
with an even number of minus signs. The nontrivial loop in the
isotropy is represented by $\eta=(1/2,\ldots,1/2)$ modulo the
$D_8$ root lattice, since the cocharacter lattice is the $E_8$
lattice. On the tangent representation the nonzero absolute
rotation numbers are $1$ with multiplicity $28$ and $2$ once.
Their sum is even, so the isotropy representation lifts to Spin.

A common long-root $\mathrm{SU}(2)$ generates $\pi_3$ in both groups
\cite{NW}, Remark~B.8(c). The homotopy sequence gives $\pi_1 X=0$,
$\pi_3 X=0$. Hence $H_3(X;\Z)=0$ by the Whitehead exact sequence
for a simply connected space (only surjectivity of $\pi_3 X\to H_3(X;\Z)$
is needed). Rationally $H^4(X;\Q)=0$ since the
two Weyl groups have the same one-dimensional space of invariant
quadratic forms and no invariant linear forms \cite{Borel}.
The universal coefficient theorem now gives $H^4(X;\Z)=0$, so the
integral class $p_1/2$ vanishes.

We obtain from Corollary~\ref{allhom} and the signature calculation
\[
 \sigma(X)=7,\qquad\Phi_q(X)=7q^{16},\qquad
 \W(X)=\A_1(X)=\A_2(X)=0.
\]
Thus $[X]\in\calC_{128}$ by \eqref{idealdescription}.

\paragraph{A quaternionic Grassmannian.}
There are also irreducible symmetric String fibres with nonzero
elliptic genus outside this list. Take
$M=\mathrm{Gr}_2(\mathbb H^4)=\mathrm{Sp}(4)/\mathrm{Sp}(2)^2$.
Its Schubert cells have dimensions divisible by four. The tautological
and quotient bundles $U$, $Q$ have complex rank four, and
$T_\C M=U^*\otimes Q$. Hence $p_1(TM)=-4(c_2(U)+c_2(Q))=0$,
and $M$ is String. Put $a=c_2(U)$ and $b=c_4(U)$. The Borel
presentation \cite{Borel} gives the relations $a^3=2ab$ and
$a^2b=b^2$ by expanding $c(U)c(Q)=1$. The middle intersection
form on $a^2$, $b$ is therefore a nonzero multiple of
$\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$.
Choosing the orientation with positive signature gives $\sigma(M)=2$ and
$\Phi_q(M)=2q^2$. In fact $[M]=2[\OP]$ since $J_{16}$ is one-dimensional and
$\sigma(\OP)=1$.

\subsection{Other compact bundles}\label{othercompact}
\begin{prop}\label{broader}
Let $F\to E\to B$ have compact Lie structure group, with $E$ String
and $B$ Ricci-positive. Assume that $F$ and $B$ have positive
dimension. No curvature hypothesis on $F$ or $E$
is required.
\begin{enumerate}
\item If no finite base cover trivializes the bundle,
$\W(E)=\A_2(E)=0$.
\item If $\A(F)=0$, then $\A_2(E)=[q^2]\W(E)$ and $\deriv(E)=0$.
Any rational linear combination of these bundles in $J$ lies in $\calC$.
\item If $\A(F)\ne0$, a finite base cover $\widetilde B\to B$
of degree $a$ gives a product $\widetilde B\times F$ of String
manifolds with
\[
 a\W(E)=\W(\widetilde B)\W(F),\qquad
 a\A_2(E)=\A(F)\A_2(\widetilde B)+\A_1(F)\A_1(\widetilde B).
\]
The last term vanishes if $\W(E)=0$. Also
$a\deriv(E)=\A(F)\deriv(\widetilde B)$.
\end{enumerate}
\end{prop}
\begin{proof}
Proposition~\ref{compactindices} and \mainresult{} give (2),
hence (1) since $\W(F)=0$ there by Proposition~\ref{introC}.
In (3), $\W(F)\ne0$ gives the product cover by the same proposition.
Both factors are String by restriction. Apply \eqref{leibniz}
and the direct sum formula following it, using $\A(\widetilde B)=0$.
If $\W(E)=0$, then $\W(\widetilde B)=0$, so $\A_1(\widetilde B)=0$.
\end{proof}

Part (2) includes fibres of positive scalar curvature and Spin
fibres with a nontrivial connected compact group action \cite{AH}.
For $\dim E=24$ it implies $\W(F)=0$ by the absence of cusp forms
in the relevant weights. For a nonorientable base apply the
proposition on the orientation cover.

\subsection{Rational homology spheres with arbitrary structure group}\label{smoothbund}
For the rest of this section take arbitrary smooth bundles with
closed connected compatibly oriented base and fibre of positive
dimension.
\begin{prop}\label{sphere}
All Pontryagin numbers of $E$ vanish if $F$ is a rational
homology sphere. The same holds if $B$ is a simply connected
rational homology sphere and all positive-degree rational
Pontryagin \emph{classes} of $F$ vanish.
\end{prop}
\begin{proof}
Whenever monodromy acts trivially on rational cohomology,
$\pi_!L(T_\pi E)=\sigma(F)$. For every map $f:M\to B$
from a closed oriented manifold, Chern--Hirzebruch--Serre
\cite{CHS} and the signature theorem give
\[
 \int_M L(TM)\,f^*\pi_!L(T_\pi E)=\sigma(f^*E)=\sigma(M)\sigma(F).
\]
Induct on $\dim M$, since $f_*[M]$ span rational homology by
Thom's theorem \cite{Thom} and $L$ has constant term one.

For a rational homology sphere fibre monodromy is trivial and
$\sigma(F)=0$. The Gysin sequence gives
$\ker\pi_!=\operatorname{im}\pi^*$. Each $L_i$ is a nonzero
multiple of $p_i$ plus a polynomial in lower classes.
Induction thus puts each $p_i(T_\pi E)$ in $\operatorname{im}\pi^*$,
and all Pontryagin numbers vanish by dimension.

In the second case each $p_i(TE)$ restricts to zero, hence lies
in Serre filtration $\dim B$. All products of two such classes
vanish, and $\sigma(E)=0$ kills the remaining top Pontryagin number.
\end{proof}

In particular, for nonlinear sphere bundles with String total
space, $\W=\A_2=0$.

\subsection{Smooth Cayley plane bundles in dimension 24}\label{smoothcayley}
For a smooth Cayley plane bundle, $\W$ can be nonzero even
in the presence of fibrewise positive scalar curvature.
\begin{prop}\label{smooth}
Let $\OP\to E^{24}\to B^8$ be a smooth bundle with String total
space. Orient the fibre by signature one. If there is a fibrewise
positive scalar curvature metric, then
\[
 \boxed{\quad \W(E)=\A_1(E)\Delta,\qquad
 \A_2(E)=\A(B)+\frac{4489}{7}\A_1(E).\quad}
\]
Consequently the intersection of the span of such bundles over
Ricci-positive bases with $J_{24}$ is exactly $\calC_{24}$.
\end{prop}

\paragraph{The vertical Spin structure.}
Every diffeomorphism preserves $v=p_2/6$ on $\OP$ and hence the
orientation. Thus $B$ is oriented. Since $H^9(B;\Z)=0$, the Serre
sequence gives an integral lift of $v$ to $E$. Its reduction $a$
modulo two satisfies $\pi_!(a^2)=1$ and
$\mathrm{Sq}^2(a^2)=(\mathrm{Sq}^1a)^2=0$. For $y\in H^6(B;\Z/2)$,
Wu's formula gives
\[
 0=\int_E\mathrm{Sq}^2(a^2\pi^*y)
  =\int_B\mathrm{Sq}^2y=\int_B w_2(B)y .
\]
By duality $B$ is Spin, and so is $T_\pi E$ by the Whitney
formula. Compare \cite{YuLi}.

\paragraph{Two characteristic identities.}
Brackets denote components of the indicated real degree. Under $p_1=0$ one has
\begin{align}
 p_2p_3&=47\,093\,760\,[\A]_{20}+45[L]_{20},\label{deg20}\\
 \langle p_3^2,[M^{24}]\rangle
 &=1\,919\,100\,800\,\A(M)-3\,591\,200\,\A_1(M)
     +5600 \A_2(M)+25\sigma(M).\label{deg24}
\end{align}
The logarithms of $\A$ and $L$ have coefficients
$a_i=-B_{2i}/(2i(2i)!)$ and $-4^i(4^i-2)a_i$ on $s_i$.
For the twists multiply $\A$ by $T(1)$ and $(T(1)^2-T(2))/2$
with $T(t)=24+\sum_i 2t^{2i}s_i/(2i)!$. Newton's identities confirm
the resulting expressions $-s_2s_3/6$ and $s_3^2/9$.

\begin{proof}[Proof of Proposition~\ref{smooth}]
Assume first that $\A(E)=0$ without any metric hypothesis. Then
$\W(E)=\A_1(E)\Delta$ by cuspidality in weight twelve. Put
$x=p_2(TE)/6$ and $\zeta=[\pi_!\A(TE)]_4$. By Leray--Hirsch
$1$, $x$, $x^2$ form a basis over $H^*(B;\Q)$, so
$p_3(TE)=x\,\pi^*\beta$ for $\beta\in H^4(B;\Q)$ and $\pi_!(x^2)=1$.
Since monodromy fixes $v$, the proof of Proposition~\ref{sphere}
gives $\pi_!L(TE)=L(TB)$ and $\sigma(E)=\sigma(B)$. Pushing
forward \eqref{deg20} and applying \eqref{deg24} gives
\[
 \beta=\tfrac52p_1(B)+7\,848\,960\,\zeta,\qquad
 5600\A_2(E)=\langle\beta^2,[B]\rangle-25\sigma(B)+3\,591\,200\,\A_1(E).
\]
For a fibrewise positive scalar curvature metric the vertical
Spin Dirac operators are invertible. Thus $\pi_!\A(TE)=0$ by
the families index theorem \cite{ASIV}, giving both $\A(E)=0$
and $\zeta=0$. Hence $p_3^2[E]=25p_1^2[B]/4$. Substitute
$\langle p_1(B)^2,[B]\rangle=4\sigma(B)+896\A(B)$ to obtain the
formula. For Ricci-positive $B$ we have $\A(B)=0$, so cancellation
of Witten genera cancels $\A_2$ as well. Thus \mainresult{}
gives containment in $\calC_{24}$. The standard bundles give equality.
\end{proof}

When $H^4(B;\Q)=0$, $\A(E)=0$ alone suffices since $\zeta=0$.
Since $B$ is Spin, $\A(B)$ and $\A_2(E)$ are integers. Hence
$7\mid\A_1(E)$, as $4489\equiv2\bmod7$. Combining this with
$24\mid\A_1(E)$ from \cite{HH22}, Theorem~1, gives
\[
  \W(E)\in168\Z\,\Delta,\qquad
  \A_2(E)-\A(B)\in107\,736\Z .
\]
Li's bundle over $S^8$ \cite{YuLi} has fibrewise positive scalar
curvature and $\W=c\Delta$ with $0\ne c\in168\Z$. Thus $\A_2=4489c/7$ and
$\deriv=\A_2+5\A_1=4524c/7$ by \eqref{change}. It has no compact
reduction by Proposition~\ref{introC}. Positive Ricci curvature
on the total space remains undecided.

The fibrewise curvature hypothesis in Proposition~\ref{smooth}
is essential. Mandal and Sarkar \cite{MS26}, Theorem~1.6, construct
a smooth Cayley plane bundle $E\to S^8$ with $\A(E)\ne0$.
Its total space is String since $H^2(E;\Z/2)=H^4(E;\Z)=0$.
The constant term of $\W(E)$ already precludes the displayed
formula and, by the families index argument above, a fibrewise
metric of positive scalar curvature.

\paragraph{Arbitrary fibres over spheres.}
Let $E^{24}$ be String and fibre over $S^b$, $b\ge2$, with
$\A(E)=0$ and $p_3(F)=0$ in rational cohomology. No vertical metric
is required. The class $p_3(E)$ has Serre filtration $b$, hence
$p_3(E)^2=0$, and $\sigma(E)=0$ by \cite{CHS}. Thus
\[
 \W(E)=\A_1(E)\Delta,\qquad 7 \A_2(E)=4489\A_1(E).
\]
The same divisibilities follow with $\A(B)$ omitted.
In particular the formulas hold whenever $b\ge11$ and both $E$ and $F$
admit positive Ricci curvature. For $b>12$ use dimension.
For $b=12$ the fibre is String by restriction, and $\A(F)=0$
forces its top class $p_3$ to vanish. For $b=11$ use
$H^{12}(F;\Q)\cong H_1(F;\Q)=0$ by duality and Bonnet--Myers.
The same proof applies to simply connected rational homology spheres.

\section{Weighted complete intersections and projective bundles}\label{wci}

For weighted projective spaces the residue method of Landweber
and Stong \cite{HBJ}, pp.~87--88, requires control of the poles at
nonzero points of finite order. Appendix~\ref{prod-sec} treats products.
We call a weighted projective space well formed if omitting any
one weight leaves gcd one. For a well-formed intersection we
require in addition that it meet the ambient singular locus in
codimension at least two in the intersection \cite{PS,Prz23}.

\begin{prop}\label{vanish}
Let $X\subset\mathbb P(a_0,\ldots,a_N)$ be a smooth well-formed
weighted complete intersection of degrees $d_1$, $\ldots$, $d_r$ and
complex dimension $\ell=N-r\ge2$. The String condition is equivalent to
\begin{equation}\label{balance}
 \sum_i a_i^2=\sum_j d_j^2 .
\end{equation}
Under this condition $X$ is Fano, admits a Ricci-positive metric
and satisfies $\W(X)=0$.
\end{prop}
\begin{proof}
The complete intersection misses the singular locus of the ambient
space by \cite{PS}, Proposition~2.11. Thus $H=\cO_X(1)$ is an ample
line bundle. With $h=c_1(H)$, the Euler and normal sequences give
\begin{equation}\label{euler}
 T^{1,0}X=\sum_i H^{a_i}-1-\sum_j H^{d_j},\qquad
 K_X=H^{-I},\qquad I=\sum_i a_i-\sum_j d_j.
\end{equation}
Since $h^2\ne0$, vanishing of $p_1$ implies \eqref{balance}.
Conversely \eqref{balance} makes $I$ even and the realification
in \eqref{euler} Spin, already for the universal line on $\CP^\infty$.
There $p_1/2=0$ since $H^4(\CP^\infty;\Z)=\Z$, giving the String
condition on $X$ by pullback.

To control the sign of $I$ and the poles, apply \cite{PS},
Lemma~2.15, to the set of weights divisible by $k$. This gives
\[
 z_k=\#\{j:k\mid d_j\}-\#\{i:k\mid a_i\}\ge0\qquad(k>1).
\]
For a direct proof, the inequality is immediate if there is no
such weight. Otherwise the corresponding coordinate stratum lies
in the singular locus by well-formedness. Only equations of degree
divisible by $k$ can cut it, and emptiness requires at least as
many equations as coordinates.

Let $\phi$ be Euler's totient and $J_2(k)=k^2\prod_{p\mid k}(1-p^{-2})$
the second Jordan totient. The identities
$\sum_{k\mid b}J_2(k)=b^2$ and $\sum_{k\mid b}\phi(k)=b$ give
\begin{equation}\label{sums}
 \ell+1=\sum_{k>1}J_2(k)z_k,\qquad
 I=\sum_{k>1}\big(J_2(k)-\phi(k)\big)z_k .
\end{equation}
Some $z_k$ is positive by the first identity, and $J_2(k)>\phi(k)$
for $k>1$. It follows that $I>0$, and Yau's theorem \cite{Y} supplies a Ricci-positive
K\"ahler metric.

Applying $z/\sigma(z)$ from \sect{addition} to \eqref{euler}
leaves $h^{\ell+1}$ in the numerator, giving
\begin{equation}\label{residue}
 \W(X)=\frac{\prod_i a_i}{\prod_j d_j}\langle h^\ell,[X]\rangle
 \Res_{z=0}
 \frac{\prod_j\sigma(d_jz)}{\prod_i\sigma(a_i z)}\,dz .
\end{equation}
For either basic period $\omega$ the multiplier of
$\sigma(bz)$ under $z\mapsto z+\omega$ is
$(-1)^b\exp(b^2\eta_\omega(z+\omega/2))$, where $\eta_\omega$
is the corresponding quasi-period. The quotient is elliptic by \eqref{balance} and the
parity of $I$. It has order $z_k\ge0$ at points of exact order $k>1$
since $\sigma$ has simple zeros. Its only pole is at the origin,
so its residue vanishes.
\end{proof}

\subsection{The exterior-square index}
\begin{prop}\label{weighted}
Suppose that $X$ in Proposition~\ref{vanish} is String of even complex
dimension $\ell\ge8$. Then $\A_2(X)\ne0$ precisely for the numerical
data in Table~\ref{exceptions}, after cancelling common weights and
degrees. Every row occurs.
\end{prop}
\begin{table}[ht]
\centering
\caption{Weighted String complete intersections with $\A_2\ne0$ in
real dimension $4n\ge16$. Exponents denote multiplicities.}\label{exceptions}
\smallskip
\begin{tabular}{rllrr}
\toprule
$2\ell$& weights & degrees & $I$ & $\A_2$\\
\midrule
16 & $(1^{12})$ & $(2^3)$ & 6 & 72\\
20 & $(1^{13})$ & $(2,3)$ & 8 & 182\\
28 & $(1^{16})$ & $(4)$ & 12 & 272\\
32 & $(1^{21})$ & $(2^3,3)$ & 12 & 2\\
40 & $(1^{24})$ & $(2^2,4)$ & 16 & 2\\
52 & $(1^{27},3)$ & $(6)$ & 24 & 2\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
For use in Appendix~\ref{prod-sec} allow formal lists satisfying
\eqref{balance}, $z_k\ge0$ and length difference $\ell+1$.
Use $C[x^\ell]$ for integration, where $C=\prod d/\prod a$
is the degree in the geometric case \cite{Dolgachev}. Put
\[
 Q(x)=\frac{x/2}{\sinh(x/2)},\qquad
 \Psi(z)=\frac{\prod_d(1-z^d)}{\prod_a(1-z^a)} .
\]
Again $I$ is positive and even.
The Dirac index twisted by $H^j$ is, with $z=e^{-x}$,
\[
 A(j)=C[x^\ell]e^{jx}\frac{\prod_a Q(ax)}{\prod_d Q(dx)}
 =-\Res_{z=1} z^{I/2-j-1}\Psi(z)\,dz .
\]
Since $\ell$ is even, $A(-j)=A(j)$. For $j\ge0$ the rational
function in the residue is $O(z^{-I/2-j-1})$ at infinity, and
$z_k\ge0$ excludes poles away from $0$, $1$. Taking the residue
at zero therefore gives
\[
 A(j)=[z^{|j|-I/2}]\Psi(z),\qquad A(j)=0\quad (|j|<I/2).
\]

Cancel common weights and degrees, preserving $\Psi$ and
\eqref{euler}. The largest entry $D\ge2$ must be a degree since
$z_D\ge0$, so $z_D>0$. Write $c_j$ for the coefficient of $H^j$
in the Laurent polynomial for $\Lambda^2T_\C X$. Then $c_{-j}=c_j$
and $c_j=0$ for $j>2D$, also for virtual summands since
$\Lambda_t(-H^b)=(1+tH^b)^{-1}$. Thus
\[
 \A_2=2\sum_{j=I/2}^{2D}c_j[z^{j-I/2}]\Psi(z),
\]
so $\A_2\ne0$ forces $I\le4D$.

For even $\ell\ge4$, $z_2$ is odd by \eqref{sums} since $J_2(k)$
is even for $k>2$. If $D=2$, then $z_2\ge3$ and $I=2z_2$. For
$D>2$ the contributions of $2$ and $D$ give
\[
 I\ge 2+J_2(D)-\phi(D)\ge2+D\phi(D),
 \qquad \frac{J_2(D)}{\phi(D)}
 =D\prod_{p\mid D}(1+1/p)\ge D+1 .
\]
In particular $I>2D$ in both cases, giving $\A=\A_1=0$.

For $\A_2\ne0$ and $D>2$, $I\le4D$ now forces $\phi(D)<4$,
so $D=3$, $4$ or $6$. The respective contributions $J_2(D)-\phi(D)$
are $6$, $10$, $22$. Hence $z_D=1$ and $z_2=1$ or $3$, with
only $1$ possible for $D=6$. All other entries vanish. For
$D=2$ only $z_2=3$ gives $\ell\ge8$.

Subtracting excesses at proper multiples in descending order
recovers the lists in Table~\ref{exceptions}, with the number of
ones fixed by $\ell$. The program \texttt{weighted.py} checks
the enumeration and indices.

In dimension $16$ the relevant coefficients are $(c_3,c_4)=(-36,6)$, so
$\A_2=2(-36+6\cdot12)=72$. In dimension $20$ they are
$(c_4,c_5,c_6)=(-12,1,1)$, giving $2(-12+13+90)=182$.
For the quartic only $c_8=1$ contributes among positive exponents,
giving $2\binom{17}{2}=272$. In the last three rows $I=4D$ and
$c_{2D}=1$, hence $\A_2=2$.
Smooth ordinary examples exist by Bertini \cite{Hartshorne}, II, Theorem~8.18.
The final row is realized below.
\end{proof}

\subsection{The sextic double cover in dimension 52}
By Table~\ref{exceptions}, ordinary complete intersections in projective
space cannot supply the missing direction in $J_{52}/\calC_{52}$. A sextic in $\PP(1^{27},3)$ avoiding the
singular point has a nonzero $y^2$ term in the weight-three
variable. Completing the square gives $y^2=f_6(x_0,\ldots,x_{26})$.
The double cover $\pi:X\to\CP^{26}$ is smooth if and only if the
branch sextic is smooth. Take, for example, $f_6=\sum_{i=0}^{26}x_i^6$.
This is the weakly $2$-Fano boundary case in \cite{AC}.

Put $H=\pi^*\cO(1)$ and $h=c_1(H)$. Adjunction in the total
space of $\cO(3)$ gives
\[
 T^{1,0}X=27H+H^3-1-H^6,\qquad
 p_1(TX)=(27+9-36)h^2=0,\qquad K_X=H^{-24}.
\]
The manifold $X$ is String by Proposition~\ref{vanish} and Ricci-positive
by \cite{Y}. The two indices can be read off directly from
$\pi_*\cO_X=\cO\oplus\cO(-3)$. With $K_X^{1/2}=H^{-12}$,
\[
 A(j)=\chi(X,H^{j-12})
 =\binom{j+14}{26}+\binom{j+11}{26}
\]
using polynomial binomial coefficients. Hence $A(j)=0$ for
$|j|<12$ and $A(12)=A(-12)=1$. All exponents in $T_\C X$ have
absolute value at most six. Thus $\A=\A_1=0$ and
$\W(X)\in\Delta^2 M_2=0$ by \eqref{witten} and modularity in
weight $26$. This also follows from Gettig's branched-cover
theorem \cite{G}, Theorem~4.3.15 and Corollary~4.3.16.

In the exterior square the two negative terms $-H^{\pm6}$ each
contribute $H^{\pm12}$ with coefficient one, since
$\Lambda_t(-H^{\pm6})=(1+tH^{\pm6})^{-1}$. All other powers $H^j$ have $|j|<12$. Hence
\[
 \A_2(X)=2,\qquad J_{52}=\calC_{52}\oplus\Q[X],\qquad
 \dim\calC_{52}=21 .
\]

\subsection{Proof of Theorem B}\label{proofB}
By \mainresult{} and Proposition~\ref{vanish}, $\calD\subseteq J$.
Thus $\calD^2\subseteq J^2\subseteq\calC$, and even
$\calD\cdot\ker\A\subseteq\calC$ by \eqref{a2intro}.
By \eqref{exact} and Proposition~\ref{weighted}, $h$ identifies
the square-zero quotient $\calD/\calC$ with
$\bigoplus_{4n\in\Sigma}\Q u^n$, the ordinary intersections
omitting only $n=13$. This gives \eqref{Dsplit} and the dimension
assertions, since $J_d=0$ below dimension $16$ or when $4\nmid d$.

Finally $J=\calC+R\cdot[X_{16}^{\rm ci}]+R\cdot[X_{20}^{\rm ci}]$.
For $n=4$ or $n\ge6$ write $n-4=2a+3b$ with $a\ge0$, $b\ge0$.
The product $x_2^ax_3^b[X_{16}^{\rm ci}]$ has $\A_2=72$ by
\eqref{a2intro} since $\A(x_2)=\A(x_3)=1$. For $n=5$ use
$[X_{20}^{\rm ci}]$. In each degree this gives a generator
of $J_{4n}/\calC_{4n}$. This proves the last assertion of
\resultB{}. Proposition~\ref{wall} shows that the intersections in
products allowed in Appendix~\ref{prod-sec} generate the same algebra
together with $\calC$.

\subsection{Generation of the Witten kernel as an ideal}\label{ideal}
As an ideal, $J$ has Ricci-positive String generators, one in
each dimension $4n\ge16$. Quadrics and cubics suffice except in
dimension $24$, where we use the bundle in \eqref{newton24}.

For $n\ge4$, $n\ne6$, write $2n+1=3a+8b$ with $a>0$ and
$b\in\{0,1,2\}$. Choosing $b$ modulo three gives this for $2n+1\ge19$,
and the smaller cases are immediate. Then $X(2^a,3^b)$ of complex
dimension $2n$ satisfies \eqref{balance} and
\[
 s_n[X]=2^a3^b\big(a(4-2^{2n})+b(9-3^{2n})\big)\ne0.
\]
Together with \eqref{newton24} for $n=6$, the criterion in
\eqref{poly} now gives generators of $J$. The multipliers in $R$
need not have Ricci-positive representatives.

\subsection{Complete intersections in projective bundles}\label{bottsplit}

For generalized complete intersections, the defining section
of a sum $V$ of complex line bundles need only be smooth and
transverse. We first treat nef line bundles, then allow signed degrees.

\begin{prop}\label{bottnef}
Let $Y$ be an iterated projective bundle starting from a point,
with the vector bundle at each stage a sum of line bundles.
Suppose $V$ is a sum of nef line bundles on $Y$ with
$p_1(V)=p_1(TY)$ in $H^4(Y;\Q)$. A transverse zero locus of positive
dimension which is String represents either zero or a positive
integral multiple of a product of ordinary String complete
intersections in rational String bordism. In particular its class
lies in $\calD^{\rm ord}$.
\end{prop}
\begin{proof}
Use the quotient convention and write the last stage as
$Y=\PP(\bigoplus_{i=1}^r L_i)\to B$, $r\ge2$. Put
$y=c_1(\OO_Y(1))$, $\ell_i=c_1(L_i)$, $\bar\ell=\sum_i\ell_i/r$
and $z=y-\bar\ell$. Write the divisor classes as
$D_a=d_a y+\alpha_a=d_a z+\beta_a$. Then
\[
 p_1(TB)+rz^2+\sum_i(\ell_i-\bar\ell)^2
 =\sum_a(d_a z+\beta_a)^2.
\]
For $r=2$, $z^2$ comes from the base, and for $r>2$ it is
independent of $1$, $z$. Thus $\sum d_a\beta_a=0$. Here $d_a\ge0$
by restriction to the fibre, and $\beta_a$ averages the nef
restrictions $d_a\ell_i+\alpha_a$ to the quotient sections.
Curves span $H_2(B;\Q)$ by induction on the tower. At each stage
the projective bundle formula adds the class of a line in a fibre
to the lifts of the preceding generators along a quotient section.
Pairing a vanishing sum of nef classes with these curves shows that
each summand vanishes. Hence $\beta_a=0$ for $d_a>0$. For each such $a$, applying the same argument to the average
defining $\beta_a$ gives $d_a\ell_i+\alpha_a=0$ for every $i$.

If all $d_a=0$, then $r=2$ and all Pontryagin classes of $TY-V$
and the Euler class of $V$ come from $B$, giving zero numbers.
Otherwise all $\ell_i$ agree, $z^r=0$ and the equations have
horizontal classes or classes $d_a z$. The Euler sequence now
splits the calculation into that for the horizontal data on $B$,
still nef and satisfying the same identity, and that on $\CP^{r-1}$
with the positive degrees. Integration extracts $[z^{r-1}]$.

For $r=2$ the fibre contributes the degree of its single divisor
or zero if there is more than one. For $r>2$, $\sum d_a^2=r$. A nonzero fibre Euler class allows
at most $r-2$ positive degrees, since $r-1$ would give
$\sum_{d_a>0}(d_a^2-1)=1$. Hence the corresponding ordinary
intersection has positive dimension and is String by the stable
tangent expression on projective space. Iteration proves the claim
by Pontryagin numbers without separate transversality assumptions.

For holomorphic sections with nonzero Pontryagin numbers this is
an actual product decomposition up to disjoint union. The Picard
group of the tower injects into rational cohomology by the projective
bundle formula. In particular, equal $\ell_i$ give isomorphic $L_i$ and the
stage is a product. The horizontal and vertical sections separate
since global functions on each connected projective factor are
constant. Transversality descends to each block. A zero-dimensional
factor from a projective line is a finite reduced set, contributing
multiplicity one for connected $X$.
\end{proof}

In particular, when $\dim_\C B>0$ and the equations are ample,
the restrictions to the quotient sections rule out the displayed
identity altogether. The identity is necessary for a smooth ample
String intersection of complex dimension at least four by the
Lefschetz argument in \sect{towers}. The case of a pulled-back
equation on a projective line bundle includes the twisted Milnor hypersurface
$H^{\pm6}_{12,1}(\pm7,0)$ of \cite{hisLHL}, Remark~8, in dimension $24$. All its Pontryagin numbers vanish.

\paragraph{A formula for arbitrary signed degrees.}
For any such tower and any sum $V$ of line bundles, let
$P=T^{1,0}Y-V$ and suppose $c_1(P)$ is even. Put $T=P+P^*$.
If $X$ is the entire zero set of a transverse smooth section,
then
\begin{equation}\label{towerchi}
 \A_2(X)=\chi\left(Y,(\det P)^{-1/2}\,
       \Lambda_{-1} V^*\,\Lambda^2 T\right).
\end{equation}
This follows from the index formula since
$\operatorname{Td}(Y)e^{-c_1(P)/2}\ch(\Lambda_{-1}V^*)=
\A(TY)e(V)/\A(V)$. Thus the right side uses holomorphic
line bundles on the ambient tower even when the section is only
smooth. At a stage $\pi:\PP(E)\to B$ of rank $r$ push down by
\[
 \pi_!\OO(k)=
 \begin{cases}
  \Sym^k E&k\ge0,\\
  0&-r<k<0,\\
  (-1)^{r-1}(\det E)^*\Sym^{-k-r}(E^*)&k\le-r .
 \end{cases}
\]
This is projective space cohomology and Serre duality.
The program \texttt{tower.py} iterates this rule with arbitrary
ranks and signed degrees. Together with \cite{W}, Corollary~5.2,
it gives both tests on generalized Bott manifolds with some stage
of rank greater than two under the ambient Spin and Pontryagin
conditions. Ricci positivity remains a separate question.

\subsection{Two equations on a projective three-space bundle}\label{bottquad}

In the construction of \cite{hisLHL}, Section~4, take $N\ge8$
even and
\[
 Y=\PP\left(\bigoplus_{i=1}^4\OO(j_i)\right)\longrightarrow
 \CP^{N-1},\qquad c=\tfrac14\sum_i j_i,\quad
 a_i=j_i-c,\quad z=y-ch ,
\]
with $h$ the base hyperplane class and $y=c_1(\OO_Y(1))$.
Two equations leave real dimension $2N$. In the ambient
$p_1$-identity the $z^2$ coefficient makes the squared relative
degrees sum to four and the mixed term fixes the horizontal twist.
Thus up to reordering and conjugation (each conjugation reverses
orientation), the divisor classes and conditions are
\begin{equation}\label{bottdata}
           2z,\,bh,\qquad 2c\in\Z,\qquad
           b^2=N+\sum_i a_i^2,\quad b>0 .
\end{equation}
Since $\sum j_i=4c$ is even,
$b^2=N+\sum j_i^2-4c^2\equiv 2c\pmod2$.
Thus $c_1(TY-V)=2y+(N-b-2c)h$ is even, so $TY-V$ is Spin and its Spin characteristic class is zero
since $H^4(Y;\Z)$ is free abelian. For the entire transverse
zero set $X$ we have $\W(X)=0$ by \cite{W}, Corollary~5.2.

Write $U=\sum_i e^{a_i h}$, $U^*=\sum_i e^{-a_i h}$ and
$Q(h)=(h/2)/\sinh(h/2)$. Then
\begin{equation}\label{bottindex}
 \boxed{\displaystyle
 \A_2(X)=[h^{N-1}]\,Q(h)^N\,2\sinh(bh/2)\,(U-U^*)^2(U+U^*).}
\end{equation}
Put $L=e^z$ and let $I$ denote fibre integration against
$\A(T_{Y/B})\,2\sinh(z)$, $B=\CP^{N-1}$, incorporating
$2z/Q(2z)$ for the first equation. Since $c_1(T_{Y/B})=4z$
the Todd twist is $L^{-1}-L^{-3}$. The preceding pushforward
formula yields
\[
 I(1)=0,\qquad I(L^k)=\Sym^{k-1}U-\Sym^{k-3}U,\qquad
 I(L^{-k})=I(L^k)^*\quad (k>0).
\]
These are formal characters with the roots translated by
their mean and negative symmetric powers set to zero. The relative
complexified tangent class after the first equation is
\[
 T=L U^*+L^{-1}U-2-L^2-L^{-2}.
\]
Here $I(T)=U^*+U-U-U^*=0$. Since $I(1)=0$ as well,
the constant $-2$ can be omitted when computing $I(\Lambda^2T)$.
The positive powers of $L$ in the resulting exterior square are
\[
 L^4-L^3 U^*+L^2\Lambda^2U^*-L U.
\]
Using $\Sym^2 U=U^2-\Lambda^2U$ and
$\Sym^3 U=U^3-2U\Lambda^2U+\Lambda^3U$, the contribution from
these terms is
$U^3-U^2U^*+(U^*-U)(\Lambda^2U+2)$.
Here $\det U=1$, so $\Lambda^3U=U^*$ and $\Lambda^2U^*=\Lambda^2U$.
The last summand cancels against its dual, leaving
$I(\Lambda^2T)=(U-U^*)^2(U+U^*)$. All other terms in the total
exterior square contain $I(T)$ or $I(1)$ after integration.
The remaining base factor gives \eqref{bottindex}.

\paragraph{Holomorphic equations and symmetric splittings.}
Write $E=\bigoplus_i\OO(j_i)$. For holomorphic equations the base
hypersurface $Z$ is smooth by transversality, since every fibre
quadric has a zero. By generic smoothness a general fibre of $X\to Z$
is a smooth quadric surface. The determinant of the symmetric map
$E^\vee(2c)\to E$ is a section of
$(\det E)^2\otimes\OO(-8c)=\OO$ on all of $\CP^{N-1}$,
hence a nonzero constant. Restricting the isomorphism to a line
gives $\{a_i\}=\{a,-a,d,-d\}$ for some $a$, $d$. The smooth
quadric bundle over $Z$ has fibre $\CP^1\times\CP^1$ and, after
a possible double cover preserving the rulings, its group reduces
from $\mathrm{PGL}_2(\C)^2$ to $\mathrm{SO}(3)^2$. Each of the
two vertical tangent planes then becomes the pullback of an
oriented three-plane bundle after adding a trivial line.

In fact any smooth transverse intersection with this symmetric
splitting has zero Pontryagin numbers. Modulo the projective bundle
relation $(z^2-a^2h^2)(z^2-d^2h^2)=0$ we have
\[
 \prod_i(1+(z-a_i h)^2)
 =(1+4z^2)(1+(a+d)^2h^2)(1+(a-d)^2h^2).
\]
Evaluate both polynomials in $z^2$ at $a^2h^2$, $d^2h^2$ with
independent formal parameters, then specialize. The first factor
cancels the normal class of the quadric. Thus all Pontryagin
classes come from the base, of real dimension $2N-2<\dim X$.

\paragraph{Smooth equations.}
Take $N=12$, $(j_i)=(-4,0,2,2)$ and $b=6$. Over a smooth
sextic $Z\subset\CP^{11}$ choose a generic smooth family of
quadrics, transverse since evaluation onto $\OO_Y(2)$ is
surjective. Extend it by a tubular cutoff. The joint section
is transverse by regularity of $Z$, and $X$ is connected by
properness and connectedness of all quadric fibres. We obtain
$\W(X)=0$ and $\A_2(X)=194\,816$ by \eqref{bottindex} and
the vanishing above.

For an integer calculation replace each $e^{s h}$ in
$(U-U^*)^2(U+U^*)$ by
\[
 \binom{N-1+k}{N-1}-\binom{N-1+k-b}{N-1},
 \qquad k=s+(b-N)/2,
\]
using polynomial binomial coefficients. This is the projective
space Euler characteristic formula. Independently, reduction
modulo $\prod_i(z-a_i h)$ gives the Newton numbers
\[
\begin{array}{c|rrrr}
 &s_2^3&s_2s_4&s_3^2&s_6\\ \hline
 X&-5\,287\,182\,336&11\,729\,829\,888&14\,332\,723\,200&-13\,663\,862\,784
\end{array}
\]
giving the same indices by \sect{fromp}, also checked by
\eqref{towerchi}. Thus $[X]\equiv\frac{194\,816}{24}[X_0]$
modulo $\calD_{24}$ by \eqref{D24split}. Positive Ricci curvature on
$X$ remains open.

In fact we can arrange $\pi_1(X)=0$. Take the family transverse
also to the rank strata. Rank $r<4$ has real codimension
$(4-r)(5-r)$ by the Schur complement. Off the discriminant
$\Delta\subset Z$ the fibre $\CP^1\times\CP^1$ gives an isomorphism
on fundamental groups. The preimage of $\Delta$ has real codimension
at least two, stratifying each singular quadric by its vertex and
smooth part (rank zero has codimension twenty and fibre $\CP^3$).
Every loop can be moved into the regular part. By Lefschetz
$\pi_1(Z)=0$, so a transverse contracting disk shows that meridians
of the rank-three stratum normally generate $\pi_1(Z\setminus\Delta)$.
A rank-three quadric has a smooth point. Through such a point
the implicit function theorem gives a local section over a small
transverse disk. Its boundary lifts the meridian, which is thus
nullhomotopic in $X$. This kills all normal generators and proves
$\pi_1(X)=0$.

\section{Zero loci on homogeneous spaces}\label{homogeneous}
\subsection{Ample divisors in rational homogeneous spaces}\label{flagapp}

\begin{prop}\label{ample}
Let $X$ be a smooth String complete intersection of one or more
ample divisors in a complex rational homogeneous variety. Suppose
$d=\dim_\R X=4n\ge16$. Then $\W(X)=0$. The possible dimensions
for $\A_2(X)\ne0$ are precisely $16$, $20$, $28$, $32$, $40$.
Outside the projective space and quadric cases they are $16$,
$20$, $28$.
\end{prop}
\begin{proof}
Write $Y=G/P$ and $h_i$ for the divisor classes. Ample divisors
here are very ample, so we can deform to smooth successive sections.
Weak Lefschetz and adjunction give $w_2(Y)=\sum h_i\bmod2$ and
$p_1(Y)=\sum h_i^2$. On a product of curves in distinct simple
factors the two sides would be zero and positive, respectively.
Take $G$ simple and simply connected. On the full flag the
unique quadratic relation is the invariant metric $Q$ \cite{Borel,hisBH}.
The full sum of positive root squares is invariant, so
\begin{equation}\label{levi}
  \sum_{\alpha\in R_L^+}\alpha^2+\sum_j h_j^2=b\,Q,\qquad b>0 ,
\end{equation}
where $R_L^+$ denotes the positive Levi roots. On two distinct
marked simple coroots the polarized left side is positive, since
each positive Levi root pairs nonpositively with both and each $h_i$ positively.
The right side is nonpositive, so only one node is marked.
Since the isotropy strictly contains a maximal torus in these
dimensions, \cite{W}, Theorem~1.1, gives $\W(X)=0$. Proposition~\ref{weighted}
handles projective spaces and quadrics, since sections on a quadric
lift to projective space.

\medskip\noindent\emph{Index test.}
For the marked fundamental weight $h$ put $h_i=d_i h$,
$H=\|h\|^2$, $a=\sum d_i^2$, $D=\sum d_i$, $m=\max d_i$.
Then $b=aH$ by \eqref{levi}. Write $\rho=\rho_L+Ih/2$ for the
half sum of positive roots, with Levi half sum $\rho_L\perp h$
and $c_1(Y)=Ih$. The Spin condition makes $j=I-D$ even.
On the full flag, let $U$ be the complementary positive roots. Put
\[
 T=\sum_{\alpha\in U}(e^\alpha+e^{-\alpha})
       -\sum_i(e^{d_i h}+e^{-d_i h}).
\]
This represents $T_\C X$ on restriction. For $C=1$, $T$,
$(T^2-\psi^2T)/2$, respectively, expand
\[
 e^{-jh/2}\prod_i(1-e^{-d_i h})\,C=\sum_\lambda c_\lambda e^\lambda .
\]
The left side includes the half-canonical twist and the Koszul
resolution. The fibres of the full flag over $Y$ have only constants
in structure sheaf cohomology. Borel--Weil--Bott \cite{Bot57} and
the Weyl dimension formula therefore give $\A$, $\A_1$, $\A_2$ as
\[
 \sum_\lambda c_\lambda\prod_{\alpha\in R^+}
 \frac{\langle\lambda+\rho,\alpha^\vee\rangle}
      {\langle\rho,\alpha^\vee\rangle}.
\]
Before the twist by $C$, the shifted weights are
$\rho_L+(D/2-\sum_{i\in S}d_i)h$ for subsets $S$ of the equations.
In ordinary $K$-theory $T_\C Y$ is the trivial adjoint bundle of
$G$ minus the Levi adjoint bundle. Twisting by $T_\C X$ or $\Lambda^2 T_\C X$
therefore adds at most two Levi roots or signed normal weights. Each shifted weight is
$\rho_L+sh+\gamma$, with $\gamma$ a sum of $r\le2$ Levi roots and
$|s|\le D/2+(2-r)m$.

For a Levi root $\alpha$ put $n_\beta=\langle\beta,\alpha^\vee\rangle$.
By \eqref{levi}
\[
 4\big(b-(\rho_L,\alpha)\big)/\|\alpha\|^2
 =\sum_{\beta\in R_L^+}n_\beta(n_\beta-1)\ge2 ,
\]
since all terms are nonnegative and the positive root among
$\pm\alpha$ contributes at least two. This bounds $2(\rho_L,\alpha)+\|\alpha\|^2$ by $2b$.
Writing $L_{\max}$ for the maximum squared root length and bounding the
cross terms by Cauchy--Schwarz gives the squared norm bound
\[
 \|\rho_L\|^2+H(D/2+(2-r)m)^2+2rb+L_{\max}r(r-1).
\]
A regular integral weight has norm at least $\|\rho\|$ by passing
to the dominant chamber. By strict convexity in $r$, the endpoint
tests for vanishing of all three indices are
\[
             I>D+4m,\qquad H(I^2-D^2)/4>4aH+2L_{\max} .
\]
We use $L_{\max}=2$ except in the symplectic normalization, where $L_{\max}=4$.

\medskip\noindent\emph{Application of the tests.}
By \eqref{levi} the Levi scalar $b$ is common to all simple blocks.
Summing positive root squares gives $k$ on $A_{k-1}$ and
$N_0-2k\mp2$ on the orthogonal and symplectic tails, respectively,
in defining dimension $N_0$. Equating scalars and using $a=b/H$
gives the list below. Both tests hold for $k\ge k_0$ by substitution,
using $(2)$ or $(1^4)$ at the spinor nodes. For smaller $k$ the
ambient complex dimension is at most $21$.
\[
\begin{array}{l|rrrrr}
 \text{ambient space}&\dim_\C Y&a&I&H&k_0\\ \hline
 \mathrm{Gr}(k,2k)&k^2&2&2k&k/2&4\\
 \mathrm{OGr}(k,3k+2)&3k(k+1)/2&1&2k+1&k&3\\
 \mathrm{IGr}(k,3k-2)\ (k\text{ even})&3k(k-1)/2&1&2k-1&k&4\\
 \mathrm{LGr}(k,2k)&k(k+1)/2&1&k+1&k&5\\
 \mathrm{OGr}^{+}(k,2k)&k(k-1)/2&4&2k-2&k/4&7\\
 \mathrm{OGr}(k,2k+1)&k(k+1)/2&4&2k&k/4&6
\end{array}
\]
For odd $k\ge3$ see the odd symplectic Grassmannians in \sect{towers}.
For $k<k_0$ the conditions $\dim_\C X\ge8$ and $\dim_\C X$ even
leave only $D_4/P_2$ with degree one and $B_5/P_5$, $D_6/P_5$,
$D_6/P_6$ with degree two, apart from projective spaces and quadrics.
Type $G_2$ is too small. The internal nodes of $F_4$ give
unequal Levi scalars.
In type $E$ with squared root length two, the scalar on each
Levi component is twice its positive root count divided by its rank.
Equal scalars leave nodes $1$, $2$, $6$ of $E_6$ (dimension at most
$21$) and the following cases.
\[
\begin{array}{c|rrrrrr}
 &E_7/P_1&E_7/P_2&E_7/P_7&E_8/P_1&E_8/P_2&E_8/P_8\\ \hline
 \dim_\C Y&33&42&27&78&92&57\\
 H&2&7/2&3/2&4&8&2\\
 I&17&14&18&23&17&29\\
 a&5&2&8&3&1&9
\end{array}
\]
Here $H$ is the inverse Cartan diagonal entry, $I$ twice the column
sum divided by $H$, and $a=b/H$. The tests hold throughout, using
$D\le a$ and $D+4m\le a+5m-m^2\le a+6$.

\smallskip\noindent\emph{The equality cases.}
For the remaining nodes of $F_4$ and $E_6$ we obtain the following
data by summing roots in the numbering of \cite{Bourbaki}.
In the simple coroot basis the matrix of the metric has entries
$2\langle\alpha_j,\alpha_i^\vee\rangle/\|\alpha_j\|^2$.
\[
\begin{array}{c|rrrrr|c}
 &\dim_\C Y&I&H&b&a&\text{degrees with even }\dim_\C X\\ \hline
 F_4/P_1&15&8&2&4&2&\text{none}\\
 F_4/P_4&15&11&1&5&5&1^5\\
 E_6/P_2&21&11&2&6&3&1^3\\
 E_6/P_1,\ E_6/P_6&16&12&4/3&8&6&1^6
\end{array}
\]
Both tests hold for $E_6/P_2$. In the remaining cases, including
the small classical cases above, the weak inequalities hold with
equality at one or both endpoints.
Strict convexity therefore gives only singular weights at $r=1$.

Equality at $r=0$ occurs only for $D_4/P_2$ and the three spinor
presentations. It requires the empty Koszul subset and twice the
positive normal weight, giving $\rho$, or the full subset and twice
the negative weight. At $r=2$ equality is possible only for
$D_4/P_2$, $E_6/P_1$, $E_6/P_6$ and $F_4/P_4$. Equality in the
cross term forces two copies of the same long Levi root. It must
maximize the pairing with $\rho_L$ in its component, hence be the
highest long root $\theta$. For the empty subset the shifted weight is
$\lambda=\rho-(I-D)h/2+2\theta$. In simple coroot coordinates the
following reflections, applied from left to right, take it to $\rho$.
\[
\begin{array}{c|c|c}
 &\lambda&\text{reflections}\\ \hline
 D_4/P_2,\ \theta=\alpha_1 &(5,-3,1,1)&2,3,4,2\\
 E_6/P_1&(-4,1,1,1,3,1)&1,3,4,2\\
 F_4/P_4&(1,3,1,-6)&4,3,2,1
\end{array}
\]
Use diagram symmetry for the other two leaves of $D_4$ and for
$E_6/P_6$. For each negative summand $-V$ of the virtual tangent class,
the coefficient of $t^2$ in $\Lambda_t(-V)$ is $\Sym^2 V$.
The repeated weight in question occurs once with positive sign.
In either endpoint calculation the paired weight for the full
subset is $-w_{0,L}\lambda$, where $w_{0,L}$ is the longest Levi
element and $\lambda=\rho$ at the first endpoint. If $w\lambda=\rho$, then $w_0 w w_{0,L}$ takes this
paired weight to $\rho$. The difference $\ell(w_0)-\ell(w_{0,L})$ counts
the complementary positive roots. Hence the relative sign $(-1)^{\dim_\C Y}$
cancels the Koszul sign since $\dim_\C X$ is even. Summing gives
$\A_2=2+3\cdot2=8$ for $D_4/P_2$ and $2$ for each of the other
exceptional presentations.
Precisely the following give $\A_2\ne0$.
\[
\begin{array}{c|cccc}
 &D_4/P_2&E_6/P_1,\,E_6/P_6&F_4/P_4&B_5/P_5,\,D_6/P_5,\,D_6/P_6\\ \hline
 \text{degrees}&1&1^6&1^5&2\\
 (d,\,j,\,\A_2)&(16,4,8)&(20,6,2)&(20,6,2)&(28,8,2)
\end{array}
\]
These give String Fano varieties by weak Lefschetz, since the
Schubert cells give free integral cohomology on $Y$.
Table~\ref{exceptions} supplies the projective examples.
\end{proof}

The four columns describe three deformation families. Diagram
symmetry exchanges the two $E_6$ presentations. A general hyperplane
section of $E_6/P_1$ is $F_4/P_4$ \cite{BKS}, Section~1, after (1.1).
Its hyperplanes lift since $H^1(E_6/P_1,\OO)=0$, and smooth linear
sections of fixed codimension form a connected open subset of a
Grassmannian. For the spinor presentations, intersection with a
fixed nondegenerate hyperplane identifies either component in
dimension twelve with $B_5/P_5$. Each isotropic five-plane in the
hyperplane extends to exactly one maximal isotropic six-plane in
each component.

As a check, \texttt{flags.py} enumerates the partitions of
$a$ into positive squares, retaining $16\le d\le100$, $4\mid d$
and $j$ even. The classical table bounds the required ranks by
$15$ after omitting projective spaces and quadrics. For all $29$
presentations the computation gives $j>0$ and the same indices
using either the complementary roots or the adjoint representation
minus the Levi part. In particular, $\A_2=0$ for three hyperplanes
in $E_6/P_2$, degrees $(1^4,2)$ in $E_7/P_7$ and nine hyperplanes
in $E_8/P_8$, in real dimensions $36$, $44$ and $96$, respectively.

\begin{proof}[Proof of \resultE{} in dimensions $16$ and $20$]
By \eqref{dim}, $J_{16}$ and $J_{20}$ are lines. In each case it
suffices to find a representative on which an integral linear
functional takes the value one.

For the Cayley plane over a point, \eqref{indexidentity} gives
$\W(\OP)=0$ and $\A_2(\OP)=1$. The Cayley plane is simply connected,
String and has positive sectional curvature.

In dimension $20$ use $\A_2/2$. In dimensions congruent to $4$
modulo $8$ both half-spin representations are quaternionic
\cite{LM89}, Chapter~I. Tensoring the parallel quaternionic structure
on spinors with conjugation on $\Lambda^2 T_\C M=(\Lambda^2 TM)\otimes\C$
gives a quaternionic structure on each chiral kernel of the twisted
Dirac operator, so $\A_2(M)$ is even.

Take $Y=E_6/P_1$ with hyperplane class $h=\omega_1$ and
$X=X_{20}^{\rm lin}$ cut out by six general hyperplanes.
Proposition~\ref{ample} gives a String Fano manifold with $\W(X)=0$.
It is simply connected by Lefschetz and Ricci-positive by \cite{Y}.
In the index test $(I,H,b,D,m,L_{\max})=(12,4/3,8,6,1,2)$.
After subtracting $\|\rho_L\|^2$ the three bounds are $100/3$,
$112/3$ and $48$. Only the last reaches
$\|\rho\|^2-\|\rho_L\|^2=48$. The empty and full Koszul subsets
then contribute one each by the reflection calculation above.
Hence $\A_2(X)/2=1$.
\end{proof}

For an independent calculation let $U_w$ be the complementary
roots at a fixed point $w$ and $e_w$ their product, as in
\sect{cover}. Localization \cite{AB} on $Y$ with normal Euler
class $h^6$ gives, for $X=X_{20}^{\rm lin}$,
\[
 s_\lambda[X]=\sum_{w\in W(E_6)h}\frac{w^6}{e_w}
   \prod_{j\in\lambda}\left(\sum_{\alpha\in U_w}\alpha^{2j}-6w^{2j}\right),
 \qquad (s_2s_3,s_5)[X]=(4320,-3960).
\]
The sum has $27$ terms (\texttt{E6\_cover\_check.py}). Since $p_1=0$
we get $(p_2p_3,p_5)[X]=(-720,-1512)$, so \sect{fromp} gives
$\sigma(X)=-16$ and $\A_2(X)=-s_5[X]/1980=2$.
In particular $[X_{20}^{\rm lin}]=2Z_5=[E_1^0]$ by \eqref{cyindex}.
The first two complete intersections of Table~\ref{exceptions}
represent $72[\OP]$ and $91[X_{20}^{\rm lin}]$, respectively.

\subsection{Homogeneous bundles on Grassmannians}\label{grass}

\begin{prop}\label{higherGr}
Let $X$ be the nonempty transverse zero scheme of a holomorphic section
of a sum $E$ of globally generated irreducible homogeneous bundles
on an ordinary complex Grassmannian $Y$ with its standard special
linear action. Suppose $p_1(TY)=p_1(E)$ in $H^4(Y;\Q)$ and
$d=\dim_\R X\ge16$ is divisible by four. Then $X$ is a connected
String Fano manifold and $\W(X)=0$. Moreover $\A_2(X)=0$ for $d>40$,
and already for $d>16$ if the reduction below does not end in a
projective space. The assertion concerns the whole zero scheme.
\end{prop}

\begin{proof}
Write $Y=\mathrm{Gr}(k,N)$, $N=k+\ell$, with tautological bundle
$U$ and quotient $Q$. The ambient equation gives $w_2(TY-E)^2=0$
since $H^4(Y;\Z)$ is free abelian. The Pl\"ucker class has nonzero
square modulo two, so $TY-E$ is Spin and hence String.
Remove summands $U^*$ or $Q$ successively, passing to planes in a
hyperplane or containing a fixed line. Adjunction and transversality
preserve the hypotheses. One tautological bundle acquires a trivial
summand, so branching gives globally generated irreducibles again.
A trivial equation contradicts transverse nonemptiness.

A nonconstant highest weight in rank $k$ has at least $k$ permutations.
Thus nontriviality on both semisimple blocks would require rank
at least $k\ell$. On projective space only line bundles remain.
Lefschetz gives connectedness and Propositions~\ref{vanish}
and~\ref{weighted} give the assertions. For $k,\ell\ge2$ each
summand is a polynomial Schur functor of
$U^*$ or $Q$. A partition with last part zero gives a trivial
summand on restriction to a line, so the Pl\"ucker twist is nonnegative
and can be absorbed into the partition.

Put $h=c_1(U^*)=c_1(Q)$ and $p=p_1(U^*)=-p_1(Q)$.
In the basis $p$, $h^2$, a first-block summand of weights $\alpha$
counted with multiplicity has $p_1=A p+B h^2$, where
\[
 A=\tfrac12\sum_\alpha(\alpha_1-\alpha_2)^2,\qquad
 B=\sum_\alpha \alpha_1\alpha_2,\qquad
 c_1=C h,\quad C=\sum_\alpha\alpha_1 .
\]
The other block has $-p$ in place of $p$. Since
$p_1(TY)=(\ell-k)p+2h^2$, the $B$'s sum to two.
If the first two parts of a partition are at least $2$, $1$,
respectively, their two orders contribute at least four to $B$,
or a single term contributes at least four if they coincide. For a single row of
length $m\ge3$ use the weights $(m-1,1,0,\ldots)$ and its swap.
For a column of length $r\ge2$ one has $B=\binom{k-2}{r-2}$.
After removal of the standard summands the list on the first
block is therefore
\[
\begin{array}{l|rrr}
 & A&B&C\\ \hline
 H=\det U^*&0&1&1\\
 P=\Lambda^2U^*&k-2&1&k-1\\
 S=\operatorname{Sym}^2U^*&k+2&1&k+1\\
 R=\Lambda^3U^*\ (k=4)&1&2&3 .
\end{array}
\]
We regard $\Lambda^2$ in rank two as $H$.

\medskip\noindent\emph{Opposite blocks.}
For two higher-rank summands on opposite blocks both have $B=1$.
A symmetric square on the $k$-block and an exterior square on the
$\ell$-block give expected complex dimension
$k\ell-k(k+1)/2-\ell(\ell-1)/2=-(k-\ell)(k-\ell+1)/2\le0$.
Two symmetric squares give $-((k-\ell)^2+k+\ell)/2<0$.
Thus both are exterior squares, and the $p$ equation forces $k=\ell$.
Adjunction gives $-K_X=2h|_X$ in additive notation.
Take a direct sum of $k$ symplectic planes and rescale
their forms by distinct nonzero constants. The original form and
the inverse of the new one give sections of $\Lambda^2U^*$ and
$\Lambda^2Q$. Common Lagrangians are invariant under the relative
endomorphism, so split into one line in each plane. The zero locus
$(\PP^1)^k$ is transverse, since both the graph variation and its
product with the diagonal of scalings must be symmetric, allowing
only diagonal variations. By adjunction the Pontryagin numbers and
Todd genus are independent of the transverse section. Computing on
$(\PP^1)^k$ gives zero for every Pontryagin number and $\chi(\OO_X)=1$.
Kodaira vanishing now gives connectedness since $-K_X$ is ample.

\medskip\noindent\emph{One block.}
In all other cases put every summand on the first block by duality,
using $\det Q=\det U^*$. Write $C$ for the total first Chern
coefficient. The table gives
$\ell=k+\sum A$ and $(N-C)/2=k+e$, where $e$ is the number of
symmetric squares minus one. Since $N-C\ge2(k-1)>0$,
$-K_X=(N-C)h|_X$ is ample. The canonical $\Spn^c$ structure
on $Y$ twisted by $\OO(-k-e)$ has determinant $\det E$.
By the proof of Lemma~\ref{equivform} for $E-TY$ the equivariant
$p_1$ comes from $B\mathrm{SU}(N)$. Take circle weights $1$, $-1$
on two quotient coordinates and zero elsewhere. At the standard
plane $E$ has zero weights and $TY$ has $2k$ nonzero weights
of absolute value one, giving equivariant coefficient $-2k$.
The Liu--Dessai theorem (\cite{hisDes00}, Theorem~3.2, and
\cite{hisWt}, Theorem~2.2) with auxiliary
bundles $E$, $0$ gives
\[
 0=\int_Y c_{\rm top}(E)\,\mathcal W_q(TY)/\mathcal W_q(E)=\W(X).
\]
Indeed the determinant factor times $\ch(\Lambda_{-1}E^*)$ gives
$c_{\rm top}(E)/\A(E)$, and adjunction needs no equivariant section.
Alternatively, lift the circle action to the Spin structure on
$TY\oplus E$ after a double cover and use \cite{G}, Theorem~4.3.8.

\medskip\noindent\emph{Connectedness and the exterior-square index.}
Use the Koszul and Weyl calculation of Proposition~\ref{ample}
in the blocks $U^*$, $Q^*$ with shift $(N-1,\ldots,0)$.
For $\chi(\OO_X)$ the shifted entries are $N-j-u_j$ ($1\le j\le k$)
and $\ell-j$ ($1\le j\le\ell$), where $u$ is a sum of a submultiset
of the weights of $E$. Since $0\le u_j\le C$ and $\ell-C=k+2e\ge0$,
all entries lie in $[0,N-1]$. If distinct they permute these integers,
forcing $\sum u_j=0$. Every weight of $E$ has positive coordinate
sum, so only the empty subset contributes. This gives
$\chi(\OO_X)=1$ and connectedness as above.

The half-canonical twist subtracts $k+e$ from the first block.
Before the exterior-square twist the entries are therefore
\[
 z_j=\ell-j-e-u_j\ge k-j+e\quad(1\le j\le k),\qquad
 z_{k+j}=\ell-j\quad(1\le j\le\ell).
\]
Let $L_2$ be the sum of the two largest entries minus that of the
two smallest. All entries lie in $[-1,\ell]$, each endpoint
occurring at most once, so $L_2\le2\ell$. For $e\ge0$ the interval
is $[0,\ell-1]$, giving $L_2\le2\ell-2$. Each of the two signed
weights of $TY$ or $E$ increases $L_2$ by at most two, since
this holds for every difference of pair sums, even for $H$ and $R$. Distinct integers require $L_2\ge2(N-2)$.
Thus all shifted weights are singular for $k\ge5$, and for $k=4$
when $e\ge0$.

Denote direct sums by juxtaposition. For $HH$, $PH$, $SH$,
$PP$, $SP$, $SS$ the complex dimensions are
$k^2-2$, $3k(k-1)/2-1$, $3k(k+1)/2-1$, $2k^2-3k$, $2k^2$,
$2k^2+3k$, respectively, and $R$ gives $16$.
This leaves $SH$, $SS$ for $k=2$, $PH$, $SP$ for $k=3$ and
$HH$, $PP$, $R$ for $k=4$. For each partition $\mu$ of $n$,
adjunction and localization \cite{AB} on $Y$ give
\begin{equation}\label{grassloc}
 s_\mu[X]=\sum_{|I|=k}\frac{\prod_{b\in E_I}b}{\prod_{a\in T_I}a}
 \prod_{j\in\mu}\left(\sum_{a\in T_I}a^{2j}-\sum_{b\in E_I}b^{2j}\right).
\end{equation}
For diagonal weights $1$, $\ldots$, $N$ on $(\C^N)^*$,
the tangent weights $T_I$ are $i-j$ for $i\in I$, $j\notin I$.
The weights in $E_I$ are the sum of all entries of $I$ for $H$,
the pair sums for $P$ and $S$ (allowing repetition only for $S$),
and the sums of three distinct entries for $R$. This computes all
Newton numbers without any invariance assumption on the section.
The program \texttt{higher.py} evaluates \eqref{grassloc} with
diagonal weights $i$ and $i^2+1$ as a check.

\smallskip\noindent\emph{Direct singularity check.}
We prove the vanishing of $\A_2$ for $HH$, $PP$, $R$, $SP$ and
$SS$ directly.
For distinct first-block positions $a$, $b$ the subset sum $u$
of the weights of $E$ used in the Koszul resolution satisfies
\[
 u_a+C-u_b\ge\sum_\alpha\min(\alpha_a,\alpha_b)=2 .
\]
Each weight $\alpha$ of $E$ contributes $\alpha_a$ to the left
side if selected and $\alpha_b$ otherwise. For $H$, $P$ and $S$
exactly one weight involves both positions, with minimum one.
For $R$ two weights do so.

For $k=4$ the endpoints $-1$, $\ell$ in the shifted list could
occur together only for $u_1=0$, $u_k=C$, excluded by this inequality.
Hence $L_2<2\ell$. For $SP$ with $k=3$ the same argument prevents
duplicating both endpoints of $[0,\ell-1]$, giving $L_2<2\ell-2$.
In each case the two twists add at most four, leaving the result
strictly below $2(N-2)$.

For $SS$ with $k=2$ the second block runs from $9$ to $0$, and
$z_1\in[2,8]$, $z_2\in[1,7]$ in the first block. The sum of the
largest three entries minus the sum of the smallest three satisfies
$L_3\le(9+8+8)-(0+1+1)=23$. Equality would require $z_1=8$,
$z_2=1$, again excluded by the inequality above. Each twist has
sum of absolute entries two. Thus the final $L_3$ is at most
$26<3(N-3)$, impossible for distinct integers. These bounds are
also checked in \texttt{short\_proofs.py}.

\smallskip\noindent\emph{The two nonzero indices.}
For $SH$ on $\mathrm{Gr}(2,8)$ a nondegenerate symmetric form cuts
out $\mathrm{OGr}(2,8)=D_4/P_2$. The Pl\"ucker line is its ample
generator, so the hyperplane section has $\A_2=8$ by Proposition~\ref{ample}.
In particular $s_4=-672$ since $s_4[\OP]=-84$ and
$\A_2(\OP)=1$ on the generator of $J_{16}$. Adjunction gives the
same numbers for every transverse section.

For roots $x_1,\ldots,x_k$ of $U^*$ put $h=\sum x_i$ and
$\Delta_k=\prod_{i<j}(x_i-x_j)$. For a symmetric polynomial $f$
of top degree the Grassmannian integration rule is
\[
 \int_{\mathrm{Gr}(k,N)}f
   =[x_1^{N-1}x_2^{N-2}\cdots x_k^{N-k}]\,\Delta_k f .
\]
Indeed in the Schur basis the alternant picks out the rectangle
$(N-k)^k$, representing a point. For $PH$ on $\mathrm{Gr}(3,7)$
write $(x_1,x_2,x_3)=(x,y,z)$. Then $V=\Delta_3 c_{\rm top}(PH)
=h\prod_{i<j}(x_i^2-x_j^2)$. Since $TY=7U^*-U^*\otimes U$,
\[
 s_4[X]=[x^6y^5z^4]V\left(7\sum_i x_i^8
 -2\sum_{i<j}(x_i-x_j)^8-\sum_{i<j}(x_i+x_j)^8-h^8\right).
\]
Pure eighth powers give zero. For either sign the pair terms
before their prefactors give $42,-42,0$ in the order $xy,xz,yz$,
by taking respectively $[z^4]V=(x+y)(x^2-y^2)$,
$[y^5]V=-(x^2-z^2)$ and $[x^6]V=0$. The coefficient for $Vh^8$
is $9!\det(1/(a_i-b_j)!)=168$ with $a=(6,5,4)$, $b=(4,2,0)$.
Together these give $s_4[X]=-168$ and hence $\A_2(X)=2$.

\smallskip\noindent\emph{The exterior cube.}
For $R$ on $\mathrm{Gr}(4,9)$ the target exponents are $(8,7,6,5)$.
In $s_8$ the pure and pair terms of $TY=9U^*-U^*\otimes U$
cannot contribute since $8+7<16$. Since $s_8(TX)$ subtracts $s_8(R)$, it suffices to show the
vanishing of this coefficient in
$\Delta_4\prod_j(h-x_j)\sum_i(h-x_i)^{16}$. For the $i$th term
put $t=x_i$ and let $y_1,y_2,y_3$ be the remaining variables in
order, with $s=\sum y_j$. That term is
\[
 (-1)^{4-i}\Delta_3(y)s^{17}\prod_{j=1}^3(y_j-t)(s-y_j+t),
 \qquad \prod_{j=1}^3(y_j-t)(s-y_j+t)=-t^6-st^5+O(t^4),
\]
where the omitted terms have degree at most four in $t$.
Only $i=3,4$ contribute. Their sum is
$[y_1^8y_2^7y_3^5]\Delta_3(y)s^{17}
 -[y_1^8y_2^7y_3^6]\Delta_3(y)s^{18}=0$.
Indeed expanding one factor $s$ in the second coefficient gives
the first and two coefficients with repeated exponents, which
vanish by antisymmetry. Hence $s_8[X]=0$.
\end{proof}

\section{Biquotients and transformation groups}\label{extra}

\subsection{Biquotients}
Schwachh\"ofer and Tuschmann \cite{secST} construct Ricci-positive
metrics on closed biquotients with finite fundamental group.
In equal rank we use $p_1=0$.

Let $G$, $H$ be compact connected groups and write $M=G/\!/H$
for the quotient by the free action $g\mapsto f_l(h)g f_r(h)^{-1}$.
We allow $f_l$, $f_r$ on a connected finite cover of $H$ with
trivially acting kernel, preserving rational classifying cohomology.

\begin{prop}\label{biq:rank}
If $\operatorname{rank}H<\operatorname{rank}G$, all Pontryagin
numbers of $M$ vanish.
\end{prop}
\begin{proof}
Let $x_1$, $\ldots$, $x_r$ and $y_1$, $\ldots$, $y_s$ generate the rational
cohomology rings of $BG$ and $BH$ as polynomial algebras, in degrees
$a_i$ and $b_j$. The Cartan model of $M$
(\cite{secKapo}, Proposition~1, see also \cite{Esch}) is
\[
 \Q[y_1,\,\ldots,\,y_s]\otimes\Lambda(u_1,\,\ldots,\,u_r),\qquad
 |u_i|=a_i-1,\qquad du_i=f_l^*x_i-f_r^*x_i,\quad dy_j=0 .
\]
Give $u_i$ weight $a_i$ and $y_j$ weight $b_j$. The differential
preserves weight and lowers exterior length by one. The alternating
sum by length in each weight is unchanged on passing to cohomology,
so finite dimensionality makes
\[
 \frac{\prod_i(1-t^{a_i})}{\prod_j(1-t^{b_j})}
 \quad\text{a polynomial of degree}\quad
 \sum_i a_i-\sum_j b_j=\dim M+r-s .
\]
Indeed $\sum_i(a_i-1)=\dim G$ and similarly for $H$. For $r>s$
some nonzero class has weight greater than $\dim M$. By duality
so does the orientation class, since weights add and are nonnegative.

Left trivialization of $TG$ gives (cf.\ \cite{Singhof})
\begin{equation}\label{biq:tangent}
 TM\oplus(G\times_H\mathfrak h)\simeq G\times_H\mathfrak g,
\end{equation}
where $H$ acts by the adjoint representation on $\mathfrak h$
and via $\operatorname{Ad}\circ f_r$ on $\mathfrak g$. Both actions
descend to $H$. Hence every Pontryagin polynomial is represented
in $\Q[y_1,\,\ldots,\,y_s]$, where weight equals degree. It must
therefore vanish in top degree.
\end{proof}

\begin{prop}\label{biq:torus}
If $H$ is a torus, $\dim M>0$ and $p_1(TM)=0$ rationally, all
Pontryagin numbers of $M$ vanish.
\end{prop}
\begin{proof}
Conjugate the two maps into a maximal torus $T$ of $G$ and
write $l$, $r$ for their differentials. Each Weyl element $w$ gives
an injection $H\to T$, $h\mapsto f_l(h)w(f_r(h))^{-1}$.
The covering kernel acts by common central elements and
any element in the kernel on $H$ fixes a representative of $w$.
By Proposition~\ref{biq:rank} we need only consider equal rank.
Then these maps are isomorphisms of tori.

Identify $\mathfrak h$ with $\mathfrak t=\mathfrak z\oplus V$
by $l-r$, where $\mathfrak z$ is central and $V=\bigoplus V_i$
comes from the simple factors. In the Cartan model the central coordinates are the differentials
of the degree-one generators. Eliminating these pairs amounts to
restricting to $V$. As $w$ fixes $\mathfrak z$, the central
component of $l-wr$ is the projection to $\mathfrak z$.
The projected maps on $V$, still denoted by $l$, $r$, thus satisfy
$l-r=1$ and $|\det(l-wr)|=1$.
For the negative Killing metrics, \eqref{biq:tangent} represents
$p_1$ up to scale by $\sum_i\|r_ix\|^2$. The only degree-four
relations are $\|l_i x\|^2-\|r_i x\|^2$, giving real $c_i$ with
\begin{equation}\label{biq:form}
 \sum_i\big(c_i\|l_i x\|^2+(1-c_i)\|r_i x\|^2\big)=0 \qquad (x\in V).
\end{equation}
Substitute $l=1+r$ and complete the square. With
$C=\bigoplus_i c_i\,\mathrm{Id}_{V_i}$ we obtain
$(r+C)^*(r+C)=C^2-C$, so $c_i\le0$ or $c_i\ge1$. In the latter
case interchange $l_i$, $r_i$, replacing $c_i$ by $1-c_i$.
This preserves the determinant condition by
$r_i-w_i l_i=-w_i(l_i-w_i^{-1}r_i)$, and the Pontryagin classes
since the two evaluations of every invariant polynomial agree in
cohomology. Reidentify the source by $l-r$.

If all $c_i<0$, \eqref{biq:form} gives $\ker l=\ker r=0$ since
$l-r=1$. For the norm $\|\cdot\|_*$ with weights $1-c_i$ we get
$\|lx\|_*^2-\|wrx\|_*^2=\sum_i\|l_i x\|^2>0$ for $x\ne0$.
Thus $\det(l-twr)\ne0$ on $0\le t\le1$, so all $\det(l-wr)$
equal $\det(l-r)=1$. Yet for $n=\dim V$,
\[
 \sum_{w\in W_G}\det(w)\det(l-wr)=(-1)^n |W_G|\det r\ne0.
\]
Terms with $k<n$ columns from $wr$ are matrix coefficients
of $\Lambda^k w$, whose alternating average is zero. A sign vector
would be divisible by each of the $n$ simple roots, since the
$-1$ eigenspace of a reflection in the exterior algebra consists
of multiples of its root. As $\dim M>0$, $V\ne0$ and $W_G$ contains
a reflection, contradicting constancy.

Let $V_-$ and $V_0$ now be the sums of the factors with $c_i<0$
and $c_i=0$, respectively, so $V_0\ne0$. If $l_-x=0$, then
\eqref{biq:form} gives $rx=0$, hence $x=lx\in V_0$.
Since $l_-$ maps to $V_-$, dimension gives $\ker l_-=V_0$.
Both $r$ and $l_-$ therefore factor through $V_-$, as do the
Pontryagin polynomials.

Set the $V_0$ coordinates and the corresponding odd generators to
zero, fixing the rest. This projection commutes with the Cartan differential
since $l_0=r_0$ on $V_-$. It fixes the Pontryagin classes but kills
a nonzero degree-two class, as all remaining relations start in
degree four. By Poincar\'e duality such an endomorphism kills the
top class, proving the assertion.
\end{proof}

In particular every String manifold in either proposition is zero
in rational String bordism by \sect{conventions}.

\subsection{Biquotients with simple numerator group}
For simple $G$ the two maps are constrained already by $p_1$.
\begin{prop}\label{biq:simple}
Suppose $\mathfrak g$ is simple and $M=G/\!/H$ has positive dimension
and $p_1(TM)=0$ rationally. In equal rank, either the action is
one-sided or $\dim M\le4$. In particular, if $M$ is String,
$\W(M)=0$ and $\A_2(M)$ vanishes except possibly in dimension $16$,
where $\A_2(M)=\sigma(M)$. In all these cases $[M]\in\calD$.
\end{prop}
\begin{proof}
By Proposition~\ref{biq:rank} it remains to consider equal rank $n$.
Write $l$, $r$ for the two Lie algebra maps and also for their
restrictions to maximal tori. On the tori, $|\det(l-wr)|$ is constant and nonzero as in
Proposition~\ref{biq:torus}. Write $K$ for the negative Killing
form. Equation~\eqref{biq:tangent} represents $p_1$ up to scale
by $r^*K_{\mathfrak g}-K_{\mathfrak h}$. The sole quadratic
relation of the Cartan model gives
\begin{equation}\label{biq:killing}
 c\,l^*K_{\mathfrak g}+(1-c)r^*K_{\mathfrak g}=K_{\mathfrak h}.
\end{equation}
On each simple ideal $\mathfrak s$ of $\mathfrak h$ a nonzero
restriction pulls back $K_{\mathfrak g}$ to a form strictly larger
than $K_{\mathfrak s}$, since simplicity of $\mathfrak g$ forces
a nontrivial action on the nonzero orthogonal complement.
Assume $c\le1/2$ by symmetry. For $c=0$, $\mathfrak h$ is abelian
and $r=0$. For $c<0$ both maps are injective on every simple ideal
and on the centre (where the kernels coincide and $l-r$ is injective).
Thus both are invertible on maximal tori and
\[
 l^*K_{\mathfrak g}-r^*K_{\mathfrak g}
       =(l^*K_{\mathfrak g}-K_{\mathfrak h})/(1-c)>0 .
\]
Consequently $\det(l-wr)$ has constant sign and hence constant value,
contradicting the alternating Weyl sum in Proposition~\ref{biq:torus}.

For $0<c<1$, \eqref{biq:killing} forces the centre to vanish.
Each simple ideal acts on just one side, since two nonzero
restrictions would give a strict inequality in \eqref{biq:killing}.
For a one-sided action the quotient is homogeneous.
Suppose both sides occur. Their torus images of ranks $a$, $b$ are
complementary after every Weyl translation of the second, since
$\det(l-wr)\ne0$ for every $w$. In particular $a+b=n$.

\smallskip\noindent\phantomsection\label{biq:estimate}\emph{The rank estimate.}
We prove $\dim\mathfrak g-\dim\mathfrak h\le4$ in this case.
Normalize long roots to squared length two and write $\iota$ for
the embedding index of a simple ideal $\mathfrak s$, the multiplier
of the normalized forms. The negative Killing form has multiplier
$2h^\vee$ \cite{biqPan}, Section~1. By \eqref{biq:killing},
$h^\vee_{\mathfrak s}/\iota$ is constant on each side, with respective
values $u=c\,h^\vee_{\mathfrak g}$ and $v=(1-c)h^\vee_{\mathfrak g}$.
In particular $u+v=h^\vee_{\mathfrak g}$.

The estimate holds for any two nonzero compact semisimple
algebras embedded separately in $\mathfrak g$, provided their
Cartan subalgebras are complementary after every Weyl translation
and the ratios have these constant values with the stated sum.
To prove it we first bound $u$ and $v$ by rank, then use the
coroot lattices to handle equality.

Integrating the embeddings on simply connected groups sends
coroot lattices into the ambient coroot lattice.
For a simple algebra this lattice is even, and its vectors of squared length two
form a single Weyl orbit \cite{Bourbaki}, Chapter~VI. A shortest
coroot maps to a vector of squared length $2\iota$, so $\iota\in\Z_{>0}$. If each side had an ideal of index one, a
Weyl element could match the two images of shortest coroots,
contradicting complementarity. Relabel the sides so that $\iota\ge2$
throughout the side of rank $b$, interchanging $u$ and $v$ if necessary.

For each simple algebra $\mathfrak s$, let $g_{\mathfrak s}$ be
the gcd of its complex representation indices
\cite{biqBNZ}, p.~142, using $B_k$ for $k\ge3$, $D_k$ for
$k\ge4$, $C_k$ for $k\ge2$.
\[
\begin{array}{c|ccccccccc}
 & A_k&B_k&C_k&D_k&G_2&F_4&E_6&E_7&E_8\\ \hline
 h^\vee & k+1&2k-1&k+1&2k-2&4&9&12&18&30\\
 g_{\mathfrak s} &1&2&1&2&2&6&6&12&60
\end{array}
\]
In ranks one through seven the maximal $h^\vee$ is
$2$, $4$, $5$, $9$, $9$, $12$, $18$, respectively. Denote these
bounds by $m_k$. Maximizing $m_a+m_b/2$ over $a+b=n$ gives upper
bounds $3$, $6$, $11$, $13$, $19$ for $u+v$ in types $G_2$, $F_4$,
$E_6$, $E_7$, $E_8$, respectively. All are smaller
than $h^\vee_{\mathfrak g}$.

For classical $\mathfrak g$ the defining representation has index
$\iota_0=1$ in types $A$, $C$ and $\iota_0=2$ in types $B$, $D$, by taking half
the weight square sum on a shortest coroot. Its restriction to
$\mathfrak s$ has index $\iota_0\iota$, so $g_{\mathfrak s}\mid \iota_0\iota$.
For an ideal of rank $t$ on the second side this gives
$v=h^\vee_{\mathfrak s}/\iota\le t$. In fact $\iota\ge2$ suffices up to
$G_2$ in the table, and in the last four columns $\iota$ is divisible
by $3$, $3$, $6$, $30$, respectively. In particular $v\le b$.

\smallskip\noindent\emph{Types $A_n$, $C_n$.}
Here $g_{\mathfrak s}\mid\iota$ gives $u\le a+1$. Since
$h^\vee_{\mathfrak g}=n+1$, we get $u=a+1$ and $v=b$.
Applying the bounds to each ideal with its own rank forces a single $A_a$ or $C_a$
of index one opposite a single $A_1$ or $G_2$ of index two.
A shortest coroot on the second side maps to a vector of squared
length four. In each ambient lattice such vectors, if present,
form a single Weyl orbit. In the sum-zero lattice of $A_n$ they
have entries $1,1,-1,-1$ and zeros, and in $\Z^n$ with twice the
Euclidean form for $C_n$ they have two entries $\pm1$ and zeros.
Both $A_a$ for $a\ge3$ and $C_a$ for $a\ge2$ contain two orthogonal
shortest coroots. Their sum on the first side would therefore
contradict complementarity. In $C_n$ the axial shortest coroots
also exclude an index-one $A_2$, whose shortest coroots can have
inner product one. This leaves $a\le2$ in type $A$ and $a=1$
in type $C$. If $b=2$, the ambient algebra is $A_3$, $A_4$ or
$C_3$. Its defining complex representation of dimension $4$, $5$
or $6$ would restrict nontrivially to $G_2$. This is impossible
since the fundamental dimensions are $7,14$ and Weyl's dimension
formula is increasing in each highest weight coefficient.
Hence $b=1$. The $A_2$ lattice has no vector of squared length four.
In $A_3$ and $C_2$ the dimension differences $15-8-3$ and $10-3-3$
are both four.

\smallskip\noindent\emph{Types $B_n$, $D_n$.}
The table gives $u\le2a$, with equality possible only for $A_1$
or $G_2$ of index one. Thus $h^\vee_{\mathfrak g}\le 2n-b$.
In type $B_n$ this gives $b\le1$, with equality
forcing $G_2$ and $A_1$ in $B_3$, of quotient dimension four.
In type $D_n$, $b\le2$. If $b=2$, equality forces $a=2$ and both
ideals to be $G_2$ (indices one and two), leaving dimension zero.
If $b=1$, then $a\ge3$ and $u\ge2a-1$. The table forces a single
$B_a$ of index one and an $A_1$ of index two. For $a=3$ the
dimension is four. For $a\ge4$ take the $2\lfloor a/2\rfloor$
orthogonal shortest coroots $e_{2i-1}\pm e_{2i}$ of $B_a$.
Their images in the even-sum lattice of $D_{a+1}$ are roots
with equal or disjoint two-coordinate supports. Two supports
coincide since $4\lfloor a/2\rfloor>a+1$, and two are disjoint
since at most two orthogonal roots share a support. Pairwise sums
therefore meet both Weyl orbits of vectors of squared length four,
represented by $2e_1$ and $e_1+e_2+e_3+e_4$. A spare zero coordinate
allows either parity of sign changes. This again contradicts
complementarity.

This completes the rank estimate. In positive dimensions at most
four the rational String class vanishes. In the one-sided case
Corollary~\ref{allhom} applies. Now use \resultB{}.
\end{proof}
\smallskip\noindent
The bound four is sharp. Let $(a,b)\in\Sp(1)^2$ act on $\Sp(2)$ by
$g\mapsto\operatorname{diag}(a,1)g\operatorname{diag}(b,b)^{-1}$.
The left quotient is the unit sphere $S^7$ of second rows.
The right factor acts freely by quaternionic scalar multiplication,
giving $\HP^1=S^4$, with $p_1=0$. The embedding indices are one and two.\par
\paragraph{Central tori and product groups.}
Finite oriented covers multiply our numbers by their degree.
For finite $\pi_1(M)$ the difference map $H\to G/[G,G]$ is onto.
Otherwise $M$ fibres over a positive-dimensional torus with
connected fibre, since the preimage of the image torus is connected.
The kernel of the surjection acts freely on $[G,G]$ with quotient $M$, so its
identity component removes the numerator torus up to finite cover.

Lift to the simply connected numerator after a finite cover of
the acting group. An element fixing a point upstairs acts trivially
downstairs, hence is a deck transformation fixing a point and is
trivial. Divide by the ineffective kernel. The central deck group
commutes with this free action. A deck transformation preserving an
orbit agrees at one point with a lift of the identity action
downstairs, hence everywhere. Thus the induced effective deck group
on the quotient also acts freely.

\begin{cor}\label{biq:product}
Suppose $M=(G_1\times G_2)/\!/H$ is String of finite fundamental
group and $K\subset H$ is a connected closed normal subgroup acting
trivially on $G_2$, of rank equal to that of $G_1$.
Let $F=G_1/\!/K$ have positive dimension. If $\W(F)=0$ and
$\dim M>\dim F$, then $[M]\in\calC$. The Witten hypothesis
holds in particular when $G_1$ is simple or $K$ is a torus.
\end{cor}
\begin{proof}
If $h\in H$ fixes a point in $G_2$, conjugate $h$ into a torus
containing a maximal torus of $K$, and both torus images in $G_1$
into a common maximal torus. The difference on the torus of $K$
is onto by freeness and equal rank. Thus some $kh$ also fixes a
point in $G_1$, forcing $kh=1$. Hence $H/K$ acts freely on $G_2$
and $M$ is an $F$-bundle over $G_2/\!/(H/K)$ with compact connected
structure group $H/K$. The base has finite fundamental group by
the homotopy sequence, hence admits positive Ricci curvature
\cite{secST}. The fibre is String by restriction. Apply
Propositions~\ref{introC} and~\ref{compactindices} and \mainresult{}.
For the last assertion use Propositions~\ref{biq:simple}
and~\ref{biq:torus}.
\end{proof}

\paragraph{Testing a remaining diagram.}
For any equal-rank diagram take basic invariant polynomials $P_i$
of $G$. In torus coordinates of degree two, compute
\[
 S_j=\sum_{\alpha\in R_G^+}\alpha(rx)^{2j}
       -\sum_{\beta\in R_H^+}\beta(x)^{2j}
 \quad\text{in}\quad
 \Q[\mathfrak t_H]^{W_H}/\big(P_i(lx)-P_i(rx)\big)_i .
\]
This polynomial part of Cartan cohomology is finite dimensional,
so the relations form a regular sequence and the quotient is the full
cohomology by Koszul exactness. Now $s_j(TM)=S_j$ by \eqref{biq:tangent}
(see also \cite{DeVito}, Theorem~2.11 in the preprint).
For String diagrams apply \sect{fromp} and test \eqref{membership}
directly in top degree, since integration there is injective.

\subsection{Torus actions and the two indices}\label{torusindices}
A torus manifold is a closed connected orientable $2n$-manifold
with an effective $n$-torus action and a fixed point. The following
strengthens Wiemeler's Witten vanishing \cite{secWtor}, Theorem~1.2.

\begin{prop}\label{torusnull}
A positive-dimensional String torus manifold with an invariant
metric of nonnegative sectional curvature represents zero in
rational String bordism.
\end{prop}
\begin{proof}
By \cite{Wie15}, Theorem~1.2, Lemma~7.1 and Corollary~7.2
(see also \cite{secWtor}, proof of Theorem~1.2), up to finite cover
this is a free linear quotient by $T^r$ of
\[
 Z=\prod_{i=1}^r S^{2n_i+1}\times\prod_{j=1}^s S^{2m_j},
 \qquad n_i\ge1,\quad m_j\ge2 .
\]
If $s>0$, the action on an even sphere has a fixed point, so
the action on the other factors alone is free. Replacing the
sphere by a disk gives an oriented filling of the quotient.
Thus all Pontryagin numbers vanish on the cover and hence on the
original manifold.

For $s=0$ the coordinate weight square sum is positive definite
by freeness and represents $p_1=0$ by the stable tangent formula.
In the Borel sequence $H^1(Z)=H^2(Z)=0$, so the sum lies in the
span of the transgressions from $S^3$ factors, each the Euler class
of a four-plane, a product of two weights. Fewer than $r$ products
would have a common zero away from the origin by annihilating
one weight in each.
Thus $Z=(S^3)^r$. Lift through $\Spn(4)^r$ after a finite torus
cover and apply Proposition~\ref{biq:torus} to $\mathrm{SU}(2)^r$.
\end{proof}

An effective torus of rank above half the dimension has no fixed
point by faithfulness of the isotropy representation. Localization
\cite{AB} kills all Pontryagin numbers, as for the cohomogeneity-two
torus actions of \cite{Corro} in dimensions greater than four.

\begin{lem}[Growth at a fixed component]\label{weightgrowth}
For a nontrivial circle action on a closed connected Spin manifold
write $a_1\ge\cdots\ge a_r>0$ for the absolute normal weights at
a fixed component, one per real two-plane, setting $a_2=0$ if $r=1$.
If
\begin{equation}\label{extra:weights}
                    \sum_{i=1}^r a_i>2(a_1+a_2),
\end{equation}
the contribution of this component to the unreduced Dirac expansion
through order two tends to zero as the complexified circle parameter
tends to $+\infty$. If this holds at every component, then
$\A_1=\A_2=0$, in particular for a semifree action with all fixed
components of codimension at least ten
(cf.\ \cite{secHS}, Section~1.5, Corollary, p.~317).
\end{lem}
\begin{proof}
After lifting through a double cover if necessary, the fixed point
denominator \cite{AS} has leading power $z^{\sum_i a_i/2}$
with invertible coefficient. The twists through order two are
$\one$, $-T_\C M$, $T_\C M+\Lambda^2T_\C M$. Their largest powers
of $z$ are at most $0$, $a_1$, $a_1+a_2$, respectively, since
the exterior square uses distinct weight lines.
Under \eqref{extra:weights} the terms decay before integration.
Rigidity of $-\A_1$ and $\A_1+\A_2$ \cite{hisBT} gives the result.
\end{proof}

\paragraph{Odd circle actions.}
An odd action requires the connected double cover to lift, as for
an odd weight sum at a fixed point. The deck argument of
Lemma~\ref{spindescent} kills all Dirac coefficients by rigidity
(see also \cite{secHS}, Section~1.5).
Thus $\A_1=\A_2=0$ on every Spin torus manifold, since the weights
at a fixed point form an integral basis by faithfulness and some
circle rotates a single plane. Without fixed points use localization.

On a String manifold combine an odd circle or \eqref{extra:weights}
with any action giving $\W=0$, e.g.\ a nontrivial compact connected
semisimple action or an effective torus of rank exceeding $b_2$
\cite{hisWt}, Theorem~1.1. The actions need not commute.

\paragraph{Curvature.}
For $4n\ge16$ and $r=\dim M^{\rm cusp}_{2n}$ the Bettiol--Goodman
condition $C_{\max(2,r)}(R)>0$ gives $\W=\A_2=0$ on String manifolds
\cite{hisBG}, Proposition~4.9 and Theorems~A and~C. Use monotonicity,
$\Lambda^2 TM\subset TM^{\otimes2}$ and, for $r=0$, positive scalar
curvature and Lichnerowicz. At $r=1$ their $C_1(R)>0$ alone
gives only the Witten test by this argument.

\paragraph{Connected sums and plumbings.}
By additivity the Ricci-positive sums $\#_m((\OP)^r)$
\cite{Bp,hisR} have $\W=\A_1=0$ and $\A_2=m$ for $r=1$, $\A_2=0$
otherwise. Reiser's $(2k-1)$-connected Ricci-positive manifolds
of dimension $6k$ \cite{secReiser}, Theorem~B and Definition~3.1,
are String for even $k\ge4$ and bound oriented plumbings, hence
vanish rationally. This includes the seven-connected examples in
dimension $24$.

\subsection{Cohomogeneity one}\label{cohomoneall}
\begin{prop}\label{cohomone:bound}
Let $M$ be a closed connected Spin manifold of dimension $4n\ge20$ with
$p_1(TM)=0$ rationally, admitting a cohomogeneity-one action of a
compact Lie group. Then $\A_2(M)=0$. In particular every Ricci-positive
String manifold of cohomogeneity one belongs to $\calD$.
In every positive dimension its $\A_2$ vanishes except possibly in
dimension $16$, where it equals the signature.
\end{prop}
\begin{proof}
Pass to the identity component and divide out the ineffective
kernel, preserving cohomogeneity. In odd cohomogeneity, principal
and exceptional orbits are odd-dimensional, so a maximal torus
$T$ fixes points only on full-rank singular orbits $G/K$.
Here these points are isolated. Orbit weights are nonzero and
a fixed vector in the slice $V$ would give a full-rank principal
orbit by transitivity of $K^0$ on its unit sphere \cite{dkc1},
Section~2. We use a single generic circle in $T$ for all orbits.

\paragraph{Homogeneous factors.}
Up to covers, $G$ is a torus times simple groups $G_i$, and
$T\subset K^0$ gives the same splitting with connected full-rank
subgroups $K_i\subseteq G_i$, since the roots of $K$ form a
subsystem of the roots of $G$.
Suppose $K_i$ acts trivially on $V$. Then $G_i/K_i$ has positive
dimension by effectiveness. On the product cover $G/K^0$ both the
normal bundle and the other orbit directions come from the remaining
factors. Hence $TM$ pulls back on $G_i/K_i$ to its tangent bundle
plus a trivial bundle, making this factor Spin with rational $p_1=0$.

Every torus fixed point lifts to $[K:K^0]$ fixed points since $T$
is connected. On $G/K^0$ the product orientation of the pulled-back
tangent bundle differs from the given orientation by a constant sign.
After a common double cover of the circle if needed, the fixed point
expressions multiply under this oriented splitting. Summing first
over the fixed points of $G_i/K_i$ factors out its unreduced
equivariant Dirac series, constant by rigidity and starting in
order at least two by \sect{homfibres}. Divide the sum on the cover
by $[K:K^0]$. Through order two only the untwisted term of the
remaining weights can contribute. It tends to zero in every generic
direction since the slice remains.

\paragraph{The quadratic relation.}
Otherwise every $K_i$ acts nontrivially on $V$.
For a group $L$ let $Q_L$ be the sum of the squares of its
positive roots. Let $Q_V$ be the sum of the squares of the slice
weights, one per opposite pair. Restrict all forms to the torus of
$G'=\prod_iG_i$. The orbit contributes $\sum_i(Q_{G_i}-Q_{K_i})$,
so subtracting the total tangent form of Lemma~\ref{equivform}
from $\sum_i Q_{G_i}$ gives
\begin{equation}\label{cohomone:form}
             \sum_i Q_{K_i}-Q_V\ \in\ H^4(BG';\Q).
\end{equation}
This form is scalar on each simple factor and has no mixed terms.

We exhibit a single $x\in\mathfrak t$ depending only on $G$ and
the choice of root coordinates such that, at every remaining fixed
point including all Weyl translates, the absolute tangent weights
$a_j(x)$ of $(\mathfrak g/\mathfrak k)\oplus V$ satisfy
\[
                 \max_j a_j(x)\le1,\qquad \sum_j a_j(x)>4 .
\]
Here $d=\dim(G/K)+\dim V\ge20$, and $\dim V$ is even and at least two.
The argument uses only these dimension bounds, the transitivity of
$K^0$ on the unit sphere of $V$, the nontriviality of each $K_i$
on $V$ and the Weyl invariance in \eqref{cohomone:form}. In particular
the direction will work simultaneously for all such pairs $(K,V)$.
This uniformity lets us perturb the direction to a single circle
after checking the strict inequality of Lemma~\ref{weightgrowth}.

\smallskip\noindent\emph{The slice action.}
Call a simple summand of the isotropy algebra \emph{active} if
it acts nontrivially on $V$.

Apply the classification of transitive linear sphere actions
\cite{Kra03}, Theorem~6.1, to the image of $K^0$ on $V$
(see also \cite{dkc1}, Theorem~2.1). For odd spheres this gives
the following list up to covers and automorphisms. On each active
simple summand $L$, normalize long roots to squared length two.
The coefficients are $h^\vee_L$ and the sum of the squares of
the slice weights, one per opposite pair, in this normalization.
\[
\begin{array}{llcc}
 L&\text{slice action}&Q_L&Q_V\\ \hline
 \mathfrak{so}(2s),\ s\ge3&\text{vector}&2s-2&1\\
 \mathfrak{su}(s)&\text{standard complex}&s&1\\
 \mathfrak{sp}(s)&\text{standard quaternionic}&s+1&1\\
 \mathfrak{so}(7),\ \mathfrak{so}(9)&\text{spin}&5,\,7&1,\,2\\
 \mathfrak{sp}(1)&\text{right multiplication on }\mathbb H^s&2&s
\end{array}
\]
The unitary and symplectic actions allow a scalar circle.
The latter also permits a right $\mathrm{Sp}(1)$ instead, giving
$\mathrm{SO}(4)$ at $s=1$. A circle alone acts on $\C$.

Call the simple algebra in the first four rows the principal slice
algebra. For $\mathrm{SO}(4)$ either $A_1$ can play this role.
On its ambient factor \eqref{cohomone:form} is positive definite,
so $K_i$ has no centre of positive dimension and cannot contain
the right $\mathfrak{sp}(1)$ for $s\ge2$. In a separate factor
the right action gives negative form for $s>2$, forcing rank one.
For $s=2$ the form is zero, allowing just one $A_1$ and a torus.
A factor acting only by scalars has toral isotropy of rank one,
since the negative square of a nonzero character is invariant.
Two such factors would give a mixed term, leaving at most two
simple factors in all. A circle slice alone gives $d\le4$.

\smallskip\noindent\phantomsection\label{halfroot}\emph{Half roots.}
Suppose a root $\alpha$ is twice a weight. Then $\langle\alpha,\beta^\vee\rangle$ is even
for every root $\beta$. Move $\alpha$ to a simple root. The Cartan
matrices leave only $A_1$ or the long simple root of $C_l$,
including $C_2$ \cite{Bourbaki}, Chapter~VI. Indeed, in rank
greater than one the node must be long and incident only to a
double edge.

Apply this to either symplectic summand acting on $\HH^s$ for
$s\ge2$. When both occur they lie in different ambient factors.
Pull the slice representation of the full torus of $K_i$ back to
the maximal torus of the simply connected cover of $G_i$. Its weights
are therefore integral ambient weights, even for disconnected $K$.
On the principal factor there is no central character. On the right
the connected centre of $K_i$ acts trivially since its image lies
in the finite centre of $\Sp(s)\cdot\Sp(1)$. On either factor
the restricted weights are the standard symplectic weights
$\pm e_j$, with doubles $\pm2e_j$ in the root system of $K_i$
and hence of $G_i$. In particular a $B_2$ block acting by its spin
representation cannot occur inside a larger $B_l$.\par
\smallskip\noindent\phantomsection\label{common:direction}\emph{A common torus direction.}
Set $x=0$ on the centre and rank-one factors. For each ambient
simple factor of higher rank use the following coordinates
\cite{Bourbaki}, with long roots of squared length two. Use $C_2$
coordinates for $B_2\cong C_2$ and $A_3$ coordinates for
$D_3\cong A_3$.
\[
\begin{array}{cl}
 G_i& x_i \\ \hline
 A_{l-1}&\lfloor l/2\rfloor\text{ ones and the rest zeros, minus their mean}\\
 B_l,\,C_l,\,D_l&(1/2,\,\ldots,\,1/2)\\
 G_2&(2/3,\,-1/3,\,-1/3)\quad(\text{long roots }e_i-e_j,\ \text{short }\pm e_i)\\
 F_4&e_1\quad(\text{short roots }\pm e_i,\;(\pm e_1\pm e_2\pm e_3\pm e_4)/2)\\
 E_6,\,E_7&\text{minuscule coweight of squared length }4/3,\,3/2\text{ respectively}\\
 E_8&\text{half a root}
\end{array}
\]
The coordinates for $B$, $C$, $D$ give the values $e_i(x)$.
All roots evaluate in $[-1,1]$. Scalar characters vanish at $x$
by the rank-one restriction above. The special unitary weights
have mean zero and differences bounded by one. Symplectic weights, including those on the right,
have absolute value at most $1/2$ since their doubles are roots,
so a left weight plus a right weight has absolute value at most one.
For the orthogonal algebras both $e_i+e_j$ and $e_i-e_j$ are
roots, so $|e_i(x)|+|e_j(x)|\le1$ for $i\ne j$, bounding the
vector weights and also the half sums in ranks three and four.
This proves the upper bound for each weight.

Write $b$ for the coefficient of \eqref{cohomone:form} on the
ambient factor $G_i$ containing the principal slice algebra.
For each simple isotropy summand in $G_i$ subtract the slice
coefficient from $h^\vee_L$ (subtract zero if inactive) and
multiply by the ratio of subsystem to ambient squared long-root
lengths. Each must give the same $b$.

\smallskip\noindent\emph{Exceptional principal factor.}
Since $0\le a_j(x)\le1$, we have
\[
 \sum_j a_j(x)\ \ge\ \sum_j a_j(x)^2
 \ \ge\ (h^\vee_{G_i}-b)\|x_i\|^2 .
\]

For $E_6$, $E_7$, $E_8$ we have $b\le7$, $b\le12$, $b\le14$,
respectively, giving
lower bounds $20/3$, $9$, $8$. Indeed the sphere list forces a proper
full-rank simply laced semisimple subsystem. If reducible use a
summand of at most half the rank, otherwise use $A$, $D$.
A full-rank $D_6$ in $E_6$ would give a squared lattice index
$4/3$, which is impossible.

For $F_4$ a reducible or simply laced short-root subsystem gives
$b\le3$. A $C_4$ subsystem would contain all $24$ short roots,
which generate $F_4$ under root addition, contradicting closure.
For $A_4$, $D_4$, $B_4$ the table gives $b\le5$, with equality
only for $D_4$ or $B_4$ containing all the long roots. The squared
sum is therefore at least four. In the equality case at most four of the
eight short-root pairs with absolute weight $1/2$ are in the
subsystem, giving strict inequality for the absolute sum.

For $G_2$, $A_1+A_1$ gives incompatible coefficients, one or two
on the long factor and at most $2/3$ on the short.
The other possibility $A_2$ gives three complementary pairs, three
slice pairs and at most one extra scalar orbital pair, too few.

\smallskip\noindent\emph{Classical principal factor.}
For $\mathrm{SO}(4)$ choose either side as principal, preferring
an ambient factor of rank at least two. We may assume this rank bound.
A rank-one principal factor alone gives at most two slice pairs
and at most one additional orbital pair from a scalar action.
Two rank-one factors acting through $\mathrm{SO}(4)$ give just
two slice pairs.

In $A_{l-1}$ a full-rank semisimple subsystem is the full system.
The vector slice of $\mathfrak{so}(6)$ is too small. A standard
unitary slice has $l$ normal pairs and at most one extra orbital
pair, so $l\ge9$. Its absolute sum is
$2\lfloor l/2\rfloor\lceil l/2\rceil/l\ge40/9$.

In $B$, $C$, $D$ full-rank semisimple closed subsystems split into
coordinate blocks of type $C$ in $C$, type $D$ in $D$, and type
$D$ with at most one $B$ in $B$. To see this, join indices
occurring in the same root. After sign changes along a spanning tree, reflections
give all differences in each component. Full rank requires a sum
or single-coordinate root too, giving all sums. Root addition
forces long single-coordinate roots in $C$ and places all short
$B$ roots in one block.

Consider the spin slices of $B_3,B_4$ and the half-spin slices
of $D_3,D_4$, including the standard $\mathrm{SU}(4)$ action via
$D_3=A_3$. Let $I$ be the coordinates of the active block. The
other blocks in this factor act trivially since its isotropy
algebra is semisimple and only one simple summand acts on these
slices. As in the \hyperref[halfroot]{half-root test}, a slice weight
restricts to an integral ambient weight
$\lambda=\tfrac12\sum_{i\in I}\epsilon_i e_i$, $\epsilon_i=\pm1$. For $i\in I$ and $j\notin I$
we would have $\langle\lambda,(e_i-e_j)^\vee\rangle=\pm1/2$.
Hence the block uses all coordinates. The $B_3,B_4$ slices give
$4,8$ normal pairs, respectively, and no orbital pairs.
Each $D_t$ slice gives four normal pairs and at most $t$ orbital
pairs from $D_t\subset B_t$. Only $D_3$ allows a further scalar
orbital pair. All totals are at most eight, whereas $d/2\ge10$.

For a principal $A_1$ we may assume all ambient factors are
classical, since for $\mathrm{SO}(4)$ we can choose an exceptional
factor first if present. An active $C_1$ or $B_1$ gives $b=1$ or
$1/2$, respectively. Neither admits an inactive block in its
ambient system, since the inactive coefficients for $C_t$, $D_t$,
$B_t$ are $t+1$, $2t-2$, $2t-1$. If one summand of $D_2$ is
active, so is the other, since otherwise the coefficients are
one and two. Only an inactive $B_1$ can then be added. A single
active $A_1$ in a factor therefore forces rank one. Two in the same factor give at most
six orbital pairs (for $D_2+B_1$ in $B_3$) and two slice pairs.
All these cases have $d<20$.

It remains to count vector slices on $D$ blocks and standard
quaternionic slices on $C$ blocks. Between distinct blocks the
two complementary roots $e_i+e_j$, $e_i-e_j$ contribute one in
total, and each missing single-coordinate root at least $1/2$.
The absolute sum is therefore at least half the number of orbital
pairs. The same bound holds for the slice since $|e_i(x)|=1/2$.
Right multiplication preserves this lower bound since
$|a+b|+|a-b|\ge2|a|$. Scalar characters vanish at $x$.

A second factor of rank one contributes at most one orbital pair.
In higher rank only the right $\Sp(1)$ of an $\Sp(2)$ slice remains.
By the \hyperref[halfroot]{half-root test} its ambient factor is
$C_l$ and the unique isotropy root pair is long. At $x_i$ the
absolute sum on all positive roots is $\binom l2+l$. Removing
the long root leaves $l(l+1)/2-1\ge(l^2-1)/2$, at least half
the number of orbital pairs.

Allowing a loss of $1/2$ for a rank-one second factor gives an
absolute sum of at least $d/4-1/2>4$ on the $d/2$ pairs.

\smallskip\noindent\emph{Conclusion.}
Since $2(a_1+a_2)\le4$, \eqref{extra:weights} holds strictly.
A small generic rational perturbation preserves it at all these points and avoids the Lie
algebras of all proper torus stabilizers, of which there are finitely
many by compactness and the slice theorem. Rescaling gives a circle
with the same fixed set as $T$.
The remaining fixed point terms tend to
zero through order two by Lemma~\ref{weightgrowth}.
Rigidity gives $\A_2=0$. For a String manifold of cohomogeneity
one, $\W=0$ by \cite{D}, Theorem~2.5, if the derived group
is nontrivial. Otherwise the effective connected group is a torus
of rank $\dim M-1$ since its principal isotropy is trivial.
In dimensions $4n>0$ this exceeds $\dim M/2$, so there is no
fixed point and localization gives $\W=0$ as well.
Below dimension $16$ the Witten genus is injective. In dimension
$16$ its kernel is generated by the Cayley plane, on which
$\A_2=\sigma=1$. Now use \mainresult{} and \resultB{}.
\end{proof}

\subsection{Isolated singular orbits and two quotient constructions}\label{isolated}

The same localization argument applies to a class of actions
of higher cohomogeneity studied by Bechtluft-Sachs and Wraith
\cite{isolTop,isolCurv} and Wraith \cite{isolMany}.

\begin{cor}\label{isolbound}
Let a compact connected Lie group act effectively with odd
cohomogeneity greater than one and only finitely many nonprincipal
orbits on a closed connected String manifold $M^{4n}$.
Then $\W(M)=0$, and $\A_2(M)=0$ except in dimension $16$, where
$\A_2(M)=\sigma(M)$. In particular $[M]\in\calD$.
\end{cor}
\begin{proof}
As in Proposition~\ref{cohomone:bound}, only full-rank singular
orbits contribute. On a punctured normal slice all stabilizers
are conjugate in $G$. Each contains a principal slice stabilizer
up to conjugacy in the isotropy group, hence equals it by dimension
and component count. The free sphere actions in \cite{isolTop},
Corollary~10, p.~3285, leave as effective connected slice group
a scalar circle on $\C^s$ or $\mathrm{Sp}(1)$ on $\HH^s$, $s\ge2$.
The normalizer of $\mathrm U(1)$ in $\mathrm{SU}(2)$ restricts to
a circle and a finite group gives an exceptional orbit.
The fixed points are therefore isolated.

For a torus, localization kills all Pontryagin numbers. Indeed,
if there is a fixed point, faithfulness forces a circle and all
absolute weights are one. Each number is then proportional to the
sum of orientation signs, zero by localization of the unit.
For a group with nontrivial semisimple part, $\W=0$ by \cite{D},
Theorem~2.5. As before assume $4n\ge20$ and remove homogeneous factors.

For a circle slice \eqref{cohomone:form} forces a single simple
ambient factor of rank one with toral isotropy, by the mixed
terms and the negative scalar in the quadratic relation. The Lie
algebra of the centre acts faithfully on the slice since it acts
trivially along the orbit. If it is nonzero, take a central
direction. The orbital weight is zero, leaving at least nine
equal nonzero absolute slice weights. Otherwise a simple coroot gives orbital weight two
and equal positive integral absolute slice weights.
In the latter case the largest two weights have sum at most
three times the common absolute slice weight. Thus both choices
give \eqref{extra:weights}.

A quaternionic slice leaves just one simple factor and no connected
centre. On the active $A_1$ the coefficient of \eqref{cohomone:form}
is $2-s$ for long roots of squared length two. For $s>2$ its sign
excludes other isotropy summands and centre. The orbit is a point
and all absolute weights coincide. For $s=2$ the coefficient is
zero, leaving exactly one isotropy root pair $\pm\alpha$. The
connected centre of the isotropy acts trivially, since its image
lies in the finite centre of the effective connected slice group
$\Sp(1)$. The slice weights $\pm\alpha/2$ are therefore ambient
weights. Rank one gives just four pairs, so the \hyperref[halfroot]{half-root test} leaves $C_l$ with
$\alpha$ long. Now $2n=l^2-1+4\ge10$ forces $l\ge3$.
At the \hyperref[common:direction]{common direction}
all absolute weights are at most one. The four slice pairs
contribute $2|\alpha(x)|=2$ in place of the omitted long root,
so the total is $l(l+1)/2+1\ge7$.

These directions depend only on the ambient group, using the same
coroot for either slice in rank one without a central torus.
Generic perturbation and rigidity give $\A_2=0$.
\end{proof}

\paragraph{Quotients of Brieskorn manifolds.}
The free quotients in \cite{secST}, arXiv version, Proposition~7.2,
have dimensions $4m-2$ and $8m-4$, $m\ge2$. The former vanish
rationally by degree. For $P=W_d^{8m-1}/\mathrm{Sp}(1)$ let $U$,
$A$ be the associated quaternionic line and adjoint three-plane.
The polynomial and radius supply three trivial normal lines,
the ambient space a trivial complex line and $2m$ quaternionic
lines. Thus $TP+A+\one=2mU$ in real $K$-theory. For the underlying complex
two-plane $E$ put $u=-c_2(E)$. Then $p_1(U)=2u$ and $p_1(A)=4u$.
Hence $p_1(TP)=4(m-1)u\ne0$ since $u$ generates
$H^4(P;\Z)$ by the sphere bundle sequence.

\paragraph{Double mapping cylinders.}
In both families of Searle and Wilhelm \cite[Theorem~D]{isoSW},
the sphere bundle maps at the ends coincide. Reflection reverses
orientation, so all Pontryagin numbers vanish. Equivalently, the
double of a disk bundle bounds after rounding corners.
Their homotopy sphere examples also have zero rational class.

\section{Branched covers and further Fano families}\label{cover}
We construct $X_{32}$ and $X_{156}$ in $\calC$ admitting none of
the first five presentations in \sect{families}. For $d=32$, $156$
write $X=X_d$, $Y=Y_d$ and take
$(Y,k)=(E_6(\C)/P_1,2)$ or $(E_8(\C)/P_1,1)$, respectively,
with Bourbaki numbering and ample generator $H$. Put $h=c_1(H)$,
$c_1(Y)=Ih$. In $H^{\oplus k}$ the equations $z_i^2=s_i$ for
general sections $s_i$ of $H^2$ give a smooth cover $\pi:X\to Y$
by Bertini and transversality. It is connected since
$\pi_*\cO_X=(\cO_Y\oplus H^{-1})^{\otimes k}$ has only constant sections.
By adjunction
\begin{equation}\label{branchtan}
 T^{1,0}X=\pi^*(T^{1,0}Y+kH-kH^2),\qquad K_X=\pi^*H^{k-I}.
\end{equation}
With roots of squared length two the sum of positive root squares for
the Levi system $D_l$ is $b(Q-h^2/\|h\|^2)$ in the notation of
\sect{flagapp}. Taking traces gives $b=2(l-1)$ since there are
$l(l-1)$ positive roots. The full sums $12Q$, $30Q$ vanish on the
flag variety. Hence $p_1(Y)=bh^2/\|h\|^2=3kh^2$, using
\[
\begin{array}{c|crrrrr}
Y &\text{Levi}& b&\|h\|^2&I&\|\rho_L\|^2&\|\rho\|^2\\ \hline
Y_{32}&D_5&8&4/3&12&30&78\\
Y_{156}&D_7&12&4&23&91&620 .
\end{array}
\]
Here $\rho=\rho_L+Ih/2$ as before.
The virtual bundle on $Y$ in
\eqref{branchtan} is Spin with $p_1=0$, hence $\lambda=0$ by
the Schubert cell decomposition. Since $I>k$, $X$ is String,
Fano and Ricci-positive \cite{Y}.

Gettig \cite{G}, Theorem~4.3.15, gives $\W(X)=0$ since $b_1(Y)=0$,
a simple group acts nontrivially and the realification of $H^{\oplus k}$
has $w_2=w_2(Y)$ and $3p_1=p_1(Y)$. In the index test of \sect{flagapp},
$\pi_*\cO_X$ replaces the Koszul resolution. Its summand $H^{-i}$
of multiplicity $\binom ki$ shifts $\rho$ after the half-canonical
twist to $\rho_L+(k/2-i)h$, $0\le i\le k$. The extra weights
are $\pm h$, $\pm2h$. Take $D=k$, $m=2$ and $L_{\max}=2$.
Both cases satisfy $I>k+8$. The second test
$\|h\|^2(I^2-k^2)/4>4b+4$ reads $140/3>36$ and $528>52$,
respectively. Hence $\A=\A_1=\A_2=0$ by Borel--Weil--Bott \cite{Bot57}.

For $w$ in the Weyl orbit of $h$ put $U_w=\{\alpha\text{ a root}:(\alpha,w)>0\}$
and $e_w=\prod_{\alpha\in U_w}\alpha$. By \eqref{branchtan} and
localization \cite{AB} at any regular torus parameter on $Y$,
\[
 s_\lambda[X]=2^k\sum_w\frac{\prod_{i\in\lambda}S_i(w)}{e_w},\qquad
 S_i(w)=\sum_{\alpha\in U_w}\alpha^{2i}+k(1-4^i)w^{2i}.
\]
Similarly $\int_Y h^{\dim_\C Y}=\sum_w w^{\dim_\C Y}/e_w$.
Localization takes place on $Y$, so the branch divisors need not
be invariant.

\subsection{A bidouble cover of the Rosenfeld plane EIII}\label{cover32}
The $27$ fixed points of $Y=E_6/(\Spn(10)\cdot U(1))$ \cite{JRT}
give $\int_Y h^{16}=78$ and $s_8[Y]=-262\,548$. For example,
evaluate the simple roots at $(1,1,1,1,1,1)$ or $(1,2,3,5,7,11)$.
Substitution for all partitions without ones and \sect{fromp} give
\begin{equation}\label{e6newton}
 s_8[X]=4\big(-262\,548+2(1-2^{16})78\big)=-41\,944\,032,\qquad
 \sigma(X)=21\,900 .
\end{equation}
The vanishing of $\A$ and $\A_1$ also proves $\W(X)=0$, since the
first two coefficients suffice in weight $16$. Let $B_1,\ldots,B_4$
be the bundles of \eqref{local} with pairs $(\mathbf d,v)$
\[
 ((2^7),(0,1,1,2)),\quad ((2^3,3),(0,0,0,2)),\quad
 ((2^3,3^2),(0,0,2,2)),\quad ((2^2,4),(0,1,1,2)).
\]
Comparing the seven Newton numbers gives
\begin{equation}\label{e6class}
 3\,802\,194[X]=3\,803\,575 B_1-3\,253\,602 B_2+288\,441 B_3+587\,716 B_4 .
\end{equation}

\subsection{The double cover in dimension 156}\label{cover156}
Take $h=2e_8$ and $\rho=(0,1,2,3,4,5,6,23)$. The roots
$\pm e_i\pm e_j$ for $1\le i<j\le7$ give the Levi $D_7$, leaving
$120-42=78$ positive complementary roots. Including this $D_7$ in the $D_8$ of \sect{homfibres}
gives, after cancelling central quotients \cite{DK}, IV.35,
\[
 Q^{14}=\mathrm{SO}(16)/(\mathrm{SO}(14)\times\mathrm{SO}(2))
 \longrightarrow Y_{156}\longrightarrow
 E_8/\mathrm{HSpin}(16)=\mathrm{EVIII}.
\]

On a fixed quadric fibre $h$ is twice the vector weight, so
$H|_Q=\cO_Q(2)$. For a general section the induced quartic branch
divisor is smooth. Its double cover
has type $(2,4)$ in $\PP(1^{16},2)$, numerically the quartic
of Table~\ref{exceptions}.

For a direct check of $\W(X)=0$, the shifted weights $\lambda$ at
order $q^r$ in the index calculation satisfy
\begin{equation}\label{cover-norm}
 \|\lambda\|\le\sqrt{92}+2r+2\le\sqrt{92}+14<\|\rho\|=\sqrt{620}
 \qquad(0\le r\le6).
\end{equation}
In fact the initial weights $\rho_L\pm h/2$ have squared norm
$91+1=92$. Roots and $\pm h$ increase the norm by at most two per
power of $q$. The negative summands of weights $\pm2h$ give exterior
factors, each sign at most once per mode. Their norm is four, so
only mode one can exceed the bound, by at most two since opposite
signs cancel. Every regular integral weight has norm at least
$\|\rho\|$ by passage to the dominant chamber. Hence each term
vanishes by Borel--Weil--Bott, and the valence bound in weight
$78$ gives $\W(X)=0$. By \eqref{change}, $\deriv(X)=\A_2(X)=0$.

On the full flag the highest-root line bundle comes from the
$57$-dimensional $E_8/P_8$, so its first Chern class has zero
$78$th power. By Weyl conjugacy this holds for every root, hence
$s_{39}(TY)=0$ by injectivity of rational pullback. Thus $[X]$ is
indecomposable since
\begin{equation}\label{cover-newton}
 s_{39}[X]=2(1-2^{78})\int_Y h^{78}\ne0 .
\end{equation}

\subsection{Why neither cover is a smooth bundle}\label{nobundle}
By \eqref{branchtan}, $\chi(X)=2^k\int_Y c(TY)((1+h)/(1+2h))^k$.
The $27$ fixed points give $\chi(X_{32})=170\,460$. For $X_{156}$
use $2(1+h)/(1+2h)=1+(1+2h)^{-1}$ and the $2160$ fixed points to get
\[
 \chi(X_{156})=\sum_w\left(1+\prod_{\alpha\in U_w}
           \frac{\alpha-2w}{\alpha}\right)>10^{54}.
\]
For example, sum at $\rho$ or $(1,2,4,8,16,32,64,128)$, clearing
the common denominator given by the product of all positive roots.

For a cyclic cover $p:Z'\to Z$ given by $z^m=s$ on a smooth
projective $n$-fold with smooth ample branch divisor, $p^*$ is an isomorphism below
degree $n$ over $\Z$, $\Z/2$ and $\Q$. Indeed $R^{>0}p_*\Z=0$
and $p_*\Z/\Z=j_!\mathcal L$ for the inclusion $j:U\hookrightarrow Z$
of the complement and the permutation system modulo the diagonal.
By duality and the affine dimension bound \cite{AF},
$H_c^i(U,\mathcal L)=0$ for $i<n$, likewise with the other
coefficients. Apply this twice to the bidouble cover by transversality
and finite pullback of ampleness.

Put $n=\dim_\C X$, $x_j=b_j(X)=b_j(Y)$ for $j<n$ over $\Q$.
Suppose $F\to X\to B$ is a smooth bundle with closed connected
base and fibre of positive dimension. The universal cover of $X$
is finite by positive Ricci curvature and itself Fano. Since both
holomorphic Euler characteristics are one, multiplicativity gives
degree one (see also Kobayashi \cite{Kob}). Hence $X$ and $B$
are simply connected and $B$, $F$ are orientable. As $\chi(B)\chi(F)\ne0$, both dimensions are even
and at most $2n-2$. Rational pullback is injective since multiplying
by the vertical Euler class and integrating takes a pullback to
$\chi(F)$ times the original class. Hence $\sum_j b_j(B)\le
C:=2\sum_{j<n}x_j$ by duality, and $b_2(B)=0$ since the generator
of $H^2(X;\Q)$ has nonzero $n$th power.

In the rational Serre sequence $E_2^{0,q}=H^q(F;\Q)$ has no
incoming differentials. At most $x_q$ dimensions survive for $q<n$,
and $d_j$ out of this term has rank at most $b_j(B)b_{q+1-j}(F)$.
Setting $x_n=C$ gives by induction and duality on $F$
\begin{equation}\label{loopbound}
 b_q(F)\le u_q=x_q+\sum_{j=3}^{q+1}x_j u_{q+1-j}
 \quad(q<n),\qquad |\chi(X)|\le 2C\sum_{q<n}u_q .
\end{equation}
For $j<n$, $x_j=[t^j]\prod_{a\in A}(1-t^{2a})/\prod_{b\in B'}(1-t^{2b})$
by the Weyl degrees \cite{Borel,Bourbaki,JRT}. The recurrence gives
\[
\begin{array}{c|ccrr}
 n&A&B'&C&2\sum u_q\\ \hline
16&9,\,12&1,\,4&24&396\\
78&14,\,18,\,20,\,24,\,30&1,\,4,\,6,\,7,\,10&2098&626\,841\,342\,472
\end{array}
\]
The resulting bounds $9504$, $1.32\cdot10^{15}$ are impossible.
In particular $X_{156}\to\mathrm{EVIII}$ cannot be a submersion by
the proper submersion theorem and simple connectivity of $\mathrm{EVIII}$.

A transitive compact connected group would have connected equal-rank
isotropy since $X$ is simply connected with $\chi(X)>0$. Signs on the
$n$ complementary root pairs distinguish the Weyl chambers in an
isotropy chamber, giving $\chi(X)\le2^n$, again impossible.

\subsection{Comparison with complete intersections}\label{separate32}
Write $\mathcal P_d$ for the span of family (3) in \sect{families}.
By Proposition~\ref{prod-reduction}, modulo $J^2$ only single factors
matter, up to scale. For one such factor in real dimension $4n$
write $s_i=S_i u^{2i}$ with $u$ the hyperplane class. For the Jordan totients
$J_{2i}(k)=k^{2i}\prod_{p\mid k}(1-p^{-2i})$ the divisor sum
$\sum_{k\mid m}J_{2i}(k)=m^{2i}$ gives
\[
 S_i=2n+1-\sum_{k\ge2}J_{2i}(k)z_k,\qquad S_1=0
\]
by \eqref{sums}. Encode $z_k$ by a nondecreasing tuple with $z_k$
copies of $k$. Starting at $2n+1$, subtract $J_2(k)$ recursively
in nondecreasing order of $k$ until zero is reached. For $n=8,16,39$
the costs for $k=2,\ldots,10$ are $3,8,12,24,24,48,48,72,72$.
Larger $k$ are excluded since $J_2(11)=120$ and
$J_2(k)\ge k^2/\zeta(2)>79$ for $k\ge12$.
Let $c_k$ count weights minus degrees equal to $k$. By definition of
$z_k$, descending substitution after cancellation gives
\[
 c_k=-z_k-\sum_{\substack{k\mid m\\m>k}}c_m\quad(k>1),\qquad
 c_1=2n+1-\sum_{k>1}c_k,\qquad S_i=\sum_k c_k k^{2i}.
\]
Number the tuples lexicographically from one. In real dimension $32$
there is only $(2^3,3)$. In dimension $64$ the six tuples give, in order,
the ordinary multidegrees $(2^{11})$, $(2^6,4)$, $(2^3,3^3)$, $(2,4^2)$
and $(2^3,5)$, then $(2,2,6)$ in $\PP(1^{35},3)$.
In dimension $156$ there are $34$ tuples, $26$ ordinary. In all
other cases the following table pairs each weight $a>1$ with a
degree $d$ divisible by $a$, with the indicated multiplicity.
\[
\begin{array}{c|cccccccc}
\text{Row}&22&24&26&27&28&29&31&32\\ \hline
(a,d)&(4,8)&(2,4)&(2,4)&(2,4)&(2,4)&(2,4)&(2,4)&(2,6)\\
\text{Multiplicity}&1&2&1&4&2&3&1&2
\end{array}
\]
Use $y^{d/a}=f_d(x)$ for each pair, with separate variables $y$ and all
other equations in the weight-one variables $x$. General forms give
smooth transverse branch divisors on a smooth ordinary intersection.
The cover avoids $x=0$ and is connected since the direct image of its
structure sheaf has just one trivial summand and otherwise negative
lines. Hence every pattern has a String Fano representative.

In dimension $32$ the only pattern gives
$Z=X(2^3,3)\subset\CP^{20}$ with $\A_2(Z)=2$. Products add at most
the square of the three-quadric intersection in $\CP^{11}$, since the surviving
$r_i^0\le16$ in Proposition~\ref{prod-reduction} are $8$, $10$, $14$, $16$.
Both $\A_2|_J$ and $s_8$ kill $J^2$. Since $\A_2(X_{32})=0$
and $s_8[X_{32}]\ne0$, adjoining $[X_{32}]$ raises the rank of $\mathcal P_{32}$ modulo $J^2$
from one to two. In this dimension Proposition~\ref{ample} reduces to
projective intersections and Proposition~\ref{higherGr} adds only
cases with $s_8=0$, including $\Lambda^3U^*$ on $\mathrm{Gr}(4,9)$
by \eqref{grassloc}.

\subsection{The complete-intersection spans in dimension 156}
Let $X=X_{156}$ and write $\mathcal P_{\rm ord}$, $\mathcal P_{\rm wt}$
for the spans in one ordinary or one well-formed weighted projective
space. Of the $p_{\ge2}(39)=5170$ monomials in $R_{156}$,
$120$ have the form $x_2^a x_3^b x_i$ with $i\ge4$. This gives
the last two rows of Table~\ref{cover-ranks} by \eqref{dim},
\eqref{linearpart} and \mainresult{}.

\begin{table}[htbp]
\centering
\caption{Dimensions of subspaces of $J_{156}$ and of their images
modulo $J^2$.}\label{cover-ranks}
\smallskip
\begin{tabular}{@{}lrr@{}}
\toprule
Subspace & In $R_{156}$ & In $(J/J^2)_{156}$\\
\midrule
$\mathcal P_{\rm ord}$ & 26 & 22\\
$\mathcal P_{\rm wt}$ & 34 & 28\\
$\mathcal P_{\rm wt}+\Q[X]$ & 35 & 29\\
$\calC_{156}$ & 5162 & 119\\
$J_{156}$ & 5163 & 120\\
\bottomrule
\end{tabular}
\end{table}

Divide each complete-intersection row by $\int u^{78}$. Then
$s_\lambda$ gives $\prod_{i\in\lambda}S_i$ and \eqref{djdef} gives
$S_{39-r}F_r$ for $D_{39-r}$, where $F_r=[u^{2r}]\mathcal W_q$.
Logarithmic differentiation gives, with $a_i$ as in \sect{fromp},
\begin{equation}\label{cover-rec}
 F_0=1,\qquad F_1=0,\qquad rF_r=\sum_{i=2}^r i a_i E_{2i} S_i F_{r-i}.
\end{equation}

\paragraph{Six relations modulo $J^2$.}
Represent the normalized row by the Laurent monomial
$X^\nu=\prod_{m\ge2}X_m^{\nu_m}$ with $\nu_m=-c_m$.
By \eqref{balance}, $c_1=\sum_{m\ge2}m^2\nu_m$, so this monomial
has weight $79$ for $\deg X_m=m^2-1$. Use the derivations
and specialization
\[
 \delta_j X_m=(m^2-m^{2j})X_m,\qquad
 X_m(z)=\frac{z^{m^2-1}\sigma(mz)}{m\,\sigma(z)^{m^2}}
       =\frac{Q(z)^{m^2}}{Q(mz)},\quad Q(z)=z/\sigma(z).
\]
By \eqref{euler} and \sect{addition}, $X^\nu(u)=\mathcal W_q$.
Since $\delta_j X^\nu=S_jX^\nu$, the normalized $D_j$ is
$[z^{2(39-j)}](\delta_jX^\nu)(z)$, differentiating before specialization.

Put $U=X_6/(X_2X_3)$, $R_0=32X_2^3X_4-27X_3^3$ and
\[
 R_1=R_0-5X_5,\quad R_2=R_0-4X_4^2/X_2^2-U,\qquad
 M_1=X_2^5 X_3^2,\quad M_2=X_3^2 X_4 .
\]
For $\psi_m=\sigma(mz)/\sigma(z)^{m^2}$ the addition identity of
\sect{addition} at $(a,b,c,d)=(3z,2z,z,0)$ and $(4z,2z,z,0)$ gives
\[
 \psi_5=\psi_2^3\psi_4-\psi_3^3,\qquad
 \psi_2\psi_6=\psi_3(\psi_2^2\psi_5-\psi_4^2).
\]
Substituting $\psi_m=mz^{1-m^2}X_m(z)$ gives $R_1(z)=R_2(z)=0$.
By the product rule all $D_j$ therefore vanish on the six combinations
\[
                M_i(R_1^2,\,R_1R_2,\,R_2^2)\qquad(i=1,2).
\]
Every term is an enumerated row. Its weight is $31+2\cdot24=79$
and $z_k=\sum_{k\mid m}\nu_m\ge0$ for $k>1$, since the two factors
with negative exponents, $X_4^2/X_2^2$ and $U$, contribute the tuples
$(4,4)$ and $(6)$. On the columns $M_i(X_5^2,X_5U,U^2)$,
namely rows $18$--$20$ and $30$--$32$ of the enumeration, the
coefficient matrix is $\operatorname{diag}(25,5,1,25,5,1)$.
This proves independence of the relations. The first four use only
ordinary rows, as $M_1$ clears all denominators and $M_2 R_1^2$
is polynomial. By \eqref{djiso} the combinations lie in $J^2$.

\subsection{Separation of the double cover in dimension 156}
Use the $29$ columns $d_{39-r}$ for $r=0,2,3,\ldots,29$.
Take the normalized rows $1$--$17$, $21$--$29$, $33$, $34$ with
entries $S_{39-r}F_r(0)$ and append the unscaled row
\[
 d_{39-r}(X)=2\sum_{w\in W(E_8)h}
       \frac{S_{39-r}(w)F_r(0;S(w))}{e_w}.
\]
Here \eqref{cover-rec} uses the $S_i(w)$ for $i\ge2$, since $s_1$
vanishes in ordinary cohomology before lifting equivariantly.
For both choices of torus parameter in \sect{nobundle} the determinant is $441$
modulo $1009$ and $786$ modulo $1013$, with unit denominators.
These residues can be computed by \eqref{cover-rec} with $E_{2i}=1$
and ordinary elimination over the prime fields.
Since the minor contains $22$ ordinary rows, the six relations
give equality in all rank bounds in the last column of
Table~\ref{cover-ranks}. In particular
$[X]\in\calC_{156}\setminus(\mathcal P_{156}+(J^2)_{156})$.

\paragraph{Independence modulo $J^3$.}
Test the six combinations on
\[
 s_i s_{39-i}\quad\text{and}\quad s_2s_i s_{37-i},\qquad i=4,5,6 .
\]
These functionals kill $J^3$ since each of three factors in $J$
must receive at least one Newton class by additivity and none can
receive $s_2$ alone as $J_8=0$. On a normalized row, apply the
corresponding derivations and then set all $X_m=1$.

Let $A_n$ have entries $(\delta_i\delta_{n-i}P)(1)$ with rows
$P=R_1^2,R_1R_2,R_2^2$ and columns $i=4,5,6$. Write
$r_j=(\delta_j R_1)(1)$, $t_j=(\delta_j R_2)(1)$ and $k=n-i$.
Since $R_1(1)=R_2(1)=0$, the column is
$(2r_ir_k,r_it_k+t_ir_k,2t_it_k)^{\rm t}$. Modulo $1009$ this gives
\[
 A_{39}\equiv\begin{pmatrix}178&596&45\\569&376&35\\169&129&146\end{pmatrix},
 \qquad
 A_{37}\equiv\begin{pmatrix}817&0&814\\267&84&600\\78&336&435\end{pmatrix}.
\]
Now $M_1(1)=M_2(1)=1$, $r_2=t_2=0$ and
$(\delta_2(M_2-M_1))(1)=-180$. Subtracting the first three rows
of the evaluation matrix from the last three therefore gives a block
upper triangular matrix with diagonal blocks $A_{39}$ and
$-180 A_{37}$. Its determinant is
$869\cdot287\cdot(-180)^3\equiv573\pmod{1009}$.
Together with the preceding minor and the six nonzero pivot
coefficients, this proves independence of all $34$ rows and $X$
in $J/J^3$, giving the remaining ranks. Exact elimination using
\eqref{cover-rec} through $q^{\lfloor r/6\rfloor}$ for $0\le r\le35$
checks the ranks modulo $J^2$ independently for the complete
intersections (\texttt{String\_span\_156.py}).

Outside projective reductions, the classical list of
Proposition~\ref{ample} and the single-block families of
Proposition~\ref{higherGr} in complex dimension $78$ would require
$k^2=80$, $3k(k\pm1)/2=79$, $k(k\pm1)/2\in\{79,82\}$,
$2k^2=78$ or $2k^2\pm3k=78$, all impossible. The only larger
exceptional candidate $E_8/P_2$ allows just a hyperplane of
dimension $91$. The exterior cube gives dimension $16$ and opposite
blocks have zero Pontryagin numbers. This completes the exclusion
of the first five families for both covers.

\subsection{Successive covers and complete intersections}\label{towers}
Start from a rational homogeneous space $Y$ of Picard number one.
Take smooth transverse intersections of ample divisors and cyclic
covers $z^m=s$, $m\ge2$, with smooth ample branch divisors in any
order, allowing repetitions and requiring at least one step. If
the final $X$ is String of real dimension $4n\ge16$, then
$[X]\in\calD_{4n}$. Every nonzero $\A_2$ already occurs in
Propositions~\ref{weighted} and~\ref{ample}.

At each step pullback is an isomorphism below the new complex
dimension, integrally and modulo two. For covers see \sect{nobundle}.
The complement of an intersection of $r$ ample divisors in an $N$-fold
has an $r$-set affine cover with affine intersections. Its cohomology
vanishes above $N+r-1$ by \cite{AF} and Mayer--Vietoris, giving the
claim by duality. Since $H^1=0$ and $H^2=\Z h$, the exponential
sequence shows that $H$ still generates the Picard group.

For $r$ divisors of degrees $d_i$ and covers of degrees $m_j$ with
root lines $H^{l_j}$, adjunction and injectivity in degree four
give for $f:X\to Y$
\begin{align*}
 T^{1,0}X&=f^*\left(T^{1,0}Y-\sum_i H^{d_i}
                +\sum_j(H^{l_j}-H^{m_j l_j})\right),\\
 f_*[X]&=\prod_i d_i\prod_j m_j\,h^r\cap[Y],\qquad
 p_1(TY)=a h^2,\qquad
 a=\sum_i d_i^2+\sum_j(m_j^2-1)l_j^2 .
\end{align*}
Whenever $d_i=l_j$, replace this divisor and cover numerically by
a divisor of degree $m_j l_j$. If all covers cancel, a general
intersection of the resulting degrees is Spin by parity and String
by weak Lefschetz and the Schubert cells of $Y$. Its Pontryagin numbers agree
with those of $X$, so Proposition~\ref{ample} applies.

For projective space or a quadric each cover adds a variable
of weight $l_j$ and an equation of degree $m_jl_j$. Sections lift to
weighted polynomials since the graded complete intersection ring has
depth at least two at the irrelevant ideal. The monic equations
exclude simultaneous vanishing of the original coordinates, so
Propositions~\ref{vanish} and~\ref{weighted} apply.

Otherwise a surviving cover forces $a\ge3$. By \sect{flagapp} this
leaves the spinor varieties ($a=4$), four entries in the $E_7$, $E_8$
table and $F_4/P_4$, $E_6/P_1$ (or $E_6/P_6$), $E_6/P_2$ with
$(\dim_\C Y,a)=(15,5)$, $(16,6)$, $(21,3)$, respectively.
Here $(b,\|h\|^2)=(5,1)$, $(8,4/3)$, $(6,2)$ for long roots of
squared length two. In $F_4$ node $1$ gives $a=2$ and nodes $2$,
$3$ have unequal Levi scalars. Since $a\le9$, each $l_j=1$ and
$m_j=2$ or $3$. After cancellation each $d_i\ge2$, leaving only
the mixed sum $4+3=7$, absent here. For covers alone, $\dim_\C Y$
must be even, leaving two double covers of EIII or one of $E_8/P_1$.
Even for successive equations the Pontryagin numbers agree with
\sects\ref{cover32} and~\ref{cover156}, so $\W=\A_2=0$.

\paragraph{Fano ambient varieties.}
For a nonempty String complete intersection $X$ of positive
codimension in a Fano $N$-fold $M$ of Picard number one, Wiemeler
\cite{W}, Corollary~1.3, gives $\W(X)=0$ under its action hypotheses.
In real dimension $4n\ge16$, Lefschetz and adjunction \cite{W},
Lemmas~5.6--5.7, give $2\ch_2(T^{1,0}M)=p_1(TM)=(\sum_i d_i^2)h^2$,
so $M$ is $2$-Fano. For index at least $N-2$ and all families
surveyed in \cite{ACH}, Section~4, we obtain $[X]\in\calD_{4n}$
without an action hypothesis. In the weighted case we assume that
$M$ admits a smooth well-formed weighted complete-intersection
presentation as in \sect{wci}. Well-formedness of the ambient
space alone would not justify the use of \cite{PS}, Proposition~2.11.

Indeed for index $\ge N-2$ and $N\ge9$, \cite{AC}, Section~2, leaves
ordinary or weighted complete intersections and linear sections of
the spinor tenfold. In the latter case squared degree sum four
gives complex dimension nine or six. For smooth well-formed weighted
intersections of dimension at least three, $\OO_M(1)$ generates
$\operatorname{Pic}(M)$ by \cite{PS}, Corollary~2.14, and Okada
\cite{Okada}, Remark~4.2. The graded ring argument therefore
reduces to Table~\ref{exceptions}.

This also handles the weighted examples in \cite{ACH}, and the
homogeneous cases and their linear sections were treated above.
Of the two nonhomogeneous horospherical cases \cite{ACH}, Theorem~4.1,
one is a hyperplane section of the spinor tenfold. The other,
$M=\mathrm{IGr}(m,6k+1)$, $m=2k+1$, $k\ge1$, is cut out on
$\mathrm{Gr}(m,6k+1)$ by a general section of $\Lambda^2 U^*$.
Lines in a fixed isotropic $(m+1)$-plane show that the Pl\"ucker
class is primitive. Subtracting $p_1(\Lambda^2 U^*)$ in the table
of Proposition~\ref{higherGr} gives
$p_1(TM)=((6k+3-3m)p_1(U^*)+h^2)|_M=h^2|_M$.
Only a hyperplane is possible. It has the Pontryagin numbers
of $(P,H)$ there and complex dimension $3k(2k+1)-1$, even precisely
for odd $k$. Hence $\W=0$ and $\A_2=2$ for $k=1$ (real dimension
$16$), $\A_2=0$ for odd $k\ge3$.

For other targets in Wiemeler's corollary set
$B=T^{1,0}M+\Omega_M^1$, $U=\sum_i(H^{d_i}+H^{-d_i})$ and
$K_M=H^{-I}$. As in \eqref{towerchi},
\[
 \A_2(X)=\chi\left(M,H^{(\sum d_i-I)/2}\prod_i(1-H^{-d_i})
             \left(\Lambda^2 B-BU+\Sym^2 U\right)\right).
\]
The exponent is integral by Spin and Lefschetz. Only the Hilbert
polynomials of $\OO_M$, $B$, $\Lambda^2B$ are needed, and the $p_1$
identity alone does not evaluate them in this argument.

\section{The Rosenfeld plane EVI and its twistor space}\label{evi}

Every map from a closed String $64$-manifold to the quaternionic
Rosenfeld plane $Y=\mathrm{EVI}=E_7/(\Spn(12)\cdot\mathrm{Sp}(1))$
has degree divisible by three. A linear section of the twistor space
of $Y$ yields nineteen Cayley plane bundles whose classes form a
basis of $(J/J^2)_{64}$. The first eighteen are Ricci-positive.

\subsection{Characteristic numbers of EVI}\label{evinumbers}
Reducing $\mathrm{Sp}(1)$ to its circle gives the twistor fibration
$\CP^1\to Z=E_7(\C)/P_1\xrightarrow{r}Y$ (see Salamon \cite{Sal}). The highest
root $\theta=(2,2,3,4,3,2,1)=\omega_1$ gives the isotropy
$A_1$ with perpendicular subsystem $D_6$. Thus the vertical
tangent line is the ample generator $H$, of fibre degree two.
Use the induced orientation on $Y$ and put $\ell=c_1(H)$.
Besides $\theta$ the positive complementary roots are the $32$
roots with $(\alpha,\theta)=1$, paired by $\alpha\mapsto\theta-\alpha$.
Thus $\dim_\C Z=33$, $c_1(Z)=17\ell$. By \sect{flagapp} and
the Schubert cell decomposition we have integrally
\begin{equation}\label{evip}
 p_1(TZ)=5\ell^2,\qquad r^*x=4\ell^2,\qquad x=p_1(TY).
\end{equation}
In particular $x^2\ne0$. Since pullback is injective on
$H^2(-;\Z/2)$ and $r^*w_2(Y)=16\ell\bmod2$, $Y$ is Spin.
The simple roots $1$, $3$ give an $A_2$ orbit $P\simeq\CP^2$ with
$H|_P=\cO(1)$ by restriction of the fundamental weight. Hence
\begin{equation}\label{evicycle}
             b=r_*[P]\in H_4(Y;\Z),\qquad \langle x,b\rangle=4 .
\end{equation}

At the $126$ fixed points of $Z$ the vertical weights $\xi$ are
the roots of $E_7$. Put $U_\xi=\{\alpha:(\alpha,\xi)=1\}$,
$S_j(\xi)=\sum_{\alpha\in U_\xi}\alpha^{2j}$ and
$e_\xi=\prod_{\alpha\in U_\xi}\alpha$. Since $r_!(\ell/2)=1$,
pullback followed by multiplication by $\ell/2$ cancels $\xi$
in the Euler denominator $\xi e_\xi$. Thus for $\mu$ a partition
of $16$, allowing ones,
\begin{equation}\label{evinums}
 s_\mu[Y]=\frac12\sum_\xi\frac{\prod_{j\in\mu}S_j(\xi)}{e_\xi},
 \qquad
 \W(Y)=\frac12\sum_\xi
 \frac{[t^{16}]\exp(\sum_{j=1}^{16}a_jE_{2j}S_j(\xi)t^j)}{e_\xi}.
\end{equation}
Here \sect{fromp} must include $E_2$ since $x\ne0$.
For instance, localization and \eqref{evip} give
\[
 \int_Z\ell^{33}=\sum_\xi\xi^{32}/e_\xi=141\,430\,680,\quad
 s_{16}[Y]=-282\,861\,360,\quad
 \int_Y x^{16}=2^{31}\int_Z\ell^{33}.
\]
The $231$
Newton numbers give $\sigma(Y)=7$, and $\chi(Y)=63$.
By Hirzebruch--Slodowy \cite{secHS}, Theorem~2.3 and (9),
$\Phi_q(Y)=7q^8$ since $Y$ is homogeneous and Spin. Thus by
\eqref{unred} and \eqref{evinums}
\begin{equation}\label{eviw}
 \A(Y)=\A_1(Y)=\A_2(Y)=0,\qquad
 \W(Y)=3q^8-192q^9-15\,462q^{10}+O(q^{11}).
\end{equation}
This series cannot be modular of weight $32$ since $8>32/12$.

\subsection{Maps and branched covers in dimension 64}\label{evidegree}
The isotropy has fundamental group $\Z/2$, so $Y$ is simply
connected with $\pi_2(Y)=\Z/2$ and $H^2(Y;\Z)=0$.
Also $H^4(Y;\Q)=\Q x$ by \cite{JRT}, Theorem~8.3.1.

\paragraph{Maps of nonzero degree.}
Let $f:M^{64}\to Y$ be a map from a closed oriented manifold with
$p_1(TM)=0$ rationally. For any closed oriented
$64$-manifold $N$ and $u\in H^{60}(N;\Z/3)$ the mod-three Wu formula (\cite{DHH}, proof of Proposition~2.11) gives
$\langle\mathcal P^1u,[N]\rangle=\langle p_1(TN)u,[N]\rangle$.

Put $\beta=\mathrm{PD}_Y(b)$ with $b$ as in \eqref{evicycle}. By naturality,
\[
 4\deg f\equiv\langle f^*\mathcal P^1\bar\beta,[M]\rangle
 =\langle\mathcal P^1 f^*\bar\beta,[M]\rangle
 \equiv\langle p_1(TM)f^*\beta,[M]\rangle=0\pmod 3
\]
since $p_1(TM)=0$ rationally and $\beta$ is integral. Thus $3\mid\deg f$, excluding
String covers of degree $2^k$ even with singular branch image.

\paragraph{Smooth embedded branch locus.}
Under the same hypothesis on $M$, suppose $f$ is a branched cover
with smooth embedded branch locus of codimension two and local power
models as in \cite{Viro}, Section~1.1, allowing regular sheets,
several branch components and nonorientable normal bundles.
Off the branch locus we have $f^*x=p_1(TM)$, so transfer for the covering
gives $x=0$ there rationally. The Thom sequence expresses
$x$ as a sum of Gysin images from the branch components with normal
orientation coefficients. Since $x^2\ne0$, the projection formula
gives a component $j:D\hookrightarrow Y$ with $j^*x\ne0$. Thus
$j^*$ is injective on $H^4(Y;\Q)$.

Choose a component of $f^{-1}(D)$ with covering map $g$ onto $D$
and normal degree $m\ge1$. Write $\nu'$ and $\nu$ for the two normal
bundles. The induced map of normal circles has fibre degree $m$
up to sign. By transgression $m e(\nu')=\pm g^*e(\nu)$ with
orientation coefficients. Restricting the tangent bundles gives
\[
 0=g^*p_1(TD)+e(\nu')^2
  =g^*\!\left(j^*x-(1-m^{-2})e(\nu)^2\right).
\]
The injectivity of $g^*$ over $\Q$ and self-intersection give
$j^*x=(1-m^{-2})j^*j_!e(\nu)$. Thus $m>1$ and
$x=(1-m^{-2})j_!e(\nu)$ rationally. The class $j_!e(\nu)$ is
integral since the orientation twists cancel. Pairing with $b$
gives $(m^2-1)\mid 4m^2$, hence $(m^2-1)\mid4$, which is impossible.
The two arguments leave open singular branch images in degrees
divisible by three.

\paragraph{Hypersurfaces in the twistor space.}
Every complex line bundle on $Y$ is trivial since $H^2(Y;\Z)=0$.
On $Z$ even a hypersurface followed by independent cyclic covers
cannot give $p_1=0$. More generally, take a nonempty compact
transverse zero locus of $k+1$ holomorphic polynomial equations of
positive degrees $b_1\le\cdots\le b_{k+1}$ in
$\bigoplus_{i=1}^k H^{a_i}$ over $Z$, with $1\le a_1\le\cdots\le a_k$.
An equation valued in $H^b$ contains only monomials of weight
at most $b$ by negativity. Fibres are compact affine varieties,
hence finite. Fixing the first $i-1$ variables at a solution leaves
$k-i+1$ variables, so at least that many equations must involve
them by the dimension theorem. Thus $b_{i+1}\ge a_i$.
Since $H$ pulls back to an ample bundle, adjunction and \eqref{evip}
would require
\[
 5=b_1^2+\sum_{i=1}^k(b_{i+1}^2-a_i^2).
\]
No sum of differences, each zero, three or at least five, equals
$5-b_1^2$. This includes a degree-$d$ hypersurface and equations
$z_i^{m_i}=s_i$ in $H^{m_i a_i}$, for which the right hand side
is $d^2+\sum_i(m_i^2-1)a_i^2$.

\subsection{Cayley plane bundles over covers of one linear section}\label{evibundles}
Fix a smooth intersection $T$ of nine general hyperplanes in $Z$.
It has complex dimension $24$, $c_1(T)=8\ell$ and $p_1(T)=-4\ell^2$
by \eqref{evip}. Encode cyclic covers of $T$ by words in
\[
 A=(3,\,1),\qquad B=(2,\,2),\qquad C=(3,\,2),\qquad D=(2,\,4).
\]
For each letter $(m,a)$ of $w$ impose $z^m=s$ in a separate
copy of $H^a$ with independent general sections $s$ of $H^{ma}$.
Transversality gives a smooth cover $B_w\to T$, connected since
the direct image $\bigotimes_w(\bigoplus_{i=0}^{m-1}H^{-ia})$
of its structure sheaf has only constant sections. Put
\[
 I_w=8-\sum_w(m-1)a,\qquad L_w=4+\sum_w(m^2-1)a^2 .
\]
By adjunction the tangent bundle is stably the pullback of
$T^{1,0}Z-9H+\sum_w(H^a-H^{ma})$, with first Chern class
$I_w\ell$ and first Pontryagin class $-L_w\ell^2$. Since $I_w$ is
even and $H^4(Z;\Z)$ is free abelian, $B_w$ is Spin with
$\lambda(TB_w)=-L_w\ell^2/2$ integrally.

Take the Cayley plane bundle $X_{w,v}=P_\ell\times_{S^1}F$
over $B_w$ with $c_1(P_\ell)=\ell$ and $v\in\Z^4$ of even
coordinate sum. Its dimension is $64$ and the String condition
\eqref{cancel} holds by \sect{pairs} since $2\|v\|^2=L_w$ in
every row of Table~\ref{evitable}. For instance row 2 gives
$c_1(B_{\rm B})=6\ell$, $p_1(B_{\rm B})=-16\ell^2$,
$\lambda(B_{\rm B})=-8\ell^2$. The total space doubly covers the
bundle for $v=(0,0,2,2)$ over $T$, branching over its restriction
to a quartic. The map to $Y$ factors through $T$ and has degree zero.

\begin{table}[htbp]
\centering\small
\caption{Cayley plane bundles over covers of $T$. The four digits
are the coordinates of $v$. Row 2 is the quartic double cover
construction.}\label{evitable}
\smallskip
\begin{tabular}{@{}rlcr@{\qquad}rlcr@{\qquad}rlcr@{}}
\toprule
 & $w$ & $v$ & $I_w$ & & $w$ & $v$ & $I_w$ & & $w$ & $v$ & $I_w$\\
\midrule
1&A&0112&6&8&D&0015&4&15&AC&0233&2\\
2&B&0022&6&9&D&0134&4&16&BC&0224&2\\
3&AA&0013&4&10&AAA&0123&2&17&AD&0125&2\\
4&AB&0222&4&11&AAB&0004&2&18&BD&0044&2\\
5&BB&0123&4&12&ABB&0033&2&19&DD&0055&0\\
6&C&0033&4&13&ABB&0114&2\\
7&C&0114&4&14&BBB&0024&2\\
\bottomrule
\end{tabular}
\end{table}

By \eqref{unrestricted} and \eqref{indexidentity} we have
\begin{equation}\label{eviindices}
 \W(X_{w,v})=0,\qquad
 \A_2(X_{w,v})=\A(B_w)=
 \begin{cases}0&\text{for rows 1--18},\\2&\text{for row 19}.\end{cases}
\end{equation}
The first eighteen bases are Spin Fano and give Ricci-positive
total spaces by \cite{Y,N}. For $DD$ the canonical bundle is trivial and the direct
image is $\cO_T\oplus 2H^{-4}\oplus H^{-8}$. The middle term is acyclic
by Kodaira vanishing and negativity. Since $H^{-8}=K_T$, Serre duality
gives $\A(B_{DD})=\chi(\cO_{B_{DD}})=2$. This excludes positive
scalar curvature on the base. It leaves the Ricci curvature question
on the last total space undecided.

\subsection{The nineteen classes modulo the square of the kernel}\label{evirank}
With the weights of \eqref{evinums} write $d_w=\prod_w m$ and
$c_j=-8+\sum_w(a^{2j}-(ma)^{2j})$. The nine hyperplanes contribute
$\ell^9$ and subtract nine tangent lines. The vertical line of $r$
adds one back, accounting for $-8$. Thus for $|\mu|\le12$
\[
 H_\mu(w)=\int_{B_w}\ell^{24-2|\mu|}s_\mu(TB_w)
 =d_w\sum_\xi\frac{\xi^{32-2|\mu|}}{e_\xi}
            \prod_{j\in\mu}\big(S_j(\xi)+c_j\xi^{2j}\big).
\]
Splitting the labelled parts of a partition $\lambda$ of $16$
without ones between base and fibre as in \eqref{local} gives
\[
 s_\lambda[X_{w,v}]=
 \sum_{\substack{\lambda=\mu\sqcup\eta\\|\mu|\le12}}
 H_\mu(w)V_\eta(v).
\]
In particular row 2 is indecomposable since
\[
 s_{16}[X_{{\rm B},(0,0,2,2)}]=2\Big(\int_Z\ell^{33}\Big)
 V_{(16)}(0,0,2,2)
 =2\cdot141\,430\,680\cdot 2^{25}
 \left(\binom{32}{2}-\binom{32}{4}\right)\ne0 .
\]

Let $M$ have rows in table order and the $19$ columns $D_{j,k}$ of
\sect{numcoord} in lexicographic order. Delete the last row and
column $D_{16,0}$ to obtain $M'$. For $N$ take the six rows of
\sect{separate32} in dimension $64$, each divided by $\int u^{32}$,
and append row 2 of Table~\ref{evitable} without rescaling.
Use the columns $d_j$ for $j=16,14,13,12,11,10,9$ in that order.
Equations \eqref{djdef} and \eqref{cover-rec} give
\[
\begin{array}{c|rrr}
\text{Modulus}&\det M'&\det M&\det N\\ \hline
1009&722&616&349\\
1013&999&286&147
\end{array}
\qquad\text{(\texttt{EVI\_check.py}).}
\]
In fact $2\det M'=\gamma_{16}\det M$. Replacing the last column of
$M$ by $\A_2$ multiplies the determinant by $\gamma_{16}$ by
\eqref{djformula}, and the only nonzero entry in the new column
is the last, equal to $2$ by \eqref{eviindices}.
Thus the nineteen rows form a basis of $(J/J^2)_{64}$, leaving
$\dim(J^2)_{64}=52-19=33$ by \eqref{dim}. The first eighteen
form a basis of $(\calC/J^2)_{64}$. The determinant of $N$ shows
that adjoining row 2 to the six complete intersections raises
the rank modulo $J^2$ from six to seven.

\section{The signature and the level-two elliptic genus}\label{signaturesec}
On $J$ the exterior-square index is the first possibly nonzero
coefficient at the Dirac cusp. We recover it from the expansion at
the signature cusp and determine how many coefficients are needed.
The full level-two genus detects whether a class in $J$ lies in
the span of differences of Cayley plane bundles over common bases
(Proposition~\ref{fixedvariation}).

\subsection{The two cusps}\label{cusps}
Write $\Phi$ for the level-two elliptic genus as a polynomial in
the generators $A=-8\delta_2$, $B=\varepsilon_2$ of degrees $1$, $2$
\cite{HH24}, Section~2. Denote the variable of \sect{diraccusp}
by $t$, reserving $q$ for the signature cusp. At the Dirac cusp,
substitution of $A=1+24t+\cdots$, $B=t+8t^2+\cdots$ gives the
reduced expansion $\Phi^{\rm red}_t$.

Let $x\in J_{4n}$, where $n=4+2k+e$, $k\ge0$, $e\in\{0,1\}$.
Since $\Phi^{\rm red}_t(x)=\A_2(x)t^2+O(t^3)$ by \sect{diraccusp},
the coefficients of $A^n$ and $A^{n-2}B$ vanish. Thus
\begin{equation}\label{level}
 \Phi(x)=B^2 A^e\sum_{j=0}^k c_j A^{2(k-j)}B^j,\qquad c_0=\A_2(x).
\end{equation}
The signature is evaluation at $(A,B)=(-8,1)$.
Thus $\A_2=\sigma$ in dimension $16$ and $\A_2=-\sigma/8$ in
dimension $20$ on $J$.

\paragraph{The image of the transfer.}
For $F=\OP$, \eqref{level} and $\sigma(F)=1$ give $\Phi(F)=B^2$.
Multiplicativity
(Lemma~\ref{spindescent}) gives $\Phi\tau=B^2\Phi U$, so by
\eqref{factors}, for a bundle over $M$ and a Spin class $b$,
\begin{equation}\label{phi}
 \Phi(E_f)=B^2\Phi(M),\qquad \Phi(T_v(b))=B^2\Phi(b).
\end{equation}
The $t^2$ coefficient recovers $\A_2(E_f)=\A(M)$. In degrees
at most three the constant and linear coefficients $\A$, $-W_1$
determine $\Phi$. Using $\A(\xi)=1$, $W_1(x_2)=240$ and
$W_1(x_3)=-504$ gives
\[
 \Phi(\xi)=A,\qquad \alpha=\Phi(x_2)=A^2-288B,\qquad
 \beta=\Phi(x_3)=A^3+432AB.
\]
Since $B=(A^2-\alpha)/288$, we have $\Phi(P)=\Q[A,B]$.
Now \eqref{short} and \eqref{phi} give
$\Phi(J)=B^2\Q[A,B]$. In particular $\Phi(Z_i)=A^{i-4}B^2$.
The bundle of \eqref{newton24} gives $32B^3$ by \sect{bases}
($p_1=-4h^2$, $p_2=28h^4$ on the base). For all $n\ge6$, $B^3A^{n-6}$ gives $\A_2=0$
and nonzero signature.

\paragraph{Twisted signatures.}
For a virtual complex bundle $V$ on $M$, write $\Sig(V)$ for
the index of the twisted signature operator. In the convention of
\cite{HH24}, Section~2, this is
\[
 \Sig(V)=\int_M\left(\prod_i\frac{z_i}{\tanh(z_i/2)}\right)\ch(V).
\]
In top degree this integrand equals $L(TM)\ch(\psi^2 V)$, by
rescaling the roots by two and using homogeneity.
At the signature cusp set
\[
 a=-32\delta_1=-8(1+24q+24q^2+\cdots),\quad
 b=16\varepsilon_1=1-16q+112q^2+\cdots .
\]
Put $Z=a/\sqrt b$ with $\sqrt b=1+O(q)$, and take the local parameter
$z=Z^2-64=4096q+O(q^2)$.
By the signature expansion \cite{HH24} and the theta product
$b=\prod_{m\ge1}((1-q^m)/(1+q^m))^8$, removing the scalar
normalization gives
\[
 \Sigma_x(q)=\Sig\left(\bigotimes_{m\ge1}
                 (S_{q^m}(T_\C M)\otimes\Lambda_{q^m}(T_\C M))\right)
       =b^{-n/2}\Phi(x)(a,b).
\]
By homogeneity the right side is $\Phi(x)(Z,1)$.
Consequently $Z^{-e}\Sigma_x=\sum_{j=0}^k c_j(z+64)^{k-j}$
is a polynomial of degree at most $k$ in $z$. Since $z$ has a simple
zero at $q=0$, we may invert the series and read off $c_0$ as
\begin{equation}\label{signature}
             \boxed{\A_2(x)=[z^k]\bigl(Z^{-e}\Sigma_x(q(z))\bigr).}
\end{equation}
Only the coefficients through $q^k$ enter, and this bound is sharp.
Indeed $B^2 A^e(A^2-64B)^k$ occurs on $J$, has $\A_2=1$, and
its signature series starts in order $k$. In particular for
every $4n\ge24$ there is a class with zero signature and nonzero
$\A_2$. Even on $J$ the ordinary signature cannot determine $\A_2$
in those dimensions. In dimension $32$ the class $[\OP]^2\in J^2$
has signature one, so the signature does not descend to $J/J^2$.

\subsection{Low-dimensional formulas and uniqueness}
Expanding the signature series with unreduced twists yields
\[
 \Sigma_x=\sigma+2\Sig(T_\C M)q+
             2\bigl(\Sig((T_\C M)^{\otimes2})+\Sig(T_\C M)\bigr)q^2+O(q^3).
\]
Since $z=4096q(1+24q+O(q^2))$ and $Z=-8(1+32q+O(q^2))$,
formula \eqref{signature} gives the following values on the Witten kernel.
\begin{center}
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}cl@{}}
\toprule
Real dimension & $\A_2$ on $J$\\
\midrule
16 & $\sigma$\\
20 & $-\sigma/8$\\
24 & $\Sig(T_\C M)/2^{11}$\\
28 & $(16\sigma-\Sig(T_\C M))/2^{14}$\\
32 & $\Sig((T_\C M)^{\otimes2}-23T_\C M)/2^{23}$\\
\bottomrule
\end{tabular}
\end{center}
In dimension $24$ this is also an immediate consequence of the
identity of Chen and Han \cite{ChenHan24}, quoted in \cite{HH24}, (3-9),
\[
    \Sig(T_\C M)=2^{11}(\A_2-47\A_1+900\A).
\]
For example $\OP\times K^8$, with $K$ an almost parallelizable
String manifold of $\A$-genus $1$ and signature $-224$ \cite{ChenHan24}, Section~3, has
$(\A_2,\sigma)=(1,-224)$. Adding seven copies of the Cayley bundle of
signature $32$ in \eqref{newton24} gives a class in $J_{24}$ with
$(\A_2,\sigma)=(1,0)$.

\paragraph{Why one coefficient survives.}
There is also an algebraic uniqueness argument independent of
Theorem~\ref{defthm} and \mainresult. The genus $\Phi$ maps
$J/J^2$ onto
\[
           N=B^2\Q[A,\,B]/B^4\Q[A,\,B].
\]
Here $E_4$, $E_6$ act by $\alpha$, $\beta$. On $N$ the discriminant
$\Delta=(E_4^3-E_6^2)/1728$ acts by multiplication by $-A^4B$,
since $(\alpha^3-\beta^2)/1728\equiv-A^4B\pmod{B^2}$.
Every graded $S$-linear map $N\to\m^2$ kills $\Delta N$ because
$\Delta$ acts by zero on $\m^2$. It therefore kills $A^4B^3\Q[A]$.
On $B^3\Q[A]$ the action of $E_4^2$ is multiplication by $A^4$,
and it acts injectively on the target. So the entire $B^3$ layer
must map to zero. The quotient by $B^3\Q[A]$ is isomorphic to $\m^2$ via
$B^2 A^j\mapsto u^{4+j}$. A graded endomorphism acts by a scalar
in each degree. These scalars agree in consecutive degrees $j$, $j+1$
by $E_6u^j=E_4u^{j+1}$ for $j\ge4$. Thus $h$ is the unique
graded $S$-linear map through $N$ sending $\bar Z_4$ to $u^4$.

\subsection{Differences of bundles over a fixed base}\label{variationphi}
Let $\mathcal V$ be the rational span of differences $[E_f]-[E_g]$
of String total spaces of standard Cayley plane bundles over the
\emph{same} positive-dimensional smooth Spin Fano complete intersection
in ordinary projective space. Recall that $U$ forgets the bundle
data and $\tau$ takes the total space.
\begin{prop}[Variation over a fixed base]\label{fixedvariation}
\begin{equation}\label{strong}
          \boxed{\,\mathcal V=\tau(\ker U)=J\cap\ker\Phi\,}.
\end{equation}
\end{prop}

As in \cite{KS93}, Proposition~3.4(1), the condition $Ub=0$
means that some positive integral multiple of $b$ is represented
by a pair whose underlying Spin manifold bounds. The classifying map need
not extend. Arbitrary bases give the same span of differences.
Compare the oriented calculation of \cite{hisMc}, Theorem~2.
Here both total spaces must be String. For a non-String base the
trivial bundle is therefore unavailable.

\begin{proof}
By definition $\mathcal V\subseteq\tau(\ker U)$. The reverse
inclusion follows from \eqref{kerforget}, since the members of
$\calB_m$ are among the allowed bases. For $m=0$, $1$ we have
$\ker U=0$ by \eqref{paircoh} and \eqref{factors}.
By \eqref{phi}, $\mathcal V\subseteq J\cap\ker\Phi$.

For the reverse inclusion set $H=J\cap\ker\Phi$ and
$I=\sum_{v,w}\im(T_v-T_w)$, summing over nonzero cocharacters.
The $R$-linearity of the formal transfers makes $I$ an ideal.
By \eqref{factors}, $(s_v-s_w)b$ belongs to $\ker U$, and hence
\[
              (T_v-T_w)b=\tau\big((s_v-s_w)b\big)\in\mathcal V.
\]
We have $I\subseteq\mathcal V\subseteq H$. To prove equality
we exhibit transfer differences spanning $H/R_+H$, where $R_+$
is the ideal of elements of positive degree.

\par\smallskip\noindent\emph{Minimal generators.}
Identify $S$ with $\Q[x_2,x_3]$ via the section of \eqref{poly}.
Eliminating $\beta$ and using $B=(A^2-\alpha)/288$ gives
\[
 \Q[A,\,B]\simeq\Q[\alpha,\,\beta][A]/(5A^3-3\alpha A-2\beta).
\]
The relation is cubic in $A$ with invertible leading coefficient.
Thus $\Phi(J)=B^2\Q[A,B]$ is free over $S$ on the images of
$Z_4$, $Z_5$, $Z_6$. The sequence $0\to H\to J\to\Phi(J)\to0$ splits
over $S$. Reducing modulo $(x_2,x_3)$ is consequently exact.
The reduced target has just weights $4$, $5$, $6$, each one-dimensional, so
inside $\Q[Z_4,Z_5,\ldots]$ we get
\[
 \overline H=(Z_n:n\ge7)+(Z_4,\,Z_5,\,Z_6)^2 .
\]
To obtain $H/R_+H$ we now divide $\overline H$ by
$(Z_4,Z_5,\ldots)\overline H$. A basis of the quotient consists of the symbols
of $Z_n$ for $n\ge7$ and the six products $Z_iZ_j$ for
$4\le i\le j\le6$. Lifts of these symbols to $H$ can involve
$x_2$, $x_3$.

Use one Newton number for each symbol, $s_n$ for $Z_n$ and
$s_i s_j$ for $Z_iZ_j$. They vanish on $R_+H$ in their respective
weights. A positive product
contributing to $s_i s_j$ would need a factor from $H$ of weight
$i$ or $j$, both below seven. Terms in $(x_2,x_3)J$ are invisible
to the same tests. On the symbols the pairing is triangular by the product rule.
Its diagonal entries are $s_n[Z_n]$ and
$(1+\delta_{ij})s_i[Z_i]s_j[Z_j]$, all nonzero by \eqref{top}.

\par\smallskip\noindent\emph{Newton numbers.}
For $|\mu|=n=m+4$ with parts at least two and $v\ne0$ put
$\widetilde V_\mu(v)=N_v^{-m} V_\mu(v)$ using \eqref{local}.
All horizontal $s_i$ for $i\ge2$ vanish on a product of copies
of $\CP^2$. The vertical pushforward contains $z^{2m}$, so
\eqref{Tv} and $p_1^m[\xi^m]=m!(-24)^m$ give
$s_\mu[T_v(\xi^m)]=m!\,12^m\widetilde V_\mu(v)$.
Use $v_0=(1,1,1,5)$ and
$v_1=(1,1,1,7)$, $v_2=(1,1,2,6)$, $v_3=(2,3,4,11)$.
For each weight form the square matrix
$(\widetilde V_\mu(v_i)-\widetilde V_\mu(v_0))_{i,\mu}$ using $1\le i\le r$, where $r$ is the
number of displayed partitions. Direct substitution gives
\begin{center}
\begin{tabular}{clc@{\qquad}clc}
\toprule
$n$ & columns $\mu$ & $\det\bmod 101$ & $n$ & columns $\mu$ & $\det\bmod 101$\\
\midrule
7 & $(7)$ &78& 10 & $(10)$, $(4,6)$, $(5,5)$ &39\\
8 & $(8)$, $(4,4)$ &33& 11 & $(11)$, $(5,6)$ &63\\
9 & $(9)$, $(4,5)$ &52& 12 & $(12)$, $(6,6)$ &42\\
\bottomrule
\end{tabular}
\end{center}
For $n\ge13$ only the symbol of $Z_n$ remains. We show that
the entry for $v_1$ in the first column is negative for every
$n\ge7$. Put
$V_n=\widetilde V_{(n)}$ and $G_i=-\sum_{m\ge0}V_{m+4}(v_i)t^m/84$.
Partial fractions at $v_0$, $v_1$ give
\[
 G_0=\prod_{a\in\{1,\,4,\,9,\,16,\,25\}}(1-at/28)^{-1},\qquad
 G_1=(1-t/28)\prod_{a\in\{1,\,4,\,9,\,16,\,25,\,49\}}(1-at/52)^{-1}.
\]
For $k\ge1$, $k[t^k]\log(G_1/G_0)$ is the difference of the power
sums of $(1,4,9,16,25,49)/52$ and $(1,1,4,9,16,25)/28$.
It is zero for $k=1$, $2$ and $22\,275/463\,736$ for $k=3$.
At $k=4$ the term $(49/52)^4$ alone exceeds the second sum, hence
the same holds for all larger $k$ by dividing by $(49/52)^k$.
Exponentiating gives $V_n(v_1)<V_n(v_0)$ for every $n\ge7$.

The six determinants and the sign calculation show that the
classes $(T_{v_i}-T_{v_0})(\xi^{n-4})$, with $1\le i\le r$ in
the table and $i=1$ thereafter, give a basis of $H/R_+H$.
By induction on degree they generate $H$ as an ideal.
Thus $I=\mathcal V=H$, proving
\eqref{strong}, and $J/I\simeq B^2\Q[A,B]$ under $\Phi$.
\end{proof}

\paragraph{String bases.}
In degree $32$ the differences in \eqref{strong} span a space of
dimension $5-3=2$. Requiring the base itself to be String reduces
this to one, even allowing arbitrary closed String bases.
Indeed $f^*a=0$ rationally by \eqref{cancel}, and in \eqref{paircoh}
the pure base numbers cancel and $p_1(TB)y_3=0$. Only $y_4$ remains.

To see that this direction occurs, evaluate the polynomial in
\eqref{local} at the formal point $v=(1,2,2,3\mathrm i)$.
Here $\sum v_i^2=0$ and $V_{(8)}(v)=-284\,427/4$. Thus the
universal pushforward of $s_8(T_\pi)$ has a nonzero $y_4$ coefficient
modulo $(a)$. The rational equivalence $q$ of \sect{variationLift}
therefore gives a map $S^{16}\to BF_4$ detecting it.
Precompose with a degree-one collapse from any closed connected
String $16$-manifold, for example the intersection of three quadrics
in $\CP^{11}$. The degree-four class pulls back to zero integrally,
and $s_8$ distinguishes the resulting total space from the trivial
bundle over that same base.

\paragraph{A second proof of the spanning assertion.}
Since \eqref{kerforget} uses only Lemma~\ref{lift} and interpolation,
the proof of \eqref{strong} is independent of Proposition~\ref{base}.
As $\mathcal V\subseteq\calC$, to recover $J\cap\ker\A_2=\calC$
it suffices to realize $\Phi(J\cap\ker\A_2)=B^3\Q[A,B]$
by bundles over Ricci-positive bases.

For $n=m+4$, $m\ge2$, and $1\le j\le\lfloor m/2\rfloor$, take a smooth
intersection $M_j$ of $e=2m+3-4j$ quadrics in $\CP^{N-1}$,
$N=2m+1+e$. Its anticanonical class is $(4j-2)h$ and $p_1=-4(m+2-3j)h^2$.
It is Spin and Fano, and Lemma~\ref{lift} gives an admissible bundle even
when $m+2-3j<0$. We claim
\begin{equation}\label{quad}
             \Phi^{\rm red}_t(M_j)=2N\binom{e+j-2}{j}t^j+O(t^{j+1}).
\end{equation}
Write $Q(x)=x/f(x)$ for the level-two series. Then
$f'^2=1+Af^2/4+Bf^4$ \cite{HBJ}, Section~1.7. Put $a=(e-1)/2$.
The duplication formula $f(2x)=2ff'/(1-Bf^4)$ and $w=f(x)$ give
\[
 \Phi(M_j)=\Res_{x=0}\frac{f(2x)^e}{f(x)^N}\,dx
 =2^e [u^m]\frac{(1+Au/4+Bu^2)^a}{(1-Bu^2)^e},\qquad u=w^2.
\]
A term $B^k$ requires $m-2k\le a=m+1-2j$, hence $k\ge j$.
At $k=j$ we need $m-2j=a-1$ linear terms from the numerator.
The remaining factor contributes either $1$ or $Bu^2$, so the coefficient of
$A^{m-2j}B^j$ is
$2^e4^{1-a}a\big(\binom{e+j-1}j+\binom{e+j-2}{j-1}\big)
=2N\binom{e+j-2}j$, proving \eqref{quad} by the expansions in \sect{cusps}.

The $\lfloor m/2\rfloor$ distinct leading orders give independent
elements, as many as the monomials of weight $m$ in $B\Q[A,B]$.
Equation~\eqref{phi} supplies the required factor $B^2$,
completing the second proof.

\paragraph{The three spans.}
By \eqref{level} the coefficient of $A^{n-4}B^2$ is $\A_2$.
Hence \resultB{} gives
\[
 \Phi(\calC)=B^3\Q[A,\,B],\quad
 \Phi(\calD)=\Phi(\calC)\oplus\!\!\bigoplus_{4n\in\Sigma}\Q A^{n-4}B^2,\quad
 \Phi(J)=B^2\Q[A,\,B],
\]
all with kernel $\mathcal V$ by \eqref{strong}. Since
$\Phi(J^2)=B^4\Q[A,B]$, as graded vector spaces
\[
 J/(\mathcal V+J^2)\simeq B^2\Q[A,\,B]/B^4\Q[A,\,B],\qquad
 \calC/(\mathcal V+J^2)\simeq B^3\Q[A].
\]
Thus for $n=m+4\ge6$ the bundle over $2m-1$ quadrics ($j=1$)
supplements the fixed-base differences in $\calC$ modulo $J^2$.
The images for $j\ge2$ span the degree-$n$ component of $\Phi(J^2)$.
Above dimension $52$ the index $\A_2$ vanishes on
$\enlarged_d\cap J_d$ by \resultC{}. The next section supplies examples with
nonzero index in every dimension $4n\ge24$.

\section{Quaternionic incidence manifolds and the Witten kernel}\label{incsec}
To prove \resultD{} and complete the proof of \resultE{}, we use two descriptions of the same change of fibre. The regular fibre $\HP^1$ bounds a
five-disk. Filling these fibres gives a bordism to a Cayley plane
bundle over the exceptional locus $D$ and reduces the index
calculation to $D$. For the metric, a tube around the exceptional
fibres has a boundary with two sphere fibrations. One describes
the cap and the other the regular bundle outside the tube.
The metric argument in \sects\ref{qlink}--\ref{join} is independent
of the bordism calculation.

\subsection{The incidence construction}\label{incidence}
Fix $n\ge6$ and a smooth quadric $B=Q^{2n-2}\subset\CP^{2n-1}$.
Let $k$, $b_1$, $b_2$, $b_3$ be integers satisfying
\begin{equation}\label{dioph}
       k>\max_i |b_i|,\qquad k^2-\sum_i b_i^2=n-2 .
\end{equation}
Use right quaternionic bundles
\[
 E=\OO_B(-k)\otimes_\C\HH,\qquad
 V=\bigoplus_{i=1}^3\big(\OO_B(-b_i)\otimes_\C\HH\big).
\]
Here $\C$ acts on the left of $\HH$ in the tensor product. We denote
restriction of a quaternionic bundle to the right complex structure
by a subscript $\C$. A Hermitian metric identifies a conjugate line
with its dual, so as smooth complex bundles
\[
 V_\C\simeq\bigoplus_i\big(\OO_B(-b_i)\oplus\OO_B(b_i)\big).
\]
Restriction to $\OO_B(-k)$ identifies quaternionic maps
$E\to V$ with complex maps $\OO_B(-k)\to V_\C$. In the displayed
splitting choose the six components of the latter to be general
forms of degrees $k\pm b_i$ restricted to $B$. These degrees are
positive, so Bertini gives a smooth transverse complete intersection
$D=\{b\in B:A_b=0\}$ of complex dimension $2n-8$, where $A$ is
the resulting smooth quaternionic map. In the projective bundle
of quaternionic lines define
\begin{equation}\label{incidenceX}
 X=X(k;b_1,\,b_2,\,b_3)
   =\{(b,\,\ell)\in\HP(V):\ell\perp\operatorname{im} A_b\},
 \qquad \pi:X\longrightarrow B.
\end{equation}

For $n=6$ and $(k;b_1,b_2,b_3)=(2;0,0,0)$ this is $X_0$ of
\eqref{firstinc}.
One explicit choice is $\sum_{j=0}^{11}t_j^m Z_j^2=0$ for
$m=0$, $\ldots$, $6$ with distinct $t_j$ and $m=0$ defining $B$.
Any seven columns of the coefficient matrix are independent.
A point of the intersection has at least eight nonzero coordinates,
so the Jacobian has rank seven.

\paragraph{The metric theorem.}
We prove the following result in \sects\ref{qlink}--\ref{join}.
\begin{thm}\label{geometric}
Let $B$ be a closed manifold admitting a metric of positive Ricci
curvature. Let $E$, $V$ be quaternionic Hermitian bundles of ranks
one and three over $B$, respectively, and let $A$ be a smooth
section of $\operatorname{Hom}_\HH(E,V)$ transverse to zero. Then
the incidence manifold
\[
 X=\{(x,\,\ell)\in\HP(V):\ell\perp\operatorname{im}A_x\}
\]
admits a metric of positive Ricci curvature.
\end{thm}

\paragraph{Smoothness.}
Let $\Pi:\HP(V)\to B$ be the ambient projection and $\mathcal L_0$
the tautological line. Projecting $A$ orthogonally onto $\mathcal L_0$
cuts out $X$ as the zero set of a section of the real four-plane
bundle $\mathcal N=\operatorname{Hom}_\HH(E,\mathcal L_0)$,
with pullbacks understood. At a zero with $A_x\ne0$, varying
$\ell$ by $T:\ell\to\ell^\perp$ differentiates the section to
$T^*A_x$, which takes all values since $A_x$ maps onto a line.
Over $D=A^{-1}(0)$ transversality makes the base derivative
surjective even before projection. Thus $X$ is smooth
and closed of dimension $\dim B+4$.

\paragraph{The String condition.}
Suppose $B$ is Spin. Write $\pm y$, $\pm x_i$ and $\pm z$ for the
complex roots of $E$, $V$ and $\mathcal L_0$, respectively, and
$u=z^2=-c_2((\mathcal L_0)_\C)$. In real $K$-theory,
\[
 T_\Pi=\operatorname{Hom}_\HH(\mathcal L_0,V)
                 -\operatorname{End}_\HH(\mathcal L_0),\qquad
 TX=(TB+T_\Pi-\mathcal N)|_X .
\]
The Pontryagin roots of these Hom and End terms are $z\pm x_i$
and $2z,0$, respectively, and those of $\mathcal N$ are $y\pm z$.
All three bundles have Spin lifts from their simply connected
symplectic structure groups. Computing the half Pontryagin classes
universally, where $H^4$ of the classifying spaces is free abelian,
gives $\lambda(T_\Pi)=u+\sum x_i^2$ and $\lambda(\mathcal N)=u+y^2$.
For the induced Spin structure this gives the integral identity
\[
 \boxed{\ \lambda(TX)=\pi^*\big(\lambda(TB)-c_2(V_\C)+c_2(E_\C)\big).\ }
\]
If $B$ is simply
connected so is $X$. Indeed $B\setminus D$ is simply connected by
general position since $D$ has codimension twelve. The $\HP^1$-bundle
therefore has simply connected total space, and its complement
$\HP(V|_D)$ in $X$ has codimension eight.

For \eqref{incidenceX} write $h$ for the hyperplane class. Then
$y=kh$, $x_i=b_i h$ up to sign. The quadric $B$ is simply connected
by Lefschetz and Ricci-positive with its symmetric metric. By adjunction
$c_1(B)=(2n-2)h$ and, by \sect{cy}, $\lambda(TB)=(n-2)h^2$ integrally.
Thus \eqref{dioph} gives a String manifold.

\subsection{An integral bordism to a Cayley plane bundle}\label{qgenus}
Let $B$ be any closed oriented manifold and take $E$, $V$, $A$ as in
Theorem~\ref{geometric}. We impose no curvature condition.
For $U=V$ or $\mathcal L_0$, evaluation at a local unit vector
of $E$ identifies $\operatorname{Hom}_\HH(E,U)$ with the underlying
real bundle of $U_\C$. The induced orientation is independent of
the unit vector since $\Sp(1)$ is connected. Give $D=A^{-1}(0)$
and $X$ their zero-set orientations, orienting the $\HP^2$ fibres
by $\int_{\HP^2}u^2=1$. Thus $e(\mathcal N)=y^2-u$ and the
bundle cutting out $D$ has Euler class $\prod_i(y^2-x_i^2)$, by the
splitting principle and evaluation on a complex line in $E$.
For the quadric family this is the complex orientation of $D$.

Let $Y\to D$ be the Cayley plane bundle associated to the frame
bundles of $V|_D$ and $E|_D$ by the action of $\Sp(3)\times\Sp(1)$
described below. In the quadric case let $Y_v\to D$ be the standard
Cayley plane bundle obtained from the circle bundle of $h|_D$
by the cocharacter
\begin{equation}\label{incv}
          v=(k+b_1,\,k-b_1,\,b_2+b_3,\,b_2-b_3)
          \quad\text{of }\Spn(9)\subset F_4 .
\end{equation}
Its coordinate sum is even and $N_v=2(k^2+\sum b_i^2)$.
The complex normal bundle of $D$ in $B$ has roots $y\pm x_i$.
By \eqref{dioph} and adjunction, $D$ is Spin and
\[
 p_1(D)=(2n-4-6k^2-2\textstyle\sum b_i^2)h^2=-2N_vh^2 .
\]
In fact $\lambda(TD)=-N_vh^2$ integrally, by taking the stable
difference on $B$ before restricting. Thus $Y_v$ is String by
\eqref{cancel}.

\begin{thm}\label{incbord}
For any closed oriented base $B$ there is an oriented bordism
$\mathcal W$ from $X$ to $Y$. Every String structure inducing
the given orientation on $X$ extends over $\mathcal W$.
If $4\mid\dim B$, then
$\sigma(X)=\sigma(D)$, with the empty locus contributing zero.
\par\nopagebreak[4]
For the quadric family \eqref{incidenceX} satisfying \eqref{dioph},
$Y\cong Y_v$ as Cayley plane bundles and
\[
             [X(k;b_1,\,b_2,\,b_3)]=[Y_v]\quad
             \text{in }\Omega_{4n}^{\Str}.
\]
\end{thm}

\begin{proof}
We use a parameter $t\ge0$. At $t=0$ we recover $X$.
For large $t$ the slice projects to a tube of radius $1/(2t)$
about $D$ in the normal coordinates below. Rescaling those
coordinates identifies the slice with $Y$.

\smallskip\noindent\emph{The Cayley plane.}
Write $(H,w)$ for an element of the Jordan algebra
$\operatorname{Herm}_3(\HH)\oplus\HH^3$ with $w$ a column and put
\[
 H^\#=H^2-(\tr H)H+
        \tfrac12\big((\tr H)^2-\tr(H^2)\big)I .
\]
By the cross product formula of \cite{Yokota}, Sections~2.8 and~2.11,
using the adjoint of the row coordinate there, the trace-one
idempotents form the Cayley plane
\[
 \tr H=1,\qquad Hw=0,\qquad H^\#=ww^* .
\]
Trace one and vanishing cross square are equivalent to these
idempotent conditions. The action
$(g,q)(H,w)=(gHg^*,gwq^{-1})$ of $\Sp(3)\times\Sp(1)$ is through
$F_4$ \cite{Yokota}, Theorem~2.11.2.

\smallskip\noindent\emph{The bordism.}
Over $b\in B$ take $H$ Hermitian on $V_b$. Define
$\mathcal W_\infty$ for $t\ge0$ by
\begin{equation}\label{tracebord}
       \tr H=1,\qquad HA_b=0,\qquad H^\#=t^2 A_b A_b^* .
\end{equation}
These equations are invariant under changes of unitary frame.
We will truncate at a sufficiently large $T$ to obtain $\mathcal W$.
At $t=0$, $H$ is a rank-one orthogonal projection and the middle
equation identifies this end with $X$.

Over $B\setminus D$ put $\mathcal U=(\im A)^\perp$. On $\mathcal U_b$
write $H=I_{\mathcal U_b}/2+Z$ with $Z$ traceless Hermitian.
Since $H$ vanishes on $\im A_b$, its adjugate is the product
of the two eigenvalues on $\mathcal U_b$ times the projection
onto $\im A_b$. The third equation becomes
\[
                    \tfrac12\tr Z^2+t^2 |A_b|^2=\tfrac14 .
\]
This describes a closed hemisphere bundle, smooth also at the
pole $Z=0$. Its equator is the regular $\HP^1$-bundle in $X$.

Away from the poles the largest eigenvalue is simple. This gives
a second chart, valid also over $D$, parametrized by $(b,\ell)\in X$
and $t\ge0$ with $t|A_b|<1/2$. Put
$\lambda_\pm=(1\pm\sqrt{1-4t^2|A_b|^2})/2$. Then
\[
 H=\lambda_- I+(\lambda_+-\lambda_-)P_\ell
                    -(t^2/\lambda_+)A_b A_b^* ,
\]
where $P_\ell$ is orthogonal projection. For $A_b\ne0$ the
eigenvalues on $\mathcal U_b$ are $\lambda_\pm$, and the last
term cancels $\lambda_- I$ on
$\operatorname{im}A_b$. At $A_b=0$ the formula reduces to $H=P_\ell$.
The inverse takes the largest eigenline, so these charts are
smoothly compatible. Since $|A|$ is bounded the second chart
gives a collar of $X$. Every finite truncation is compact since
$B$ is compact and $0\le H\le I$.

If $D$ is empty, $|A|$ has a positive minimum, so the upper end
is empty for large $T$. Otherwise choose a tubular retraction to
$D$ and identify $E$, $V$ with pullbacks by unitary transport.
By transversality the retraction and $a=A_b$ give normal coordinates
near $D$, with $a$ viewed in $\HH^3$ in unitary frames.
For $t\ge T$ with $T$ sufficiently large, the bound
$|A_b|\le 1/(2t)$ confines the slice to this tube. Substitution
of $w=ta$ in \eqref{tracebord} gives exactly the Cayley plane
equations. Conversely every point of $Y$ has $|w|\le1/2$ by
the same eigenvalue bound, so $a=w/t$ lies in the tube. The two
constructions are inverse and equivariant under changes of frame.
Thus the end is $Y\times[T,\infty)$.

\smallskip\noindent\emph{Extension of structures.}
The eigenline chart misses precisely the poles
$C=\{A_b\ne0,\ Z=0\}\subset\mathcal W_\infty$.
This copy of $B\setminus D$ is closed in $\mathcal W_\infty$,
since it is given there by $t|A_b|=1/2$. Its normal bundle is
$\operatorname{Herm}_0(\mathcal U)$ by the hemisphere chart.
It has real rank five and is oriented since $\Sp(2)$ is connected.

Collapsing the product end to $t=T$ retracts $\mathcal W_\infty$
onto $\mathcal W$ relative to $X$. Decreasing $t$ to zero at fixed
$(b,\ell)$ retracts $\mathcal W_\infty\setminus C$ onto $X$.
By excision and the Thom isomorphism, for $G=\Z$ or $\Z/2$ we obtain
\[
 \begin{aligned}
 H^j(\mathcal W,X;G)
 &\cong H^j(\mathcal W_\infty,\mathcal W_\infty\setminus C;G)\\
 &\cong H^{j-5}(B\setminus D;G).
 \end{aligned}
\]
In particular the relative groups vanish for $j\le4$.
Stabilize $TX$ by the inward normal $\partial_t$ at $t=0$.
The orientation extends since $H^1(\mathcal W,X;\Z/2)=0$.
For a prescribed String structure on $X$ the successive obstructions
to extending the Spin lift and the chosen nullhomotopy of $\lambda$
lie in $H^2(\mathcal W,X;\Z/2)$ and $H^4(\mathcal W,X;\Z)$,
respectively. Both groups vanish.

\smallskip\noindent\emph{Boundary orientations.}
The orientation near $X$ is $dt\wedge\operatorname{or}(X)$.
Along $\HP(V|_D)$ the orientation of $X$ is the product of those of
$D$, $\HP^2$ and $\operatorname{Hom}_\HH(E,\ell^\perp)$, by the
oriented splitting of $\operatorname{Hom}_\HH(E,V)$ into this last
summand and $\mathcal N$. The eigenline chart transports this
orientation along $a=0$. At the upper end $w=ta$ rescales the
normal coordinate by a positive factor. In each Cayley plane fibre the normal bundle
of this $\HP^2$ is therefore $\ell^\perp$ with its complex
orientation. Its self-intersection is
$\int_{\HP^2}c_4((\ell^\perp)_\C)=\int_{\HP^2}u^2=1$.
Since the middle cohomology of $\OP$ has rank one, this fixes
the signature-one orientation on every fibre. Hence
$\partial\mathcal W=Y\sqcup(-X)$. Since the structure group is
connected, the signature formula follows from \cite{CHS}.

\smallskip\noindent\emph{The quadric family.}
Here $E$, $V$ are induced by powers of one line. The action reduces
to the circle with exponents $k$, $b_1$, $b_2$, $b_3$ up to simultaneous
inversion. It fixes $H=\operatorname{diag}(1,0,0)$, $w=0$.
The vector representation of the stabilizer $\Spn(9)$ is
the traceless lower two-by-two Hermitian octonionic block
\cite{Yokota}, Theorem~2.7.4. Its nine real coordinates are the diagonal
difference and the two quaternions $H_{23}$, $w_1$. The diagonal
difference is fixed. On $\HH=\C\oplus\C j$, left and right multiplication
by unit complex numbers give the sum and difference of the two
exponents. Thus $H_{23}$ gives $b_2\pm b_3$ and $w_1$ gives
$k\pm b_1$, up to signs.
Signed permutations are Weyl transformations of $\Spn(9)$, giving
\eqref{incv} and identifying $Y$ with $Y_v$.
Since $\dim_\C D=2n-8\ge4$, Lefschetz and the $7$-connectivity
of $\OP$ give $H^1(Y_v;\Z/2)=H^3(Y_v;\Z)=0$.
The induced String structure on $Y_v$ is therefore the unique one
for this orientation.
\end{proof}

\paragraph{The genera.}
Suppose $X$ is String of dimension divisible by four. Theorem~\ref{incbord}
makes $Y$ String and hence $D$ Spin by \eqref{cancel}. Applying
\eqref{indexidentity} and \eqref{phi} componentwise, with $B_{\rm ell}$
the modular generator $B$ of \sect{cusps}, gives
\begin{equation}\label{incsigma}
 \boxed{\quad \W(X)=0,\qquad \Phi(X)=B_{\rm ell}^2\Phi(D),\qquad
 \A_2(X)=\A(D),\qquad \sigma(X)=\sigma(D).\quad}
\end{equation}
In particular $\A(X)=\A_1(X)=0$. For any String $24$-manifold $M$,
the first two coefficients in weight twelve give
\begin{equation}\label{Witten}
 \W(M)=\A(M)E_4^3+\big(\A_1(M)-744\A(M)\big)\Delta .
\end{equation}
Division by $\eta^{24}=\Delta$ gives
$\A(q,\mathcal L M)=\A(M)(j(\zeta)-744)+\A_1(M)$ with $j=E_4^3/\Delta$,
so for positive scalar curvature the unnormalized genus is the
constant $\A_1(M)$.

\paragraph{Fibre integration by interpolation.}
One can also prove the characteristic number identities directly.
Put $N=\operatorname{Hom}_\HH(E,V)$ and treat $y,x_1,x_2,x_3$
as independent.
For an even series $Q(w)=w/f(w)$ with $Q(0)=1$, put
$K(a,b)=f(a+b)f(a-b)$, $\alpha_i=K(y,x_i)$ and
$\beta_{ij}=K(x_i,x_j)=-\beta_{ji}$.
At $(y+x_1,y-x_1,x_2+x_3,x_2-x_3)$ the products of $f$ over
$A$, $B'$, $C$ in \sect{fixedsign} are respectively
$L_1=\alpha_1\beta_{23}$, $L_2=\alpha_2\beta_{13}$, $L_3=\alpha_3\beta_{12}$.
Since $e(\mathcal N)=y^2-u$, at $z=x_i$ the ratio
$e(\mathcal N)/Q(\mathcal N)$ is $\alpha_i$.
By the projective bundle formula $\Pi_!$ extracts the coefficient
of $u^2$ modulo $\prod_i(u-x_i^2)$. By Lagrange interpolation this
amounts to summing the values at $u=x_i^2$ divided by
$\prod_{j\ne i}(x_i^2-x_j^2)$. At $z=x_i$ the pair of roots $2z$, $0$
in the endomorphism term cancels the $i$th pair in the Hom term.
Each remaining pair contributes
$(x_i^2-x_j^2)/\beta_{ij}$, cancelling the corresponding factor
of the interpolation denominator. Thus
\begin{equation}\label{functional}
 \Pi_!\left(e(\mathcal N)\frac{Q(T_\Pi)}{Q(\mathcal N)}\right)
 =\sum_i\frac{\alpha_i}{\prod_{j\ne i}\beta_{ij}}
 =\prod_i\alpha_i\left(
 \frac1{L_1L_2}-\frac1{L_1L_3}+\frac1{L_2L_3}\right).
\end{equation}
The second equality uses $\beta_{ji}=-\beta_{ij}$, since $f$ is odd.
The parenthesis is the Cayley plane pushforward of \sect{fixedsign}
and the prefactor equals $e(N)/Q(N)$. The coefficient description
shows that the sum is regular even at repeated or zero weights. Multiplying by $Q(TB)$ and integrating gives equal genera
on $X$ and $Y$ by adjunction. Independent coefficients of $Q$
recover all Pontryagin numbers.

For $f=\sigma$ the parenthesis in \eqref{functional} vanishes
by \sect{addition}, also in the theta normalization. For $Q_\eps$
it equals $\eps$ by Theorem~\ref{defthm}, so only the constant
term of the prefactor contributes, giving $\eps e(N)/\A(N)$.
For the signature take $f(w)=\tanh w$, $R=\cosh(2y)$ and
$T_i=\cosh(2x_i)$. Then $K(y,x_i)=(R-T_i)/(R+T_i)$.
The sum in \eqref{functional} and $\prod_i\alpha_i$ have the same
residues at $R=-T_i$ and are bounded at infinity. Their difference
is constant and takes opposite values at zero and infinity, so
the parenthesis is one. Thus for oriented $B$ of dimension divisible
by four, adjunction and \eqref{change} give $\W(X)=0$,
$\A_2(X)=\deriv(X)=\A(D)$ and $\sigma(X)=\sigma(D)$.

\smallskip\noindent\emph{Oriented examples.}
Take $B$ to be a smooth hypersurface of degree $a$
in $\CP^{2n-1}$ and let $y=kh$, $x_i=b_i h$ as above. The tangent
formula of \sect{incidence} gives
\[
 p_1(X)=\big(2n-a^2+2\textstyle\sum_i b_i^2-2k^2\big)\pi^*h^2 .
\]
For $n\ge4$, removing $D$ preserves $H^4(B;\Q)$ by codimension
twelve. On the remaining $S^4$-bundle pullback is injective in
degree four by the Gysin sequence. Thus $\pi^*h^2\ne0$, allowing
tests of Theorem~\ref{incbord} with $p_1(X)\ne0$.

\subsection{Proof of Theorem D}\label{incall}
By \eqref{incsigma}, to obtain the missing class modulo $\calC$
we need only arrange $\A(D)\ne0$. Put $m_D=3k+1-n$. By adjunction for the seven equations of degrees
$2$, $k\pm b_i$, we have $K_D=\OO_D(2m_D)$. Thus $D$ is Spin with
Dirac index $\chi(D,\OO_D(m_D))$. The Koszul resolution gives
vanishing of the intermediate cohomology of $\OO_D(j)$ for all $j$.
Since $\dim_\C D=2n-8$ is even, Serre duality gives
\begin{equation}\label{inctwist}
       \A_2(X)=\A(D)=2\dim H^0(D,\OO_D(m_D)).
\end{equation}
For $m_D<0$ the line bundle has no sections. For $m_D\ge0$
the right side is at least $2\binom{m_D+2n-8}{2n-8}$ by pullback
along a finite linear projection to $\CP^{2n-8}$. In dimension $24$
we always have $m_D=3k-5>0$.

\paragraph{The exceptional locus.}
Since $\W(X)=0$ and $\OO_D(1)$ is ample, \mainresult{} and
\eqref{inctwist} give
\[
 [X]\in\calC_{4n}\quad\Longleftrightarrow\quad n>3k+1
 \quad\Longleftrightarrow\quad D\text{ is Fano}.
\]
These conditions are also equivalent to the existence of a
positive scalar curvature metric on $D$. Indeed, in the
Fano case Yau's theorem \cite{Y} gives positive Ricci curvature.
Otherwise $\A(D)>0$ rules out positive scalar curvature by
Lichnerowicz's theorem \cite{hisLic}. For $n<3k+1$ the canonical
bundle is ample. At $n=3k+1$ it is trivial and $\A(D)=2$ since
$D$ is connected. For example, $X(3;1,0,0)$ in dimension $40$ has $\A_2=2$,
whereas $X(3;0,0,0)$ in dimension $44$ has $\A_2=0$.

\begin{proof}[Proof of \resultD{} assuming Theorem~\ref{geometric}]
For $n\ge6$ take
\begin{equation}\label{incparams}
   k=\lfloor n/2\rfloor,\qquad
   (b_1,\,b_2,\,b_3)=(k-1,\,2k+1-n,\,0),\qquad
   X_n^{\rm inc}=X(k;b_1,\,b_2,\,b_3).
\end{equation}
With $\epsilon=2k+1-n\in\{0,1\}$ we have
$k^2-(k-1)^2-\epsilon^2=n-2$ and $m_D=k+\epsilon>0$.
Since $k\ge3$, \eqref{dioph} holds. Hence $X_n^{\rm inc}$ is
simply connected and String by \sect{incidence}, and Ricci-positive
by Theorem~\ref{geometric}. By \eqref{incsigma} and \eqref{inctwist}
its class lies in $J_{4n}$ with $\A_2>0$, proving \eqref{incsplit}
by \mainresult.

More generally take $t\ge0$ integral with $t\equiv n-1\bmod2$ and set
\[
 k=(n-1+t^2)/2,\qquad (b_1,b_2,b_3)=(k-1,t,0).
\]
Then $2(k-t)=(t-1)^2+n-2>0$ and $2k-1-t^2=n-2$.
The least such $t$ gives \eqref{incparams}. As $t\to\infty$,
$m_D=3k+1-n\to\infty$. The lower bound
$\A_2(X)\ge2\binom{m_D+2n-8}{2n-8}$ following \eqref{inctwist}
therefore gives infinitely many distinct images modulo $\calC$.

Choose a basis of $\calC_{4n}$ from the Cayley plane bundles over
smooth Fano complete intersections of \mainresult. Their total
spaces are simply connected by Lefschetz and the homotopy sequence,
and Ricci-positive by \cite{Y,N,Poor}. Adjoin $[X_n^{\rm inc}]$.
In dimensions $16$, $20$ use the first two complete intersections in
Table~\ref{exceptions}, simply connected by Lefschetz and
Ricci-positive by \cite{Y}. Their Witten genera vanish by
the cusp form bound in \sect{evidence}. Their Newton numbers
$s_4=8(12-3\cdot2^8)$ and $s_5=6(13-2^{10}-3^{10})$ are nonzero,
so each spans the corresponding one-dimensional kernel. In the remaining positive dimensions
$J_d=0$ by \eqref{dim} and \eqref{poly}.
\end{proof}

For instance, the resulting indices $\A_2$ in dimensions
$24$, $28$, $32$, $36$ are $1694$, $876$, $21\,596$, $9376$. The first of these
comes from the second row of Table~\ref{numbers}. At $n=6$
one may use the simpler $X_0$ instead. For $4n\notin\Sigma$ we have
$[X_n^{\rm inc}]\in J_{4n}\setminus\calD_{4n}$ by \eqref{membership}.

\subsection{Proof of Theorem E in dimension 24}\label{numberssec}
\begin{proof}[Basis assertion, assuming Theorem~\ref{geometric}]
For a String $24$-manifold $M$ put $a_M=\A_2(M)$ and $s_M=\sigma(M)/8$.
The first is integral by \eqref{indices}, the second by Han and
Huang \cite{HH22}, Lemma~2.2. For a direct proof, note that
$v_1=v_2=v_4=0$ for the Wu classes of $M$ since $M$ is Spin
and $w_4=\lambda\bmod2=0$. The Adem relations give
\[
 \mathrm{Sq}^{12}=\mathrm{Sq}^4\mathrm{Sq}^8+
 \mathrm{Sq}^{11}\mathrm{Sq}^1+\mathrm{Sq}^{10}\mathrm{Sq}^2,\qquad
 \mathrm{Sq}^{10}=\mathrm{Sq}^2\mathrm{Sq}^8+\mathrm{Sq}^9\mathrm{Sq}^1 .
\]
Since $\mathrm{Sq}^{2j+1}=\mathrm{Sq}^1\mathrm{Sq}^{2j}$, each term
after substitution begins with $\mathrm{Sq}^1$, $\mathrm{Sq}^2$ or
$\mathrm{Sq}^4$. Hence $x^2=\mathrm{Sq}^{12}x$ pairs trivially with
$[M]$ for $x\in H^{12}(M;\Z/2)$. The even unimodular middle
intersection form has signature divisible by eight.

\smallskip\noindent\emph{A Cayley plane bundle with signature eight.}
On $G_0=\mathrm{Gr}(2,6)$ let $U$, $Q$ be the tautological and quotient
bundles and put $H=\det U^*$, $h=c_1(H)$, $c=c_2(U)$.
A section $B$ by four general Pl\"ucker hyperplanes is smooth and
simply connected by Bertini and Lefschetz. On $G_0$ we have
$TG_0=6U^*-\operatorname{End}U$ in complex $K$-theory,
$c_1(Q)=h$ and $c_2(Q)=h^2-c$. The virtual bundle $TG_0-4H$
and the bundle $Q\oplus H$ both have first Chern class $2h$,
so their realifications are Spin. Their first Pontryagin classes
are $-4c$ and $2c$, respectively. Since the Schubert cells give
free integral $H^4(G_0;\Z)$, their $\lambda$-classes are $-2c$
and $c$. Restriction gives $c_1(B)=2h$ and $\lambda(TB)=-2c$.
Hence $B$ is Spin Fano, admits positive Ricci curvature by \cite{Y}
and has $\A(B)=0$.
Two general sections of $U^*$ cut out the Pl\"ucker quadric
$\mathrm{Gr}(2,4)$, so
\[
 \int_B c^2=\int_{G_0} h^4c^2=2,\qquad
 \sigma(B)=\int_B\lambda(TB)^2-224\A(B)=8 .
\]
Split off a trivial line from $(Q\oplus H)_\R|_B$, possible since
$10>8$. Extend the Spin frame bundle of the remaining nine-plane,
with $\lambda=c$, along $\Spn(9)\subset F_4$.
The associated Cayley plane bundle $P$ is String by \eqref{cancel}
since $f^*a=c$. It is simply connected and Ricci-positive
\cite{N,Poor}, with $\W(P)=\A_2(P)=0$ and $\sigma(P)=8$
by \eqref{indexidentity} and \cite{CHS}.

\smallskip\noindent\emph{An incidence manifold with $\A_2=1$.}
On $T=(S^4)^3$ let $H_i$ be the three pulled-back quaternionic
Hopf lines, $u_i=-c_2((H_i)_\C)$ and $\omega=u_1u_2u_3$, with $\int_T\omega=1$.
To construct a quaternionic rank-three bundle $V$ with $\ch(V_\C)=6-\omega$,
consider $-\prod_{i=1}^3((H_i)_\C-\C^2)$. It lifts to a virtual
quaternionic bundle since each tensor product of three quaternionic
structures squares to $-1$, also for the trivial factors. Adding a
complement of the negative summand to both terms makes that summand
trivial. Stabilize and split off trivial quaternionic lines down to
rank three, possible at each rank $r>3$ since $4r>12$.
Now $\ch((H_i)_\C)=2+u_i$ gives the desired character.
Since $H^*(T;\Z)$ is free abelian, Newton's identities give
$c_2(V_\C)=c_4(V_\C)=0$ and $c_6(V_\C)=120\omega$.

Take $B=\HP^2\times T$, pull $V$ back and let $E$ be the tautological
line from $\HP^2$. Put $l=-c_2(E_\C)$, $\int_{\HP^2} l^2=1$.
The base is simply connected, Spin and Ricci-positive.
By \sect{incidence} and stable parallelizability of spheres,
$p(TB)=(1+l)^6/(1+4l)=1+2l+7l^2$ and $\lambda(TB)=l$.
Thus any transverse section of $N=\operatorname{Hom}_\HH(E,V)$
gives a simply connected String manifold $X_*$ by \sect{incidence},
Ricci-positive by Theorem~\ref{geometric}.
The roots $y\pm x_i$, $y^2=l$, give
\[
 e(N)=\prod_i(l-x_i^2)=120\omega,\qquad p_1(N)=6l,\qquad p_2(N)=15l^2 .
\]
Thus $\int_D l^2=120$, $p_1(TD)=-4l$ and $p_2(TD)=16l^2$ by
adjunction. Equation~\eqref{incsigma} gives $\W(X_*)=0$ and
\[
 \A_2(X_*)=\A(D)=\frac{(7\cdot16-4\cdot16)120}{5760}=1,\qquad
 \sigma(X_*)=\sigma(D)=4\cdot120-224\A(D)=256 .
\]

\smallskip\noindent\emph{The integral basis.}
Since $\dim_\Q J_{24}=2$ by \eqref{dim} and the pairs $(0,1)$,
$(1,32)$ have determinant $-1$, $[P]$ and $[X_*]$ form a rational
basis. Solving for the coefficients of $[M]\in J_{24}^{\Z}$ gives
\[
 \boxed{\ [M]=a_M[X_*]+(s_M-32a_M)[P].\ }
\]
Both coefficients are integers. Hence $[P]$ and $[X_*]$ form a
$\Z$-basis of $J_{24}^{\Z}$, and the map $[M]\mapsto(a_M,s_M)$
identifies this lattice with $\Z^2$.
\end{proof}

Replacing the virtual quaternionic bundle by its $m$-fold multiple
gives a simply connected Ricci-positive representative of $(m,32m)$
for every $m\in\Z$.

\paragraph{Comparison with Han and Huang.}
Building on Gorbounov and Mahowald \cite{GM95} and Mahowald and
Hopkins \cite{MH02}, Han and Huang \cite{HH22}, Theorem~1 and (2.4),
identify integral String bordism in degree $24$ with $\Z^4$ via
$(\A,\A_1/24,\A_2,\sigma/8)$. Comparing the last two coordinates
in \sect{bases} gives $[P]=[M_4]$ and $[X_*]=-[M_3]+60[M_4]$.
The metrics constructed here are on $P$ and $X_*$.

\paragraph{The split quadric family.}
Now take $n=6$ in \eqref{dioph}.
Write $d_1$, $\ldots$, $d_7$ for the degrees $2$, $k\pm b_i$, and put
\[
 N=\prod_jd_j,\qquad a=12-\sum_jd_j^2,\qquad
 c=\tfrac12\left(a^2-12+\sum_jd_j^4\right).
\]
Then $\int_D h^4=N$, $p_1(D)=ah^2$ and $p_2(D)=ch^4$.
With $C=\sum_{i<j}b_i^2b_j^2$, expansion gives
$a=16-8k^2$ and $c=42k^4-160k^2+146-2C$.
By \eqref{incsigma},
\begin{equation}\label{values}
 \A_2(X)=N\frac{7a^2-4c}{5760},\qquad
 \sigma(X)=N\frac{7c-a^2}{45}.
\end{equation}
For the seven quadrics $m_D=1$ and the twelve independent linear
forms give $\A_2(X_0)=24$. Formula~\eqref{values} gives
$\sigma(X_0)=2816$, proving \eqref{D24split} by \mainresult{}
and \resultB{}.

\begin{table}[!htb]
\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{crrrrrr}
\toprule
$(k;b_1,b_2,b_3)$&$N$&$a$&$c$&$\A_2(X)$&$\sigma(X)$&$\chi(X)$\\
\midrule
$(2;0,0,0)$&128&$-16$&178&24&2816&13\,208\\
$(3;2,1,0)$&720&$-56$&2100&1694&185\,024&1\,717\,944\\
$(4;2,2,2)$&3456&$-112$&8242&32\,904&3\,467\,520&44\,095\,128\\
$(7;6,3,0)$&50\,960&$-376$&92\,500&5\,482\,022&573\,157\,312&10\,731\,870\,264\\
\bottomrule
\end{tabular}
\caption{Indices and Euler characteristics. In each row $\A=\A_1=\W=0$.}\label{numbers}
\end{table}

\begin{prop}\label{integral}
In the coordinates $(a_X,s_X)$ the split quadric family generates
the subgroup of $J_{24}^{\Z}$
\[
        \{(r,s)\in\Z^2:r\equiv0\pmod2,\quad s\equiv20r\pmod{128}\}.
\]
\end{prop}
\begin{proof}
By \eqref{inctwist}, $a_X$ is even. From \eqref{values} we find
\[
            15(s_X-20a_X)=-N(C+5k^4-24k^2+31).
\]
Here $N=2\prod_i(k^2-b_i^2)$. For even $k$, reducing
\eqref{dioph} modulo four forces all $b_i$ even,
so $128\mid N$. For odd $k$ exactly one $b_i$ is odd, and
$16\mid N$ since $k^2-b_i^2$ for this $i$ is divisible by eight.
Now $k^2\equiv1\pmod8$ and the two even squares sum to $4$ modulo
eight, so $C\equiv4\pmod8$. The parenthesis is divisible by eight.
This proves containment in the stated lattice of index $256$.
In Table~\ref{numbers} the first row paired with the second and
third gives determinants $-41\,216$ and $-1\,179\,648$ in the coordinates $(a_X,s_X)$.
Thus the first two rows form a rational basis, and the index divides
the greatest common divisor $256$, proving equality.
\end{proof}

This proves the index assertion of \resultE{}. For instance,
$[X_0]=24[X_*]-416[P]=-24[M_3]+1024[M_4]$.
The incidence subgroup is generated by $(2,40)$ and $(0,128)$.
Adjoining the Cayley plane bundle of \eqref{newton24}, with coordinates
$(0,4)$, gives the subgroup $2\Z\oplus4\Z$ of index eight.
Adjoining $[P]=(0,1)$ instead leaves precisely the condition
$a_X\equiv0\pmod2$. For $k\le200$ the $2551$ solutions up to signs
and permutations give distinct integral classes (\texttt{incidence.py}).

\paragraph{Pontryagin numbers.}
In the basis of Han and Huang, $[X]=-a_X[M_3]+(s_X+28a_X)[M_4]$.
Since $p_1(X)=0$, their Theorem~2.1 \cite{HH22} and \eqref{values}
give all potentially nonzero Pontryagin numbers
\begin{equation}\label{pnums}
 \begin{pmatrix}p_2^3\\p_2p_4\\p_3^2\\p_6\end{pmatrix}[X]
 =
 \begin{pmatrix}155\,520&3888\\108\,000&2868\\0&200\\56\,160&1958\end{pmatrix}
 \begin{pmatrix}-a_X\\s_X+28a_X\end{pmatrix}
 =
 N\begin{pmatrix}-1080&108\\-666&75\\100&0\\-113&39\end{pmatrix}
 \begin{pmatrix}a^2/16\\c\end{pmatrix}.
\end{equation}
In particular $p_2^3[X]=216N(k^4-C-7)$.

For a direct verification of \eqref{pnums}, put $h=1$ by
homogeneity and $H_d(t)=1+2(u+d)t+(u-d)^2t^2$.
The roots in \sect{incidence} give
\[
 \sum_j p_jt^j=\frac{(1+t)^{12}\prod_i H_{b_i^2}(t)}
                         {(1+4t)(1+4ut)H_{k^2}(t)} .
\]
For a Pontryagin monomial $M$ of weight six take twice the
coefficient of $u^2$ in $(k^2-u)M$ modulo $\prod_i(u-b_i^2)$,
using $e(\mathcal N)=k^2-u$ and the degree of the quadric.
Explicitly, for $u^j$ the reduced coefficient $L_j$ satisfies
\[
 L_0=L_1=0,\quad L_2=1,\qquad
 L_{j+3}=(k^2-4)L_{j+2}-CL_{j+1}+b_1^2b_2^2b_3^2 L_j .
\]
For example $p_2=6u^2+24u+2C+8k^2-14$ gives the displayed value of
$p_2^3[X]$ by this recurrence.

Conversely \sect{fromp} recovers $\A=\A_1=0$ and \eqref{values}
from these numbers. For instance
$p_3^2[X]=25p_1^2[D]/4$ also follows from \eqref{deg24}.
With $a_6$ as in \sect{fromp}, the full series takes the form
\[
 \W(X)=\frac{a_6\,s_6[X]}{691}
       \big(691E_{12}-441E_4^3-250E_6^2\big)=0,
 \qquad s_6[X]=-858Na^2/16 .
\]
Here the parenthesis vanishes by the weight-twelve Eisenstein identity.

\paragraph{Euler and Stiefel--Whitney numbers.}
Additivity over the two strata, using compactly supported Euler
characteristics and $\chi(B)=12$, gives
\[
 \chi(X)=2\chi(B)+\chi(D)
        =24+N[h^4]\frac{(1+h)^{12}}{\prod_j(1+d_jh)} .
\]
For $X_0$ we obtain $\chi(D)=13\,184$ and $\chi(X_0)=13\,208$,
whereas $\chi(Y_{(2,2,0,0)})=3\chi(D)=39\,552$. Even the Euler
characteristic distinguishes the two ends of this bordism.

Every Stiefel--Whitney number vanishes. Reducing classes
modulo two, we have
\[
 w(TX)=(1+h)^{12}\frac{\prod_i(1+u+x_i^2)}{1+u+y^2}\Big|_X.
\]
Each quaternionic Hom summand is a Spin four-plane with top class
its Euler class modulo two. The endomorphism bundle also has a
trivial real line and hence total class one. Every monomial thus
lifts to a polynomial in $h$, $u$. Multiplying by $y^2-u$ and integrating
along $\Pi$ gives a multiple of $h^{10}$ on $B$, whose integral is even.

\paragraph{Direct checks of the two integral generators.}
For the base $B$ of $P$, use the Grassmannian integration rule
of \sect{grass} with Chern roots $x,y$ of $U^*$. Then
\[
 \int_B f=[x^5y^4](x-y)(x+y)^4 f,\qquad
 s_j(TB)=6(x^{2j}+y^{2j})-2(x-y)^{2j}-4(x+y)^{2j}.
\]
This gives $(c^2,p_1^2,p_2)[B]=(2,32,56)$, hence
$\A(B)=0$, $\sigma(B)=8$. Also $p_1((Q\oplus H)_\R)=2xy$,
as required for the String cancellation on $P$.

For the Spin nine-plane $W$ used to construct $P$ we have $\int_Bp_1(W)^2=8$. Put
$s=s_2[B]=-80$. For $|I|=6$ the pushforward in \eqref{local} lies in
$H^8(BF_4;\Q)$, generated by the square of the degree-four class.
It restricts to a multiple of $p_1^2$ on $B\Spn(9)$, hence evaluates
on $B$ as $T_I=8V_I(w)/(\sum w_i^2)^2$ for any regular cocharacter $w$.
For $|I|=4$ it is constant. Additivity gives
\[
 \begin{aligned}
 s_2^3[P]&=T_{(2,2,2)}+3sV_{(2,2)},& s_2s_4[P]&=T_{(2,4)}+sV_{(4)},\\
 s_3^2[P]&=T_{(3,3)},&s_6[P]&=T_{(6)} .
 \end{aligned}
\]
At both $w=(2,4,8,16)$ and $(2,4,8,18)$ conversion using $p_1(P)=0$
gives
\[
 (p_2^3,p_2p_4,p_3^2,p_6)[P]=(3888,2868,200,1958),
\]
the $M_4$ column in \eqref{pnums}.

For $X_*$ use the classes $l,\omega$ defined above. Multiply by $l-u$
and extract $[l^2\omega u^2]$ in $\Z[l,\omega,u]/(l^3,\omega^2,u^3+120\omega)$. With $a=(1+ut)^2$, $b=2(1-ut)$,
the Pontryagin polynomial $p_t=\sum_j p_jt^j$ satisfies
\[
 p_t(TX_*)=
 \frac{(1+2lt+7l^2t^2)\big(a^3-120\omega t^3(b^3-3ab)\big)}
 {(1+4ut)\big((1+(u+l)t)^2-4ult^2\big)} .
\]
Indeed the second factor of the numerator is
$\prod_i(a+btx_i^2+t^2x_i^4)$, since the elementary symmetric
functions of the $x_i^2$ are $0,0,-120\omega$. The two denominator
factors remove $\operatorname{End}_\HH(\mathcal L_0)$ and
$\mathcal N$. Expansion gives $p_1=0$ and
\[
 (p_2^3,p_2p_4,p_3^2,p_6)[X_*]=(77\,760,64\,080,12\,000,61\,320).
\]
These are exactly the entries for $-[M_3]+60[M_4]$ in the first
matrix of \eqref{pnums}. By \sect{fromp} they give
$\W(X_*)=0$, $\A_2(X_*)=1$ and $\sigma(X_*)=256$ independently
of the bordism calculation (\texttt{additional\_checks.py}).

\subsection{The normal model and its link}\label{qlink}
We now prove Theorem~\ref{geometric}. Put $d=\dim X=\dim B+4$.
If $D=A^{-1}(0)$ is empty, $X=\HP((\im A)^\perp)$ and shrinking
the $\HP^1$ fibres of a connection metric suffices
\cite{hisR}, Proposition~2.7. Otherwise transversality gives
$\dim D=d-16$, so $d\ge16$. For $d=16$ the zeros are isolated.
In this case omit the $TD$ block throughout and attach a cap at
each of the finitely many zeros.

The boundary of a tube of $\HP(V|_D)$ is a bundle over $D$ whose
fibre $L$ admits two sphere fibrations
\[
 S^7\longrightarrow L\longrightarrow\HP^2,\qquad
 \HP^1\longrightarrow L\longrightarrow S^{11}.
\]
At unit scale their connection metrics agree. We fill the first
fibration by hemispheres. On the exterior we let the $\HP^1$
fibres of the second grow more slowly than the normal spheres.
A conformal change supplies positive Ricci curvature along $D$
and allows the two pieces to be joined in a single gluing.

\paragraph{Coordinates.}
Choose a tubular neighbourhood embedding of the normal bundle of
$D$ in $B$. Along the images of radial segments, transport $E$, $V$
unitarily back to $D$. In these identifications the tubular
projection together with $A$ identifies a neighbourhood of $D$
with a neighbourhood of the zero section of
$\operatorname{Hom}_\HH(E,V)|_D$, by transversality and compactness.
In unitary frames write $a\in\HH^3$ for the image of the unit
generator of $E$, and $r=|a|$. After rescaling the incidence tube
has fibre
\[
 F=\{(a,\,\ell)\in\HH^3\times\HP^2: |a|\le1,\ a\perp\ell\},
 \quad L=\partial F,\qquad (g,\,q)(a,\,\ell)=(gaq^{-1},\,g\ell)
\]
for $(g,q)\in\Sp(3)\times\Sp(1)$. Here $F$ is the unit disk
bundle of $\ell^\perp$ over $\HP^2$, and the boundary identification
uses $(a/|a|,\ell)$. Fix frame connections over $D$. A superscript
$\nabla$ extends a fibre tensor by zero on horizontal spaces.

Choose a Ricci-positive metric $g_B$ on $B$ and put $g_D=g_B|_D$.
On the preliminary tube we can arrange $g_B=g_D+|da|^2$ at
the zero section. In the tubular splitting of $TB|_D$ choose a bundle
automorphism fixing $TD$ pointwise and sending the normal summand
isometrically to the $g_B$-orthogonal complement. Its normal block
can be chosen positive definite by taking a positive square root.
Join this upper triangular automorphism to the identity by the
linear path $J_t$ starting at $J_0=I$. Since $\dot J_tJ_t^{-1}$
annihilates $TD$, applying it to the normal variable, lifting by
the connection and cutting off gives a vector field vanishing on
$D$ with linearization $\dot J_tJ_t^{-1}$ there. Its flow has
derivative $J_t$ along $D$. Pull back $g_B$ by the time-one map,
leaving $A$ fixed.

With this normalization and the connections fixed, first choose
a sufficiently small tube radius $R$. Take $A_0>0$ small enough
to cut off the exponent $-A_0r^\nu$ on $[R/2,R]$ while preserving
positivity there. Then choose $r_0$ so that the conformal gain
dominates the curvature loss on $[r_0,2r_0]$ in the transition to
the normal metric. Finally take $\rho$ small. The tube metric
\eqref{gcone} occupies $[\rho,r_0]$ and the cap attaches at $r=\rho$.
This last choice determines $\eps,\tau,\delta$ and $b$.

\paragraph{Connection metrics.}
On an associated bundle with fibre metric $\gamma$ preserved by parallel
transport the fibres are totally geodesic. Let $X$, $Z$ be unit horizontal
and vertical vectors, $(E_i)$ a horizontal orthonormal frame and
$F_{XY}=\Omega(X,Y)^\#=-[X,Y]^{\rm vert}$ the field of the connection
curvature on basic lifts. Set
\[
 Q_X=\sum_i|F_{XE_i}|_\gamma^2,\quad
 P_Z=\sum_{i,j}\langle F_{E_iE_j},Z\rangle_\gamma^2,\quad
 J_X=\sum_i((\nabla^{\rm ad}_{E_i}\Omega)(E_i,X))^\# .
\]
The last sum uses the base and adjoint connections.
The submersion formulas \cite{ON} give horizontal and vertical
Ricci corrections $-Q_X/2$ and $P_Z/4$ to the base and fibre
respectively, cf.~\cite{hisR}, (2.6). With our curvature convention the mixed
entry is $-\langle J_X,Z\rangle_\gamma/2$. Indeed the integrability tensor
is $-F/2$, and its horizontal divergence uses only $\nabla^{\rm ad}\Omega$,
since $(\nabla_X Z)^{\rm vert}=[X,Z]$ for a basic $X$ by total
geodesy. In a gauge parallel at the base point the horizontal
derivative of $-F/2$ is therefore $-(\nabla^{\rm ad}\Omega)^\#/2$.
The vertical trace in the mixed entry vanishes by total geodesy.
If the fundamental fields of unit Lie algebra elements have
length $O(\eta)$, the diagonal corrections are $O(\eta^2)$
and the mixed term is $O(\eta)$ for fixed compact base and
connection. No vertical derivatives enter these bounds.

Normalize the projective metrics by the Hopf maps from unit spheres,
so $\Ric_{\HP^j}=(4j+8)g_{\HP^j}$. On $L$ project the flat connection
to $\ell^\perp$ and $a^\perp$ for the two fibrations. Let $h_v(t)$
have standard base and round $S^7$ fibres of radius $t$, and $h_a(s)$
have unit round base and fibre metric $s^2g_{\HP^1}$.

\begin{lem}\label{qpath}
The two families meet at $h_v(1)=h_a(1)=h_\circ$. For $0<s\le1$ and $0<t\le1$
both satisfy $h\le h_\circ$ and $\Ric_h\ge8h$.
\end{lem}
\begin{proof}
At $(e_1,[e_2])$ choose variations of the two unit vectors of
the form $(\eta,x,y)$ and $(-\bar x,0,w)$, with $\eta\in\operatorname{Im}\HH$
and $x$, $y$, $w$ in $\HH$. The squared length coefficients on these
four blocks are $(t^2,1,t^2,1)$ and $(1,1,1,s^2)$ by projection.
The action is transitive. The stabilizer
$(\operatorname{diag}(q,u,v),q)$ acts by conjugation on $\eta$ and
through three distinct pairs of factors on $x$, $y$, $w$.
These four real representations are irreducible, pairwise
inequivalent and nontrivial. Hence invariant symmetric tensors
are scalar on each block, with no cross terms, and there are
no invariant one-forms. The Ricci eigenvalues in unit frames are
\[
\begin{array}{c|cccc}
 &\eta&x&y&w\\ \hline
 h_a(s)&10&10-2s^2&10-2s^2&12/s^2+2s^2\\
 h_v(t)&6/t^2+4t^2&16-8t^2&6/t^2+2t^2&16-2t^2 .
\end{array}
\]
Differentiating $I-aa^*$ gives curvature
$UV^*-VU^*$ for the projected variations $U=(x,y)$, $V=(x',y')$.
Its field on the line is $y\bar x'-y'\bar x$, whose squared norm
sums to $4(|x|^2+|y|^2)$ over a real orthonormal basis at unit scale.
The ordered vertical contraction then has trace $32$, hence
value $8$ on each unit vector in the four-space. Both corrections
scale by $s^2$ in unit frames. This gives the first row.
For $h_v(t)$ the horizontal blocks $x$, $w$ have entries
$16-Ct^2$ and the vertical blocks $\eta$, $y$ have entries
$6/t^2+Ct^2$. The first row at $s=1$ determines each constant
at $t=1$. All four entries are decreasing on $0<t\le1$.
In the first row the smallest entry is $10-2s^2$.
\end{proof}

\subsection{The cap and the normal tube}\label{inner}
With $\Delta=\operatorname{tr}\Hess$, in dimension $d$ write
\begin{equation}\label{confric}
 \Ric_{e^{2v}g}-\Ric_g
 =-(d-2)(\Hess_g v-dv\otimes dv)
  -(\Delta_g v+(d-2)|dv|_g^2)g=:\mathcal R_d(g,v).
\end{equation}
In a connection metric the Hessian of an invariant fibre function
has only the fibre block. Horizontal lifts and their brackets
annihilate the function and $\nabla_Z X$ is horizontal. We use unit
frames before the conformal change when estimating its effect.

\paragraph{The cap.}
Identify each disk of $F$ with a unit round hemisphere by sending
its radial variable $|a|$ to the polar distance $\psi=\pi|a|/2$.
The connection metric $\widehat\gamma=d\psi^2+h_v(\sin \psi)$ is smooth at
the pole. Its radial Ricci entry is $7$, and the angular vertical
entries over $\HP^2$ are $7+4\sin^2\psi$, $7+2\sin^2\psi$ by the curvature
contractions of Lemma~\ref{qpath}, since the induced fields have
lengths multiplied by $\sin \psi$. The horizontal loss is likewise
$\sin^2\psi$ times the loss on the equator. Mixed terms vanish by
isotropy, so $\Ric_{\widehat\gamma}\ge7\widehat\gamma$.

Put $u_F=\psi^2-\pi^2/4$ and $\gamma_F=e^{u_F/8}\widehat\gamma$.
The Hessian of $u_F$ for $\widehat\gamma$ has entries $2$, $2\psi\cot \psi$, $0$
of multiplicities $1$, $7$, $8$, so $2\le\Delta u_F\le16$ and
$|du_F|\le\pi$. Thus \eqref{confric} in dimension sixteen gives
\[
 \Ric_{\gamma_F}\ge(7-44/16-14\pi^2/256)\widehat\gamma\ge3\gamma_F,\quad
 \Hess_{\gamma_F}u_F\ge0,\quad \Delta_{\gamma_F}u_F\ge2 .
\]
Indeed the only decreasing Hessian entry in the old frame becomes
$2-\psi^2/4$, and $\Delta_{\gamma_F}u_F=e^{-u_F/8}
(\Delta_{\widehat\gamma}u_F+14|du_F|_{\widehat\gamma}^2/16)$.

On the associated $F$-bundle over $D$ take the metric with constants $f$, $\tau$, $b$
\begin{equation}\label{capmetric}
 e^{-2b u_F}(f^2g_D+\tau^2 \gamma_F^\nabla),\qquad
 1/2\le f\le2,\quad 0<\tau\le1,\quad b>0.
\end{equation}
The connection metric has Ricci curvature bounded below by $-C$
since fundamental fields have length $O(\tau)$. As
$\Hess_{\gamma_F}u_F\ge0$ and $\Delta_{\gamma_F}u_F\ge2$, the linear terms
of \eqref{confric} gain at least $2b/\tau^2$ in every direction.
The gradient is bounded on $(F,\gamma_F)$, so the net gain is at least
$(2b-C_d b^2)/\tau^2$. Thus $b\to0$ and $b/\tau^2\to\infty$
suffice for positivity, even along $D$.

The boundary metric is
$f^2g_D+\tau^2h_\circ^\nabla$. With outward shape operator
$\nabla N$, the principal curvatures along $D$ and $L$ are
\begin{equation}\label{capslopes}
          -\pi b/\tau,\qquad (\pi/16-\pi b)/\tau ,
\end{equation}
since the equator is totally geodesic for $\widehat\gamma$ and the
outward derivative of $u_F$ there is $\pi$.

\paragraph{The tube.}
Cut at $r=\rho>0$. On $\rho\le r\le r_0$ take
\begin{equation}\label{gcone}
 e^{-2A_0 r^\nu}(g_D+\gamma^\nabla),\qquad
 \gamma=\frac{dr^2}{p^2}+r^2 h_a(s),\qquad
 s=c/r,\qquad \nu=1-\frac1{d-1},
\end{equation}
with $A_0>0$ and positive radial functions $p$, $c$. The choice of
$\nu$ keeps the radial conformal gain positive while making
$r^{\nu-2}$ grow faster than the transition loss of order $r^{-1}$
in \sect{outer}. A dot denotes differentiation in $\log r$. Put $q=\dot c/c$, $\mu=\dot p/p$. In increasing arclength
the shape is $S=(p/r)\operatorname{diag}(I_{11},qI_4)$.
The radial Ricci entry of $\gamma$ is $-\tr(S'+S^2)$ and the slice
Ricci endomorphism is corrected by $-S'-(\tr S)S$ with
$'=p\,d/dr$ \cite{hisR}, Lemma~2.1. Hence by Lemma~\ref{qpath}
the unit entries of $r^2\Ric_\gamma$ satisfy
\begin{equation}\label{entries}
\begin{aligned}
 \text{radial}\quad&=p^2\big(4q(1-q)-4\dot q-(11+4q)\mu\big),\\
 S^{11}\text{ directions}\quad&\ge10-2s^2-p^2(10+\mu+4q),\\
 \HP^1\text{ directions}\quad&=12/s^2+2s^2-p^2\big(\dot q+(10+\mu+4q)q\big).
\end{aligned}
\end{equation}
The radial mixed term vanishes by invariance.

We need $s=1$ at the cut and a small fibre radius $c$ on the fixed
exterior, with $p$ increasing to restore the normal metric. With
constant $c$ the radial bracket would be $-11\mu$. To compensate
for this loss we let $c$ grow as a power of $p$, so that the
positive term $4q(1-q)$ and the loss are both of order $q$. Take
\begin{equation}\label{tubeprofile}
 p=\frac1{1+7(\rho/r)^{1/14}},\qquad c=\rho(8p)^7,\qquad
 q=\tfrac12(1-p),\quad\mu=q/7,\quad\dot q=-pq/14 .
\end{equation}
At $r=\rho$ we have $p=1/8$ and $s=1$. Now the radial bracket
is $q(1+18p)/7$. The logarithmic derivative of $s^2/(1-p)$ is
$2q-2+p/14=-1-13p/14$, so $s^2\le(8/7)(1-p)\le1$.
The second bound in \eqref{entries} is therefore at least
$(1-p)(10+10p-16/7-29p^2/14)>0$. The last entry exceeds
$12-(10+1/14+2)/2=167/28$. Hence $\Ric_\gamma>0$.

It remains to control the directions along $D$ uniformly as
$\rho\to0$. The fundamental fields over $D$ have length $O(r)$ since
$h_a(s)\le h_\circ$. Thus the mixed terms are $O(r)$ and
$\Ric_{g_D+\gamma^\nabla}\ge-C(g_D+\gamma^\nabla)$ independently of $\rho$.
In units of $\nu p^2 r^{\nu-2}$ the Hessian of $r^\nu$ has entries
$(0_{TD},\nu-1+\mu,I_{11},qI_4)$. Its trace in these units is
$10+\nu+\mu+4q$. The linear gain from \eqref{confric} in units of
$A_0\nu p^2 r^{\nu-2}$ is thus at least $10$ in every direction,
since the choice $(d-1)(\nu-1)=-1$ makes the radial entry
$10+(d-1)\mu+4q$. The quadratic loss in
the same units is at most $(d-2)A_0\nu r^\nu$. Thus for fixed
$A_0$ and sufficiently small $r_0$ the full Ricci tensor has
lower bound $5A_0\nu r^{\nu-2}/64-C>0$ in the original unit frames,
uniformly in the cut, since $p\ge1/8$.

\subsection{The compact exterior}\label{outer}
Recall $\mathcal U=(\im A)^\perp$ on $B\setminus D$. For a small
fixed tube radius $R$ use on $0<r\le R/2$ the connection obtained
by projecting the pulled-back connection of $V|_D$ to $a^\perp$.
On $[R/2,R]$ use a smooth cutoff, constant near both endpoints,
to interpolate affinely between this connection and a fixed
quaternionic metric connection on $\mathcal U$. This choice is
independent of $r_0$, $\rho$.
Write $h^\nabla$ for the vertical metric of $\HP(\mathcal U)$ with
standard fibre $\HP^1$. Parallel transport of $a$ and $\ell$ along
$D$ preserves orthogonality, since the additional right action on
$a$ changes only the generator of its line. Radial transport fixes
$a^\perp$ and angular transport uses the projected connection of
\sect{qlink}. Thus for $0<r\le R/2$ we have on the link bundle
$r^2 h_a(s)^\nabla=r^2g_{S^{11}}^\nabla+c^2h^\nabla$.

\paragraph{Shrinking the regular fibres.}
On a fixed compact base take a metric $g$ and functions $\omega>0$, $v$.
Using their pullbacks, write
\begin{equation}\label{extmetric}
 e^{2v}(g+\eps^2 \omega^2 h^\nabla)
   =e^{2(v+\log \omega)}(\omega^{-2}g+\eps^2 h^\nabla).
\end{equation}
Put $g'=\omega^{-2}g$ and $v'=v+\log\omega$. In unit frames for
the connection metric $g'+\eps^2 h^\nabla$, the Hessian of $v'$
has horizontal block lifted from $g'$ and zero vertical block by
total geodesy. Its mixed block is $O(\eps)$ since the vertical
part of the horizontal derivative of the gradient is given by
the integrability tensor. In particular the Laplacian is
$\Delta_{g'}v'$. By \eqref{confric} and \sect{qlink}
the horizontal Ricci block of \eqref{extmetric} is
\begin{equation}\label{baseineq}
             \Ric_{g'}+\mathcal R_d(g',v')+O(\eps^2).
\end{equation}
Here $\mathcal R_d$ uses the total dimension $d$. The mixed block is
$O(\eps)$ and the vertical block is at least $12/\eps^2-O(1)$.
The Schur complement therefore changes the horizontal block by
$O(\eps^4)$. These bounds are uniform for smoothly convergent
data with positive limiting metric and $\omega$ bounded away
from zero. A positive horizontal limit suffices.

\paragraph{Returning to $g_B$.}
Cut $v=-A_0r^\nu$ off to zero on $[R/2,R]$ in the tube.
Take $2r_0<R/2$ and a fixed smooth cutoff $\theta$ in $r/r_0$,
one up to $r_0$ and zero from $2r_0$ onwards. Put
$g_{\rm mod}=g_D+dr^2+r^2g_{S^{11}}^\nabla$, the smooth normal
connection metric. On the compact region outside $r<r_0$ use
\eqref{extmetric} with
\[
 \begin{aligned}
 g&=(1-\theta)g_B+\theta\big(g_{\rm mod}+(p^{-2}-1)dr^2\big),\\
 \omega&=(1+\theta(p-1))^7,\qquad \eps=8^7\rho .
 \end{aligned}
\]
This extends \eqref{gcone} smoothly since $\eps \omega=c$ where $\theta=1$.
For fixed $r_0$ and $\rho\to0$, $p\to1$ smoothly on the cutoff
annulus by \eqref{tubeprofile}. Hence $\omega\to1$, $v'\to v$
and $g'\to g_0=(1-\theta)g_B+\theta g_{\rm mod}$. By
\eqref{baseineq} it remains to show
$H=\Ric_{g_0}+\mathcal R_d(g_0,v)>0$.

In normal Cartesian coordinates $y$ we have $r=|y|$. Since
$g_{\rm mod}-g_B=O(r)$, on $[r_0,2r_0]$ the bounds
$|\partial\theta|=O(r_0^{-1})$, $|\partial^2\theta|=O(r_0^{-2})$
give $\partial g_0=O(1)$ and $\partial^2g_0=O(r_0^{-1})$.
In particular $g_0=g_D+|dy|^2+O(r)$ with uniformly bounded first
derivatives on $[r_0,R/2]$. There
\[
 \Hess_{g_0}r^\nu=\nu r^{\nu-2}\big(|dy|^2+(\nu-2)dr^2+O(r)\big),
 \qquad \Delta_{g_0}r^\nu=\nu r^{\nu-2}(10+\nu+O(r)).
\]
The Christoffel term is $O(r^{\nu-1})$ and the normal rank
is twelve. The linear gain is at least $A_0\nu r^{\nu-2}(10-O(r))$
and the quadratic loss is $O(A_0^2 r^{2\nu-2})$. Choose $R$ small
for a net gain of at least $5A_0\nu r^{\nu-2}$ for $0<A_0\le1$.
Next choose $A_0$ small for the fixed outer cutoff by $\Ric_{g_B}>0$.
This gives $H>0$ from $2r_0$ outwards.

On $[r_0,2r_0]$ the derivative bounds give
\[
 H\ge(c_d A_0 r_0^{\nu-2}-C_1/r_0)g_0,\qquad
 \frac{A_0 r_0^{\nu-2}}{r_0^{-1}}=A_0r_0^{-1/(d-1)}\longrightarrow\infty .
\]
Here $c_d$ and $C_1$ are positive and independent of $r_0$.
The fixed cutoff in $r/r_0$ and the smooth metrics on the original
tube give the same derivative bounds on every transition annulus.
Fix $r_0$ small enough both here and in \sect{inner}. Now the
exterior and its connection are fixed. The positive lower bound
for $H$ on this compact set may depend on $r_0$. Smooth convergence
in \eqref{baseineq} suffices since we choose $\rho$ last.

\subsection{Gluing the cap to the exterior}\label{join}
At $r=\rho$ put $f=e^{-A_0\rho^\nu}$, $\delta=f\rho$ and
$z=A_0\nu\rho^\nu$. Since $s(\rho)=1$, taking $\tau=\delta$ in
\eqref{capmetric} matches the boundary metrics
$f^2g_D+\delta^2h_\circ^\nabla$. The outward normal on the exterior
is $-(8f)^{-1}\partial_r$, giving principal curvature $z/(8\delta)$
along $D$. To retain half of it after adding \eqref{capslopes}, take
\[
 \boxed{\quad b=\frac{z}{16\pi}\quad}\qquad\text{so that}\qquad
 \frac b{\delta^2}=\frac{A_0\nu}{16\pi}\,
 e^{2A_0\rho^\nu}\rho^{\nu-2}\longrightarrow\infty .
\]
As $b\to0$, the gain $(2-C_db)b/\delta^2$ dominates the fixed
Ricci loss on the cap.

On both sides the radial flow preserves the connection splitting,
so the mixed second fundamental forms vanish. Taking logarithmic
derivatives of the exterior length factors $e^{-A_0 r^\nu}(1,\,r,\,c)$
and using \eqref{capslopes} gives the following outward principal
curvatures, multiplied by $16\delta$.
\[
 \begin{array}{c|ccc}
 &TD&S^{11}\text{ directions}&\HP^1\text{ directions}\\ \hline
 \text{cap}&-z&\pi-z&\pi-z\\
 \text{exterior}&2z&2(z-1)&2(z-q(\rho))\\ \hline
 \text{sum}&z&\pi-2+z&\pi-2q(\rho)+z
 \end{array}
\]
All sums are positive since $z>0$ and $q(\rho)=7/16$.
For $d=16$ the $TD$ column is absent.

The signed distance collars preserve $(a/|a|,\ell)$ over $D$.
An increasing radial reparametrization, linear near the pole and
agreeing near the cut with the exterior radius as a function of
signed distance, identifies the glued manifold with $X$. Prescribe
its positive derivative on short end intervals and extend with total
integral $\rho$. Perelman's gluing theorem \cite{Perelman}, in the
form of \cite{hisR}, Proposition~2.11, gives a smooth Ricci-positive
metric on $X$. This proves Theorem~\ref{geometric} and completes
the proofs of \resultD{} and \resultE{}.\qed

\appendix

\section{Products of weighted projective spaces}\label{prod-sec}

Let $X$ be a nonempty smooth scheme-theoretic complete intersection of complex
dimension $N=\sum_i n_i-c>0$ in the smooth locus of
\[
 M=\prod_{i=1}^b\mathbb P(w_{i0},\,\ldots,\,w_{in_i}),\qquad n_i\ge1 ,
\]
with well-formed factors. The $c$ defining equations have
multidegrees $(d_{ai})_i$ with $d_{ai}\ge0$. Even for mixed equations,
vanishing of the rational $p_1$ will reduce the Pontryagin number
calculation to separate factors. For Witten vanishing in products
of ordinary projective spaces see also \cite{hisCH}.

Write
\[
 R_{\rm amb}=\mathbb Q[x_1,\,\ldots,\,x_b]/(x_i^{n_i+1}\mid 1\le i\le b),
 \qquad \ell_a=\sum_i d_{ai}x_i,\qquad F=\prod_a\ell_a ,
\]
where $x_i$ denotes the rational hyperplane class in complex
degree one. The power sums of the squared tangent roots are the
restrictions of
\[
 S_q=\sum_i\Big(\sum_j w_{ij}^{2q}\Big)x_i^{2q}
         -\sum_a\ell_a^{2q},\qquad q\ge1 ,
\]
by the Euler and normal sequences. For any ambient homogeneous polynomial
$P$ of complex degree $N$ we have
\begin{equation}\label{prod-integral}
 \int_X P=\frac{[x_1^{n_1}\cdots x_b^{n_b}]\,F P}
                  {\prod_{i,j}w_{ij}} .
\end{equation}
Indeed, raising the coordinates on $\prod_i\mathbb P^{n_i}$ to
their respective weights gives a finite map of degree $\prod_{i,j}w_{ij}$.
It is flat over the smooth locus by Cohen--Macaulayness of the
source, so the inverse image of $X$ is a complete intersection
of the stated multidegrees with its scheme multiplicities.
Consequently $F\ne0$ by positivity of the degree, and for
$p_1(TX)=0$ rationally we have
\begin{equation}\label{prod-p}
             S_1 F=0 \quad\text{in } R_{\rm amb}
\end{equation}
by testing against all complementary monomials. No injectivity of
restriction in degree four is assumed.

Put $m_i^0=\#\{a:d_{ai}>0\}$ and $r_i^0=n_i-m_i^0$.
For $k>1$ set
\[
 z_{ik}=\#\{a:d_{ai}>0,\ k\mid d_{ai}\}
                 -\#\{j:k\mid w_{ij}\}.
\]
At a point of $X$, fix homogeneous coordinates in all factors
except the $i$th. The equations independent of this factor remain satisfied. The
argument of Proposition~\ref{vanish} in the $i$th factor now gives
$z_{ik}\ge0$, since only equations counted in the first term can
cut the stratum of weights divisible by $k$. As in \eqref{sums},
\begin{equation}\label{prod-delta}
 [x_i^2]S_1=r_i^0+1-\delta_i,\qquad
 \delta_i=\sum_{k>1}J_2(k) z_{ik}\in\{0,\,3,\,6,\,8,\,\ldots\}.
\end{equation}
Read diagonal coefficients before truncation, even for $n_i=1$.

\begin{prop}\label{prod-reduction}
Assume $N$ is even and $p_1(TX)=0$ rationally. If some Pontryagin
number is nonzero, there is a nonempty set $I$ of factors with
\[
 r_i^0\ge4\text{ even},\qquad
 r_i^0+1=\delta_i\quad(i\in I),\qquad
 \sum_{i\in I}r_i^0=N .
\]
Moreover for every homogeneous $P(S_2,S_3,\ldots)$ of degree $N$
the integral in \eqref{prod-integral} equals
\begin{equation}\label{prod-factors}
 K \left[\prod_{i\in I}x_i^{r_i^0}\right]
 P\left(\left(\sum_{i\in I}
 \left(\sum_j w_{ij}^{2q}-\sum_a d_{ai}^{2q}\right)x_i^{2q}
 \right)_{q\ge2}\right)
\end{equation}
with the same positive rational constant $K$ for all $P$.
In fact $X$ is a disjoint union of products, one smooth String
complete intersection in each factor $i\in I$ with the original
positive degrees in that column. The number of products is
$K/\prod_{i\in I}C_i$, where $C_i=\prod_{a:d_{ai}>0}d_{ai}/\prod_j w_{ij}$.
\end{prop}

\begin{proof}
By Newton's identities and $S_1|_X=0$, some polynomial in the
$S_q$ for $q\ge2$ has nonzero integral. We successively remove
factors with positive diagonal coefficient, together with all
equations involving them. Use $F$, $S_q$, $m_i$, $r_i$ for the
remaining data. Carry along a quadratic form $p$ with
$pF=0$, starting with $p=S_1$ by \eqref{prod-p}. We retain a
nonzero integral of the same polynomial in the remaining $S_q$,
up to a positive factor. In particular $F\ne0$.

Call a remaining variable $x_i$ affected if a removed equation
involved it. The updates only decrease coefficients of $p$ and
leave all terms involving unaffected variables unchanged.
For an affected variable we maintain
\[
 x_i^3F=0,\qquad a_i:=[x_i^2]p\le r_i^0-1-\delta_i\le r_i-2 .
\]
Indeed its diagonal will decrease by at least two on first being
affected, and then $r_i\ge r_i^0+1$. Initially all variables are
unaffected and $a_i=r_i^0+1-\delta_i$ by \eqref{prod-delta}.

\medskip\noindent\emph{Removing a positive diagonal.}
Suppose $a_i>0$, and write $x=x_i$, $n=n_i$, $m=m_i$, $r=n-m$,
$a=a_i$. Then $r\ge0$. Denote by $F'$ the product of all current
equations independent of $x$. Omitting a positive scalar we have
\[
 F=F'\prod_{\alpha=1}^m(x+u_\alpha),\qquad
 \ell_\alpha=d_\alpha x+t_\alpha,\qquad
 u_\alpha=t_\alpha/d_\alpha
\]
for the equations involving $x$, reindexed here. Since $F'\ne0$,
the coefficient $aF'$ of $x^{m+2}$ in $pF$ rules out $r\ge2$.
Hence $r=0$ or $1$. The variable $x$ is unaffected, so $r=r_i^0$
and $a=r+1$ by \eqref{prod-delta}, since a positive $\delta_i$ is
at least three.

Write $e_j$, $h_j$ for the elementary and complete homogeneous
symmetric polynomials in the $u_\alpha$. Put
\[
 s=e_1,\qquad B=\sum_\alpha d_\alpha t_\alpha
 =\sum_\alpha d_\alpha^2 u_\alpha,\qquad p=ax^2-2Bx+p_0 .
\]
The mixed term is unchanged because $x$ is unaffected.
Modulo the annihilator of $F'$ in the other variables, comparison
of the coefficients of $x^m$ and $x^{m-1}$ in $pF=0$ gives
\[
 p_0\equiv2Bs-ae_2,\qquad
 0\equiv p_0s-2Be_2+ae_3\equiv(2B-as)h_2+a h_3 .
\]
The second relation is automatic for $m=0$. Since $B\ge s$
coefficientwise and $a\le2$, both summands on the right have
nonnegative coefficients. Hence $h_3F'=0$ and every triple
product of the $u_\alpha$ kills $F'$.

As $F'$ divides $F$, we can reduce modulo the annihilator of $F$ by
$ax^2\equiv2Bx-2Bs+ae_2$. Every monomial of degree at least four
in $x$ and the $u_\alpha$ then has at least three $u_\alpha$
in each reduced term, so kills $F$. Hence $x^{2q}$ and
$\ell_\alpha^{2q}$ drop out of every $S_q$ for $q\ge2$.
Now only $F$ can supply $x^n$ in \eqref{prod-integral}, so $m=n$,
$r=0$ and $a=1$. Extracting $x^n$ leaves $F'\prod_\alpha d_\alpha$
with the same dimension $N$. Replace $p$ by $p_0-(2Bs-e_2)$,
which kills $F'$ by the first congruence. The correction
\[
 2Bs-e_2=2\sum_\alpha t_\alpha^2+
 \sum_{\alpha<\beta}(2d_\alpha^2+2d_\beta^2-1)u_\alpha u_\beta
\]
involves only variables in the removed equations and lowers
each of their remaining diagonal coefficients by at least two.
Each such variable has cube killing $F'$ since $u_\alpha^3F'=0$
and all coefficients are nonnegative. For previously affected
variables extract the coefficient of $x^m$ in $x_j^3F=0$.
This proves the induction conditions.

\medskip\noindent\emph{No positive diagonal remains.}
All coefficients of $p$ are now nonpositive. Each monomial with a
strictly negative coefficient kills $F$ separately. In particular
$x_i x_j F=0$ for distinct variables in any one remaining equation,
since their mixed coefficient was already negative in $S_1$.
Let $I$ consist of the indices for which $x_i^3F\ne0$.
For $i\in I$ we have $a_i=0$ and $x_i$ is unaffected. Choose a surviving
monomial of $x_i^3F$. Each equation involving $x_i$ must have
contributed $x_i$ to it. Otherwise, if it contributed $x_j$,
switching that choice to $x_i$ and replacing the prefactor
$x_i^3$ by $x_i x_j$ would lower the exponent of $x_i$ by one
and preserve all the others. The resulting monomial would survive
in $x_i x_j F$, a contradiction. Hence $r_i=r_i^0\ge3$, and
\eqref{prod-delta} gives $r_i^0+1=\delta_i$.

For any such neighbouring $j$, the coefficient of $x_i^{m_i+1}$
in $x_i x_j F=0$ shows that $x_j F'=0$ for the product $F'$
omitting the $i$-equations. Consequently $F$ equals a positive
constant times $x_i^{m_i}F'$ and $x_j F=0$. In particular no
equation involves two indices in $I$. The product $F$ thus has
fixed exponent $m_i$ in each $x_i$ for $i\in I$.

All mixed terms of $\ell_a^{2q}$ kill $F$, as do all pure powers
of variables outside $I$ for $q\ge2$. Thus only the power sums
displayed in \eqref{prod-factors} are needed. For a nonzero integral
their monomials must supply exactly the exponents $r_i^0$ for $i\in I$.
These are even, sum to $N$ and are at least four.

All variables indexed by $I$ are unaffected, so no removed
equation meets $I$.
In the complementary product let $Y$ be cut out by the equations
independent of $I$. Their number is
$c-\sum_{i\in I}m_i^0=\sum_{j\notin I}n_j$. Every point of $Y$
lifts to $X$. Indeed, after fixing its coordinates the remaining
equations separate by $i\in I$. At most $m_i^0\le n_i-4$ equations
of positive degree have a common zero in each factor by the
projective dimension theorem applied on the finite cover in
\eqref{prod-integral}. This holds even if some specialize to zero.

Thus $Y$ lies in the smooth locus. At any lift its Jacobian rows
are independent and supported on the complementary factors, so
their square block is invertible. Hence $Y$ is finite and reduced.
Eliminating those columns leaves a surjective block for each $i\in I$.
Consequently the fibre over each point is a product of smooth
complete intersections in the smooth loci, String by
\eqref{prod-delta} and Proposition~\ref{vanish}. Their weight and
degree lists are independent of the point. Integration on this
disjoint union gives \eqref{prod-factors} with $K=\#Y\prod_{i\in I}C_i$.
\end{proof}

\begin{cor}
In real dimension $24$, $p_1(TX)=0$ rationally implies that all
Pontryagin numbers of $X$ vanish.
\end{cor}
\begin{proof}
For $4\le r_i^0\le12$ even, $r_i^0+1=\delta_i$ is a sum of
$3$, $8$, $12$ with nonnegative multiplicities, since $J_2(k)\ge k^2/\zeta(2)>13$
for $k\ge5$. The only possibilities are $r_i^0=8$, $10$.
They cannot sum to twelve. The proposition excludes every
nonzero Pontryagin number.
\end{proof}

\subsection{The Witten genus and the exterior-square index}
\begin{prop}\label{wall}
For a String complete intersection as in \sect{prod-sec},
with $N$ even and $N\ge8$, $\W(X)=0$. If $\A_2(X)\ne0$, then
\[
                 2N\in\{16,\,20,\,28,\,32,\,40,\,52\}.
\]
Every one of these real dimensions occurs in a single weighted
projective space.
\end{prop}

\begin{proof}
We may assume some Pontryagin number is nonzero.
By Proposition~\ref{prod-reduction}, $X$ is a disjoint union of
$K/\prod C_i$ products of String complete intersections, each with
vanishing Witten genus by Proposition~\ref{vanish}. Two or more
factors put $[X]$ in $J^2\subseteq\calC$. With one factor,
Proposition~\ref{weighted} gives
\begin{equation}\label{scaled-index}
       \A_2(X)=\deriv(X)=(K/C_i)\,\A_2^{\rm formal},
\end{equation}
where $\A_2^{\rm formal}$ is the last column of Table~\ref{exceptions},
extended by zero outside the table. The multiplier is one for
connected $X$. All six rows are realized by that table.
\end{proof}

\section{Filling the link with prescribed fibre size}\label{appfilling}

In \sect{join} the $\HP^1$ fibres over $S^{11}$ have relative
size one at the cut. To shrink the regular fibres at a fixed cut,
we prescribe the relative size and the outward curvature along
the link independently. The construction inserts an annulus
between the cap and the prescribed boundary.

Use the disk bundle $F$ and its boundary $L$ from \sect{qlink}.
Over a closed Riemannian manifold $(D,g_D)$ fix a principal
$\Sp(3)\times\Sp(1)$-bundle with connection. Equip the associated
$L$-bundle with the family $h_a(s)$ of Lemma~\ref{qpath} on the fibres.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<10\baselineskip\newpage\fi
\begin{samepage}
\begin{prop}\label{uniform}
There are constants $K>0$ and $\delta_0>0$ such that for every
\[
 0<\delta<\delta_0,\qquad 0<s_*\le1,\qquad
 \tfrac12\le f_*\le1,\qquad \tfrac1{16}\le\kappa\le\tfrac18
\]
the $F$-bundle over $D$ admits a metric of positive Ricci curvature
inducing
\begin{equation}\label{boundarymetric}
                 f_*^2g_D+\delta^2 h_a(s_*)^\nabla
\end{equation}
on its boundary. The outward shape operator acts by
$-K\delta/(8f_*)$ along $D$ and by $\kappa/\delta$ along $L$.
In particular the horizontal principal curvature is at least
$-K\delta/4$ uniformly in $s_*$ and $\kappa$.
\end{prop}
\end{samepage}

\begin{proof}
Choose $K$ large, then $\delta$ small independently of $s_*,f_*,\kappa$.
In particular require $K\delta^2\le1/14$.

\smallskip\noindent\emph{The annulus.}
On $r_-\le r\le1$ take $\gamma=dr^2/p^2+r^2h_a(s)$, $s=c/r$,
as in \eqref{gcone}. A dot denotes differentiation in $\log r$. Set
\[
 \begin{gathered}
 T=1+4|\log s_*|,\quad r_-=\exp(-T),\quad x=\log(r/r_-),\quad
 \eta=2|\log s_*|/T,\\
 c=r\exp\big(-\eta x(1-x/(2T))\big),\qquad
 q=\dot c/c=1-\eta(1-x/T),\\
 P=\kappa+\frac{K\delta^2}{8f_*},\qquad
 p=\frac{15P}{11+4q},\qquad \mu=\dot p/p=-\frac{4\dot q}{11+4q}.
 \end{gathered}
\]
Then $s$ is nonincreasing from $1$ to $s_*$, with $1/2\le q\le1$ and
$0\le\dot q\le1/2$. In the radial entry of $r^2\Ric_\gamma$ in \eqref{entries},
the choice of $p$ gives
\[
 p^2\big(4q(1-q)-4\dot q-(11+4q)\mu\big)=4p^2q(1-q).
\]
We have $P\le1/8+K\delta^2/4\le1/7$, so
$1/16\le p\le15/91<1/6$. Since $\mu\le0$ and $s\le1$, the other
two entries in \eqref{entries} are bounded below by $8-14/36$
and $12-(14+1/2)/36$, respectively. Hence $\Ric_\gamma\ge0$,
including at $s_*=1$.

Put $\alpha=K\delta^2/(16f_*P)$ and use the metric
\[
 \exp(2\alpha(1-r^2))\big(f_*^2g_D+\delta^2\gamma^\nabla\big).
\]
At $r=1$ we have $p=P$ and $q=1$. The outward logarithmic
derivatives of the horizontal and link lengths are
\[
 -2\alpha P/\delta=-K\delta/(8f_*),\qquad
 (1-2\alpha)P/\delta=\kappa/\delta .
\]
Since $\mu\ge-2/13$, in $\gamma$-unit frames
\[
 \Hess_\gamma r^2=2p^2\operatorname{diag}(1+\mu,\,I_{11},\,qI_4)
       \ge I/256,\qquad |d(r^2)|_\gamma\le1/3 .
\]
The fundamental fields have length $O(\delta r)$ before the conformal
change, since $h_a(s)\le h_\circ$. The connection estimates in
\sect{qlink} therefore give a uniform lower Ricci bound $-C$ in the
original unit frames. In these frames the Hessian of $r^2$ has
only a fibre block, scaled by $\delta^{-2}$. By \eqref{confric} the full
Ricci tensor after conformal change is bounded below by
\[
 -C+c_d\alpha/\delta^2-C_d\alpha^2/\delta^2,\qquad d=\dim D+16,
\]
with $c_d,C_d>0$ independent of the parameters. Since
$7K/16\le\alpha/\delta^2\le2K$, a large $K$ followed by a
small $\delta$ makes this positive.

\smallskip\noindent\emph{The cap.}
Set $f_-=\exp(\alpha(1-r_-^2))$ and $p_-=p(r_-)$. Use the cap
of \eqref{capmetric} with
\[
 f=f_-f_*,\qquad \tau=f_-\delta r_-,\qquad b=\alpha p_-r_-^2/\pi .
\]
For small $\delta$ we have $1\le f_-\le2$, $1/2\le f\le2$
and $0<\tau\le1$. The lower Ricci bound in \sect{inner} is
$-C+(2b-C_db^2)/\tau^2$. The inner radius cancels, giving
\[
 \frac b{\tau^2}
 =\frac{\alpha p_-}{\pi f_-^2\delta^2}
 =\frac{15K}{16\pi f_* f_-^2(11+4q(r_-))}
 \ge\frac K{64\pi}.
\]
First take $K$ large enough for the annulus and for
$K/(64\pi)>C$. Since $b=O(K\delta^2)$ uniformly, we can then
arrange $2-C_db\ge1$ by decreasing $\delta_0$. This proves
positivity on the cap even as $r_-\to0$.

\smallskip\noindent\emph{Gluing.}
Both boundary metrics at the seam are $f^2g_D+\tau^2 h_\circ^\nabla$.
The outward normal on the inner boundary of the annulus is
$-(p_-/(\delta f_-))\partial_r$. Add its principal curvatures
to \eqref{capslopes} and use $2\alpha p_-r_-^2=2\pi b$.
The sums multiplied by $\tau$ are
\[
 \pi b\quad\text{along }D,\qquad
 \pi/16+\pi b-\xi p_-\quad\text{along }L ,
\]
where $\xi=1$ in the $S^{11}$ directions and $\xi=q(r_-)$ in the
$\HP^1$ directions. Both are positive since $\xi\le1$ and
$p_-<1/6<\pi/16$.
Normal flow preserves the splitting, so the mixed entries vanish.
With $r=1$ omitted, smooth in an arbitrarily small neighbourhood
of the compact seam by \cite{hisR}, Proposition~2.11, then restore
the unchanged outer collar. Its width may depend on $s_*$. The
annulus extends the collar of the original disk bundle.
\end{proof}

\paragraph{Shrinking the regular fibres at a fixed cut.}
In Theorem~\ref{geometric} with $D\ne\varnothing$ take the tube
of \eqref{tubeprofile} and multiply $c$ and $\eps$ by $s_*$.
This leaves $p,q,\mu$ unchanged and replaces $s$ by $s_*s$.
In particular $s(\rho)=s_*$ for the new profile. The upper bounds
on $s^2$ in \sect{inner} still hold, and $h_a(s)\le h_\circ$
gives the same connection estimates. In \sect{outer} the data
$g,\omega,v$ are independent of $s_*$ and $\eps=8^7s_*\rho\le8^7\rho$.
Thus convergence to the positive horizontal limit in
\eqref{baseineq} is uniform in $s_*$ as $\rho\to0$.

With $f,\delta,z$ as in \sect{join}, take $f_*=f$ and $\kappa=1/8$
in Proposition~\ref{uniform}. For small $\rho$ we have $f\ge1/2$
and \eqref{boundarymetric} agrees with the tube at $r=\rho$.
The exterior curvatures are unchanged since the additional length
factor is constant. In the order $TD,S^{11},\HP^1$ the sums of
outward principal curvatures multiplied by $8\delta$ are
\[
 z-K\delta^2/f,\qquad z,\qquad 1+z-7/16 .
\]
Omit $TD$ when $d=16$. Since $\delta^2/(fz)=O(\rho^{2-\nu})$,
one sufficiently small $\rho$ works for every $0<s_*\le1$.
For each $s_*$ the smoothing in \sect{join} can be confined to
$r<r_0$. Hence $\eps$ can be made arbitrarily small with the
cut and the data $g,\omega,v$ on the compact exterior fixed.

\section{Computer calculations}\label{computer}
The directory \texttt{anc/} in the Hexagon source archive contains the
programs, data and transcripts. See \texttt{README.txt} in the root
directory for commands and outputs. The rows of \texttt{bases.csv} specify the
bases in \sect{bases}. The program \texttt{incidence.py} checks
the integral basis expansion in \sect{numberssec} and \eqref{pnums}.

With Python 3.10 or later and assertions enabled, run
\texttt{python3 anc/run\_checks.py} for the $23$
standard-library checks.
Add \texttt{--sympy} to run the two symbolic programs as well.
Nonzero minors over finite fields give
lower bounds for rational ranks. Dimension counts or rational
elimination give upper bounds. The program \texttt{lie\_checks.py} tests \sect{extra} for all
exceptional types and classical ranks through twelve. The tests of
Theorem~\ref{incbord} include $990$ oriented examples with $p_1(X)\ne0$.
The metric checks cover \sects\ref{qlink}--\ref{join} and
both gluings in Appendix~\ref{appfilling}.

\paragraph{Use of artificial intelligence.}
The mathematical sections following the literature review and
the accompanying calculations were generated with publicly available
AI models under my guidance.

\linespread{0.97}

\end{document}